\documentclass[11pt,a4paper]{article}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=27mm,headheight=23pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{183F6B}
\definecolor{link}{HTML}{155D68}
\usepackage[hypertexnames=false,colorlinks=true,urlcolor=link,citecolor=link,linkcolor=ink,
  pdftitle={A conditional sqrt(log\string_3 k) gain for log L(1/2,f) in the weight aspect},
  pdfkeywords={Hecke eigenforms, resonance, central values, Petersson trace}]{hyperref}
\renewcommand{\headrulewidth}{.3pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{ink}\leaders\hrule height\headrulewidth\hfill}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.5em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 1pt}{5pt}
\hypersetup{bookmarksdepth=2}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{hyp}[lemma]{Hypothesis}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\HH}{\mathcal H_k}
\newcommand{\EE}{\mathbb E}
\newcommand{\One}{\mathbf 1}
\newcommand{\avg}[1]{\langle #1\rangle_k}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ee}{\varepsilon}
\newcommand{\Hh}{\mathsf H}
\newcommand{\KL}{\operatorname{KL}}
\renewcommand{\author}[2][]{%
  \def\shortauthor{#1}\def\paperauthors{#2}%
  \hypersetup{pdfauthor={#2}}}
\newcommand{\email}[1]{\def\authoremail{#1}}
\newcommand{\address}[1]{\def\authoraddress{#1}}

\author[Z. Dong]{Zikang Dong}
\email{zikangdong@gmail.com}
\address{(Zikang Dong) School of Mathematical Sciences, Soochow University, Suzhou, China}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}\boldmath A conditional $\sqrt{\log_3 k}$ gain for $\log L(1/2,f)$\\[5pt]
in the weight aspect\par}
\vspace{6pt}{\large\scshape\paperauthors\par}
\end{center}
\begin{abstract}
For level-one holomorphic Hecke eigenforms of fixed weight
$k\equiv0\pmod4$, we study a gain of $\sqrt{\log_3 k}$ in
the size of the logarithm of a positive central value.
Under three long trace estimates, for each fixed $c>0$
and either sign,
\[
 \log L(1/2,f)=\pm c\sqrt{\frac{\log k\,\log_3 k}{\log_2 k}}+O_c(1)
\]
for at least
\[
 k\exp\left\{-\left(\frac{1+2e^{-3/2}}9+o(1)\right)c^2
                  \frac{\log k\,\log_3 k}{\log_2 k}\right\}
\]
forms. Under GRH a single additional signed trace estimate
suffices. This estimate remains open for the untwisted family.

For almost all prime quadratic twists with $q\equiv1\pmod4$
in $[k^\beta,2k^\beta]$, $\beta\ge2c^2$ fixed, GRH for Dirichlet
$L$-functions and the twists gives the small-value bound at
this scale. For untwisted forms GRH alone gives the constant
$2.10824990\ldots$ at the scale $\sqrt{\log k/\log_2 k}$.
Both one-sided bounds allow zeros.

In the local model the optimal length of a signed test is
$k^{(c^2/2+o(1))\log_3 k}$. Fix $0<\ee<c^2/2$. We remove the tail
of the smoothed prime sum while preserving all ordinary traces through
$k^{(c^2/2-\ee)\log_3 k}$. The least relative excess of the total
variation distance over the deleted probability has order
$(\log_2 k)^5\log_3 k/\log k$. Under the density bound $1+e^{-w}$,
$w\ge1$, the least excess tends to zero precisely when
$w=o(\log k/((\log_2 k)^5\log_3 k))$. Every such law violates
four signed bounds simultaneously. On a fixed prime interval,
GRH extends the mixed first moment to the full degree range
proved for the ordinary trace.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 11F67. Secondary 11F11, 11F72, 11M41.}
\begingroup
\small
\makeatletter
\renewcommand*\l@section{\vskip 1pt\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\tableofcontents
\endgroup

\clearpage
\section{Introduction}\label{intro}
Write $\log_j$ for the $j$-fold iterated natural logarithm.
We ask whether, at each sufficiently large weight divisible by
four, one can gain a factor $\sqrt{\log_3 k}$ over the scale
$\sqrt{\log k/\log_2 k}$ for large and small positive central
values. Our main result gives a conditional answer in both
directions, with a count in intervals of bounded logarithmic
width. For almost all prime quadratic twists we prove a
one-sided small-value result at the larger scale under GRH.

Soundararajan \cite[Theorem~3]{S} obtained the constant
$\sqrt2+o(1)$ in both directions at the smaller scale, allowing
zeros for small values. For any fixed positive constant below
$\sqrt2$, Gun and Lunia \cite[Theorem~1 and Remark~1.1]{GL}
gave a lower bound of order
$k(\log k)^{-11}\exp\{-3\log k/(2\log_2 k)\}$ for the large-value
count. Theorem~\ref{uncond} below gives at least
$k\exp\{-0.863\log k/\log_2 k\}$ forms at the larger constant
$1.69729558\ldots$ on this scale. The question of a growing
factor is motivated by the work of Bondarenko and Seip \cite{BS}
and de la Bret\`eche and Tenenbaum \cite{BT} on GCD sums and
the zeta function.

Let $k$ tend to infinity through multiples of four. Denote by
$\HH$ the set of normalized holomorphic Hecke eigenforms of weight
$k$ for $\mathrm{SL}_2(\mathbb Z)$ in the cuspidal subspace. We write
\[
 f(z)=\sum_{n\ge1}\lambda_f(n)n^{(k-1)/2}e^{2\pi inz},\qquad
 \lambda_f(1)=1,\qquad
 L(s,f)=\sum_{n\ge1}\frac{\lambda_f(n)}{n^s}\quad(\Re s>1).
\]
The completed function $(2\pi)^{-s}\Gamma(s+(k-1)/2)L(s,f)$
extends to an entire function and is invariant under $s\mapsto1-s$.
In particular the central point is not forced to be a zero.
The formula of Kohnen and Zagier \cite{KZ} gives
$L_f:=L(1/2,f)\ge0$. We put $\log0=-\infty$.

\subsection{The \texorpdfstring{$\sqrt{\log_3 k}$}{sqrt(log3 k)} gain}
For fixed $c>0$ choose one of the two signs and put
\[
 \boxed{\displaystyle v=\pm c\sqrt{\frac{\log k\,\log_3 k}{\log_2 k}}.}
\]
We use the harmonic average
\[
 \avg F=\sum_{f\in\HH}w_f F(f),\qquad
 w_f=\frac{\Gamma(k-1)}{(4\pi)^{k-1}(f,f)}
           \ll \frac{(\log k)^2}{k},
\]
where $(f,f)$ is the Petersson norm squared \cite[(16a)--(16c)]{S}.

\begin{theorem}[Conditional]\label{conditional}
Use the shifted prime weights of Section~\ref{common} to form
the three polynomials in \eqref{weights}. Suppose that
\begin{equation}\tag{F}\label{ftest}
 \avg{P_0}\ll1,\qquad
 \avg{L_f P_1}\gg e^v,\qquad
 \avg{L_f^2 P_2}\ll e^{2v}.
\end{equation}
Then for some fixed $C>0$ and all sufficiently large $k\equiv0\pmod4$,
\begin{equation}\label{goal}
 \#\{f\in\HH:e^{v-C}\le L_f\le e^{v+C}\}
 \ \ge\ k\exp\left\{-\left(\frac{1+2e^{-3/2}}9+o(1)\right)v^2\right\}.
\end{equation}
If \eqref{ftest} holds instead for the unshifted weights, the
same conclusion holds with the coefficient
$(1+2e^{-3/2})/9=0.16069559\ldots$ replaced by $1/4$.

For either choice, under GRH for the standard $L(s,f)$ it suffices
to assume the first two inequalities of \eqref{ftest} for the
corresponding smoothed polynomials. The constant $C$ may depend
on $c$ and the constants in the assumptions.
\end{theorem}

The middle inequality in \eqref{ftest} is a positive lower bound.
If the hypotheses hold separately for each sign, then
\[
 \min\left\{\max_{\substack{f\in\HH\\ L_f>0}}\log L_f,\
        \max_{\substack{f\in\HH\\ L_f>0}}\log\frac1{L_f}\right\}
 \ge c\sqrt{\frac{\log k\,\log_3 k}{\log_2 k}}-O_c(1).
\]
In fact \eqref{goal} gives $k^{1-o(1)}$ forms for each sign.
Zeros contribute to neither count.

\lead{What GRH supplies}
For positive values, Proposition~\ref{oneordinary} replaces
\eqref{ftest} by GRH and the single lower bound \eqref{oneerror}.
The test detects a gap around the central point. Its coefficients
involve neither central values nor zeros. The signed lower bound
is open. If zeros are allowed, the simpler prime sum in
\eqref{shortmult} suffices to detect small values on GRH.

\lead{The full gain for prime twists}
Assume GRH for Dirichlet $L$-functions and the twists in
Proposition~\ref{twistprop}. For each sufficiently large $k$
and almost every prime $q\equiv1\pmod4$ in $[k,2k]$, writing
$\chi_q=(\cdot/q)$, we obtain
\[
 \begin{aligned}
 &\#\left\{f\in\HH:0\le L(1/2,f\otimes\chi_q)
     \le\exp\left(-\sqrt{\frac{\log k\,\log_3 k}
                                  {2\log_2 k}}\right)\right\}\\
 &\hspace{11mm}\ge k\exp\left\{-\left(\frac1e+o(1)\right)
       \frac{\log k}{\sqrt{\log_2 k}\,\log_3 k}\right\}.
 \end{aligned}
\]
More generally one can take any fixed $c>0$ in the threshold
$e^{-|v|}$ if the primes lie in $[k^\beta,2k^\beta]$ with fixed
$\beta\ge2c^2$. The average over $q$ supplies cancellation
between square-free parts.

\lead{The untwisted small-value problem}
For the original family, Proposition~\ref{ordinaryoptimal}
gives under GRH and \eqref{ordinarythin}
\[
 \boxed{\displaystyle
 \#\{f\in\HH:0\le L_f\le e^{-|v|}\}
       \ge k\exp\{-(1/4+o(1))v^2\}.}
\]
Here \eqref{ordinarythin} is a single inequality for two sums
over square-free indices up to $k^{(c^2/2+o(1))\log_3 k}$, each
with a multiplier of length $k^{o(1)}$. Lemma~\ref{lowering}
gives positivity after grouping primes in each interval.
The length is optimal for signed tests in the local model.
Proposition~\ref{simultaneous} shows why agreement of the shorter
traces alone cannot imply \eqref{ordinarythin}.

Under GRH alone, failure of the corresponding count
\eqref{splitcount} with $u=e^2$ forces $(\log k)^{1-o(1)}$
distinct zeros of the product in \eqref{splitexp} within
$O((\log_2 k)^{-1/2})$ of $[0,1]$. These are zeros in a moment
parameter. We have no estimate excluding this alternative.
At the smaller scale, Theorem~\ref{grhmain} gives the constant
$2.10824990\ldots$ by three applications of Poisson summation.

\lead{What is known about the signed sums}
For the sparse square of Section~\ref{fourthrange}, the ordinary
trace with the multiplier \eqref{shortmult} is evaluated through
$k^{4-12/(\log_3 k)^2}$. At the highest degree there are
$N=k^{c^2/2+o(1)}$ square-free indices. For their polynomial $Q$,
\eqref{signedfull} gives
\[
 |\avg{QG}|\le\sqrt N\,k^{-(2+o(1))/(\log_3 k)^2}.
\]
The right side still tends to infinity. Changing the coefficients
allows us to discard all but a vanishing fraction of the degree
range in Proposition~\ref{radtop}. For the test in
\eqref{clipheight}, Proposition~\ref{bridge} shows that the forms
with $G\le0$ contribute at most $-1+o(1)$. The remaining forms
have harmonic mass at most
$\exp\{-(2+o(1))(\log k)\log_4 k/\log_2 k\}$.

\subsection{The length required for the gain}\label{lengthintro}
The three polynomials share a square factor. For the unshifted
weights the largest Hecke index is at most
\begin{equation}\label{limitlength}
 \exp\{(1/2+o(1))v^2\log_2 k\}
       = k^{(c^2/2+o(1))\log_3 k}.
\end{equation}
The shift replaces $1/2$ by $4(\cosh(3/2)-1)/9=0.60107094\ldots$
and reduces the loss in the count from $1/4$ to $0.16069559\ldots$.
Corollary~\ref{trade} gives the full dependence on the shift.
The exponent of $k$ grows without bound in both cases.

Proposition~\ref{formalF} evaluates the model averages.
In Section~\ref{conclusion} we give three one-sided error bounds
\eqref{longerrors} sufficient for \eqref{ftest}. These bounds are open even
for the shorter square. At the smaller scale
$v=\pm c\sqrt{\log k/\log_2 k}$, the count in \eqref{goal}
holds unconditionally for $0<c\le1$ and under GRH for
$0<c\le3/2$, with a more precise error term in \eqref{improvedcount}.

\lead{Why the length matters}
The main terms of the ordinary and first traces define a
finite-dimensional extremal problem. Let $\sigma_1(n)=\sum_{d\mid n}d$.
With $1\le m,n\le N$, consider the positive definite matrix
\[
 \mathcal A_N=\left(\frac{\sigma_1((m,n))}{\sqrt{mn}}\right)_{m,n\le N}.
\]
Indeed $\mathcal A_N=CC^*$ with
$C_{n,d}=\One_{d\mid n}\sqrt{d/n}$. The matrix $C$ is the
finite divisor operator studied by Hilberdink
\cite[Theorem~2.3]{Hil} at $p=2$ and $\alpha=1/2$.
His estimate gives the leading term for the largest eigenvalue.
M\"obius inversion connects the two extremes. The next result
retains the secondary term for each of them.

\begin{theorem}\label{matrix}
As $N\to\infty$, both $\log\lambda_{\max}(\mathcal A_N)$
and $-\log\lambda_{\min}(\mathcal A_N)$ are equal to
\begin{equation}\label{ev}
 2\sqrt{\frac{\log N}{\log_2 N-\log_3 N}}
                  \left(1+O\left(\frac1{\log_2 N}\right)\right).
\end{equation}
\end{theorem}
\lead{The spectral difference}
To resolve the difference in Theorem~\ref{matrix}, take
$\log N\sim(c^2/4)\log k\,\log_3 k$. Proposition~\ref{spectralgap}
gives, with Euler's constant $\gamma$,
\[
 \log\bigl(\lambda_{\max}(\mathcal A_N)\lambda_{\min}(\mathcal A_N)\bigr)
 =2\log_3 k+2\gamma
 -2\frac{\log_3 k-\log_4 k}{\log_2 k}
 +O_c\left(\frac1{\log_2 k}\right).
\]
By \eqref{kernel} the Rayleigh quotient compares the first and
ordinary model means of a square. For either sign, to attain a
signed log ratio $|v|$ the least nominal log length of the
square is
\[
 \frac{c^2}2\log k\,\log_3 k
 \left(1-\frac{\log_3 k-\log_4 k+O_c(1)}{\log_2 k}\right).
\]
This explains the leading exponent in \eqref{limitlength}
without giving an upper bound on central values.

\lead{The cost of preserving short traces}
For the smoothed prime sum $S$ in \eqref{shortmult},
Proposition~\ref{sharpsign} gives the same leading length even for
signed tests. Let $\mathcal E=\{|S|\ge |v|\}$ and fix $0<\ee<c^2/2$.
Among probability laws $\nu$ on the model coordinates which remove
$\mathcal E$ and agree with $\mu_0$ on every ordinary trace through
$k^{(c^2/2-\ee)\log_3 k}$, Proposition~\ref{simultaneous} gives
\[
 \boxed{\displaystyle
 \inf_\nu\left(\frac{\|\nu-\mu_0\|_{\rm TV}}{\mu_0(\mathcal E)}-1\right)
 \asymp_{c,\ee}\frac{(\log_2 k)^5\log_3 k}{\log k}.}
\]
With the further constraint $\nu\le(1+e^{-w})\mu_0$, $w\ge1$,
we can still have $\|\nu-\mu_0\|_{\rm TV}\sim\mu_0(\mathcal E)$
if and only if
\[
 \boxed{\displaystyle w=o\left(\frac{\log k}
            {(\log_2 k)^5\log_3 k}\right).}
\]
For every law with the stated deletion and moment conditions
and with density at most two, the left sides of
\eqref{ordinarysquare}, \eqref{clipheight}, \eqref{sharpwindowopen}
and \eqref{ordinarythin} equal $-1+o(1)$. In \eqref{ordinarythin}
the entire discrepancy can occur above the matching range.
These laws respect the local Hecke relations.

\lead{How far GRH takes the first moment}
On the fixed interval $(\log k)^2<p\le(\log k)^{2e}$,
Proposition~\ref{prop:grh} brings the mixed first moment
\eqref{first} up to the ordinary trace range under GRH. In terms
of the nominal length $k^\gamma$ of the Hermite square this gives
\[
 \gamma\le 2+\frac{e^{-1}\log_3 k-C}{\log_2 k}.
\]
The proof combines a bilinear trace estimate with bounds for large
central values on the terms of small model norm.
The exponent stays bounded, whereas \eqref{limitlength} requires
an exponent of order $\log_3 k$.

\lead{Guide to the proof}
Section~\ref{longwindow} proves Theorem~\ref{conditional}.
Sections~\ref{models} and~\ref{res} introduce the model and
the test by even powers. Section~\ref{modelF} studies the
long traces. Sections~\ref{lower} and~\ref{secondheight} prove
the model bounds and Theorem~\ref{matrix}. Section~\ref{comparison}
states the results without long trace hypotheses, proved in
the appendices.

\section{Proof of the conditional \texorpdfstring{$\sqrt{\log_3 k}$}{sqrt(log3 k)} gain}\label{longwindow}

We construct $P_0,P_2\ge0$ and a signed $P_1$ such that, on $P_1>0$,
\begin{equation}\label{comp}
 P_1\ll P_0,\qquad P_1\ll P_2,\qquad
 \log P_1\le (2+o(1))\sum_p u_p^2 .
\end{equation}
Only the first and last bounds are needed under GRH. All coefficients
are independent of the central values. Length means the largest index
with nonzero coefficient after Hecke multiplication.

\subsection{The common square}\label{common}
On the primes $\log k<p\le(\log k)^{\log_3 k}$ put
$t_p=\log p/\log_2 k$. Choose $u_p$ proportional to
\[
 \frac{1}{\sqrt p\,(t_p+e^{3/2}-1)}
 \quad\text{(shifted)},\qquad
 \frac{1}{\sqrt p\,t_p}
 \quad\text{(unshifted)}.
\]
In either case fix the proportionality constant by
\begin{equation}\label{centering}
 \sum_p\frac{2u_p}{(1+u_p^2)\sqrt p}=v-\tfrac12\log_2 k .
\end{equation}
Choose the solution with $\max_p|u_p|=o(1)$ throughout.
All factors in \eqref{weights} use this same choice.

For the calculation write $a=e^{3/2}-1$ or $0$, respectively.
By partial summation the sum of $1/(p(t_p+a))$ tends to
$\int_1^\infty\dd t/(t(t+a))=\log(1+a)/a$. We use continuous
limits at $a=0$. Thus the proportionality constant is
$(1+o(1))va/(2\log(1+a))$. Indeed, within a factor of two of
this value, $\max|u_p|\ll_c\sqrt{\log_3 k/\log_2 k}=o(1)$.
The left side of \eqref{centering} is continuous and strictly
increasing in that range and brackets the required value.
Using
\[
 \int_1^\infty\frac{\dd t}{t(t+a)^2}
 =\frac{\log(1+a)-a/(1+a)}{a^2},\qquad
 \int_1^\infty\frac{\dd t}{(t+a)^2}=\frac1{1+a},
\]
we obtain
\begin{equation}\label{twocost}
 \left(\frac{2\sum_p u_p^2}{v^2},
       \frac{2\sum_p u_p^2\log p}{v^2\log_2 k}\right)
 \longrightarrow
 \begin{cases}
 \displaystyle\left(\frac{1+2e^{-3/2}}9,\frac{4(\cosh(3/2)-1)}9\right)
       &\text{shifted},\\[5pt]
 (1/4,1/2)&\text{unshifted}.
 \end{cases}
\end{equation}
The first entry controls the count and the second the length.

Divide $(1,\log_3 k]$ into
$\lceil(\log_3 k-1)\log_3 k\rceil$ equal intervals $I_j$,
open on the left. Let
\[
 V_j=\sum_{t_p\in I_j}u_p^2,\qquad
 m_j=\left\lceil\left(1+\frac1{\log_3 k}\right)V_j\right\rceil.
\]
For each interval keep only degrees up to $m_j$ in the product
over its primes. With $[z^r]$ denoting coefficient extraction,
\[
 R_j=\sum_{r=0}^{m_j}[z^r]
        \prod_{t_p\in I_j}(1+zu_p\lambda_f(p)),\qquad
 R=\prod_j R_j,\qquad
 P=\frac{R^2}{\prod_p(1+u_p^2)}.
\]
The Hecke relation \eqref{hecke} shows that $R$ is supported
on square-free integers. The log length of $P$ is at most
$2\sum_j m_j(\sup I_j)\log_2 k$. The mesh and rounding contribute
$O(v^2\log_2 k/\log_3 k+(\log_3 k)^3\log_2 k)$, so
\eqref{twocost} gives the two length bounds in Section~\ref{lengthintro}.
For $P$ the lower endpoints give the same leading terms. Indeed,
$\max_p u_p^2=o(1)$ ensures that each bin contains at least $m_j$
primes. Taking the largest $m_j$ in each bin gives the largest
index of $R$, whose square occurs in $R^2$ with nonzero coefficient.

\subsection{A bound on the square}\label{conditions}
For each interval use the first two power sums
\[
 S_{j,l}=\sum_{t_p\in I_j}(u_p\lambda_f(p))^l,\qquad l=1,2 .
\]
To restrict both sums to a common window, put
\[
 D=(\log_3 k)^4\sum_j\frac{(S_{j,1}-2V_j)^2+(S_{j,2}-V_j)^2}{V_j^2}.
\]
We need only the following upper bound,
\begin{equation}\label{capP}
        D\le1\quad\Longrightarrow\quad
        \log P\le (2+o(1))\sum_p u_p^2 .
\end{equation}
Indeed, on $D\le1$ the two sums are $(2+o(1))V_j$ and
$(1+o(1))V_j$ uniformly. By Deligne's bound \cite{Del},
on $|z|=1$ the logarithm of the modulus of the $j$th product
is
\[
 S_{j,1}\Re z-\tfrac12 S_{j,2}\Re(z^2)+O(V_j\max_p|u_p|)
 \le (3/2+o(1))V_j.
\]
Here $2\Re z-\Re(z^2)/2=3/2-(1-\Re z)^2$. Cauchy's estimate
bounds $|R_j|$ by $m_j+1$ times the maximum modulus.
Since $\sum_j\log(m_j+1)=o(v^2)$, squaring and dividing by
the normalizing product gives $\log P\le(2+o(1))\sum_p u_p^2$.
This proves \eqref{capP}.

\subsection{A common Fourier cutoff}\label{primeblocks}
Put $x=k^\delta$ with fixed $0<\delta\le1/2$.
We may take $\delta=1/2$ for Theorem~\ref{conditional}.
Extend $u_p$ by zero outside the resonator. Set
\[
 a_p=\frac{2u_p}{1+u_p^2},\qquad
 A=\sum_{p\le x}\frac{\lambda_f(p)-a_p}{\sqrt p},
 \qquad B=\sum_{p\le x}\frac1p=\log_2 k+O_\delta(1).
\]
For the smoothed version under GRH replace the summand of $A$ by
\[
 \frac{q(p)\lambda_f(p)-a_p}{\sqrt p}
      +\frac{q(p^2)\lambda_f(p^2)}{2p},\qquad
 q(n)=e^{-\log n/\log x}\max(1-\log n/\log x,0).
\]
Write $\tau=v-\tfrac12\log_2 k$ as in \eqref{centering}.
The smoothed sum satisfies, on GRH,
\begin{equation}\label{grhpoly}
 \log L_f\le \tau+A-B/2+O_\delta(1).
\end{equation}
To see this, take $\lambda=1$ in
\cite[proof of Theorem 2.1, (13)]{Ch}. For the prime squares
the coefficient of the logarithmic derivative divided by
$\log p$ is $\lambda_f(p^2)-1$. Furthermore
$\sum_{p\le x} q(p^2)/p=B+O(1)$ by partial summation.
Higher powers contribute $O(1)$ by Deligne, and the conductor
term is $O(1/\delta)$.

Put all primes $p\le k^{1/(\log_2 k)^2}$ into a block denoted by $*$.
Group the remaining primes by
$k^{\delta 2^{-j-1}}<p\le k^{\delta 2^{-j}}$, $j\ge0$,
retaining only nonempty intersections with $(k^{1/(\log_2 k)^2},x]$.
Denote the parts of $A,B$ by $A_\nu,B_\nu$.
We have $B_*\sim\log_2 k$ and the other blocks have bounded reciprocal
mass. For a large fixed $K$ choose
\[
 n_*=\lceil K{\log_2 k}\rceil,\qquad n_j=\lceil K(j+1)^2\rceil,\qquad
 T_n(z)=\sum_{r=0}^n z^r/r! .
\]
Fix one even nonnegative smooth function $\psi$ of integral one,
supported in $(-1,1)$, whose Fourier transform is strictly positive
on the real axis. Such a function is obtained from any even,
nonnegative smooth function $\eta$ of integral one supported in
$(-1/2,1/2)$ by taking
\[
 \psi(t)=\int_1^2 s(\eta*\eta)(st)\dd s .
\]
Its transform is $\int_1^2|\widehat\eta(\xi/s)|^2\dd s>0$, since
$\widehat\eta$ is entire and $\widehat\eta(0)=1$.
For real $|\alpha|\le1$ use
\begin{equation}\label{Fourier}
 Q_\alpha=\int_{\mathbb R}\psi(t)e^{-itB}
                \prod_\nu T_{n_\nu}((\alpha+it)A_\nu)\dd t .
\end{equation}
The product is a polynomial in the prime sums. As $t$ varies
only its coefficients change. Thus \eqref{Fourier} still defines
a finite Hecke polynomial.

\subsection{Normalization and comparison}\label{definitionF}
Fix a sufficiently large constant $R_0$, then choose $K$ sufficiently
large. The weights in \eqref{ftest} are
\begin{equation}\label{weights}
 \begin{aligned}
 P_0&=\sqrt B\, e^{-B/2}P|Q_{1/2}|^2,\\
 P_1&=\sqrt B\, e^{ B/2}P|Q_0|^2
 \left(1-D-\frac{(A-B)^2}{R_0^2}
              -10^4\sum_\nu\frac{A_\nu^2}{n_\nu^2}\right),\\
 P_2&=\sqrt B\, e^{3B/2}P|Q_{-1/2}|^2 .
 \end{aligned}
\end{equation}
The extra factors have length $k^{O(K/\log_2 k+K\delta)}$.
Indeed the initial block contributes $O(K/\log_2 k)$ to
the exponent of $k$ and the others contribute
$O(\sum_j n_j\delta 2^{-j})=O(K\delta)$. The quadratic
insertions obey the same bound, while the length of $D$ is
at most $(\log k)^{4\log_3 k}$. This leaves both leading exponents in Section~\ref{lengthintro} unchanged.

If $P_1>0$, then
\[
 D\le1,\qquad |A-B|\le R_0,\qquad
 |A_\nu|\le n_\nu/100\quad\text{for every block}.
\]
Taylor's formula now gives, for $|\alpha|\le1$,
\begin{equation}\label{samecut}
 e^{-\alpha A}Q_\alpha
 =\int\psi(t)e^{it(A-B)}\dd t+O(e^{-K/4}).
\end{equation}
Indeed $|(\alpha+it)A_\nu|\le n_\nu/50$ on the support,
so the relative error per block is $O(e^{-n_\nu/2})$.
The integral is bounded below by a positive constant depending
on $R_0$. On this set
\[
 P_1\ll \sqrt B\,e^{B/2}P\asymp P_0\asymp P_2.
\]
Since $B=O(\log_2 k)=o(v^2)$, \eqref{capP} proves \eqref{comp}.

\begin{proof}[Proof of Theorem~\ref{conditional}]
Since $L_f\ge0$, the middle inequality of \eqref{ftest} gives
$\sum_{P_1>0}w_fL_fP_1\gg e^v$. By \eqref{comp} the contributions
below $e^{v-C}$ and above $e^{v+C}$ on this set are bounded,
respectively, by constant multiples of
\[
 e^{v-C}\avg{P_0}\ll e^{v-C},\qquad
 e^{-v-C}\avg{L_f^2P_2}\ll e^{v-C}.
\]
In the smoothed case, GRH and \eqref{grhpoly} give
$\log L_f\le v+O(1)$ there, since $A=B+O(1)$ and
$\tau=v-\tfrac12\log_2 k$. The upper range is then empty for
large fixed $C$.

Choose $C$ so that the interval retains mass $\gg e^v$.
On the interval a single positive term is at most
\[
 \frac{(\log k)^2}{k}\,e^{v+C}
       \exp\left\{(2+o(1))\sum_p u_p^2\right\}
\]
up to a constant factor. Dividing cancels $e^v$ for either sign.
The first entry of \eqref{twocost} now gives \eqref{goal} and its
unshifted version since $\log_2 k=o(v^2)$.
\end{proof}

\section{The local model for the three traces}\label{models}
In the local model each $\lambda_f(p)$ is replaced by a real
coordinate. The Hecke relations extend this substitution to
every index. For a polynomial $H$ we use the following means.
\[
 \begin{array}{c|l}
 \text{average} &\text{formal main term}\\ \hline
 \avg{H} &\EE_0 H\\
 \avg{L_fH} &2\EE_1 H\\
 \avg{L_f^2H}&2 C_k\EE_2 H+2\left.\partial_w\EE_{2,w}H\right|_{w=0}
 \end{array}
\]
The short trace formulas giving these expressions appear in
Appendix~\ref{inputs}. At the lengths in Section~\ref{lengthintro} we
will evaluate only the model side of the table.
Throughout we use Deligne's bound \cite{Del}
$|\lambda_f(p)|\le2$ and its consequence $|\lambda_f(n)|\le d(n)$,
where $d(n)$ counts the divisors of $n$.
All constants may depend on fixed parameters. The asymptotic
notation refers to $k\to\infty$ unless a different variable is
specified.

\subsection{The local measures}
Write $\mu_0$ for the product of the Sato--Tate laws
$\sqrt{4-u^2}\,\dd u/(2\pi)$ on $[-2,2]$ over the primes in use.
Only finite products of laws occur. Let $U_p$ be the coordinates,
$U_1=1$, and define $U_n$ by the same relations as the Hecke
eigenvalues,
\begin{equation}\label{hecke}
 U_m U_n=\sum_{b\mid(m,n)} U_{mn/b^2}.
\end{equation}
The $U_n$ form an orthonormal system by the formula
$U_{p^j}(2\cos t)=\sin((j+1)t)/\sin t$.
Put
\[
 K_p(u)=(1-u/\sqrt p+1/p)^{-1},\qquad
 \dd\mu_1=K\,\dd\mu_0,\qquad K=\prod_p K_p(U_p).
\]
Use $\EE_i$ for expectation under $\mu_i$. The expansion
$K_p=\sum_{j\ge0}U_{p^j}p^{-j/2}$ gives
\[
 \EE_0 U_n=\One_{n=1},\qquad \EE_1 U_n=n^{-1/2}.
\]
The formal main terms for $\avg F$ and $\avg{L_f F}$ are
$\EE_0F$ and $2\EE_1F$ respectively. Here $F$ denotes the same
formal Hecke polynomial evaluated on the family or in the model.

\subsection{The tilted basis}
For $i=0,1$ set $P_{p,0}=1$ and
$P_{p,j}=U_{p^j}-i p^{-1/2}U_{p^{j-1}}$ for $j\ge1$.
The index $i$ is an integer. These polynomials are orthonormal
for the $p$-component of $\mu_i$. For $i=1$ this follows from
\[
 \EE_1 U_{p^a} U_{p^b}
          =\sum_{j=0}^{\min(a,b)}p^{-(a+b-2j)/2}.
\]
Multiplication by $U_p$ sends $P_{p,0}$ to $P_{p,1}+i p^{-1/2}$
and $P_{p,j}$ to $P_{p,j+1}+P_{p,j-1}$ for $j\ge1$.
Changing to the product basis preserves support on $n\le N$,
since only divisors of $n$ arise in the change of basis.

In particular,
\begin{equation}\label{kernel}
 \EE_1(U_mU_n)=\frac1{\sqrt{mn}}\sum_{d\mid(m,n)}d .
\end{equation}
Consequently the quotient $\EE_1|R|^2/\EE_0|R|^2$ on the span
of the $U_n$ with $n\le N$ is precisely the Rayleigh quotient of
$\mathcal A_N$.

\subsection{A differentiated main term}\label{modelcheck}
For the second moment define the multiplicative functional
$\EE_{2,w}U_n=d(n)n^{-1/2-w}$ where $d(n)$ counts divisors.
Its local density relative to $\mu_0$ is
\[
 (1-z^2)(1-zU_p+z^2)^{-2},\qquad z=p^{-1/2-w}.
\]
This follows by differentiating the generating series in
Section~\ref{models}. We take $|w|\le1/\log k$, and write $\EE_2$
at $w=0$. The constant in the table is
\[
 C_k=2\log(k/2)-2\log(2\pi)+2\gamma_{\rm E}.
\]
The third entry evaluated at $U_n$ equals
$2d(n)(C_k-\log n)/\sqrt n$. For complex $w$ the functional
need not be positive.

\section{An alternative using even powers}\label{res}
A simpler variant of Theorem~\ref{conditional} uses an
auxiliary polynomial of length $k^{o(1)}$. It locates
$\log L_f$ to within $O_c(\sqrt{\log_2 k})$. The shorter
auxiliary polynomial also permits the length refinement
in Section~\ref{refined}.

\subsection{Changing the prime weights}
Put
\[
 M=\frac{\log k}{\log_2 k},\qquad
 \Phi=\sqrt{M\log_3 k}.
\]
Thus $v=\pm c\Phi$ in Theorem~\ref{conditional}. All statements
in this section also hold with $\Phi$ replaced throughout by
$\sqrt M$, as used in the appendices.

Let $g$ be a positive piecewise smooth function on
$[1,\infty)$ with finitely many pieces, $g(t)\asymp1/t$ and
$g'(t)\ll t^{-2}$ on each piece. Write
\begin{equation}\label{costs}
 c=\int_1^\infty g(t)\frac{\dd t}t,\quad
 h=\frac12\int_1^\infty g(t)^2\dd t,\quad
 d=\frac12\int_1^\infty g(t)^2\frac{\dd t}t .
\end{equation}
We use $v=\pm c\Phi$ with this value of $c$. The constants $h$
and $d$ measure the length and the loss in the count, respectively.
For the unshifted choice $g(t)=c/t$ these integrals give $h=c^2/2$
and $d=c^2/4$.

\subsection{Choice of the coefficients}\label{powerscale}
Write $t_p=\log p/\log_2 k$.
Set $y=k^{1/(\log_2 k)^2}$. Reserve the
primes with $t_p>\log_3 k$ and $p\le y$ for the auxiliary sum
\[
 T=\frac1b\sum_{\substack{t_p>\log_3 k\\p\le y}}
       \frac{\lambda_f(p)}{\sqrt p},\qquad
 b^2=\sum_{\substack{t_p>\log_3 k\\p\le y}}\frac1p
     =\log_2 k-3\log_3 k-\log_4 k+O(1).
\]
For $1<t_p\le\log_3 k$ choose $u_p$ proportional to
$g(t_p)/\sqrt p$, with $\max_p|u_p|=o(1)$, so that
\[
 \sum_p\frac{2u_p}{(1+u_p^2)\sqrt p}=v-\frac{b^2}2 .
\]
The proportionality constant is $(1+o(1))v/(2c)$.
Indeed, within a factor of two of $v/(2c)$,
$\max|u_p|\ll_g\sqrt{\log_3 k/\log_2 k}$ and
$\sum_p g(t_p)/p=c+o(1)$ by partial summation. The argument of
Section~\ref{common} applies also to the centers $v$ and
$v-(\log_2 k)/2$.

Use the construction of Sections~\ref{common}--\ref{conditions}
for $V_j,m_j,R_j,R,P,D$, subdividing at the breakpoints of
$g$ first. Divide each piece into equal intervals, taking the
ceiling of its length times $\log_3 k$ for their number.
At a breakpoint use the value from the left and assign the
endpoint to that interval. The finitely many possible endpoint
primes have total reciprocal mass $O_g(1/\log k)$. Unrestricted
prime sums in the resonator use $1<t_p\le\log_3 k$.
The prime number theorem and partial summation give
\begin{align}
 V:=\sum_j V_j&=(d/2+o(1))\Phi^2,\qquad
             \min_j V_j\gg_g \Phi^2/(\log_3 k)^4,\label{mus}\\
 \sum_p u_p^2\log p&=(h/2+o(1))\Phi^2\log_2 k.\label{budget}
\end{align}
Indeed $\sum_{t_p\in I_j}1/p\sim\int_{I_j}\dd t/t$ uniformly,
by the classical prime number theorem with its exponential error
term \cite[Chapter~5]{IK}. Replacing $g$ by its left limit at the right endpoint
within each interval incurs a relative error $O(1/\log_3 k)$.
The tails beyond $\log_3 k$ in \eqref{costs} are $o(1)$.
By \eqref{budget} every index in $R$ has logarithm at most
$\sum_j m_j(\sup I_j)\log_2 k\le(h/2+o(1))\Phi^2\log_2 k$.
The mesh costs $O(V \log_2 k/\log_3 k)$ and rounding costs $O((\log_3 k)^3\log_2 k)$.

\subsection{The power tests}
Normalize the even powers by
$\Hh_\ell(t)=t^{2\ell}/(2\ell-1)!!$ with $\ell=\lfloor(b^2+1)/2\rfloor$.
Consider the following three averages.

\begin{hyp}\label{hyp}
For all sufficiently large admissible weights,
\begin{equation}\tag{T}\label{tests}
 \boxed{\begin{aligned}
 \avg{P\Hh_\ell(T)}&\ll 1,\\
 \left\langle L_fP\left(1-D-\frac{(T-b)^2}4\right)\right\rangle_k
    &\gg e^{v-b^2/2},\\
 \avg{L_f^2P\Hh_\ell(T-2b)}&\ll e^{2v-b^2}\log k .
 \end{aligned}}
\end{equation}
\end{hyp}
The middle inequality is a lower bound in the real order.
Each line is a single family average. All coefficients are
chosen independently of the values of $L_f$. By \eqref{hecke}
the factors multiplying $P$ increase the length by at most
$(\log k)^{4\log_3 k}y^{2\ell+2}=k^{o(1)}$. Thus the maximum
Hecke index is at most $\exp((h+o(1))\Phi^2\log_2 k)$.

\begin{prop}\label{windowprop}
Under \eqref{tests}, at least $k\exp(-(d+o(1))\Phi^2)$ forms satisfy
\[
 L_f>0,\qquad \log L_f=v+O_g(\sqrt{\log_2 k}),
\]
where the implied constant may depend on the constants in
\eqref{tests}.
\end{prop}

\begin{proof}
By mass on a set we mean its harmonic sum with the indicated
weight. Use the window $D+(T-b)^2/4\le1$. By nonnegativity of $L_f$
\cite{KZ}, the middle line gives $L_fP$ mass $\gg e^{v-b^2/2}$
on this window. There $T=b+O(1)$, so
\[
 \log\Hh_\ell(T)=b^2/2+O(\sqrt{\log_2 k}),\qquad
 \log\Hh_\ell(T-2b)=b^2/2+O(\sqrt{\log_2 k}).
\]
Indeed Stirling gives $\log\Hh_\ell(t)=t^2/2+O(1)$ when
$\big||t|-\sqrt{2\ell}\big|\le C$ for fixed $C$.
The other two lines of \eqref{tests} therefore control the two
tails around the same center $v$.

\lead{Size of the weight on the window}
Uniformly on $D\le1$ we have
\begin{equation}\label{sizeP}
 \log P=(d+o(1))\Phi^2 .
\end{equation}
To prove this, for interval $I_j$ put
$F_j(w)=\prod_{t_p\in I_j}(1+w u_p\lambda_f(p))$.
Then $R_j$ is the Taylor polynomial of $F_j$ through degree
$m_j$ evaluated at 1. Uniformly for $|w|\le2$,
\[
 \log|F_j(w)|= S_{j,1}\Re w-\tfrac12 S_{j,2}\Re(w^2)
                  +O(V_j\max |u_p|).
\]
This uses Deligne's bound and $\max|u_p|=o((\log_3 k)^{-C})$ for every
fixed $C$. On the window $S_{j,1}=2V_j+O(V_j/(\log_3 k)^2)$ and
$S_{j,2}=V_j+O(V_j/(\log_3 k)^2)$, so $\log F_j(1)=(3/2+o(1))V_j$.
For $\rho=1+1/(2\log_3 k)$, completing the square in $\cos(\arg w)$
gives
\[
 \log\frac{\max_{|w|=\rho}|F_j(w)|}{F_j(1)}
 \le \frac{(S_{j,1}-2S_{j,2})^2}{4S_{j,2}}
                +\frac{\rho^2-1}{2} S_{j,2}+o(V_j/(\log_3 k)^2).
\]
By Cauchy's estimate the logarithm of the relative truncation
error is at most this bound minus $m_j\log\rho+\log(\rho-1)$.
It is $\le-(1/4+o(1))V_j/(\log_3 k)^2$, uniformly in $j$.
This proves \eqref{sizeP} since $\sum_p\log(1+u_p^2)\sim V$.

\lead{Completing the proof}
On the selected window, the first line of \eqref{tests} bounds
the $L_fP$ mass below $e^{v-C\sqrt{\log_2 k}}$ by
\[
 e^{v-b^2/2}\exp\{-(C-O(1))\sqrt{\log_2 k}\}.
\]
Above $e^{v+C\sqrt{\log_2 k}}$ the last line gives the same bound
up to a factor $e^{\log_2 k-b^2}$. Since $\log_2 k-b^2=o(\sqrt{\log_2 k})$,
a large fixed $C$ leaves mass $\gg e^{v-b^2/2}$ in the stated interval.
Divide by the maximum of $w_fL_fP$ there, using \eqref{sizeP}
and $w_f\ll (\log k)^2/k$ from \cite[(16a)--(16c)]{S}. This gives the
claimed count. The first line also bounds the ordinary harmonic
mass of the joint window by $\exp(-(d+o(1))\Phi^2)$.
\end{proof}

For the unshifted weights $g(t)=c/t$ we obtain
\begin{equation}\label{powergoal}
 \#\{ f\in\HH : L_f>0,\ |\log L_f-v|\le C\sqrt{\log_2 k}\}
 \ge k\exp\{-(1/4+o(1))v^2\}.
\end{equation}
Here $C$ is sufficiently large. This conclusion
uses \eqref{tests} alone. The bounded window of
Theorem~\ref{conditional} requires the Fourier weights in \eqref{ftest}.

\subsection{One-sided estimates}\label{two}
\begin{cor}\label{onesided}
Omit the auxiliary primes and normalize the weights by
$\sum_p 2u_p/((1+u_p^2)\sqrt p)=v$.
Assume the estimates in the row for the chosen sign.
Both lower bounds below are positive.
\begin{equation}\label{twoT}
 \begin{array}{c|cc}
 +&\avg{L_fP(1-D)}\gg e^{c\Phi}&\avg P\ll1\\[2pt]
 -&\avg{P(1-D)}\gg1&\avg{L_fP}\ll e^{-c\Phi} .
 \end{array}
\end{equation}
For some large fixed $C$ there are at least
$k\exp(-(2d+o(1))\Phi^2)$ forms with $L_f\ge e^{c\Phi}/C$ in
the first case and $k\exp(-(d+o(1))\Phi^2)$ forms with
$0\le L_f\le C e^{-c\Phi}$ in the second.

\end{cor}
\begin{proof}
In the first row, on $D\le1$ the $L_fP$ mass is
$\gg e^{c\Phi}$. The part below the stated threshold contributes
$O(e^{c\Phi}/C)$. Apply \eqref{sizeP} and Cauchy--Schwarz with
$\avg{L_f^2}\ll \log k$ to the remaining mass.
For the second row the $P$ mass on $D\le1$ is $\gg1$ and
the part above $C e^{-c\Phi}$ costs $O(1/C)$ using the mixed test.
For clarity, let $\mathcal E$ denote the surviving set in either
row, including $D\le1$. The preceding estimates give, respectively,
\[
 e^{c\Phi}\ll e^{(d+o(1))\Phi^2}
 \left(\frac{\#\mathcal E\,(\log k)^3}{k}\right)^{1/2},
 \qquad
 1\ll e^{(d+o(1))\Phi^2}\frac{\#\mathcal E\,(\log k)^2}{k}.
\]
Here we used \eqref{sizeP} and the bound for $w_f$.
In both cases $\Phi+\log_2 k=o(\Phi^2)$. The small-value statement
allows central zeros.
\end{proof}

\subsection{Evaluation of the formal main terms}\label{expect}
We now evaluate the main terms predicted by the local laws. This calculation is also
used in Appendix~\ref{actual}, where the arithmetic errors can be
estimated. In the following formulas the complex parameter $w$
of the differentiated main term satisfies $|w|\le1/\log k$.
At a prime $p$ put $z=p^{-1/2-w}$.

\lead{Product calculations}
Before the degree cutoffs the local means of the squared factor
under $\EE_0,\EE_1,\EE_{2,w}$ are respectively
\[
 1+u_p^2,\quad
 1+u_p^2(1+1/p)+2u_p/\sqrt p,\quad
 1+u_p^2(1+3z^2)+4u_pz .
\]
Dividing their products by $\prod_p(1+u_p^2)$ gives, uniformly in $w$,
\[
 1,\qquad (1+o(1))e^{v-b^2/2},\qquad
 (1+o(1))e^{2v-b^2}.
\]
To see this, expand the logarithm of each normalized factor.
The quadratic errors sum to $O(\sum u_p^2/p)=O(V/\log k)=o(1)$.
Replacing $p^{-w}$ by $1$ in the linear term also costs $o(1)$,
since
\[
 \sum_p |u_p|(\log p)/\sqrt p
       \ll \Phi\log_2 k\log(2\log_3 k)=o(\log k).
\]

To bound discarded terms replace $u_p$ and $z$ by absolute values
in the monomial expansion. The factors for a pair of subsets
are then nonnegative. This follows from \eqref{hecke} and
$\EE_{2,w}U_n=d(n)n^{-1/2-w}$ after taking absolute values.
Divide by the total product to obtain a probability measure on
such pairs.
In the resulting positive product a given member of a pair of
monomials contains $p$ with probability
\[
 u_p^2(1+o(1/\log_3 k)),
\]
uniformly, since $\min |u_p|\sqrt p\gg \Phi/\log_3 k$ and
$\max u_p^2=o((\log_3 k)^{-C})$ for any fixed $C$.
Selections at different primes are independent. Bernstein's
inequality and a union bound give relative loss
$\ll (\log_3 k)^2\exp(-c_1\Phi^2/(\log_3 k)^6)$ in the positive product.
This exponential saving absorbs the factor $\exp(O(\Phi))$ needed to compare
opposite signs. All three estimates persist after the cutoffs.

Under either $\mu_0$ or $\mu_1$ weighted by the untruncated
squared product and normalized, coordinates remain independent.
For $i=0,1$ the local means satisfy
\[
 \EE_{\rm tilt} U_p=2u_p+O(|u_p|^3+p^{-1/2}),\qquad
 \EE_{\rm tilt} U_p^2=1+O(u_p^2+p^{-1/2}).
\]
This follows by expansion using the first four Sato--Tate moments.
Thus $\EE_{\rm tilt} S_{j,1}=2V_j+o(V_j/(\log_3 k)^C)$ and
$\EE_{\rm tilt} S_{j,2}=V_j+o(V_j/(\log_3 k)^C)$ for any fixed $C$.
Both variances are $O(V_j)$. By \eqref{mus} the expectation of
$D$ tends to zero. The cutoffs preserve this conclusion.
Indeed the squared norm of the discarded polynomial under each
law is bounded by the discarded positive-pair sum just estimated. Apply Cauchy--Schwarz and use
$\sup D\le\exp(O(\log_2 k\,\log_3 k))$.

For the Fourier weights use the centering
\eqref{centering} in place of $v-b^2/2$. The same proof
works for every fixed profile in Section~\ref{frontier}, including
both choices in Section~\ref{common}. We now complete the model calculation for
\eqref{tests}.
The auxiliary primes are disjoint. Under $\EE_1$ the mean of $T$
is $b$ and the variance is 1 by the local recurrence.
Under $\EE_0$ and $\EE_{2,w}$, respectively, we have
\[
 \EE_0\Hh_\ell(T)=1+o(1),\qquad
 \EE_{2,w}\Hh_\ell(T-2b)=1+o(1).
\]
Indeed for $i=0,2$ the generating function of $T-ib$ is
$e^{s^2/2}(1+o(1))$ on $|s|\le 3\sqrt{\log_2 k}$, uniformly in $w$.
The local expansion and coefficient estimate are detailed in
Section~\ref{calibrate}. In particular the parameter derivative
at zero in the second formula is $o(\log k)$ by Cauchy's inequality.

The formal main terms in \eqref{tests} are therefore
\[
 1+o(1),\qquad (3/2+o(1))e^{v-b^2/2},\qquad
                        (4+o(1))e^{2v-b^2}\log k.
\]
For the middle term the main constant is $2(1-1/4)$, by the
variance of $T$. For the last term Cauchy's inequality applied
to the entire normalized product on $|w|=1/\log k$ bounds its
derivative at zero by $o(e^{2v-b^2}\log k)$.
For \eqref{twoT}, replace $v-b^2/2$ by $v$
throughout and omit $T$. The formal values in the positive row
are $(2+o(1))e^{c\Phi}$ and $1+o(1)$. The negative row gives
$1+o(1)$ and $(2+o(1))e^{-c\Phi}$, in that order.
Appendices~\ref{fourth} and~\ref{actual} bound the arithmetic
errors at the smaller scale $\sqrt M$.

\section{Long traces for the \texorpdfstring{$\sqrt{\log_3 k}$}{sqrt(log3 k)} gain}\label{modelF}
\subsection{The three model averages}
We now return to the bounded interval of Theorem~\ref{conditional}.
The normalizing factors in \eqref{weights} give the following
model estimates.

\begin{prop}\label{formalF}
For $R_0$ sufficiently large and $K$ sufficiently large in terms
of $R_0$, the polynomials in \eqref{weights} for either choice
in Section~\ref{common} satisfy
\[
 \EE_0P_0\ll 1,\qquad
 \EE_1P_1\gg e^v,\qquad
 \sup_{|w|\le 1/\log k}|\EE_{2,w}P_2|\ll e^{2v}/\log k .
\]
The first two estimates hold also for the smoothed polynomials.
The estimates extend to every fixed profile of Section~\ref{frontier},
with constants allowed to depend on the profile.
\end{prop}
The last estimate and Cauchy's inequality give an upper bound
$O(e^{2v})$ for the third main term in Section~\ref{models}.
This proposition leaves the trace errors in \eqref{ftest} open.

\begin{proof}
In this section $x=k^\delta$ is again the prime cutoff in
Section~\ref{primeblocks}. Write $V_p$ for the summand of $A$,
with $\lambda_f(n)$ replaced by $U_n$. The same calculation
will be used in Appendix~\ref{local} for shorter resonators.
We allow $1/\log_2 k\le\delta\le1/2$ in the intermediate
estimates below, taking $\delta$ fixed in the proposition.

\lead{Local estimates with the resonator present}
Write $P^\circ=\prod_p(1+u_pU_p)^2/(1+u_p^2)$ for the full
product before the degree cutoffs. For $m=0,1,2$ define
\[
 \mathbb E_m^\circ G=\frac{\EE_{m,w}(P^\circ G)}
                       {\EE_{m,w}P^\circ},
 \qquad |w|\le1/\log k,
\]
where $\EE_{0,w}=\EE_0$ and $\EE_{1,w}=\EE_1$. These functionals
factor over primes, even in the complex case $m=2$. The
denominators are $(1+o(1))e^{m\tau}$ by Section~\ref{expect}.
For either version of $V_p$,
\begin{equation}\label{overlapmom}
 \mathbb E_m^\circ V_p=\frac m p+O(r_p),\qquad
 \mathbb E_m^\circ V_p^2=\frac1p+O(r_p),
\end{equation}
where
\[
 r_p=p^{-3/2}+\frac{u_p^2}p+\frac{\log p}{p\log x}
               +\frac{|a_p|\log p}{\sqrt p\log x},
 \qquad \sum_{p\le x}r_p\ll_c1 .
\]
Indeed $\mathbb E_0^\circ U_p=a_p$ and
$\mathbb E_0^\circ U_p^2=(1+2u_p^2)/(1+u_p^2)$.
Relative to this tilted law, before local renormalization, the
other densities equal
$1+mU_p/\sqrt p+O(1/p+(\log p)/(\sqrt p\log k))$. Thus
\[
 \mathbb E_m^\circ U_p=a_p+\frac m{\sqrt p}
   +O\left(\frac{u_p^2}{\sqrt p}+\frac1p+
                 \frac{\log p}{\sqrt p\log k}\right),\qquad
 \mathbb E_m^\circ U_{p^2}=O(u_p^2+p^{-1/2}).
\]
This gives \eqref{overlapmom}. The last term in $\sum r_p$ is
$o(1)$ by the estimate for $\sum |u_p|(\log p)/\sqrt p$ in
Section~\ref{expect}, and the rest follows from
$\sum u_p^2/p=o(1)$ and partial summation.

For $|z|\le 24$ we obtain
\begin{equation}\label{overlapmgf}
 \mathbb E_m^\circ e^{zA_\nu}
   =\exp\{(mz+z^2/2)B_\nu\}\,G_\nu(z),\quad
 G_\nu(0)=1,\quad
 |G_\nu(z)|\le\exp\left(C\sum_{p\in\nu}r_p\right).
\end{equation}
This follows by expanding each factor through degree two, since
$|V_p|\ll p^{-1/2}$ and the absolute integrals of the normalized
local densities are uniformly bounded. There is no need to take
logarithms of the finitely many small-prime factors. In particular
$\prod_\nu G_\nu(z)=1+O_c(|z|)$ near zero, by Cauchy's estimate.
All the bounds are uniform in $w$.

\lead{Fourier estimates}
Below $Q_\alpha(\psi)$ denotes \eqref{Fourier} with the indicated
test function, which can be any fixed real smooth function supported
in $(-1,1)$. We revert to the chosen nonnegative function when
proving a lower bound.
For $m=0,1,2$ put $\alpha=(1-m)/2$ and
$\beta=2m\alpha+2\alpha^2$. We claim
\begin{align}
 \left|\mathbb E_m^\circ |Q_\alpha(\psi)|^2\right|
       &\ll_{\psi} e^{\beta B}/\sqrt B,\label{boundedupper}\\
 \sqrt B\,\mathbb E_1^\circ |Q_0(\psi)|^2
       &=\sqrt{2\pi}\int_{\mathbb R}\psi(t)^2\dd t
                    +O_{\psi}(e^{-\eta_0 K})+o(1)
                    \label{boundedlower}
\end{align}
for an absolute $\eta_0>0$. The constants in these estimates
are uniform once $K$ is sufficiently large and $k$ is sufficiently
large in terms of the fixed parameters.

Expand the square as a double integral in $t,s$ and put $u=t-s$.
With full exponentials the block factor is
$\mathbb E_m^\circ e^{(2\alpha+iu)A_\nu}$, of modulus at most
\[
 \exp\left((\beta-u^2/2)B_\nu+C\sum_{p\in\nu}r_p\right).
\]
For $m=1$ the linear phase cancels $e^{-iuB}$. Substituting
$u=z/\sqrt B$ and using \eqref{overlapmgf} and dominated
convergence gives the main term in \eqref{boundedlower}.

To justify all Taylor truncations consider the entire function
\[
 (z_1,\ldots,z_l)\longmapsto
       \mathbb E_m^\circ[A_\nu^a\exp\{(z_1+\cdots+z_l)A_\nu\}],
       \qquad 1\le l\le4,\quad 0\le a\le2
\]
for integer $l,a$. It is bounded by $\exp(O_c(1+B_\nu))$
on $|z_i|\le4$, by \eqref{overlapmgf} and Cauchy's derivative
estimate. Truncating separately at degree $n_\nu$ in each
variable and evaluating at $|z_i|\le2$ costs
$O_c(2^{-n_\nu}\exp(CB_\nu))=O_c(e^{-\eta_0 n_\nu})$
by the multivariate Cauchy estimate, since $B_\nu\ll n_\nu/K$.
The same bound applies when one variable is restricted to
degree exactly $n_\nu$. In the product of paired factors retain
the Gaussian decay from block $*$ and bound the other exact
factors without this decay. Since $B_\nu\ll1$ for $\nu\ne *$ and
$\sum_j e^{-\eta_0 n_j}\ll e^{-\eta_0 K}$, the total error is
\[
 \ll_c e^{\beta B}
   \left(e^{-\eta_0 K}e^{-u^2 B_*/2}+e^{-\eta_0 K{\log_2 k}}\right)
\]
after decreasing $\eta_0$ if necessary. Integration proves
\eqref{boundedupper} and \eqref{boundedlower}.

For $Q=Q_0(\psi)$ this reasoning also gives
\begin{equation}\label{boundedtails}
 \sum_\nu \frac{\mathbb E_1^\circ[A_\nu^2|Q|^2]}{n_\nu^2}
       \ll_{\psi}\frac{1}{K^2\sqrt B},\qquad
 \mathbb E_1^{\circ}|(A-B)Q|^2\ll_{\psi}\frac1{\sqrt B}.
\end{equation}
For the first bound, two differentiations in \eqref{overlapmgf}
show that insertion of $A_\nu^2$ costs at most a factor
$O_c((1+B_\nu)^2)$ in the full exponential bound, with the
Gaussian still present. The preceding truncation argument
applies unchanged. For the second bound use the identity
\[
 (A-B)Q_\alpha(\psi)=iQ_\alpha(\psi')+\sum_\nu Q_\alpha^{(\nu)},
\]
where $Q_\alpha^{(\nu)}$ replaces the factor in block $\nu$
with $A_\nu((\alpha+it)A_\nu)^{n_\nu}/n_\nu!$. This follows
by integration by parts since $T_n'=T_{n-1}$, and holds for
all $\alpha$. Set $\alpha=0$ here. The coefficient bound just
proved and the same double integral give
$(\mathbb E_1^{\circ}|Q_0^{(\nu)}|^2)^{1/2}
 \ll_{\psi} e^{-\eta_0 n_\nu}B^{-1/4}$.
For $\nu=*$ the missing Gaussian integral is absorbed by a
decrease in $\eta_0$. Now use \eqref{boundedupper} for $\psi'$
and the triangle inequality.

Finally $\mathbb E_1^{\circ}|Q|^4\ll_{\psi}1$ by the same argument
with four purely imaginary variables, discarding Gaussian
decay. The other error term in $P_1$ satisfies
$\mathbb E_1^\circ D^2=o((\log_2 k)^{-2})$. Indeed the
centered bin sums in Section~\ref{conditions} have fourth
moments $O(V_j^2)$, by independence and boundedness.
Their means differ from $2V_j,V_j$ by at most
\[
 O\left(V_j\left(\max_p |u_p|^2+(\log_3 k)/\Phi\right)\right)
   \ll_c V_j(\log_3 k)/\log_2 k .
\]
Squaring the definition of $D$ and using \eqref{mus} gives
the claim since the number of bins is $O((\log_3 k)^2)$.
In particular $\mathbb E_1^\circ(D|Q|^2)=o(B^{-1/2})$.

\lead{Restoring the cutoffs}
For every polynomial $H$ occurring in the preceding estimates
we may replace $P^\circ$ by $P$ in $\EE_{m,w}(P^\circ H)$
at absolute cost $\ll\exp(-c_1\Phi^2/(\log_3 k)^6)$ with
some $c_1>0$.
To verify this, first integrate out the primes off the
resonator. All resonator primes lie in block $*$. The resulting
function of their coordinates has supremum $\exp(O_{c,K}((\log_2 k)^3))$.
Indeed the resonator part of $A_*$ is bounded by $\exp(O((\log_2 k)^2))$.
In each Taylor polynomial of degree $O_K({\log_2 k})$ use
$T_n(z+z')=\sum_{r\le n} z^r T_{n-r}(z')/r!$, taking $z$ from
this resonator part. For the remaining variables the Cauchy
estimate following \eqref{overlapmgf}, now with $u_p=0$,
bounds any partial Taylor sum in expectation by
$\exp(O_c(1+B_\nu))$ per block, also with the quadratic
insertions. These factors cost at most $\exp(O_c({\log_2 k}))$ in total.
The factors involving $D$ have supremum $\exp(O((\log_2 k)^2))$.

For $m=0,1$ the claimed replacement now follows from
Cauchy--Schwarz and the discarded pair estimate in
Section~\ref{expect}. For $m=2$, on the resonator primes the
absolute density with parameter $p^{-1/2-w}$ is bounded by the
positive density with parameter $\Re(p^{-1/2-w})$ times
$\exp(O((\Im(p^{-1/2-w}))^2))$. This follows by Taylor expansion
in the imaginary part using the local formula in
Section~\ref{modelcheck}. The product of the extra factors is
bounded since $\sum_{p\le x}(\log p)^2/(p(\log k)^2)\ll1$.
The same discarded pair estimate applies to these real
parameters. The factors $\exp(O_c(\Phi))$ from taking
absolute coefficients and $\exp(O_{c,K}((\log_2 k)^3))$ above are
absorbed in the exponential saving.

\lead{Completion}
For $m=0,2$ the exponent $\beta$ in \eqref{boundedupper}
is $1/2,-3/2$, respectively. These cancel the exponential
factors of $P_0,P_2$ in \eqref{weights}. We obtain
$\EE_0P_0\ll1$ and $|\EE_{2,w}P_2|\ll e^{2\tau}=e^{2v}/\log k$.
For the middle weight, \eqref{boundedlower} and
\eqref{boundedtails} give
\[
 \sqrt B\,\mathbb E_1^\circ\!\left[|Q_0|^2
  \left(1-D-\frac{(A-B)^2}{R_0^2}
      -10^4\sum_\nu\frac{A_\nu^2}{n_\nu^2}\right)\right]
 =\sqrt{2\pi}\int\psi^2+O_\psi(R_0^{-2}+K^{-2})+o(1).
\]
After restoring the cutoffs and multiplying by
$(1+o(1))e^{\tau+B/2}\asymp e^v$, this gives the required
lower bound.
\end{proof}

\subsection{What remains for the \texorpdfstring{$\sqrt{\log_3 k}$}{sqrt(log3 k)} gain}\label{conclusion}
The model computation separates the arithmetic question from the
choice of weights. It suffices to retain a positive proportion
of the first moment and to bound the other two moments from above.
Write $P_j=\sum_n b_j(n)\lambda_f(n)$ for $j=0,1,2$.
By Proposition~\ref{formalF} the following one-sided bounds on
the errors suffice.
\begin{equation}\label{longerrors}
\begin{aligned}
 \sum_{n>1}b_0(n)\avg{\lambda_f(n)}&\le 1,\\
 \sum_{n\ge1}b_1(n)\left(\avg{L_f\lambda_f(n)}-\frac2{\sqrt n}\right)
    &\ge -\EE_1P_1,\\
 \sum_{n\ge1}b_2(n)\left(\avg{L_f^2\lambda_f(n)}
             -\frac{2d(n)}{\sqrt n}(C_k-\log n)\right)&\le e^{2v}.
\end{aligned}
\end{equation}
Indeed $b_0(1)=\EE_0P_0\ll1$ and $\avg{1}=1+o(1)$. In the
middle line the main term is $2\EE_1P_1$, so even after this
loss at least $\EE_1P_1\gg e^v$ remains. For the last line
use the derivative estimate after Proposition~\ref{formalF}.
One may replace the upper bounds by arbitrary fixed multiples
of the displayed quantities. When $v<0$, even a bounded absolute error in the middle line
could exceed the entire predicted main term. For the shifted
count in \eqref{goal}, all three coefficient sequences in
\eqref{longerrors} must come from the shifted weights. Under GRH
only the first two lines for the smoothed weights are needed.

The fixed-power estimates in the appendices do not reach these
lengths. Even the unshifted bound \eqref{limitlength} exceeds
$k^A$ for every fixed $A$ when $k$ is large. The Hermite
polynomial in Appendix~\ref{old} would require degree parameter
$(1/2+o(1))v^2$ for the same target and hence nominal length
$k^{(ec^2+o(1))\log_3 k}$. The estimates there cover degrees
of order $M$ or smaller. Neither of the two smoothed estimates
is a consequence of the GRH arguments in the appendices.
The next three subsections give a different trace condition,
a sparse version, and a partial evaluation for the small-value
problem, respectively.

\subsection{A single ordinary trace under GRH}\label{single}
We can remove the mixed moment from the question in
Section~\ref{conclusion}. The new weight tests for a gap around
the central point as well as for the required prime sum. Its
coefficients involve neither central values nor zero ordinates.
The lower bound for its ordinary trace remains open.

\lead{A test for a gap}
In this subsection put $T=\log k$. Fix $0<\ee<2/3$ and choose
$2/3<a<b<\min(3/4,2/3+\ee/4)$. Set
\[
 H(u)=\frac1{b-a}\int_a^b\left(\frac{\sin(tu)}{tu}\right)^2\dd t,
 \qquad
 W(y)=\frac1{b-a}\int_a^b\left(1-\frac{y}{2t}\right)_+\frac{\dd t}t
 \quad(y\ge0).
\]
Here $H(0)=1$, $\int_0^\infty W(y)\dd y=1$ and
$\int_{\mathbb R}H(u)e^{-iyu}\dd u=\pi W(|y|)$.
Also $H(u)\asymp(1+u^2)^{-1}$ on the real axis. For large $|u|$
this follows by integrating $\sin^2(tu)$, and on compact intervals
by continuity and strict positivity. Define the Hecke polynomial
\begin{equation}\label{zeropoly}
 Z=W(0)+\frac12-
 \sum_{j=1}^2\ \sum_{p^j\le k^{2b}}
 W\left(\frac{j\log p}{T}\right)
 \frac{\lambda_f(p^j)\log p}{T p^{j/2}}.
\end{equation}
Since $W(0)\le1/a<3/2$, fix $W(0)+1/2<\theta<2$.

\begin{lemma}\label{gap}
Assume GRH for $L(s,f)$. Uniformly in $f$ we have $Z\ge-o(1)$.
If $Z<\theta$, then $L_f>0$ and, with the smoothed $A$ of
Section~\ref{primeblocks}, any fixed $0<\delta\le1/2$ and
$\tau=\sum_{p\le x} a_p/\sqrt p$,
\begin{equation}\label{twolog}
 \log L_f=\tau+A-B/2+O_{a,b,\theta,\delta}(1).
\end{equation}
\end{lemma}

\begin{proof}
Write $\Lambda(s,f)$ for the completed function, and let
$1/2+i\gamma$ run over all its zeros with multiplicity.
Write $\alpha_p,\beta_p$ for the local parameters, so
$\alpha_p+\beta_p=\lambda_f(p)$ and $\alpha_p\beta_p=1$.
The explicit formula in the normalization above gives
\begin{align*}
 \sum_\gamma H(T\gamma)
 &=\frac1{\pi T}\int_{\mathbb R} H(u)
 \left(\Re\frac{\Gamma'}{\Gamma}(k/2+iu/T)-\log(2\pi)\right)\dd u\\
 &\quad-\sum_p\sum_{j\ge1} W\left(\frac{j\log p}T\right)
       \frac{(\alpha_p^j+\beta_p^j)\log p}{T p^{j/2}}
 =Z+o(1).
\end{align*}
For the first equality see also \cite[Section 2]{DFS}. Integrate
$(\Lambda'/\Lambda)(s,f)H(-iT(s-1/2))$ on the lines
$\Re s=3/2,-1/2$ and use the functional equation. For fixed $k$
the test decays quadratically on this strip. The local zero count
and partial fraction estimate allow the horizontal sides to be
taken at heights tending to infinity with logarithmic derivative
$O_k(\log^2(2+|\Im s|))$. Moving the gamma integral to the
critical line and applying the Fourier transform to each
Dirichlet coefficient gives the displayed normalization.
By Stirling the integral is $W(0)+O(1/T)$. The terms with
$j\ge3$ are $O(1/T)$, and
$\alpha_p^2+\beta_p^2=\lambda_f(p^2)-1$. The prime number
theorem gives
$\sum_p W(2\log p/T)(\log p)/(Tp)=1/2+o(1)$.

On GRH all summands on the zero side are nonnegative.
A central zero has even multiplicity, and every nonzero ordinate
occurs with its negative. Since $\theta<2$, on $Z<\theta$ there
is no central zero and $T|\gamma|\gg1$ for every $\gamma$.
The lower bound for $H$ then yields
\[
                 \sum_\gamma (T\gamma)^{-2}\ll1 .
\]
Put $\eta=1/\log x$ and $\sigma=1/2+\eta$. The even Hadamard
product gives
\[
 \log\frac{\Lambda(\sigma,f)}{\Lambda(1/2,f)}
  =\frac12\sum_\gamma\log(1+\eta^2/\gamma^2)\ll_\delta1,\qquad
 \eta\frac{\Lambda'}{\Lambda}(\sigma,f)
  =\sum_\gamma\frac{\eta^2}{\eta^2+\gamma^2}\ll_\delta1 .
\]
Removing the gamma factor costs $O_\delta(1)$ in both formulas.
Integrate the smoothed logarithmic derivative identity
\cite[Lemma 2.4]{Ch} from $\sigma$ to infinity to obtain
\[
 \log L(\sigma,f)
 =\sum_{p^j\le x}\frac{q(p^j)(\alpha_p^j+\beta_p^j)}{j p^{j/2}}
   -\eta\frac{L'}L(\sigma,f)+O_\delta(1).
\]
Indeed each zero contributes in absolute value at most
$\eta\int_\eta^\infty e^{-r/\eta}(r^2+\gamma^2)^{-1}\dd r
 \ll\eta^2/(\eta^2+\gamma^2)$, and the trivial zeros contribute
$O(1)$ in total. Treating squares and higher powers as in
\eqref{grhpoly} proves \eqref{twolog}.
\end{proof}

\lead{The signed polynomial}
Keep $P,D$ from Sections~\ref{common}--\ref{conditions}, but
change the center in \eqref{centering} to
\[
             \tau=\sum_p\frac{a_p}{\sqrt p}=v+\frac B2 .
\]
This leaves \eqref{twocost} unchanged since $B=o(|v|)$.
The choice compensates for the prime squares in \eqref{twolog}.
Use the smoothed $A$ and the same blocks as before. Omit the
phase $e^{-itB}$ from \eqref{Fourier} at $\alpha=0$ and put
\begin{equation}\label{signedF}
 \begin{aligned}
 Q&=\int_{\mathbb R}\psi(t)\prod_\nu T_{n_\nu}(itA_\nu)\dd t,\\
 F&=\sqrt B\,|Q|^2\left(1-\frac Z\theta-D-
              \frac{A^2}{R_0^2}-10^5\sum_\nu\frac{A_\nu^2}{n_\nu^2}\right).
 \end{aligned}
\end{equation}
Write $P=\sum b_n U_n$ in the model. For each index define
\[
 \Delta(n)=\avg{\lambda_f(n) F}-\EE_0(U_n F).
\]
This is an ordinary trace error with a polynomial multiplier independent of $n$.
Equivalently, expand $U_n F$ by \eqref{hecke} and replace each
$U_m$ by $\avg{\lambda_f(m)}-\One_{m=1}$.

\begin{prop}[One ordinary trace]\label{oneordinary}
With $\ee,a,b,\theta$ fixed as above, take $R_0$ sufficiently
large, then $K$ sufficiently large, and finally $\delta>0$
sufficiently small in terms of the preceding choices.
For either choice of prime
weights and either sign of $v$,
\[
                \EE_0(PF)\asymp1 .
\]
Assume GRH for the standard $L(s,f)$. For the shifted weights
the single inequality
\begin{equation}\label{oneerror}
 \boxed{\displaystyle
    \sum_{n>k^{2/3-\ee}} b_n\Delta(n)\ \ge\ -\tfrac12\,\EE_0(PF)}
\end{equation}
implies \eqref{goal}. For the unshifted weights it gives the
corresponding count with coefficient $1/4$.
The leading exponents in the length bounds for $PF$ are those of
Section~\ref{lengthintro}.
\end{prop}

\begin{proof}
We first compute the main term. Under the uncut probability
measure $\EE_0^\circ$ of Section~\ref{modelF},
\[
 \EE_0^\circ U_p=a_p,\qquad
 \EE_0^\circ U_{p^2}=\frac{u_p^2}{1+u_p^2},\qquad
 \EE_0^\circ Z=W(0)+1/2+o(1).
\]
The last assertion follows from
$\sum_p|u_p|(\log p)/\sqrt p=o(T)$ and $\sum_p u_p^2/p=o(1)$.
In particular the mean of $Z$ stays strictly below $\theta$.

\lead{Insertion of the zero statistic}
For the centered sum $Z-\EE_0^\circ Z=\sum_p Y_p$, group the
two powers of a prime together. Let $V_p$ again denote the
summand of $A$, set to zero for $p>x$. Since
$\|Y_p\|_\infty\ll(\log p)/(T\sqrt p)$,
\[
 \sum_p\left(\|Y_p\|_\infty^2+
        \|Y_p\|_\infty\|V_p\|_\infty\right)\ll1 .
\]
For $|w|\le1$ insert $\exp(w\sum_p Y_p)$ in the proof of
\eqref{boundedlower}. In each block the normalized factor is now
\[
 G_\nu(z,w)=e^{-z^2 B_\nu/2}
       \EE_0^\circ\exp\left(zA_\nu+w\sum_{p\in\nu}Y_p\right).
\]
Include the primes above $x$ in a block with $A_\nu=B_\nu=0$
and no Taylor cutoff. For $|z|\le24$ the last inequality in
\eqref{overlapmgf} holds with $m=0$ and with
$\|Y_p\|_\infty^2+\|Y_p\|_\infty\|V_p\|_\infty$ added to $r_p$
(take $r_p=0$ for $p>x$ before this addition).
Here $G_\nu(0,w)=\EE_0^\circ\exp(w\sum_{p\in\nu}Y_p)$.
Centering gives $\partial_wG_\nu(0,0)=0$, and Cauchy's estimate gives
$\prod_\nu G_\nu(z,w)=\prod_\nu G_\nu(0,w)+O(|z|)$ near zero,
uniformly for $|w|\le1$.

With $z=i(t-s)$ there is no linear phase. The Gaussian integral
and the same Cauchy bounds for each Taylor remainder as in
Section~\ref{modelF} give, uniformly on this disk,
\[
 \sqrt B\,\EE_0^\circ\big[|Q|^2e^{w\sum_pY_p}\big]
 =\sqrt{2\pi}\left(\int\psi(t)^2\dd t\right)
              \EE_0^\circ e^{w\sum_pY_p}
       +O_\psi(e^{-\eta_0K})+o(1).
\]
Differentiating at $w=0$ by Cauchy's formula removes the main
term for the centered insertion. At $w=0$ the proof of
\eqref{boundedtails}, with $A$ in place of $A-B$, gives
\[
 \sqrt B\,\EE_0^\circ\left[|Q|^2
       \left(A^2+K^2\sum_\nu A_\nu^2/n_\nu^2\right)\right]\ll_\psi1 .
\]
Also $\EE_0^\circ |Q|^4\ll1$ and $\EE_0^\circ D^2=o(B^{-2})$
by the fourth moment argument there. These estimates are
uniform for fixed $\delta$ after taking $k$ sufficiently large,
since $\sum r_p$ is bounded independently of $\delta$ in this limit.

Restore the cutoffs only after differentiating. On integrating
out the primes off the resonator, the inserted polynomial still
has supremum $\exp(O_{c,K}((\log_2 k)^3))$ on the resonator
coordinates. For its $Z$ term this follows from the preceding
uniform bound and Cauchy's formula on the outside primes, and
the elementary bound $\exp(O((\log_2 k)^2))$ for the part of
$Z$ on the resonator. Thus the discarded terms are negligible
by Section~\ref{modelF}. We have proved
\[
 \EE_0(PF)=\sqrt{2\pi}\left(\int\psi^2\right)
       \left(1-\frac{W(0)+1/2}{\theta}\right)
       +O_\psi(R_0^{-2}+K^{-2})+o(1).
\]
Here the error constant may also depend on $\ee,a,b,\theta$.
We choose $R_0$ and $K$ so that the error is less than half
the positive main term for large $k$.

\lead{Passage to the family}
By the length calculation following \eqref{weights}, $F$ has
length at most $k^{2b+O(K\delta+K/\log_2 k)}$. The same bound
holds for its supremum in the model, by bounding each prime sum
trivially before expanding the Taylor polynomials.
Choose $\delta$ small enough that this exponent is at most
$4/3+3\ee/4$. Thus if $n\le k^{2/3-\ee}$ the product has length
at most $k^{2-\ee/4}$, and the short Petersson
formula in Appendix~\ref{inputs} gives $\Delta(n)\ll e^{-c_0 k}$
after decreasing $c_0>0$. Here the sum of absolute coefficients
of $U_nF$ is polynomial in $k$ by orthogonality and Cauchy--Schwarz.
Also $\sum |b_n|^2\le\exp(O(\sum u_p^2))$ by the fourth moment
product in Lemma~\ref{costlemma}. Hence \eqref{oneerror} gives
\[
 \avg{PF}=\EE_0(PF)+\sum_n b_n\Delta(n)
            \ge \tfrac12\EE_0(PF)+o(1)\gg1 .
\]

On $PF>0$ we have $Z<\theta$. By Lemma~\ref{gap} also
$Z\ge-o(1)$, so $D\le2$, $|A|\le2R_0$ and
$|A_\nu|\le n_\nu/100$. Consequently $L_f>0$ and
$\log L_f=v+O(1)$ by \eqref{twolog}. The Taylor estimate
\eqref{samecut} without the phase gives $|Q|\ll1$ there.
The proof of \eqref{capP} holds unchanged for $D\le2$, whence
\[
    0<PF\ll\sqrt B\exp\left\{(2+o(1))\sum_p u_p^2\right\}.
\]
Dividing the positive mass by the maximum of $w_fPF$ proves
the two counts.
\end{proof}

For comparison, at $v=\pm c\sqrt M$ the same proof works
with no extra trace hypothesis if $h<2/3$, where $h$ is the
length cost in \eqref{costs}. Indeed choose $2b>4/3$ close
enough to $4/3$ that $h+2b<2$, and then decrease $\delta$.
All indices of $PF$ are now below $k^{2-\ee}$ for some fixed
$\ee>0$. The estimates \eqref{mus}--\eqref{budget} with
$\sqrt M$ in place of $\Phi$ still justify the cutoffs.
At $v=\pm c\Phi$ this argument proves only the short part
of the trace. The advantage of \eqref{oneerror} is that the
allowed negative error is of constant size even for $v<0$.

\subsection{A sparse set of long indices}\label{sparsered}
The number of indices in \eqref{oneerror} can be reduced to
a fixed power of $k$ at the cost of increasing their maximum
size. The logarithmic target $v$ is unchanged. The count below
is weaker than \eqref{goal} but still gives $k^{1-o(1)}$ forms.

\begin{prop}\label{sparselemma}
For $v=\pm c\Phi$ there are weights of the form \eqref{signedF}
and a square $P=\sum b_n U_n$ with
\begin{equation}\label{spsizes}
 \begin{aligned}
 \#\{n:b_n\ne0\}&\le k^{c^2/2+o(1)},\qquad
 \sum_n |b_n|^2\le k^{o(1)},\\
 \log\max_{b_n\ne0} n&\le
 \left(\frac{c^2}2+o(1)\right)
 \frac{\log k\,\log_2 k}{(\log_3 k)^3}.
 \end{aligned}
\end{equation}
Assume GRH and suppose for these weights that for some fixed
$\sigma>0$, with $\ee$ as in Section~\ref{single},
\begin{equation}\label{sparseerror}
    \sum_{\substack{n>k^{2/3-\ee}\\ b_n\ne0}}|\Delta(n)|^2\le k^{-\sigma}.
\end{equation}
Then for some fixed $C$,
\[
 \#\{f\in\HH:e^{v-C}\le L_f\le e^{v+C}\}
 \ge k\exp\left\{-\left(\frac{c^2}2+o(1)\right)
                      \frac{\log k}{(\log_3 k)^3}\right\}.
\]
\end{prop}

\begin{proof}
In this proof write $T=\log k$, $L=\log_2 k$, $J=\log_3 k$.
Take primes with $J^2<z_p:=\log(p/T)\le L$ and set $u_p$
proportional to $1/(\sqrt p\,z_p)$, with $\tau=v+B/2$ as in
Section~\ref{single}. By partial summation,
\[
 \sum_p\frac1{p z_p}\sim\int_{J^2}^L\frac{\dd z}{z(L+z)}
        \sim\frac J L,\qquad
 \sum_p\frac1{p z_p^2}\sim\frac1{LJ^2}.
\]
The multiplier is $(1+o(1))vL/(2J)$, by the same bracketing
as in Section~\ref{common}. Hence
\[
 \max_p |u_p|^2\ll_c Le^{-J^2}/J^3,\qquad
 V=\sum_p u_p^2\sim\frac{c^2 T}{4J^3},\qquad
 \sum_p z_p u_p^2\sim\frac{c^2 T}4 .
\]
Divide the $z_p$ range into equal bins of width between $1/2$
and $1$. As in Section~\ref{common} use
$m_j=\lceil(1+1/J)V_j\rceil$ and the same formulas for $P,D$.
A bin with right endpoint $z_j$ contains $\asymp Te^{z_j}/L$
primes and $V_j\asymp_c T/(J z_j^2)$. The binomial bound for
the number of subsets of size at most $m_j$ gives
\[
 \log\#\operatorname{supp} R
   \le\sum_j m_j\{z_j+O_c(J)\}
   \le (c^2/4+o(1))T .
\]
In the Hecke product of two indices of $R$ there are at most
$2^{\sum m_j}=k^{o(1)}$ contractions. The log length of $P$ is
at most $2\sum_jm_j(L+z_j)$, and orthogonality gives
\[
 \sum_n|b_n|^2\le\prod_p\frac{1+6u_p^2+2u_p^4}{(1+u_p^2)^2}
        \le e^{(4+o(1))V}.
\]
This proves \eqref{spsizes}.

For the model estimate we still have $\sum u_p^2/p=o(1)$ and
$\sum |u_p|(\log p)/\sqrt p\ll L|v|=o(T)$.
The fourth moment calculation with $O(L)$ bins gives
\[
 \EE_0^\circ D^2\ll_c J^8 L^2
     \left(\max_p |u_p|^8+\frac1{(\min_jV_j)^2}\right)=o(B^{-2}).
\]
Before the cutoffs the squared coefficients of the normalized
product give independent inclusions of probability
$u_p^2/(1+u_p^2)$. The discarded squared norm is at most
$O(L)\exp(-c_1 T/(J^3L^2))$ by Bernstein's inequality, since
$\min V_j\gg_c T/(JL^2)$. This absorbs the bound
$\exp(O_{c,K}(L^3))$ after the outside primes are integrated out,
by Cauchy--Schwarz as before. Thus $\EE_0(PF)\asymp1$.
The proof of \eqref{capP} applies since
$\sum_j\log(m_j+1)=O(L^2)=o(V)$.

By Cauchy--Schwarz, \eqref{spsizes} and \eqref{sparseerror}
give an error $O(k^{-\sigma/2+o(1)})$ in \eqref{oneerror}.
The short indices are covered by the same Petersson argument.
Now divide the positive mass by the maximum weight as before,
using $2V\sim c^2 T/(2J^3)$.
\end{proof}

For example, when $c=1$ there are at most $k^{1/2+o(1)}$
indices. A uniform estimate $|\Delta(n)|\le k^{-1/3+o(1)}$
on the indicated set would suffice for every $0<c<2/\sqrt3$.
This is a sufficient condition on the traces \emph{with} the
multiplier $F$. Neither this pointwise bound nor the mean
square bound \eqref{sparseerror} has been proved here.

\subsection{An ordinary trace up to \texorpdfstring{$k^{4-o(1)}$}{nearly the fourth power} for small values}\label{fourthrange}
For small values allowing zeros, the gap test can be omitted.
The remaining multiplier can then be taken very short. For
this problem we can evaluate a longer initial segment of the
ordinary trace while keeping the full $\sqrt{\log_3 k}$ gain
in the target.

Use $T,L,J$ as in Section~\ref{sparsered}. In the construction
there shorten the prime range to
\begin{equation}\label{narrowprime}
          J^2<\log(p/T)\le L/J^2 .
\end{equation}
The two prime sums in that proof still have the same equivalents.
Indeed the first integral is now
$(J-4\log J+o(1))/L$, and the second is governed by the lower
limit. All bounds in \eqref{spsizes} remain valid, as do the
model estimates, for any center $\tau=v+O(L^2)$.

\begin{prop}\label{almostfour}
Let $P=\sum b_nU_n$ use \eqref{narrowprime}. If a Hecke
polynomial $G$ has length and model supremum at most $k^{O(1/L)}$,
then unconditionally
\begin{equation}\label{through4}
 \sum_{n\le k^{4-12/J^2}} |b_n|\,
       \left|\avg{\lambda_f(n)G}-\EE_0(U_nG)\right|
        \ll k^{-(1+o(1))/J^2} .
\end{equation}
For the negative target $v=-c\Phi$, choose $\tau=v-L^{3/2}$,
$x=k^{1/L}$ and
\begin{equation}\label{shortmult}
 S_f=\sum_{p\le x}\frac{q(p)\lambda_f(p)}{\sqrt p},\qquad
 G=1-D-\frac{(S_f-\tau)^2}{L^{5/2}} .
\end{equation}
Assume GRH for $L(s,f)$. If
\begin{equation}\label{negonly}
 \sum_{n>k^{4-12/J^2}} b_n
       \left(\avg{\lambda_f(n)G}-\EE_0(U_nG)\right)\ge-\frac12 ,
\end{equation}
then
\[
 \#\{f\in\HH:0\le L_f\le e^{-c\Phi}\}
 \ge k\exp\left\{-\left(\frac{c^2}2+o(1)\right)
                       \frac{\log k}{(\log_3 k)^3}\right\}.
\]
\end{prop}

\begin{proof}
For $m\le k^5$ the ordinary Petersson formula gives
\[
 |\avg{\lambda_f(m)}-\One_{m=1}|
 \ll e^{O(T/L)}(m^{1/4}/k+k^{-1/3}).
\]
Indeed the estimate for all but the nearest modulus in
Section~\ref{pastk2} gives the first term, and Landau's pointwise
bound at the nearest modulus gives the second. This argument
uses no restriction on the prime factors of $m$.
For $n\le k^{4-12/J^2}$ every index of $U_nG$ is at most
$k^{4-12/J^2+O(1/L)}$. Its coefficients have absolute sum
$k^{O(1/L)}$ by Cauchy--Schwarz for $G$ and \eqref{hecke},
since the number of contractions per term is at most $d(n)$.
Thus each absolute error in \eqref{through4} is at most
$k^{-3/J^2+O(1/L)}$.

An index $n\le k^4$ of $P$ has at most $\lfloor4T/L\rfloor$
prime factors, counted with multiplicity, all below $Te^{L/J^2}$.
The number of possible indices is at most
\[
 \binom{\pi(Te^{L/J^2})+\lfloor4T/L\rfloor}{\lfloor4T/L\rfloor}
 \le \exp((4+o(1))T/J^2).
\]
Indeed for $r=\lfloor4T/L\rfloor$ the logarithm of the
binomial coefficient is at most
$r\{1+\log(1+\pi(Te^{L/J^2})/r)\}\le r(L/J^2+O(1))$.
By the fourth moment product in Section~\ref{sparsered},
$\sum |b_n|^2\le\exp(O_c(T/J^3))$. Thus
$\sum_{n\le k^4}|b_n|\le k^{(2+o(1))/J^2}$ by Cauchy--Schwarz.
Multiplication by the bound for each error gives \eqref{through4}.

For \eqref{shortmult}, both the length and supremum of $G$
are $k^{O(1/L)}$ by direct estimation. Under the uncut tilt
the mean of $S_f$ differs from $\tau$ by
$O(L|v|/\log x)=o(1)$ and its variance is $O(L)$.
Integrate out the primes off the resonator first. The remaining
prime sum has supremum $e^{O(L)}$, so the discarded norm
bound of Section~\ref{sparsered} applies. Hence
$\EE_0(PG)=1+o(1)$, using also $\EE_0(PD)=o(1)$.
By \eqref{through4} and \eqref{negonly}, $\avg{PG}\ge1/2+o(1)$.
On $PG>0$ we have $D<1$ and $S_f\le v-L^{3/2}+L^{5/4}$.
The GRH upper bound \eqref{chand} gives $\log L_f\le v$,
and \eqref{capP} gives the count since $G\le1$.
\end{proof}

The estimate \eqref{through4} does not include $F$ from
\eqref{signedF}, whose zero statistic has length $k^{2b}$.
Moreover \eqref{negonly} still extends to indices larger than
any fixed power of $k$. The initial segment alone yields no
assertion about the full trace.

\subsection{A mean square condition on ordinary traces}\label{exactdegree}
We can remove the multiplier $G$ from the remaining arithmetic
condition and specify the precision required. We first compute
the cost of Cauchy--Schwarz in \eqref{negonly}. The truncations
in the square affect this cost at the leading order.

Use $T,L,J,V$ from Section~\ref{sparsered} and let $\Omega(n)$
count prime factors with multiplicity. The following calculation
applies to both sparse prime ranges, for either sign.
\begin{prop}\label{degreelaw}
For each fixed $z>0$ the coefficients $P=\sum b_nU_n$ satisfy
\begin{equation}\label{degreegen}
 \log\sum_n b_n^2 z^{\Omega(n)}
        =\big(2\log(1+2z)+o(1)\big)V .
\end{equation}
In particular $\|b\|_2=\exp((\log 3+o(1))V)$. Outside
$|\Omega(n)-4V/3|\le\eta V$ the squared norm is an exponentially
small fraction of the total for each fixed $\eta>0$.
\end{prop}

\begin{proof}
Expand four copies of $R$, paired as in the two copies of $P$.
At a given prime the output exponents of the two pairs must
agree. Attach a marker $r$ to each occurrence of that prime in
the four subsets. By $U_p^2=1+U_{p^2}$ the local unnormalized
sum before truncation is
\[
           1+(2+4z)r^2u_p^2+(1+z^2)r^4u_p^4 .
\]
The term $2$ counts a double occurrence in one pair giving
output $1$. The term $4z$ counts the four ways of selecting the
prime once in each pair. Every contribution is nonnegative,
also for the negative sign.

Take $r=(1+2z)^{-1/2}$. Divide the product of these sums by
$\prod(1+u_p^2)^2$. Its logarithm is $O_z(\sum u_p^4)=o(V)$.
Since the four subsets together contain at most
$4\sum m_j=(4+o(1))V$ occurrences, removing the markers costs
at most $r^{-4\sum m_j}$. This proves the upper bound.

For the converse normalize the marked local sums to probability
measures, independent over primes. By symmetry the probability
of inclusion in a prescribed subset is $u_p^2+O_z(u_p^4)$.
Since $\max u_p^2=o(1/J)$, Bernstein's inequality gives
probability $1-o(1)$ that in every bin each of the four subset
sizes lies between $(1-1/J)V_j$ and $m_j$. Indeed the failure
probability is $O_z(L\exp(-c_1\min V_j/J^2))$ for some $c_1>0$.
On this event removing the markers gives at least
$r^{-4(1-1/J)V}$. This proves \eqref{degreegen}.
Finally substitute $z=e^t$ and divide by the value at $1$.
The normalized logarithm divided by $V$ tends to
$2\log((1+2e^t)/3)$, whose derivative at zero is $4/3$.
Taking small fixed $t$ of the two signs proves the last assertion.
\end{proof}

\begin{cor}\label{rawtrace}
Take $P,G$ as in \eqref{shortmult} and expand
$PG=\sum a_m U_m$. The conclusion of Proposition~\ref{almostfour}
holds under GRH if, for some fixed $\eta>0$,
\begin{equation}\label{rawcondition}
 \boxed{\displaystyle
 \sum_{\substack{m>k^{4-12/J^2}\\ a_m\ne0}}
       \left|\avg{\lambda_f(m)}\right|^2
       \le \exp\{-(2\log 3+\eta)V\}.}
\end{equation}
There are at most $k^{c^2/2+o(1)}$ indices in this condition.
For $c=1$ the right side can be taken to be
$k^{-(\log 3/2+\eta)/(\log_3 k)^3}$ for any fixed $\eta>0$.
\end{cor}

\begin{proof}
By orthogonality and \eqref{degreegen},
\[
 \|a\|_2\le\|G\|_\infty\|b\|_2\le\exp\{(\log 3+o(1))V\},
\]
since $T/L=o(V)$. Multiplication by $G$ increases the support
size by at most $k^{O(1/L)}$ by \eqref{hecke}, as its indices
and their numbers of divisors are bounded by the same quantity.
For an output $m\le k^4$, the input index of $P$ must be at
most $k^{4+O(1/L)}$. The binomial argument in the proof of
\eqref{through4} gives at most $\exp((4+o(1))T/J^2)$ such
inputs and hence the same bound for the number of outputs.
The short contribution to the trace error is therefore at most
\[
       k^{-3/J^2+O(1/L)}\, k^{(2+o(1))/J^2}
           \exp\{(\log 3+o(1))V\}=o(1).
\]
This separate check is necessary because the product can move
indices across the cutoff. For the remaining contribution,
Cauchy--Schwarz and \eqref{rawcondition} give
$\exp\{(-\eta/2+o(1))V\}$. Thus $\avg{PG}=1+o(1)$, and
\eqref{through4} shows that the sum in \eqref{negonly} is $o(1)$.
\end{proof}

The hypothesis \eqref{rawcondition} asks for a saving whose
exponent as a power of $k$ tends to zero. It uses no mixed
moment and no polynomial multiplier inside the trace.
It is sufficient for \eqref{negonly}, which only asks for
a one-sided bound and may allow more cancellation.

\lead{Different precisions at different degrees}
We give a less restrictive version of \eqref{rawcondition}.
Write $\Omega_*(m)$ for the number of prime factors in
\eqref{narrowprime}, counted with multiplicity. For $0\le t\le1$
put
\[
 I(t)=t\log2-t\log t-(1-t)\log(1-t),
 \qquad 0\log0=0 .
\]
Let $t_j=\min(j/(2V),1)$. For every fixed $\eta>0$ the
following collection of bounds also suffices in
Corollary~\ref{rawtrace}:
\begin{equation}\label{layerbounds}
 \sum_{\substack{m>k^{4-12/J^2},\ a_m\ne0\\\Omega_*(m)=j}}
      |\avg{\lambda_f(m)}|^2
 \le \exp\{-(2I(t_j)+\eta)V\}\qquad(j\ge0).
\end{equation}
The maximum $I(2/3)=\log 3$ is required only near $j=4V/3$.
For $j=(2+o(1))V$ the coefficient in the exponent decreases
from $2\log 3$ to $2\log 2$ before adding the slack $\eta$.

Indeed the $j$th layer of $P$ has squared norm at most
\[
             \exp\{(2I(t_j)+o(1))V\}
\]
uniformly in $j$. By \eqref{degreegen}, for each fixed $z>0$
its log norm squared divided by $2V$ is at most
$\log(1+2z)-(j/(2V))\log z+o(1)$. Any sequence of nonempty
layers has a subsequence along which $j/(2V)$ converges to
some $t\in[0,1]$, since $j\le 2\sum m_j=(2+o(1))V$.
Taking the infimum over $z>0$ gives $I(t)$ including the two
endpoints, which proves uniformity by compactness.
Multiplication by $G$ changes the degree by at most four in
either direction, and has operator norm $e^{o(V)}$ on $L^2(\mu_0)$.
Projecting onto one layer after this multiplication therefore
gives the same bound for its squared norm in $PG$.
Cauchy--Schwarz on each layer of the long sum now costs at most
$\exp\{(-\eta/2+o(1))V\}$. There are only $O(V)$ layers.

\subsection{Cancellation after grouping by the square-free part}\label{parityenergy}
Write $M=T/L$, $Z_0=L/J^2$ and $m=\sum_jm_j$. In this and
the next subsection $Z_0$ denotes a prime cutoff, distinct from the
zero statistic $Z$. Each index of $P$ is uniquely $n=ab^2$ with
$a,b$ coprime and square-free. Write $\operatorname{sf}(n)=a$.
We retain the signs of the traces for each fixed $a$. In particular,
the following estimate includes the contribution from the top degrees.

Use either of the following two choices.
\begin{itemize}
\item In \eqref{narrowprime} put $Y=3Z_0/4$ and mark the bins
contained in $(Y,Z_0]$.
\item Restrict the whole construction to $\sqrt L<z_p\le Z_0$,
put $Y=\sqrt L$ and mark all bins. Recompute the multiplier
in $u_p$ to give the prescribed center $\tau=v+O(L^2)$.
\end{itemize}
In both cases take $|v|=c\Phi$ with fixed $c>0$. In the second
case, partial summation gives
\[
 \sum_p\frac1{p z_p}\sim\frac{J}{2L},\qquad
 \sum_p\frac1{p z_p^2}\sim L^{-3/2},\qquad
 u_p\sim\frac{vL}{J\sqrt p\,z_p}
\]
uniformly on the support. In particular
\begin{equation}\label{rootrange}
 V\sim\frac{c^2 T}{J\sqrt L},\qquad
 \sum_p z_p u_p^2\sim\frac{c^2T}2,\qquad
 \sum_n|b_n|\le k^{c^2/2+o(1)} .
\end{equation}
For the last estimate the subset count of Section~\ref{sparsered}
gives $\#\operatorname{supp}R\le k^{c^2/2+o(1)}$. The square has at
most $2^{m}(\#\operatorname{supp}R)^2$ indices, with
$\sum |b_n|^2\le e^{O(V)}$. In either case
\[
 V=o(MY),\quad V_j\asymp_c T/(Jz_j^2),\qquad
 \max_{p\ {\rm marked}}u_p^2\le e^{-Y+O(J)} ,
\]
where $z_j$ is the right endpoint of the bin. Let $\Omega_j(n)$
count prime factors from bin $j$ with multiplicity, and let
$\Omega_{\rm mark}(n)$ be the sum over the marked bins.

\begin{prop}\label{pairgain}
Select any collection of vectors $(\Omega_j(n))_j$ with
$\Omega_{\rm mark}(n)\ge M/2$. A prime on a sum below restricts
it to all indices having a selected vector. For any function
$H$ on $\HH$ with $\avg{|H|^2}\le e^{o(MY)}$, unconditionally
\begin{equation}\label{energysf}
 \boxed{\displaystyle
 \sum_a\left|\sideset{}{'}\sum_{\operatorname{sf}(n)=a}
     b_n\avg{\lambda_f(n)H(f)}\right|^2\le e^{-MY/20}.}
\end{equation}
The estimate holds also with the outer sum of squares replaced by
$\sum_n' |b_n\avg{\lambda_f(n)H(f)}|^2$.
\end{prop}

\begin{proof}
Take two independent harmonic sums over $f,g$. We first bound three
correlations in every marked bin. Apart from pairs of total harmonic
mass at most $\exp\{-(1/8+o(1))MY\}$ we have, simultaneously,
\begin{equation}\label{pairbin}
 \left|\sum_{p\in j}u_p^2 X_p\right|\le V_j e^{-Y/4},
 \qquad X_p=\lambda_f(p^2),\ \lambda_g(p^2)
                    \ \text{or}\ \lambda_f(p)\lambda_g(p).
\end{equation}
Indeed, put $r=\lfloor M/4\rfloor$. In the $2r$-th moment the
index on either side is at most $(Te^{Z_0})^{4r}\le k^{1+o(1)}$.
The sum of absolute coefficients is at most $(4V_j)^{2r}$
by Hecke multiplication, using the values at $\lambda(p)=2$.
Thus Appendix~\ref{inputs} gives the moment for two independent
copies of the model up to $O(e^{-c_0 k})$, with a possibly smaller
$c_0>0$. The model variables $X_p$ are centered, independent across
primes and bounded by four. The moment is at most
\[
 \left(Cr\sum_{p\in j}u_p^4\right)^r
 \le \left(CrV_j\max_{p\in j}u_p^2\right)^r .
\]
For instance, bound the exponential moment by
$\exp(8t^2\sum u_p^4)$ and integrate the resulting Gaussian tail.
Since $r/V_j=L^{O(1)}$, Markov's inequality gives the exceptional
mass claimed above, even after summing over $O(L)$ bins.

For each bin use four variables $x_1,\ldots,x_4$ for the subset
sizes in the four copies of $R$, and two variables $s,t$ for the
output degrees in $P(f),P(g)$. At a prime of this bin put
\[
 A_f=1+u_p^2 x_1x_2(1+s^2\lambda_f(p^2)),\qquad
 B_f=u_p(x_1+x_2)s\lambda_f(p).
\]
Use $x_3,x_4,t$ for $A_g,B_g$. The local factor for equal
square-free parts, including the normalization, is exactly
\[
                 \frac{A_f A_g+B_f B_g}{(1+u_p^2)^2}.
\]
This follows by separating even and odd output exponents in
$\lambda_f(p)^2=1+\lambda_f(p^2)$. In the product over primes
retain subset sizes at most $m_j$ and the selected output vectors
on both sides. Multiplying by $H(f)\overline{H(g)}$ and summing
over pairs gives precisely the left side of \eqref{energysf}.

Use unit radii except that on pairs satisfying \eqref{pairbin}
both output radii in each marked bin are $e^{Y/10}$. The product
has modulus at most $e^{O(V)}$. Indeed, unmarked bins have this
bound by absolute values. In a marked bin the terms of order
$u_p^2$ in the logarithm involving $s,t$ sum to
$O(e^{Y/5} V_j e^{-Y/4})$ by \eqref{pairbin}. All terms beyond
first order in $u_p^2$ cost $O(e^{2Y/5}\sum_{p\in j}u_p^4)=o(V_j)$
by the local maximum bound. The remaining terms cost $O(V_j)$.
On exceptional pairs all radii are one and the same product bound
holds trivially.

There are at most $(2m+1)^{O(L)}=e^{O(L^2)}$ coefficient vectors.
Cauchy's formula saves $e^{-MY/10}$ on good pairs. On the
exceptional pairs Cauchy--Schwarz saves $e^{-(1/16+o(1))MY}$
after inserting $H(f)\overline{H(g)}$. The other factors are
$e^{o(MY)}$, giving \eqref{energysf}. For equal indices replace
$A_fA_g$ by
\[
 (1+u_p^2x_1x_2)(1+u_p^2x_3x_4)
   +u_p^4x_1x_2x_3x_4s^2t^2\lambda_f(p^2)\lambda_g(p^2).
\]
The same bounds apply.
\end{proof}

\lead{Application at the highest degrees}
For the original range \eqref{narrowprime} the marked capacity is
\[
 \sum_{j\ {\rm marked}}m_j
  \sim \frac{c^2 T}{4J}\int_{3Z_0/4}^{Z_0}\frac{\dd z}{z^2}
  =\frac{c^2 JM}{12}.
\]
Omitting a boundary bin has relative cost $O(1/Z_0)$. Thus throughout
\begin{equation}\label{topstrip}
                   2m-\Omega(n)\le c^2 JM/16
\end{equation}
the marked degree is at least $(5c^2/48+o(1))JM$. These indices
satisfy $\log n\sim 2VL\gg T$ with $\log n/T\to\infty$.
In particular $\EE_0(U_nG)=0$ for \eqref{shortmult}.

\lead{A stronger estimate in the top range}
For $\log(1+\sup_f|H(f)|)=o(T/J^2)$ the estimate
\eqref{energysf} improves considerably on \eqref{topstrip}.
In fact, for any fixed $0<\gamma<1$ and any selection of
bin degree vectors with $2m-\Omega(n)\le c^2\gamma JM/2$,
\begin{equation}\label{sharpenergy}
 \sum_a\left|\sideset{}{'}\sum_{\operatorname{sf}(n)=a}
       b_n\avg{\lambda_f(n)H(f)}\right|^2
 \le \exp\left\{-\left(\frac{2}{1+\gamma}+o(1)\right)
                        \frac{T}{J^2}\right\}.
\end{equation}
In particular, the coefficient is $16/9$ for \eqref{topstrip}.
For the very highest degree $2m$ one can take $2$ by letting
$\gamma$ tend to zero after taking the upper limit in $k$.

To prove this, fix $0<t<1/(1+\gamma)$ and mark the whole bins
above $Y=tZ_0$. Their capacity is
$(c^2/4+o(1))(1/t-1)JM$. Thus every selected vector has
marked degree $\gg_{c,t,\gamma}JM$. Fix $0<\eta<1/10$ and
use the threshold $V_j e^{-\eta Y}$ in \eqref{pairbin}.
We treat the three correlations separately. For the individual
correlation involving $\lambda_f(p^2)$ take
$r=\lfloor(1-\eta)M\rfloor$. For the mixed correlation involving
$\lambda_f(p)\lambda_g(p)$ take $r=\lfloor2(1-\eta)M\rfloor$.
Every index on either side of the $2r$-th moment is at most
$k^{4-3\eta}$ for large $k$. Use the pointwise estimate in
the proof of \eqref{through4}. In the moment of the sum divided
by $V_j$ the model error is $O(k^{-3\eta/4+o(1)})$, since the
absolute coefficient sum is at most $4^{2r}$. Even after
multiplication by $e^{2r\eta Y}$ this error is negligible.
The model moment bound used for \eqref{pairbin} therefore gives
exceptional mass at most
\[
  \exp\{-(1-2\eta+o(1))rY\}
\]
for the respective choices of $r$, summed over all marked bins.

Discard pairs on which the mixed bound fails, and pairs on
which both individual bounds fail, possibly in different bins.
The two individual exceptional sets are independent in the
product of the harmonic sums. With unit radii the total cost
of the discarded pairs, including the multiplier, is at most
\[
 \exp\{-(2(1-\eta)(1-2\eta)+o(1))MY\}.
\]
For every remaining pair at least one individual bound holds
in all marked bins. Increase the marked output radii on that
side alone to $e^{\eta Y/4}$. Its linear terms and the mixed
term are controlled by the respective correlation bounds.
The terms from the other side cost $O(V)$ in the logarithm
with no cancellation. Terms of higher order cost
$O(e^{\eta Y}\sum_{p\ {\rm marked}}u_p^4)=o(V)$.
Extraction on the good side alone contributes at most
$\exp(-c_1JMY)$ for some $c_1=c_1(c,t,\gamma,\eta)>0$.
Let $\eta\downarrow0$ and $t\uparrow1/(1+\gamma)$ to
obtain \eqref{sharpenergy}.

For example, in \eqref{topstrip} the signed sum in \eqref{negonly}
over any collection of at most $k^{(16/9-\ee)/J^2}$
square-free parts is $O(k^{-\ee/(3J^2)})$ for fixed
$0<\ee<1$, by Cauchy--Schwarz. The same estimates hold when
the inner sum is restricted to square-free $n$. Indeed one simply
replaces $A_f,A_g$ by $1+u_p^2 x_1x_2,1+u_p^2 x_3x_4$ in the local
product, so only the mixed correlation is needed. Each square-free
part then contributes at most one term.

\lead{A further range with the original lower cutoff}
For \eqref{narrowprime}, \eqref{energysf} also has a version
which is independent of where the prime factors occur.
Fix $0<\ee<1/2$ and assume $\sup_f|H(f)|\le e^{O(M)}$.
For any selection of bin degree vectors with
\[
 M/2\le\Omega(n)\le(1/2-\ee)MJ
\]
the left side of \eqref{energysf} is $\ll e^{-\kappa MJ^2}$
for some $\kappa=\kappa(\ee)>0$. In particular this applies
to $G$ and reaches degrees corresponding to indices of size
$k^{(1/2-\ee+o(1))\log_3 k}$.

To see this, mark all bins, take $Y=J^2$ and fix
$0<\eta<\ee/10$. With $r=\lfloor(1/2-\eta)M\rfloor$
the moments above still involve indices at most
$k^{2-3\eta}$ for sufficiently large $k$. Change the threshold
in \eqref{pairbin} to $V_je^{-\eta Y}$. The exceptional mass is
at most $\exp\{-((1/2-\eta)(1-2\eta)+o(1))MY\}$.
Now $V$ may exceed $MY$, so keep the constant part
$(1+u_p^2x_1x_2)(1+u_p^2x_3x_4)/(1+u_p^2)^2$ intact.
Its modulus is at most one and it is bounded away from zero.
After division by this part the terms linear in $u_p^2$ are
unchanged up to terms of order $u_p^4$. Thus on the good pairs,
at output radii $e^{\eta Y/4}$ the log modulus is at most
\[
 O\big(Ve^{-\eta Y/2}+e^{\eta Y}\textstyle\sum_p u_p^4\big)=o(M).
\]
On the other pairs take both output radii equal to $\sqrt{M/V}$.
The modulus is at most $e^{O(M)}$ and coefficient extraction costs
at most
\[
 (V/M)^{(1/2-\ee)MJ}
     =\exp\{(1/2-\ee+o(1))MJ^2\}.
\]
The exceptional mass absorbs this loss, since the supremum
bound on $H$ lets us use the full mass. On good pairs the
saving is at least $e^{\eta MY/4}$ in the denominator.
This proves the assertion.

\subsection{A signed trace at the highest degrees}\label{topsigned}
We now sum over the square-free parts themselves. Return to
\eqref{narrowprime} and the range \eqref{topstrip}. For $n=ab^2$
call the primes dividing $a$ single and those dividing $b$ double.
The following saving comes from retaining double primes in two
short Hecke polynomials.

\begin{prop}\label{topreal}
Fix $0<\ee\le2$ and $|v|=c\Phi$, with $\tau=v+O(L^2)$. Let $H$ be
a Hecke polynomial of length $k^{O(1)}$ with
$\sup_{f\in\HH}|H(f)|\le e^{o(T/J^2)}$. Then
\begin{equation}\label{topdirect}
 \boxed{\displaystyle
 \left|\sum_{\substack{n=ab^2\in\operatorname{supp}P\\
                  2m-\Omega(n)\le c^2JM/16\\
                  \Omega(a)\le(4-2\ee)M}}
 b_n\big(\avg{\lambda_f(n)H}-\EE_0(U_nH)\big)\right|
 \le \exp\left\{-\left(\frac{4\ee}9+o(1)\right)\frac{T}{J^2}\right\}.}
\end{equation}
More generally, erase the first $\lfloor(4-2\ee)M\rfloor$ single
primes in decreasing order of bin endpoints $z_j$, or all if there are fewer. For
fixed $0\le\delta<8\ee/9$ replace
the condition on $\Omega(a)$ by
\[
       \sum_{\text{remaining single primes }p}z_{j(p)}
                          \le \delta MZ_0 ,
\]
where $j(p)$ is the bin containing $p$. Then \eqref{topdirect}
holds with $4\ee/9-\delta/2$ in place of $4\ee/9$.
Both estimates apply to $H=G$ in \eqref{shortmult} unconditionally,
and to $H=F$ in \eqref{signedF} under GRH for $L(s,f)$, using
the corresponding centers on \eqref{narrowprime}.
\end{prop}

\begin{proof}
All model terms vanish by the length comparison after
\eqref{topstrip}. In the two copies of $R$ forming $P$, a prime
occurring just once has one of two labels and contributes
$u_p\lambda_f(p)$. A common prime contributes either
$u_p^2\lambda_f(p^2)$ or $u_p^2$, by Hecke multiplication.
Fix the counts of these four types in each bin, subject to the
two subset cutoffs and the stated restrictions. There are
$e^{O(L^2)}$ choices. The normalizing factor is at most one.

Fix $0<t<8/9$ and mark bins above $tZ_0$ as in the proof
of \eqref{sharpenergy}, taking $\gamma=1/8$. At most
$\delta M/t$ of the remaining single primes are marked. In
both cases only $O(M)$ marked primes are single, so there are
$\gg_{c,t} JM$ marked double primes. Divide the erased singles as
evenly as possible between two groups (in \eqref{topdirect}
erase all singles). Give each group also
$s=\lfloor(\ee-\eta)M/2\rfloor$ marked double primes with
$0<\eta<\min(\ee,1/2)$ fixed. Put everything
else in a third group. Prescribe the split by counts within each
bin and type, dividing by the corresponding multinomial
coefficients to undo overcounting. Color each prime independently
and uniformly with three colors and require each group to use
its own color. Averaging recovers the original sum upon multiplication
by $3^d$, where $d\le2m$ is the fixed number of distinct primes
used, including contractions. This costs $e^{O(V)}$ and leaves
a product of three polynomials for every coloring.

For either of the first two polynomials the index is at most
\[
 (Te^{Z_0})^{(2-\ee)M+1+2s}\le k^{2-\eta+o(1)}.
\]
Its squared coefficient norm is bounded by
\[
 \left(\max_{p\ {\rm marked}}u_p^2\right)^s
                 \prod_p(1+5u_p^2)
 \le \exp\{-(t+o(1))Z_0s\}.
\]
Indeed the two labels give at most $4u_p^2$ after squaring
and each double prime leaves $u_p^2$ after extracting the
maximum. The sparse count in the proof of
Proposition~\ref{almostfour} and Cauchy--Schwarz give absolute
coefficient sum $k^{o(1)}$. On squaring, the indices are at most
$k^{4-2\eta+o(1)}$, with at most $2^{O(M)}$ contractions per
pair. Thus the pointwise Petersson estimate in that proof
identifies the harmonic second moment with the squared
coefficient norm up to $O(k^{-\eta/2+o(1)})$.
Cauchy--Schwarz on the two polynomials therefore saves
$\exp\{-(t(\ee-\eta)/2+o(1))MZ_0\}$.

In \eqref{topdirect} the third polynomial is bounded by
$\prod_p(1+4u_p^2)\le e^{4V}$ by Deligne. For the extension,
the number of possible sets of remaining singles is at most
\[
 e^{(1+1/J)\delta MZ_0}\prod_p(1+e^{-(1+1/J)z_p})
 \le e^{(\delta+o(1))MZ_0},
\]
since the sum of the exponential weights is
$\ll M\sum_j e^{-z_j/J}\ll MJ e^{-J}$ by the bin sizes.
For each set the extra absolute weight is at most
$\prod_{p\ {\rm in\ the\ set}}4|u_p|$. Its squared sum over
sets is at most $e^{16V}$. Cauchy--Schwarz now costs at most
$e^{(\delta/2+o(1))MZ_0}$. Since $V+L^2=o(MZ_0)$ and
$MZ_0=T/J^2$, both bounds follow by letting $t\uparrow8/9$
and $\eta\downarrow0$ after taking the upper limit in $k$.

The bounds for $G$ were checked in Proposition~\ref{almostfour}.
For $F$, GRH and the standard explicit formula
\cite[Chapter~5]{IK} give
$\sum_{p\le y}\lambda_f(p)\log p\ll\sqrt y\log^2(ky)$
for $2\le y\le k^2$, removing higher powers by Deligne.
Partial summation in \eqref{zeropoly} and the smoothed blocks
gives $|Z|+\max_\nu|A_\nu|\ll T^3$.
Since $\sum_\nu n_\nu\ll_K L$ and $D\le e^{O(L)}$ trivially,
\eqref{signedF} gives $\sup_f |F|\le e^{O_K(L^2)}$.
The block lengths in Section~\ref{definitionF} and the factor
$Z$ give length $k^{O(1)}$, as required.
\end{proof}

Thus the indices of \eqref{topdirect} may be omitted from
\eqref{negonly} without changing the conclusion, since the
argument there absorbs an extra $o(1)$. This still leaves the
square-free indices near $2m$. For them \eqref{sharpenergy}
bounds a sum of squares. The number of terms prevents a direct
application of Cauchy--Schwarz to their signed sum.

\subsection{The full gain for almost all prime quadratic twists}\label{primetwist}
Averaging over real characters supplies the missing cancellation
between distinct square-free parts. We keep the weight fixed.
All counts below are over the original level-one forms $f$, with
their central values evaluated after twisting. Put
$\chi_q(n)=(n/q)$ for odd primes $q$. In this subsection
$T=\log k$, $L=\log_2 k$, $J=\log_3 k$ and $\Phi=\sqrt{TJ/L}$.

\begin{prop}[GRH]\label{twistprop}
Let $c>0$ and $\beta\ge2c^2$ be fixed. Assume GRH for Dirichlet
$L$-functions and for the $L(s,f\otimes\chi_q)$ in the assertion.
Among primes $q\equiv1\pmod4$ in $[k^\beta,2k^\beta]$,
apart from a proportion at most $\exp\{-T/(\sqrt L\,J^{1/2})\}$
for sufficiently large $k$, we have
\begin{equation}\label{twistcount}
 \begin{aligned}
 &\#\left\{f\in\HH:
  0\le L(1/2,f\otimes\chi_q)\le
        \exp\left(-c\sqrt{\frac{\log k\,\log_3 k}{\log_2 k}}\right)
  \right\}\\
 &\hspace{20mm}\ge k\exp\left\{-\left(\frac{\beta^2}{2e c^2}
       +o(1)\right)\frac{T}{J L^{1-c^2/\beta}}\right\}.
 \end{aligned}
\end{equation}
In particular for $k\le q\le 2k$ one can take $c=1/\sqrt2$,
with loss $(1/e+o(1))T/(J\sqrt L)$ in the logarithm of the count.
Zeros are allowed.
\end{prop}

\begin{proof}
\lead{Choice of the prime weights}
Write $z_p=\log(p/T)$ and $x=k^{1/L}$. To retain the margin
in the coefficient sum at $\beta=2c^2$, put
\[
 Y=\frac{\sqrt L}{J^{1/8}},\qquad
 B_0=\exp(1-2J^{-1/10})L^{1-c^2/\beta}.
\]
Take $Y<z_p\le LJ^{1/4}$, and let $u_p$ be proportional to
$1/(\sqrt p(z_p+B_0))$ with center $\tau=-c\Phi-L^{3/2}$.
Use the same bin widths as in Section~\ref{sparsered} and set
$m_j=\lceil(1+J^{-2})V_j\rceil$. Define $P,D,G$ as before,
with $G$ as in \eqref{shortmult}. For the two prime sums put
\[
 I=L\sum_p\frac1{p(z_p+B_0)},\qquad
 I_2=LB_0\sum_p\frac1{p(z_p+B_0)^2}.
\]
Then
\begin{equation}\label{shiftedsums}
 I=\frac{c^2}\beta J-1+2J^{-1/10}+O(J^{-1/8}),\qquad
 I_2=1+O(J^{-1/8}).
\end{equation}
Indeed by partial summation and the prime number theorem with
classical error term, the first sum is, up to $O(J^{-2})$,
\[
 \int_Y^{LJ^{1/4}}\frac{L\dd z}{(L+z)(z+B_0)}
 =\frac L{L-B_0}\left[\log\frac{z+B_0}{L+z}\right]_Y^{LJ^{1/4}} .
\]
Here $Y/B_0=O(J^{-1/8})$, and $B_0/L\ll L^{-c^2/\beta}$.
In the second integral replacing $L/(L+z)$ by one costs
$O((B_0/L)J)$ and extending the limits to zero and infinity
costs $O(Y/B_0+B_0/L)$.

The multiplier is $(1+O(J^{-3}))\tau L/(2I)$, by bracketing
and $\max u_p^2\le e^{-Y+O(J)}$ in that bracket. Consequently
\begin{equation}\label{twistcost}
 \begin{aligned}
 V&=(1+o(1))\frac{c^2TJ I_2}{4B_0 I^2}
   \sim\frac{\beta^2}{4e c^2}\frac{T}{J L^{1-c^2/\beta}},\\
 \sum_p z_pu_p^2
   &= (1+O(J^{-3}))\frac{c^2TJ(I-I_2)}{4 I^2}\\
   &=\frac{\beta T}4
      \left(1-\left(\frac{2\beta}{c^2}+o(1)\right)J^{-11/10}\right).
 \end{aligned}
\end{equation}
The shift $B_0$ gives the factor $1/e$ in the first line.
For the last line, writing $u=I-c^2J/\beta$, we have
\[
 \frac{c^2 J(I-I_2)}{\beta I^2}
 =1-\frac{\beta(u+I_2)}{c^2J}+O(J^{-2}),\qquad
 u+I_2=2J^{-1/10}+O(J^{-1/8}).
\]
Each bin has
$V_j\asymp_{\beta,c} TL/(J(L+z_j)(z_j+B_0)^2)$,
so $\min V_j\ge T/L^4$ for large $k$.
The subset count used in \eqref{rootrange} gives, for some
$\delta>0$ depending on $\beta,c$,
\begin{equation}\label{twistabs}
 \log\sum_n|b_n|\le\sum_jm_j(z_j+O_{\beta,c}(J))+O(V)
       \le\frac{\beta T}4-\delta T J^{-11/10}.
\end{equation}
Indeed the ratio of the prime count in bin $j$ to $V_j$ is
$e^{z_j+O_{\beta,c}(J)}$. Rounding costs $O(L^3)$, and the
other errors are $O(T/J^2+JV)$. Also $\log n\ll VLJ^{1/4}$
on the support.

The model calculations of Sections~\ref{sparsered}
and~\ref{fourthrange} give
\begin{equation}\label{twistmodel}
 \EE_0(PG)=1+o(1),\qquad P\le e^{(2+o(1))V}\quad(D<1).
\end{equation}
For clarity, the discarded squared norm is now
$\ll LJ^{1/4}\exp(-c_0\min V_j/J^4)$ by Bernstein's inequality.
It absorbs the supremum $e^{O(L^3)}$ after integrating the
outside primes. The uncut estimate for $D$ follows from the
fourth moment bound there with $O(LJ^{1/4})$ bins. The mean
error in the smoothed prime sum is
$O(|\tau|LJ^{1/4}/\log x)=o(1)$ and its variance is $O(L)$.
Finally $\sum_j\log(m_j+1)=o(V)$ in the proof of \eqref{capP}.

\lead{A mean square over independent signs}
For independent uniform signs $\epsilon_p$ at $p\le x$, replace
$\lambda_f(p)$ by $\epsilon_p\lambda_f(p)$ in each polynomial,
using a subscript $\epsilon$ for the result. By the Hecke
recurrence $U_n$ acquires the sign
$\epsilon(n)=\prod_p\epsilon_p^{\operatorname{ord}_p(n)}$.
Write $M_0=M/(1+J^{1/4})$. We claim that
\begin{equation}\label{signvariance}
 \EE_\epsilon
 \left|\avg{P_\epsilon G_\epsilon}-\EE_0(PG)\right|^2
 \le e^{-M_0Y/25}.
\end{equation}
In the proof of Proposition~\ref{pairgain} mark all bins and
replace $M$ by $M_0$. Indeed $V=o(M_0Y)$ by
$\beta\ge2c^2$, $M_0/V_j=L^{O(1)}$, and the $2r$-th moment
with $r=\lfloor M_0/4\rfloor$ involves indices at most
$\exp(4rL(1+J^{1/4}))\le k$. The number of coefficient vectors
has logarithm $O(L^2J^{1/4})=o(M_0Y)$. This proves
\eqref{energysf} with $M_0$ for the full range
$\Omega(n)\ge M_0/2$.

Expand $G=\sum_l g_lU_l$. Its length, supremum and absolute
coefficient sum are at most $e^{O(M)}$, by the direct bounds in
Section~\ref{fourthrange} and Cauchy--Schwarz. For each $l$,
use $H(f)=\lambda_f(l)$ in this version of \eqref{energysf}.
The long indices satisfy
$\log n\ge LM_0/2\gg M$ with $\log n/M\to\infty$, so none equals
$l$. Orthogonality of the signs gives exactly the grouped
sum of squares, since
\[
 \EE_\epsilon\,\epsilon(nl)\epsilon(n'l)
     =\One_{\operatorname{sf}(n)=\operatorname{sf}(n')}.
\]
For $\Omega(n)<M_0/2$ we have $n\le k^{1/2}$, and
$\avg{\lambda_f(n)\lambda_f(l)}=\One_{n=l}+O(e^{-c_0 k})$
by Appendix~\ref{inputs}. The sign on the diagonal is one.
The triangle inequality in $L^2$ over $l$, together with
\eqref{twistabs} and $M=o(M_0Y)$, proves \eqref{signvariance}.

\lead{Passage to primes}
For large $k$ every $q$ under consideration exceeds $x$.
Let $\EE_q$ denote the uniform average over the indicated primes.
For a positive integer $d$ composed of primes up to $x$ and
$\log d\le T^3$ we have, under Dirichlet GRH,
\[
  \EE_q\,\chi_q(d)=\One_{d=\square}+O_\beta(k^{-\beta/2}T^8).
\]
If $d$ is a nonsquare, quadratic reciprocity expresses $(d/q)$
through the character of a positive quadratic discriminant.
This character and its product with the character modulo four
are both nonprincipal. Apply the prime number theorem on GRH
\cite[Chapter~5]{IK} to each, using
$\sum_{p\le y}\chi(p)\log p\ll\sqrt y\log^2(2dy)$ here, and
divide by the number of primes in the progression. Squares give
one exactly.

Expand the square in \eqref{signvariance}. All character
arguments satisfy the stated bound on $\log d$. Before squaring,
the absolute sum of the signed monomial coefficients is at most
\[
 \exp(O(M+V))\sum_n|b_n|
\]
by Deligne, since $\Omega(n)\le 2m=O(V)$ and $l\le e^{O(M)}$.
Thus \eqref{twistabs} bounds the change of average by
$O(\exp(-\delta TJ^{-11/10}))$, decreasing $\delta$ if necessary.
By \eqref{signvariance}, \eqref{twistmodel} and Chebyshev's
inequality we have $\avg{P_{\chi_q}G_{\chi_q}}\ge1/2$
apart from a proportion $O(e^{-M_0Y/25})$. This is at most
the stated exceptional proportion since
$M_0Y\sim T/(\sqrt L\,J^{3/8})$.

\lead{Counting forms}
The twists have conductor $q^2$ and the same archimedean factor
as $f$. The sign is $+1$ and Kohnen--Zagier \cite{KZ} gives
nonnegativity since $q$ is a positive fundamental discriminant
and $4\mid k$. The argument for \eqref{chand} under GRH now gives
\[
 \log L(1/2,f\otimes\chi_q)
 \le\sum_{p\le x}\frac{q(p)\chi_q(p)\lambda_f(p)}{\sqrt p}
      +O_\beta(L),
\]
where $q(p)$ is the smoothing weight of Section~\ref{primeblocks}.
Indeed $\log(kq)/\log x=O_\beta(L)$ and no ramified prime
occurs in the sum. On $P_{\chi_q}G_{\chi_q}>0$ this is at most
$\tau+L^{5/4}+O_\beta(L)\le-c\Phi$. There $G_{\chi_q}\le1$
and \eqref{twistmodel} bounds $P_{\chi_q}$, since each signed
coordinate still belongs to $[-2,2]$. Divide the positive mass
by the maximal harmonic weight times $e^{(2+o(1))V}$ and use
\eqref{twistcost} to obtain \eqref{twistcount}.
\end{proof}

The exceptional set concerns $q$ for each individual $k$. Neither
\eqref{signvariance} nor \eqref{twistcount} selects the all-positive
sign vector. The untwisted sum in \eqref{negonly} therefore remains
a separate question.

\subsection{Signed sums of square-free indices in the untwisted family}\label{signedblocks}
Return to \eqref{narrowprime}. We can sum over two disjoint sets
of primes before taking absolute values, even when every prime
occurs only once. This saves twice as much in the exponent as
Cauchy--Schwarz applied directly to \eqref{sharpenergy}.

\begin{prop}\label{blocksprop}
Fix $0\le\gamma<1$. Let $\mathcal S$ consist of the square-free
indices of $P$ with prescribed bin degrees $0\le r_j\le2m_j$
satisfying $2m-\sum_j r_j\le c^2\gamma JM/2$. Put $N=|\mathcal S|$.
For $H$ as in Proposition~\ref{topreal}, unconditionally
\begin{equation}\label{signedfull}
 \left|\sum_{n\in\mathcal S} b_n\avg{\lambda_f(n)H}\right|
 \le \sqrt N\,\exp\left\{-\left(\frac{2}{1+\gamma}+o(1)\right)
                            \frac{T}{J^2}\right\}.
\end{equation}
In fact $\mathcal S$ splits into equal blocks by fixing the primes
outside two groups of upper bins. For any union $\mathcal U$ of
these blocks, the right side can be multiplied by $|\mathcal U|/N$,
even with absolute values taken separately on each block.
Thus for fixed $0<\ee<1$ every such union of size at most
\[
 \sqrt N\,k^{(2/(1+\gamma)-\ee)/J^2}
\]
contributes $O(k^{-\ee/(2J^2)})$. The conclusion includes
$\gamma=0$, the exact top degree.
\end{prop}

\begin{proof}
Write $N_j$ for the prime count of bin $j$. Then
$N=\prod_j\binom{N_j}{r_j}$ and uniformly on $\mathcal S$
\[
 |b_n|=N^{-1/2}e^{O(V)},\qquad N=k^{c^2/2+o(1)} .
\]
Indeed all decompositions of $n$ in the square have the same sign.
Splitting the $r_j$ primes evenly between the two copies gives
a lower bound $e^{-V}\prod_{p\mid n}|u_p|$. The two choices of
labels and all possible contractions give an upper bound
$2^{\sum r_j}\prod_{p\mid n}|u_p|$, since the contraction factors
are absorbed by the denominator. Now $u_p^2\asymp V_j/N_j$
within a bin and $r_j|\log(r_j/V_j)|\ll V_j$ for $r_j>0$.
The elementary binomial bounds give the first assertion and
$\log N=\sum_j r_j z_j+O_c(JV)$.
The deficit costs $O_c(JMZ_0)=o(T)$ here, and
$2\sum_jm_jz_j\sim c^2T/2$.

In decreasing order of $z_j$ take consecutive whole bins until
their degrees first total at least $(2-J^{-1/2})M$. Repeat once
with the next bins. For every fixed $t<1/(1+\gamma)$ with $t>0$
the bins above $tZ_0$ supply $\gg_{c,t,\gamma} JM$ degrees by
the capacity calculation in \eqref{sharpenergy}.
Each such bin has $m_j\ll_{c,t} MJ^3/L=o(M/\sqrt J)$.
Thus the two groups exist and use only bins with
$z_j\ge(1/(1+\gamma)-o(1))Z_0$.

Write $n=abd$ according to these groups and the remaining bins.
The three choices are independent, and fixing $d$ gives a block
of size $W$. In the two groups combined $\sum r_j=(4+o(1))M$.
The binomial bounds now give $\log W=\sum r_j z_j+O_c(JM+V)$
with the sum over these groups, since the terms involving
$r_j\log(r_j/V_j)$ still cost $O(V)$. Thus
\[
 \left(\frac4{1+\gamma}+o(1)\right)\frac{T}{J^2}
 \le\log W\le(4+o(1))\frac{T}{J^2}.
\]
Both $a,b$ are at most $k^{2-1/(2\sqrt J)}$.
Consequently for arbitrary coefficients on the first group,
\[
 \avg{\left|\sum_a x_a\lambda_f(a)\right|^2}
       \le (1+o(1))\sum_a|x_a|^2 ,
\]
and likewise for the second. Indeed the pointwise estimate in
the proof of \eqref{through4} bounds each Gram matrix error
by $k^{-1/(4\sqrt J)+O(1/L)}$, including the $e^{O(M)}$
contractions. Multiplication by $W$ still gives $o(1)$.

As $P$ factors over bins, for fixed $d$ write $b_{abd}=x_a y_b$.
The prime supports are disjoint and
$\sup_f|\lambda_f(d)H(f)|\le 2^{2m}\sup_f|H(f)|=e^{o(T/J^2)}$.
Cauchy--Schwarz in the harmonic sum now bounds each block by
\[
 e^{o(T/J^2)}\|x\|_2\|y\|_2
 =e^{o(T/J^2)}\left(\sum_{a,b}|b_{abd}|^2\right)^{1/2}
 \le e^{o(T/J^2)}\sqrt{W/N}.
\]
Summing over $|\mathcal U|/W$ blocks proves both estimates.
\end{proof}

The block size is $k^{o(1)}$, so unions can attain the displayed
size up to rounding. For $H=G$ all model terms vanish by length.
For the full set the factor $\sqrt N=k^{c^2/4+o(1)}$ still dominates
the saving. Cancellation between distinct choices of $d$ remains
necessary to deduce \eqref{negonly} by this method.

\subsection{Restricting the prime sums at a single weight}\label{cutdegrees}
We next change the multiplier on a set of small harmonic mass.
This is permissible for detecting small values because the change
only removes nonpositive contributions. Small mass by itself
would not justify using the new multiplier on a long polynomial.
We prove the transfer separately on the short part.

Use the bins of \eqref{narrowprime}, allowing also the lower
endpoint $J^2$ to be replaced by $bJ^2$ with $1\le b\le J$.
Recompute $u_p$ with center $\tau=-c\Phi-L^{3/2}$ in each case,
keeping $G$ from \eqref{shortmult}. Then
\begin{equation}\label{newprimebudget}
 V\sim\frac{c^2T}{4bJ^3},\qquad
 \sum_p z_pu_p^2\sim\frac{c^2 T}4,\qquad
 V_j\asymp_c\frac T{Jz_j^2}.
\end{equation}
Indeed $\log(Z_0/(bJ^2))=J+O(\log J)$ in the integral for
$\sum 1/(pz_p)$, while the second integral is asymptotic to
$1/(bLJ^2)$. The model calculation in Section~\ref{fourthrange} still gives
$\EE_0(PG)=1+o(1)$. Recall $S_{j,1},S_{j,2}$ from
Section~\ref{conditions}. Put
\begin{equation}\label{clipcondition}
 \begin{aligned}
 \mathcal C&=\left\{
 \sum_j\frac{S_{j,1}^2}{V_j}\le(4+1/J)V,\
 |S_{j,2}-V_j|\le V_j/J\ \text{for every }j\right\},\\
 H&=G\One_{\mathcal C},\qquad d_0=\lfloor(2-J^{-1/2})M\rfloor .
 \end{aligned}
\end{equation}
Since $D<1$ implies $\mathcal C$ for large $k$, we have
$G\le H\le1$ and $H=G$ wherever $G>0$. The restriction uses
only the original Hecke eigenvalues. In particular $H$ need
not be a Hecke polynomial.

\begin{lemma}\label{clipshort}
Let $B=\sum b_n' U_n$ be supported on cube-free integers formed
from the indicated primes. Suppose that for an absolute constant
$C$,
\[
 |b_n'|\le
 \prod_{p\parallel n} C|u_p|\prod_{p^2\parallel n} C u_p^2 ,
 \qquad \EE_0(BG)=1+o(1).
\]
Then, without GRH,
\begin{equation}\label{clipmain}
 \avg{\One_{\mathcal C^c}}\le\exp\{-2MJ+O_c(M\log J)\},
 \qquad
 \sum_{\Omega(n)\le d_0}b_n'\avg{\lambda_f(n)H(f)}=1+o(1).
\end{equation}
\end{lemma}

\begin{proof}
Write $X=\sum_j S_{j,1}^2/V_j$ and
$r=\lfloor(2-1/J)M\rfloor$. In the model,
$\EE_0 X^r\le(C_1r)^r$. In fact each $S_{j,1}/\sqrt{V_j}$
has exponential moment at $t$ bounded by $e^{2t^2}$ by
independence, centering and boundedness. Its square has bounded
exponential moment at a sufficiently small positive constant.
Multiply over the $O(L)$ bins and use $L=o(r)$.

The polynomial $X^r$ has length at most
$(Te^{Z_0})^{2r}\le k^{4-1/J}$. Its absolute coefficient sum
is at most $(4\cdot\pi(Te^{Z_0}))^r$, where $\pi$ counts primes.
Indeed the coefficients are nonnegative, and at all eigenvalues
equal to two the value of $X$ is at most $4\sum_j\#\{p\in j\}$
by Cauchy--Schwarz. After division by $r^r$ this bound is
$\exp(O(T/J^2))$. The pointwise trace estimate used in
\eqref{through4} therefore gives $\avg{X^r}\le(C_2r)^r$.
Markov's inequality and $\log(V/M)=J+O(\log J)$ give the
first exceptional mass in \eqref{clipmain}.

For the second restriction use
$S_{j,2}-V_j=\sum_{p\in j}u_p^2\lambda_f(p^2)$.
Its $2\lfloor M/3\rfloor$-th moment involves indices below
$k^{3/2}$, so the argument of \eqref{pairbin} gives an
exceptional mass $\ll e^{-c_1 MJ^2}$ even after summation
over $j$. Indeed $M/V_j=L^{O(1)}$ and
$\max u_p^2\le e^{-J^2+O(J)}$.

Let $B_0$ be the sum through degree $d_0$. With $z=M/V<1$,
\[
 \sum_{\Omega(n)\le d_0}|b_n'|^2
 \le z^{-d_0}\prod_p(1+C^2 z u_p^2+C^2 z^2 u_p^4)
 \le \exp\{d_0\log(V/M)+O(M)\}.
\]
The length of $B_0$ is at most $k^{2-1/(2\sqrt J)}$.
Its support has size at most $\exp(O(T/J^2))$ by the
binomial estimate of Section~\ref{fourthrange}. As in
Proposition~\ref{blocksprop}, the Gram matrix error has
operator norm $o(1)$. Hence $\avg{|B_0|^2}$ is bounded by
$1+o(1)$ times the last displayed bound. Cauchy--Schwarz yields
\[
 |\avg{B_0(H-G)}|
 \le\exp\{-M\sqrt J/2+O_c(M\log J)\}=o(1).
\]
The polynomial $B_0G$ has length less than $k^2$ by a factor
at least $k^{1/(3\sqrt J)}$, and absolute coefficient sum $k^{o(1)}$.
The pointwise estimate of Section~\ref{fourthrange} gives
$\avg{B_0G}=\EE_0(B_0G)+o(1)$. Finally $G$ has degree at most
four in the resonator primes, so $\EE_0(B_0G)=\EE_0(BG)$.
\end{proof}

\lead{The original coefficients on the restricted set}
For the original lower endpoint and the original polynomial
$P$, the coefficient hypothesis holds with $C=2$ by summing the
contractions without the cutoffs. On the top square-free layer
we now have
\begin{equation}\label{origcut}
 \left|\sum_{\substack{n\ {\rm square\!-\!free}\\\Omega(n)=2m}}
     b_n\avg{\lambda_f(n)H(f)}\right|
 \le \exp\{(1+\log 2+o(1))V\}=k^{o(1)} .
\end{equation}
Indeed the local sum at degree $2m_j$ equals
$\binom{2m_j}{m_j}[z^{2m_j}]\prod_{p\in j}(1+zu_p\lambda_f(p))$
before normalization. On $|z|=\sqrt2$ the logarithm of the product
in modulus is at most
\[
 S_{j,1}\Re z-S_{j,2}(\Re z)^2+S_{j,2}+o(V_j)
 \le \frac{S_{j,1}^2}{4S_{j,2}}+S_{j,2}+o(V_j).
\]
Sum over bins on $\mathcal C$, include the denominator and
use $\binom{2m_j}{m_j}2^{-m_j}\le 2^{m_j}$. This proves
\eqref{origcut}, since $\log(1+\|G\|_\infty)=O(M)=o(V)$.
This bound is smaller than \eqref{signedfull}, but concerns
a different multiplier and is still larger than one.

\subsection{Removing the highest degrees in a modified test}\label{topremove}
The previous calculation suggests changing the cost of placing a
prime in both copies of the square. We do this while preserving
positivity and the mean of every prime in the uncut model.
The following construction applies to the original family at each
weight. No values of twisted $L$-functions enter the argument.

\lead{A positive polynomial}
Use \eqref{newprimebudget} and \eqref{clipcondition} with
$4\le b\le\sqrt J$. Split the log-prime range at $J^4$
in the $z_p$ variable, then subdivide each side separately
into equal bins of width between $1/2$ and one. Below this boundary replace $u_p$ by the small solution $w_p$ of
\begin{equation}\label{radidentity}
 \frac{w_p}{1+b w_p^2}=\frac{u_p}{1+u_p^2},\qquad
 w_p=u_p+O(b|u_p|^3).
\end{equation}
In those bins use a local variable taking the two values
$\sqrt b,-\sqrt b$ with respective probabilities
$(1+\lambda_f(p)/\sqrt b)/2,(1-\lambda_f(p)/\sqrt b)/2$,
independently at different primes. These probabilities are
nonnegative by Deligne. Each variable has conditional mean
$\lambda_f(p)$ and square $b$.

Form the normalized square in the new variables with weights
$w_p$, dividing by $\prod(1+bw_p^2)$ on the modified bins
and using subset cutoffs
\[
 m'_j=\left\lceil(1+1/J)b\sum_{p\in j}w_p^2\right\rceil .
\]
Take its conditional expectation at each $f$. On the other
bins use the old square, with $m'_j=m_j$. Denote the resulting
product by $P^*=\sum b_n^* U_n$ and write
$P^*_d=\sum_{\Omega(n)=d} b_n^*U_n$.
Equivalently, on a modified bin the generating polynomial is
\begin{equation}\label{radlocal}
 \prod_{p\in j}
 \frac{1+b w_p^2 xy+w_p(x+y)s\lambda_f(p)}{1+bw_p^2}.
\end{equation}
Keep the terms with both $x,y$ degrees at most $m'_j$ and
then set $x=y=1$. The exponent of $s$ records the output degree.
This deterministic formula shows that the modified primes
occur only to the first power. The conditional expectation
proves $P^*\ge0$ pointwise.

\begin{prop}\label{radtop}
The polynomial $P^*$ satisfies
\begin{equation}\label{radsize}
 2\sum_j m'_j\sim 2bV\sim\frac{c^2T}{2J^3},\qquad
 \#\operatorname{supp}P^*\le k^{c^2/2+o(1)},\qquad
 \EE_0(P^*G)=1+o(1).
\end{equation}
Put $d_1=\min(9b/5,13)V$. Without GRH,
\begin{equation}\label{radend}
 \boxed{\displaystyle
 \sum_{d\le d_0}\avg{H P^*_d}=1+o(1),\qquad
 \sum_{d\ge d_1}|\avg{H P^*_d}|\le e^{-V/20}.}
\end{equation}
The second bound holds separately on restricting each $P^*_d$
to its square-free terms. It also permits absolute values after
summing over each individual vector of bin degrees.
Under GRH for $L(s,f)$, the single inequality
\begin{equation}\label{middleonly}
             \sum_{d_0<d<d_1}\avg{H P^*_d}\ge-1/2
\end{equation}
would imply
\begin{equation}\label{radgoal}
 \#\{f\in\HH:0\le L_f\le e^{-c\Phi}\}
 \ge k\exp\left\{-\left(\frac{c^2}2+o(1)\right)
                               \frac{T}{bJ^3}\right\}.
\end{equation}
\end{prop}

With $b=4$ the second estimate in \eqref{radend} treats the
top tenth of the degree range up to rounding and lower order
terms. With $b=\sqrt J$ the upper endpoint of \eqref{middleonly}
is only $(13/2+o(1))/\sqrt J$ times the maximum degree.
The second choice changes the lower prime cutoff to $J^{5/2}$.
Both choices retain the leading maximum degree and the support
bound of the original square. These estimates concern the modified polynomial and restricted
multiplier. The original summands of \eqref{negonly} are unchanged.

\begin{proof}
\lead{Size and mean}
The unmodified bins have total variance
$O_c(T/J^5)=o(V)$ by partial summation. Also
\[
 \sum_{z_p\le J^4}z_p u_p^2\ll_c T\log J/J .
\]
Thus the first assertion of \eqref{radsize} follows from
\eqref{radidentity}, and the increase in the logarithmic support
bound from the extra places below $J^4$ is
$O_c(bT\log J/J)=o(T)$. More explicitly, the binomial estimate
in Section~\ref{sparsered} gives
$\log\#\operatorname{supp}P^*\le
2\sum_jm'_j(z_j+O_c(J))$. Use \eqref{newprimebudget} and
$J\sum m'_j=o(T)$ to conclude.

In the uncut model the density on a modified prime is
$1+2u_p U_p/(1+u_p^2)$ by \eqref{radidentity}.
Its first two moments are $2u_p/(1+u_p^2)$ and $1$.
On other primes the second moment is $1+O(u_p^2)$.
Consequently the original calculation of the mean and variance
of $S$ applies. In each bin the two means of $S_{j,1},S_{j,2}$
are $2V_j+O(V_j\max u_p^2)$ and $V_j+O(V_j\max u_p^2)$,
respectively, with variances $O(V_j)$. This gives mean $o(1)$
for $D$. To restore the cutoffs, integrate jointly over the
model and the auxiliary variables. Unconditionally the latter
are independent symmetric signs times $\sqrt b$ on modified
primes. Orthogonality gives independent subset probabilities
$bw_p^2/(1+bw_p^2)$ there, and the old probabilities elsewhere.
The discarded squared norm of the normalized unsquared product
is $\ll L\exp(-c_1\min_j V_j/J^2)$, as in
Section~\ref{sparsered}. After integration over the outside
primes $G$ has supremum $e^{O(L)}$ on the resonator by direct
estimation. Cauchy--Schwarz proves the model assertion.
The coefficient bound of Lemma~\ref{clipshort} follows by
allowing all contractions in \eqref{radlocal} and its unmodified
counterpart. This proves the short assertion in \eqref{radend}.

\lead{A bound on the positive set}
At $D<1$ use the unit circles for $x,y$ in \eqref{radlocal}
and set $s=1$. Uniformly in the modified bins, the log modulus
is at most
\[
 V_j\Re\left(2x-\frac{x^2}2+2y-\frac{y^2}2
                 +(b-1)xy-b\right)+o(V_j)\le (2+o(1))V_j .
\]
Here \eqref{radidentity} changes the linear sum by
$O(bV_j\max |u_p|)$, and the Taylor remainder is
$O((1+b)^2 V_j\max |u_p|)$. Both are $o(V_j)$.
Use \eqref{capP} on the other bins. The total number of input
degree vectors is $\exp(O(L^2))=e^{o(V)}$, so
\begin{equation}\label{radcap}
                      P^*\le e^{(2+o(1))V}\qquad(D<1).
\end{equation}

\lead{Cancellation on the entire upper range}
Fix a constant $R>1$. In \eqref{radlocal} take
$|s|=R$ and $|x|=|y|=r=(1+2R^2/b)^{-1/2}$.
With $z=s(x+y)$, Taylor expansion gives the upper bound
\[
 bV_j(\Re(xy)-1)+S_{j,1}\Re z-\tfrac12 S_{j,2}\Re(z^2)+o_R(V_j)
\]
for the log modulus. On $\mathcal C$, completing the square
in $\Re z$ bounds this by
\[
 bV_j(r^2-1)+2R^2r^2 S_{j,2}
       +\frac{S_{j,1}^2}{4S_{j,2}}+o_R(V_j).
\]
The first two terms cancel up to $O_R(V_j/J)$ by the choice
of $r$. The quotients sum to at most $(1+o(1))V$.
For each remaining bin use unit input radii and output radius
$R$. Its local factors before normalization are
\[
 1+u_p(x+y)s\lambda_f(p)+u_p^2xy(1+s^2\lambda_f(p^2)).
\]
The log modulus after normalization is at most
$O_R(|S_{j,1}|+V_j)$ per bin. These costs sum to $o_R(V)$
by Cauchy--Schwarz, \eqref{clipcondition} and the variance bound
for the unmodified bins. Deleting the $s^2$ term gives the same
bound for the square-free projection.

Cauchy's formula now gives the following bound on $\mathcal C$,
even summing absolute values over the bin degree vectors of
total degree $d$,
\begin{equation}\label{radcircle}
 |P^*_d(f)|\le
 \exp\left\{\left(1+b\log(1+2R^2/b)+o_R(1)\right)V-d\log R\right\}.
\end{equation}
Indeed the cost of the input radii is
$r^{-2\sum_{\rm modified} m'_j}$, whose logarithm is
$(b\log(1+2R^2/b)+o_R(1))V$. The error is uniform for
$b\le\sqrt J$ since $\log(1+2R^2/b)\ll_R 1/b$.
There are $e^{O(L^2)}$ input and output degree vectors, and
$\log(1+\|G\|_\infty)=O(M)=o(V)$.

For $d\ge9bV/5$ take $R=4$. The exponent divided by $V$
is bounded above, up to $o(1)$, by
\[
 1+b\log(1+32/b)-(9b/5)\log4
 \le 1+4\log9-(36/5)\log4<-0.19 .
\]
For $d\ge13V$ take $R=\sqrt e$, giving at most
$1+2e-13/2<-0.06$. This proves \eqref{radend}.
For fixed $b$, at $d=(2b+o(1))V$ one can let $R$ increase
after taking the upper limit in $k$. The coefficient of $V$
then becomes $1-b\log(b/2)$.

Finally, \eqref{middleonly} and \eqref{radend} give
$\avg{P^*H}\ge1/2+o(1)$. Positivity of $P^*$ ensures that every
positive contribution has $G>0$. Now \eqref{chand} gives
$\log L_f\le-c\Phi$ under GRH, and \eqref{radcap} together
with the harmonic weight bound proves \eqref{radgoal}.
\end{proof}

\begin{cor}\label{squareonly}
For any fixed $b\ge4$, modify \emph{all} bins by
\eqref{radlocal}. Then \eqref{radend} and the implication
\eqref{middleonly} $\Rightarrow$ \eqref{radgoal} under GRH
still hold. Every index in \eqref{middleonly} is now square-free.
The support bound becomes $k^{bc^2/2+o(1)}$.
\end{cor}
\begin{proof}
Use the modified calculation in every bin in the proof above.
The subset count now uses
$2\sum_j m'_j z_j=(bc^2/2+o(1))T$.
The multiplier $H$ is unchanged and is still inside the
harmonic average.
\end{proof}

Even the shorter interval in \eqref{middleonly} contains
degrees much larger than $M$. The estimates of this section
give no lower bound for its signed sum. In particular,
\eqref{radgoal} for the untwisted family is conditional on
more than GRH.

\subsection{A one-sided estimate through twice as many degrees}\label{twicelow}

We can remove a further $(2+o(1))M$ degrees at the lower end
of the unresolved interval. We use larger groups of primes for
the input cutoffs, and replace absolute estimation on the
exceptional set by a lower bound for an even partial sum.
The prime range, center and multiplier $G$ remain as in
Section~\ref{topremove}.

\lead{Grouping the original bins}
Keep $4\le b\le\sqrt J$ and the original fine bins in $D$.
For the two input degrees in the square only, join adjacent
fine bins as follows. Take a first group from $bJ^2$ to
$bJ^{9/4}$ and a last group from $L/J^{11/4}$ to $Z_0=L/J^2$.
In between use intervals whose right-to-left endpoint ratios
exceed one by $\asymp J^{-1/8}$, with $J^4$ an endpoint.
The fine bins may be laid out between these endpoints, with
widths in $[1/2,1]$. Use the modified factors \eqref{radlocal}
below $J^4$ and the original factors above it. In each group
$I$ use the input cutoff
\[
 \left\lceil(1+J^{-1/8})W_I\right\rceil,\qquad
 W_I=\begin{cases}
       b\sum_{p\in I}w_p^2& (I\text{ below }J^4),\\
       \sum_{p\in I}u_p^2& (I\text{ above }J^4).
     \end{cases}
\]
Denote the product by $\widetilde P$, with degree-$d$ part
$\widetilde P_d$. For group $I$ write
$A_I=\sum_{p\in I}u_p\lambda_f(p)$ and $V(I)=\sum_{p\in I}u_p^2$.
Index the groups starting at $1$. Replace $\mathcal C$ by
\begin{equation}\label{raisedclip}
 \widetilde{\mathcal C}=
 \left\{|A_1|\le(2+1/J)V(1),\quad
      \sum_{I\ne1}\frac{A_I^2}{V(I)}\le J^{1/8}V,\quad
      |S_{j,2}-V_j|\le V_j/J\ \text{for all fine bins }j\right\}.
\end{equation}
Here $V_j$ in the last restriction still refers to a fine bin.
Again $D<1$ implies $\widetilde{\mathcal C}$. Write
$\widetilde H=G\One_{\widetilde{\mathcal C}}$.

\begin{prop}\label{raiseprop}
Put
\[
 d_*=2\lfloor(2-8/J^2)M\rfloor,\qquad d_1=\min(9b/5,13)V .
\]
At each sufficiently large weight, unconditionally,
\begin{equation}\label{raisedshort}
 \boxed{\displaystyle
   \sum_{d\le d_*}\avg{\widetilde H\widetilde P_d}\ge1-o(1),
   \qquad
   \sum_{d\ge d_1}|\avg{\widetilde H\widetilde P_d}|
          \le e^{-V/20}.}
\end{equation}
The support, maximum degree and counting bound of
Proposition~\ref{radtop} are unchanged to leading order.
In particular, under GRH for $L(s,f)$, \eqref{radgoal} follows if
\begin{equation}\label{raisedmiddle}
            \sum_{d_*<d<d_1}\avg{\widetilde H\widetilde P_d}\ge-1/2 .
\end{equation}
For fixed $b\ge4$ the same statements hold if all groups use
\eqref{radlocal}, with the support bound in Corollary~\ref{squareonly}.
\end{prop}

\begin{proof}
\lead{Estimates retained after grouping}
The fine bin estimates and partial summation give
\[
 V-V(1)\ll VJ^{-1/4},\qquad
 \min_I V(I)\gg_c M J^{13/8},\qquad
 \sum_{I\ne1}|A_I|\ll VJ^{-1/16}
              \quad(f\in\widetilde{\mathcal C}).
\]
Indeed the variance density in $z$ is comparable to
$T/(Jz^2)$. The smallest intermediate group has variance
$\gg_c TJ^{-1/8}/(J L/J^{11/4})$, and the last has
variance $\asymp_c M J^{7/4}$. The last displayed bound follows
from Cauchy--Schwarz. The support calculation uses the upper
endpoint of each group. The costs in its logarithm for the first
and last groups are
\[
 O_c(bV\cdot bJ^{9/4})+O_c(MJ^{7/4} Z_0)=O_c(TJ^{-1/4}).
\]
The intermediate groups increase the endpoint sum by a factor
$1+O(J^{-1/8})$. The added input places below $J^4$ still cost
$o(T)$ as in the proof of \eqref{radsize}.
This proves the support assertion, and summing the cutoffs
gives the same maximum degree. For the all-modified version
the factor $b$ on the last group is fixed.

On $D<1$ we have $S_{j,1}=(2+O(J^{-2}))V_j$ and
$S_{j,2}=(1+O(J^{-2}))V_j$. These give \eqref{raisedclip} and
the same cap $\widetilde P\le e^{(2+o(1))V}$ as in
\eqref{radcap}, by using common input circles within each group.
In the model the discarded squared norm is now at most
$\exp\{-\Omega_c(MJ^{11/8})\}$, by the independent subset
calculation above with relative excess $J^{-1/8}$. Thus
$\EE_0(\widetilde P G)=1+o(1)$.

For the upper degrees use the radii of \eqref{radcircle}.
In the first group $\sum_{j\subset 1}S_{j,2}=(1+O(1/J))V(1)$.
Completing the square as before costs at most
\[
 \frac{A_1^2}{4\sum_{j\subset 1}S_{j,2}}+o_R(V)\le(1+o_R(1))V.
\]
In every other group the term independent of $s$ in the
logarithm has nonpositive real part. Bound the remaining terms
in total by
\[
 O_R\left(\sum_{I\ne1}|A_I|+V-V(1)\right)+o_R(V)=o_R(V).
\]
The input radii cost $(b\log(1+2R^2/b)+o_R(1))V$ in the
logarithm. This proves \eqref{radcircle} for the new polynomial
and hence the upper estimate in \eqref{raisedshort}.

\lead{Removing the input cutoffs at small output degree}
Let $\eta_p$ be zero at modified primes and one elsewhere. Put
\[
 F(s)=\prod_p\left(1+\frac{2u_p\lambda_f(p)s+
                \eta_p u_p^2\lambda_f(p^2)s^2}{1+u_p^2}\right),
 \qquad F_{\le d_*}=\sum_{l=0}^{d_*}[s^l]F(s),
\]
using just the resonator primes. By \eqref{radidentity}, $F$
is obtained by setting both input variables to one before
truncation. Uniformly on $\widetilde{\mathcal C}$ we claim
\begin{equation}\label{inputerror}
 \sum_{d\le d_*}\widetilde P_d
      =F_{\le d_*}+O\left(\exp\{-\Omega_c(MJ^{11/8})\}\right).
\end{equation}
For a discarded input vector choose one offending coordinate
in group $I$. Give it radius $1+\delta$, $\delta=J^{-1/8}$,
and all other input variables radius one. Take $|s|=M/V$.
The product of the normalized terms independent of $s$ has
modulus at most $e^{\delta W_I}$. Divide each factor by its
own constant term, which is $1+O(bu_p^2)$ and bounded away
from zero. Since the two input variables are common within
each group, Taylor expansion bounds the remaining log modulus by
\[
 O\left(|s|\sum_I|A_I|+|s|bV\max_p|u_p|+|s|^2V\right)=O(M).
\]
Extraction in the offending coordinate leaves the exponent
\[
 \big(\delta-(1+\delta)\log(1+\delta)\big) W_I
                 \le -\delta^2 W_I/3\le -c_1 MJ^{11/8},
\]
with $c_1>0$ depending on $c$. This absorbs the output extraction
cost $e^{O(MJ)}$ and all $e^{O(L^2)}$ choices, proving
\eqref{inputerror}.

\lead{Sign of an even partial sum}
Factor $F(s)=\prod_i(1+t_i s)$ over $\mathbb C$, pairing
conjugates. The quadratic formula and Deligne give
\[
 \sum_i|t_i|^2\ll V,\quad \max_i|t_i|\ll\max_p|u_p|=o(1),
 \quad A:=\sum_i t_i=2\sum_I A_I+O(V\max_p|u_p|).
\]
For a sufficiently large absolute constant $C$, we have everywhere
\begin{equation}\label{evenpart}
 F_{\le d_*}\ \ge\
 \begin{cases}
   0,& |A|>C\sqrt{d_* V},\\
   -\exp\{(d_*/2)\log(V/M)+O(M)\},& |A|\le C\sqrt{d_* V}.
 \end{cases}
\end{equation}
For the second line take $|s|=\sqrt{M/V}$. The log modulus
is at most $|s A|+O(|s|^2V)=O(M)$. For the first line let
$e_l$ be the elementary symmetric functions of the real or
conjugate-paired numbers $\operatorname{sgn}(A)t_i$.
Newton's identities give inductively
\[
                    l e_l\ge (|A|/2)e_{l-1}>0
                 \qquad (1\le l\le d_*).
\]
Indeed $e_0=1$ and the first power sum is $|A|$. After division
by $e_{l-1}$ the terms involving higher powers are bounded by
\[
 \frac{(2d_*/|A|)\sum_i |t_i|^2}
      {1-(2d_*/|A|)\max_i |t_i|}< |A|/2
\]
by the previous ratios and the choice of $C$. As $V/M\to\infty$,
the $e_l$ are increasing. For $A<0$ pair each odd term with
its even successor, using the evenness of $d_*$. This proves
\eqref{evenpart}.

\lead{Loss on the deleted set}
Write $r=d_*/2$ and $X=\sum_{I\ne1}A_I^2/V(I)$.
When only the first restriction of \eqref{raisedclip} fails,
the estimate for $\sum_{I\ne1}|A_I|$ still holds, so that
$|A|\gg V$. This deletion costs nothing in a lower bound,
since $\widetilde H-G\ge0$ and the first line of \eqref{evenpart}
applies. For the other deletions we need
\[
 \avg{X^r}\le(C_1 r)^r,\qquad
 \avg{\One_{\{X>J^{1/8}V\}}}
 \le\exp\{-r\log(V/M)-(r/8)\log J+O(M)\}.
\]
The model moment follows by the same exponential moment bound
as in Lemma~\ref{clipshort}, now on disjoint groups. All
indices are at most
$(Te^{Z_0})^{2r}\le k^{4-12/J^2}$. The absolute coefficient
sum of $X^r/r^r$ is at most
$(4\pi(Te^{Z_0})/r)^r\le\exp\{(2+o(1))T/J^2\}$.
Thus the pointwise bound $k^{-3/J^2+O(1/L)}$ in the proof
of \eqref{through4} suffices. Apply Markov's inequality.
The union of the fine bin variance exceptions still has mass
$\exp\{-\Omega_c(MJ^2)\}$ as in Lemma~\ref{clipshort}.
Since $\|G\|_\infty\le e^{O(M)}$, the extra saving
$e^{-(r/8)\log J}$ in the preceding display and \eqref{evenpart}
give
\[
               \avg{(\widetilde H-G) F_{\le d_*}}\ge-o(1).
\]

Finally the absolute coefficient sum of $F_{\le d_*}$ is at
most $\exp\{(2+o(1))T/J^2\}$. Indeed there are at most
$\binom{\pi(Te^{Z_0})+d_*}{d_*}\le\exp\{(4+o(1))T/J^2\}$
multisets, and the squared coefficient sum is $e^{O(V)}$ by
the Euler product. Apply the same pointwise estimate with
$G$ as in \eqref{through4}. By orthogonality $G$ sees only
degrees up to four in $F$, so
\[
 \avg{G F_{\le d_*}}=\EE_0(G F_{\le d_*})+o(1)
                    =\EE_0(G F(1))+o(1)=1+o(1).
\]
Together with \eqref{inputerror} this proves the short estimate.
Under \eqref{raisedmiddle} the average of
$\widetilde H\widetilde P$ is at least $1/2-o(1)$. Positivity,
the cap on $D<1$ and \eqref{chand} give \eqref{radgoal} as before.
\end{proof}

The new lower endpoint uses a one-sided estimate for the sum of
the layers. It gives no separate absolute estimate on these
layers. The obstruction in \eqref{middlefail} also applies to
the new test, as explained below.

\lead{Two smaller ranges with exclusively square-free indices}
There is no need to tie the beginning of the prime interval
to the parameter $b$ in \eqref{radlocal}. In particular, the
following two choices reduce the upper endpoint in actual
degrees. The second also gives a simple test involving only
one group of primes.

\begin{cor}\label{twosquare}
Use $b=4$ in \eqref{radlocal} at every resonator prime.
For either of the choices below, the two unconditional bounds
in \eqref{raisedshort} hold with the indicated $d_*$ and
$d_1=36V/5$. Under GRH for $L(s,f)$ and the corresponding
inequality \eqref{raisedmiddle} one has
\begin{equation}\label{squarecount}
 \#\{f\in\HH:0\le L_f\le e^{-c\Phi}\}
           \ge k\exp\{-(2+o(1))V\}.
\end{equation}
All indices in the expansion of $\widetilde P$ are square-free.

\smallskip
\noindent\textit{Fixed power of the weight for the support size.}
Take $Z=J^{\sqrt J}$ and $Z<z_p\le L/J^2$ in place of
\eqref{newprimebudget}, with the same weight proportional
to $1/(\sqrt p\,z_p)$ and the same $d_*$ as in
Proposition~\ref{raiseprop}. Then
\[
 V\sim\frac{c^2T}{4JZ},\qquad
 \#\operatorname{supp}\widetilde P\le k^{2c^2+o(1)}.
\]
Compared to the all-modified choice with $b=4$ in that
proposition, the upper endpoint and the loss in the
logarithm of the count are both multiplied by
$(4+o(1))J^2/Z$.

\smallskip
\noindent\textit{Length of the order required for the gain.}
Take a single group $Te^{J^2}<p\le T^e$, and take $u_p$
proportional to $1/\sqrt p$, with the same center $\tau$.
Then
\begin{equation}\label{singlesquare}
 \boxed{\displaystyle
 d_*=2\left\lfloor\frac{(1-1/J)M}{e}\right\rfloor,\qquad
 V\sim\frac{c^2}4 MJ,\qquad
 d_1=\left(\frac{9c^2}5+o(1)\right)MJ .}
\end{equation}
In particular the count in \eqref{squarecount} is at least
$k\exp\{-(c^2/2+o(1))MJ\}$. In the remaining signed sum
each index is at most $k^{(9ec^2/5+o(1))J}$, and their number
is at most $k^{(9(e-1)c^2/5+o(1))J}$.
\end{cor}

\begin{proof}
For the first choice take the first group from $Z$ to $ZJ^{1/4}$.
Keep the last group unchanged and use the same intermediate
ratios. Since $\log(Z_0/Z)\sim J$, the prime sums for
$1/(pz_p)$ and $1/(pz_p^2)$ are asymptotic to $J/L$ and
$1/(LZ)$, respectively. This proves the formula for $V$ and
gives $\sum_p z_pu_p^2\sim c^2T/4$. The first group now costs
$O_c(VZJ^{1/4})=O_c(TJ^{-3/4})$ in the logarithm of the
support bound. The intermediate and last groups are as in
Proposition~\ref{raiseprop}, giving the claimed exponent.
We still have $V-V(1)\ll VJ^{-1/4}$, $\min_I V(I)\gg_c MJ^{13/8}$
and $\log(V/M)\sim J$. The maximum $u_p^2$ has only decreased
in order of magnitude. These are the estimates used in the
proof of \eqref{raisedshort}, which therefore applies verbatim.

For the second choice let $D$ also use just this single group,
so the sum over $I\ne1$ in \eqref{raisedclip} disappears.
We have $\sum 1/p=1+o(1)$ on this interval, since
$\log(L+J^2)=J+o(1)$. Thus $u_p=(1+o(1))\tau/(2\sqrt p)$
with the constant of proportionality fixed by
$\sum 2u_p/((1+u_p^2)\sqrt p)=\tau$.
In particular $\max u_p^2\le e^{-J^2+O(J)}$ and
$\sum |u_p|\log p/\sqrt p\ll_c L\Phi$.
The uncut model has mean $\tau+o(1)$ for $S$ in
\eqref{shortmult} and variance $O(L)$ by independence.
The two power sums have the same means and variance bounds
as in the proof of \eqref{radsize}. The cap and the upper
estimate use only this group, and are unchanged.

For precision, the input extraction in \eqref{inputerror}
now saves $\exp\{-\Omega_c(MJ^{3/4})\}$ since $V\asymp_c MJ$.
This absorbs $e^{O_c(M\log J)}$ from the output radius $M/V$
and $e^{O(M)}$ from $G$. The sign argument \eqref{evenpart}
still applies since $V/M\to\infty$. The only potentially
costly deletion is $|S_{1,2}-V|>V/J$. For
$r=\lfloor M/(4e)\rfloor$ the model $2r$-th moment of
$S_{1,2}-V$ is at most $(C r V\max u_p^2)^r$ by independence
and boundedness. Its indices are at most $T^{4er}\le k$,
so Petersson's formula transfers the estimate with an additive
error $O(e^{-c_0 k})$ after division by $(V/J)^{2r}$.
The resulting exceptional mass is $\exp\{-\Omega_c(MJ^2)\}$.

Finally $F_{\le d_*}G$ has length at most
$(T^e)^{d_*}k^{O(1/L)}\le k^{2-1/J}$. At this length the
exponential Petersson estimate still applies, since the
largest Bessel argument is at most $4\pi k^{1-1/(2J)}=o(k)$.
The absolute coefficient sum is at most $e^{O(T)}$ by
direct expansion. Thus the last model transfer in
Proposition~\ref{raiseprop} holds. This proves both estimates
and the conditional count. The bounds on the remaining indices
follow from $(T^e)^{d_1}$ and
$\sum_{d<d_1}\binom{\pi(T^e)}d\le
\exp\{(e-1+o(1))Ld_1\}$, respectively.
\end{proof}

The choice of $e$ minimizes $u/\log u$ for $u>1$.
Indeed replacing $T^e$ by $T^u$ in the single group replaces
$V$ by $(c^2+o(1))MJ/(4\log u)$ and the upper bound for
the log length by $(9c^2/5+o(1))TJ\,u/\log u$.
The length here refers to the square-free factors inside the
restricted average. The multiplier $\widetilde H$ still
depends on the form.

\subsection{Cancellation by index size in a square-free test}\label{purelength}
A different choice of radii controls both the size and the
degree of the indices. We return to the unshifted weights of
Section~\ref{common} and give two sufficient conditions. The
first uses ordinary traces. The second has a shorter range
with a restriction inside the average.

Take $B=(\log J)^{1/3}$, $t_p=\log p/L$, and
\[
 Te^{J^2}<p\le T^B,\qquad u_p\ \text{proportional to}\
       \frac1{\sqrt p\,t_p},\qquad
 \sum_p\frac{2u_p}{(1+u_p^2)\sqrt p}=\tau=-c\Phi-L^{3/2}.
\]
Use equal bins in $t_p$ of widths between $1/(2B)$ and $1/B$.
Use $b=4$ and \eqref{radlocal} on every bin, with the
original relative slack $1/J$ in the two subset cutoffs.
Write $P^*=\sum b_n^* U_n$, $G$ as in \eqref{shortmult}, and
$H=G\One_{\mathcal C}$ using \eqref{clipcondition} with these
new bins. Thus $b_n^*$ is supported on square-free integers,
and every nonzero coefficient has sign $(-1)^{\Omega(n)}$.

\begin{prop}\label{byheight}
Let $c>0$ be fixed. Without any hypothesis,
\begin{equation}\label{squarelength}
 \log\max_{b_n^*\ne0}n\le(2c^2+o(1))TJ,\qquad
 V\sim c^2MJ/8 .
\end{equation}
Let $t_j$ be the right endpoints of the bins. Call a bin
degree vector $\mathbf d$ large if $\sum_j d_j\ge36V/5$
or $\sum_j d_jt_j\ge14.88V$. Denote by $P^*_{\mathbf d}$
the part of $P^*$ with this vector. Unconditionally,
\begin{equation}\label{heighttail}
 \boxed{\displaystyle
     \sum_{\mathbf d\ \mathrm{large}}
             |\avg{H P^*_{\mathbf d}}|\le e^{-V/20}.}
\end{equation}
For the remaining vectors every index satisfies
\begin{equation}\label{heightcut}
 \Omega(n)<(0.90c^2+o(1))MJ,\qquad
             n\le k^{(1.86c^2+o(1))J}.
\end{equation}
Assume GRH for $L(s,f)$. Either one of the following further
inequalities suffices for \eqref{countheight} below.
\begin{align}
 \sum_{n> k^{2-1/J}} b_n^*\,\avg{\lambda_f(n)G}
                       &\ge-1/2, \label{ordinarysquare}\\
 \sum_{\substack{\mathbf d\ \mathrm{not\ large}\\
                 \sum_j d_j>(1-1/B)M/B}}
                   \avg{H P^*_{\mathbf d}}&\ge-1/2 .\label{clipheight}
\end{align}
In either case,
\begin{equation}\label{countheight}
 \boxed{\displaystyle
 \#\{f\in\HH:0\le L_f\le e^{-c\sqrt{MJ}}\}
       \ge k\exp\{-(c^2/4+o(1))MJ\}.}
\end{equation}
\end{prop}

In \eqref{heighttail} the absolute value is outside each
complete vector. We may omit every vector meeting
$n\ge\exp(14.88VL)$, together with the other indices of that
vector. We do not claim an estimate with an arbitrary sharp
cutoff through the interior of a vector.

\begin{proof}
By partial summation the constant multiplying
$1/(\sqrt p\,t_p)$ is $(1+o(1))\tau/2$, since
$\int_1^\infty t^{-2}\dd t=1$.
The variance measure, divided by $V$, tends to
$2t^{-3}\dd t$ on $[1,\infty)$. More precisely, partial
summation with the prime number theorem gives
\[
 V\sim\frac{\tau^2}8,\qquad
 \sum_j t_jV_j\sim 2V,\qquad
 \sum_j e^{-2t_j}V_j
 \le \left(\frac1{2e^2}+o(1)\right)V .
\]
For the last bound use $e^{-2(t-1)}\le t^{-2}$ for $t\ge1$.
Also $\min_j V_j\gg_c MJ/B^4$ and
$\max_p u_p^2\le e^{-J^2+O(J)}$. The maximum of
$\sum_j d_j t_j$ is at most
$(8+o(1))\sum_j t_j V_j$, proving \eqref{squarelength}.

The model calculation and the cap in the proof of
Proposition~\ref{radtop} give
\[
 \EE_0(P^*G)=1+o(1),\qquad
              P^*\le e^{(2+o(1))V}\quad(D<1).
\]
Indeed the squared norm discarded at the input cutoffs is
$\ll B^2\exp(-c_1\min V_j/J^2)$, which absorbs $e^{O(BL)}$,
a bound for $G$ after averaging over the exterior primes.
Before truncation the mean of $S$ differs from $\tau$ by
$O_c(\Phi BL/M)=o(1)$ and its variance is $O(L)$.
The power sums in $D$ satisfy the same mean and variance
estimates as in the proof of \eqref{radsize}.

\lead{A different circle in each bin}
Use \eqref{radcircle} with output radii $R_j=e^{t_j}$
and input radii $(1+R_j^2/2)^{-1/2}$. The argument remains
uniform, since $R_j(1+R_j^2/2)^{-1/2}\le\sqrt 2$.
The Taylor estimates and the cancellation of the two quadratic
costs therefore have uniform errors $o(V)$ after summation.
The input slack costs $O(\sum_j(1+t_j)V_j/J)=o(V)$ in
the logarithm. Thus on $\mathcal C$,
\[
\begin{aligned}
 \log|P^*_{\mathbf d}|
 &\le (1+o(1))V+4\sum_j V_j\log(1+e^{2t_j}/2)
                                  -\sum_j d_j t_j\\
 &\le (17-4\log 2+4e^{-2}+o(1))V-\sum_j d_j t_j .
\end{aligned}
\]
Here we used $\log(1+2e^{-2t})\le2e^{-2t}$.
Since $17-4\log 2+4e^{-2}-14.88<-0.11$, this handles the
weighted cutoff. The total degree cutoff follows from the
fixed radius $4$ in \eqref{radcircle}. There are $e^{o(V)}$
vectors, and $\|G\|_\infty\le e^{O(M)}$.
This proves \eqref{heighttail}. Both inequalities
in \eqref{heightcut} now follow from square-freeness and
$\log n\le L\sum_j d_j t_j$.

\lead{The two lower endpoints}
For \eqref{ordinarysquare}, the sum through $k^{2-1/J}$
has average $1+o(1)$ against $G$. Indeed all model terms
that can contribute are included, and after multiplication
by $G$ the largest index is at most $k^{2-1/J+O(1/L)}$. The
exponential Petersson error absorbs the coefficient sum
$e^{O_c(TJ)}$ by \eqref{squarelength} and the squared
coefficient bound $e^{O(V)}$.

For \eqref{clipheight} set $l=\lfloor(1-1/B)M/B\rfloor$
and $r=\lfloor(1-1/J)M/B\rfloor$. Let $P_{\le l}^*$ be the
sum through total degree $l$. All these vectors have weighted
degree at most $M=o(V)$. We claim that
$\avg{H P_{\le l}^*}=1+o(1)$. In fact
$\avg{G P_{\le l}^*}=1+o(1)$ by the preceding argument.
For the cost of the restriction we use
\[
 \avg{|P_{\le l}^*|^2}\le\exp\{l\log(V/r)+O(r)\},\qquad
 \avg{\One_{\mathcal C^c}}
       \le\exp\{-r\log(V/r)+O(r)\}.
\]
For the first estimate, weight squared coefficients in the
Euler product by $(r/V)^{\Omega(n)}$ as in
Lemma~\ref{clipshort}. For the second apply the $r$-th
moment estimate there to $\sum_j S_{j,1}^2/V_j$.
For $S_{j,2}-V_j$ use the $2\lfloor r/3\rfloor$-th moment.
The model bound after division by the corresponding power
of $V_j/J$ is at most
$(C r J^2\max u_p^2/V_j)^{\lfloor r/3\rfloor}$, which
saves $\exp\{-\Omega(rJ^2)\}$. All these moment transfers
involve indices at most $(T^B)^{2r}\le k^{2-2/J}$ and
absolute coefficient sums at most $e^{O_c(TJ)}$.
Finally $(r-l)\log(V/r)\sim MB$ since $\log J=B^3$.
Cauchy--Schwarz absorbs $\|G\|_\infty$ and proves the claim.

In both cases the corresponding full average is at least
$1/2-o(1)$. The cap, positivity, the harmonic weight bound and
\eqref{chand} give \eqref{countheight}.
\end{proof}

\subsection{An alternative in terms of distinct complex zeros}\label{zeroroute}
There is a second approach to the single-weight problem. It
uses a short initial sequence of moments, followed by analytic
continuation of their logarithmic generating function. We give
a quantitative alternative that allows zeros with arbitrarily
large individual multiplicities.

In this subsection put
\[
 m=\left\lfloor\sqrt T/L\right\rfloor,\qquad x=k^{1/(2m)},
 \qquad a=c\Phi,\qquad \delta=L^{-1/2}.
\]
Use $q(p)=e^{-\log p/\log x}(1-\log p/\log x)$ with this new
$x$, and put
\begin{equation}\label{finiteexp}
 Y_f=-\sum_{T<p\le x}\frac{q(p)\lambda_f(p)}{\sqrt p},\quad
 B=\sum_{T<p\le x}\frac{q(p)^2}{p},\quad
 W(z)=\frac{\avg{\exp(zaY_f/B)}}{\avg{1}} .
\end{equation}
The function $W$ is a finite sum of exponentials with positive
coefficients, and $W(0)=1$.

\begin{prop}\label{zerodichotomy}
Fix $c>0$ and assume GRH for $L(s,f)$, $f\in\HH$.
For all sufficiently large weights, either
\begin{equation}\label{countzeroalternative}
 \boxed{\displaystyle
 \#\left\{f\in\HH:0\le L_f\le
   \exp\left(-c\sqrt{\frac{\log k\,\log_3 k}{\log_2 k}}\right)\right\}
 \ge k\exp\left\{-(1+6\delta)c^2\frac{T J}{L^2}\right\},}
\end{equation}
or, for every $4/L\le h\le1/2$, the function $W$ has at least
\begin{equation}\label{forcedzeros}
 \frac{m}{1000L}\exp\left(-\frac{\pi(1+2\delta)}{2h}\right)
 \quad\text{distinct zeros in}\quad
 -h\le\Re z\le1+2\delta+h,\qquad |\Im z|\le h .
\end{equation}
\end{prop}

In particular, failure of the count forces at least
$(\log k)^{1/2-o(1)}$ distinct zeros for $h=L^{-1/2}$, and
at least $(\log k)^{1/2-\pi/16-o(1)}$ even for $h=8/L$.
These are zeros of a sum over the untwisted family.
GRH controls the individual $L$-functions and we have no
upper bound excluding \eqref{forcedzeros}.

\begin{proof}
\lead{Initial logarithmic coefficients}
Write $t=a/B$, and let $W_0(z)=\EE_0\exp(ztY)$ with the
independent model coordinates in $Y$. Partial summation gives
\[
 B=\log\log x-\log\log T+O(1)=L/2+O(1).
\]
Since $t/\sqrt T=o(1)$, symmetry, variance one and boundedness
of the model coordinates give an analytic logarithm on $|z|\le3$
with
\begin{equation}\label{analyticmodel}
 \log W_0(z)=\frac{a^2}{2B}z^2+O\left(\frac{t^4}{TL}\right).
\end{equation}
Indeed every local factor is $1+O(t^2/p)$ there, with log
remainder $O(t^4/p^2)$ after the quadratic term, and
$\sum_{p>T}p^{-2}\ll 1/(TL)$. The error is $o(\delta^2 a^2/B)$.

The explicit formula on GRH as in Proposition~\ref{topreal}
and partial summation give $|Y_f|\ll T^3$ uniformly. Hence
$\log |W|\le T^5$ on the same disk. For $0\le j\le m$,
Petersson's formula in Section~\ref{inputs} gives
\[
       |[z^j](W-W_0)|\le e^{-c_0 k}
\]
for some absolute $c_0>0$. In fact $x^m=k^{1/2}$ and the
absolute coefficient sum of $(tY)^j/j!$ is at most
$(1+C t\sqrt x)^m=e^{O(T)}$, by Hecke multiplication.
The normalization by $\avg 1=1+O(e^{-c_0'k})$ is harmless.
The corresponding estimate holds for
$[z^j](\log W-\log W_0)$ with a smaller $c_0$. To see this,
truncate both series for $W,W_0$ at $m$ on $|z|=T^{-7}$.
The first polynomial is $1+o(1)$ by the uniform bound for
$Y_f$, and the second is exponentially close to it. Taking
logarithms and applying Cauchy's inequality costs at most
$T^{7m}=e^{o(k)}$. These coefficients depend only on the two
truncated polynomials.

\lead{From a rectangle to a disk}
Suppose that for some allowed $h$ the number of distinct zeros
is smaller than \eqref{forcedzeros}. Set
\[
 \alpha=e^{-\pi(1+2\delta)/(2h)},\qquad
 g(w)=-\frac{2h}{\pi}\log(1-(1-\alpha/e)w),\qquad
 F(w)=\frac{W(g(w))}{W_0(g(w))}.
\]
The principal branch maps the unit disk injectively into the
rectangle in \eqref{forcedzeros}. Indeed $|\Im g|<h$
and $-(2h/\pi)\log 2\le\Re g\le1+2\delta+2h/\pi$.
The interval $[0,1+2\delta]$ has inverse image in
$[0,1-\alpha/2]$, since $(1-\alpha)/(1-\alpha/e)\le1-\alpha/2$.
We have $F(0)=1$, $\log|F|\le T^6$, and the first $m$
nonconstant Taylor coefficients of $\log F$ at zero are
$O(e^{-c_2 k})$ for some $c_2>0$. For the last assertion
compose the truncated log difference with $g$ on $|w|=1/4$
and use Cauchy's inequality and $g(0)=0$.

Choose $1-\alpha/8\le R\le1-\alpha/10$ with no zero on
$|w|=R$. Let $r_1,\ldots,r_n$ be the distinct zeros of
$F(Rw)$ inside the disk, of multiplicities $m_i$, in order
of increasing modulus. Their total multiplicity $N$ satisfies
$N\ll T^6/\alpha$ by Jensen's formula for $F$. Divide $F(Rw)$
by the product, with multiplicities, of
\[
             \frac{|r_i|}{r_i}\frac{r_i-w}{1-\overline r_i w}.
\]
The quotient has an analytic logarithm whose real part is
bounded above by $T^6$ and is nonnegative at zero. Its
nonconstant coefficients have modulus at most $2T^6$, by
taking Fourier coefficients of $T^6$ minus that real part
on circles tending to the boundary. Expanding the logarithms
of the displayed factors near zero now gives
\begin{equation}\label{diskpowers}
 \left|\sum_i m_i r_i^{-j}\right|\le 2jT^6+N+1
                  \qquad(1\le j\le m).
\end{equation}

\lead{Distinct zeros and positive multiplicities}
We show that $n=0$ or $|r_1|>1-\alpha/8$.
Otherwise put $s_j=\sum_i m_i (r_1/r_i)^j$. Since
$m\alpha\ge T^{1/2-\pi/8-o(1)}$, \eqref{diskpowers} gives
\[
 |s_j|\le e^{-m\alpha/20}\qquad(\lceil m/2\rceil\le j\le m).
\]
The assumption on the rectangle gives $n<m\alpha/(1000L)$.
With $b=\lceil m/2\rceil$, the series
$\sum_{l\ge0}s_{b+l}z^l$ has denominator
$\prod_i(1-zr_1/r_i)$ and numerator of degree less than $n$,
whose coefficients are bounded by $2^n e^{-m\alpha/20}$.
The coefficients of the reciprocal denominator are bounded by
$\binom{l+n-1}{n-1}$. Thus for $K=5mN$,
\[
  \max_{b\le j\le K}|s_j|
       \le n\,2^n(K+n)^n e^{-m\alpha/20}
       \le e^{-m\alpha/40},
\]
since $\log(K+n)\le9L$ for large $k$.
On the closed unit disk the harmonic polynomial
\[
  1+2\Re\sum_{j=1}^K(1-j/(K+1))u^j
\]
is nonnegative by the Fej\'er kernel on the boundary. At $u=1$
it is $K+1$. Sum with $u=r_1/r_i$ and weights $m_i$.
The result is at least $K+1$, but is at most
$(1+2b)N+2K e^{-m\alpha/40}$, a contradiction.
This argument uses the number of distinct zeros in the
recurrence and keeps the multiplicities in the positive sum.

\lead{Continuation and the count}
It follows that $F$ has no zero in $|w|\le1-\alpha/4$.
Use the same real-part coefficient bound on this smaller
disk for $\log F$, now with value zero at the origin.
On $[0,1-\alpha/2]$ the tail after degree $m$ is
$O(T^6\alpha^{-1}e^{-m\alpha/4})=o(1)$.
The initial coefficients were exponentially small. Inverting
$g$ proves
\[
      \log W(z)=\log W_0(z)+o(1)\qquad(0\le z\le1+2\delta).
\]

Normalize harmonic mass to one. Tilt this probability by
$\exp((1+\delta)tY_f)/W(1+\delta)$. Applying the exponential
Markov bound with shifts $\pm\delta/2$ in $z$ and using
\eqref{analyticmodel}, the tilted mass outside
\[
             1+\delta/2\le Y_f/a\le1+3\delta/2
\]
is at most $2\exp\{-(1/8+o(1))\delta^2 a^2/B\}=o(1)$.
Undoing the tilt on this interval gives original probability
at least
\[
 (1-o(1)) W(1+\delta)e^{-(1+\delta)(1+3\delta/2)a^2/B}
 \ge\exp\{-(1+4\delta)c^2TJ/L^2\},
\]
since $J/L=o(\delta)$. Finally the proof of \eqref{chand}
with the present $x$ gives, uniformly on GRH,
\[
 \log L_f\le -Y_f+O\big(m+L+\sqrt T/L\big)=-Y_f+o(\delta a).
\]
Here the conductor term is $O(m)$, prime powers cost $O(L)$,
and the primes up to $T$ cost $O(\sqrt T/L)$ by Deligne
and partial summation. Thus the interval implies
$0\le L_f\le e^{-a}$. The bound $w_f\ll T^2/k$ converts the
probability estimate to \eqref{countzeroalternative}.
\end{proof}

\subsection{Separating the prime intervals in the zero criterion}\label{splitdisk}
High powers are needed only for the first prime interval.
A second moment suffices for the remaining primes. This raises
the number of matched coefficients from about $\sqrt T/L$ to
about $2T/(uL)$ when the first interval ends at $T^u$.

Keep $a=c\Phi$ and $\delta=L^{-1/2}$. Take $x=k^{1/L}$ as in
\eqref{shortmult}, with its weight $q(p)$, and put
\[
 y=T^u,\quad m=\left\lfloor(2-3/L)\frac{T}{uL}\right\rfloor,
 \quad B=\sum_{T<p\le y}\frac{q(p)^2}{p},\quad
 \alpha=\exp\left(-\frac{\pi(1+2\delta)}{2h}\right).
\]
Write
\[
 Y_f=-\sum_{T<p\le y}\frac{q(p)\lambda_f(p)}{\sqrt p},\qquad
 R_f=\sum_{y<p\le x}\frac{q(p)\lambda_f(p)}{\sqrt p}.
\]
Consider the two finite sums
\begin{equation}\label{splitexp}
 W_j(z)=\frac{\avg{(1+R_f^2)^j\exp(zaY_f/B)}}
                   {\avg{(1+R_f^2)^j}},\qquad j=0,1 .
\end{equation}

\begin{prop}\label{splitprop}
Assume GRH for $L(s,f)$, $f\in\HH$. Fix $c>0$ and
$\ee>0$. For $1+\ee\le u\le T/L^2$ and $0<h\le1/2$
with $m\alpha\ge1000L$, either
\begin{equation}\label{splitcount}
 \boxed{\displaystyle
 \#\{f\in\HH:0\le L_f\le e^{-c\sqrt{MJ}}\}
 \ge k\exp\left\{-(1+6\delta)\frac{c^2MJ}{2\log u}\right\},}
\end{equation}
or $W_0 W_1$ has at least
\begin{equation}\label{splitzeros}
               \frac{m\alpha}{1000(1+\log(1/\alpha))}
\end{equation}
distinct zeros in the rectangle of \eqref{forcedzeros}.
\end{prop}

The condition $m\alpha\ge1000L$ is essential to the range
stated here. For instance $u=T/L^2$ gives $m\le2L$ and is
excluded. For $u=e^2$ this gives the count in \eqref{countheight}
unless the zero alternative holds. Taking $u=L^\ee$ gives
loss $(c^2/(2\ee)+o(1))M$ in the logarithm of the count.
For both choices the number in \eqref{splitzeros} is
$T^{1-o(1)}$ when $h=\delta$, and $T^{1-\pi/16-o(1)}$
when $h=8/L$. Even $u=T^\theta$ with fixed $0<\theta<1$
is permissible for $h=\delta$, with $T^{1-\theta-o(1)}$
distinct zeros and logarithmic loss
$(c^2/(2\theta)+o(1))TJ/L^2$.
We have no estimate ruling out these zeros.

\begin{proof}
\lead{Interpolation at the distinct zeros}
First we strengthen the disk argument in
Proposition~\ref{zerodichotomy}. For the $m$ of that proposition
one can also replace the number in \eqref{forcedzeros} by
\eqref{splitzeros}. Keep the notation of \eqref{diskpowers}.
Suppose $|r_1|\le1-\alpha/8$. Put $z_i=r_1/r_i$ and
$b=\lceil m/2\rceil$. Since $m\le T$, $m\alpha\ge1000L$
and $N\ll T^6/\alpha$, we have
\[
 \left|\sum_i m_i z_i^j\right|
 \le e^{-m\alpha/20}\qquad (b\le j\le m).
\]
Indeed the factor $|r_1|^b$ is at most $e^{-m\alpha/16}$
and the right side of \eqref{diskpowers} is $O(T^7)$.

Assume that $n$ is smaller than \eqref{splitzeros}, and put
$\rho=n/m$ and $P(z)=\prod_{i=1}^n(z-z_i)$. There exists
$d\in[\rho,2\rho]$ such that
\[
 \min_{|\xi-1|=d}|P(\xi)|
 \ge\prod_i\big|d-|1-z_i|\big|\ge(\rho e^{-2})^n .
\]
For the last inequality average the logarithm of the product
over this interval, using
$\int_1^2\log|s-v|\dd s\ge-1-\log2$ for real $v$.
The polynomial
\[
 Q(z)=\frac1{2\pi i}\int_{|\xi-1|=d}
       \xi^{-b}\frac{P(\xi)-P(z)}{(\xi-z)P(\xi)}\dd\xi
\]
has degree at most $n-1$, and $z_i^b Q(z_i)$ equals one
inside the circle and zero outside. Its absolute coefficient
sum is at most $(e^{10}/\rho)^n$. Indeed
$|\xi|^{-b}\le(1-2\rho)^{-m}\le e^{4n}$, and telescoping the
product shows that the absolute coefficient sum of
$(P(\xi)-P(z))/(\xi-z)$ is at most $n\,3^{n-1}$.
Since $z_1=1$ and $b+n-1\le m$, we obtain
\[
 1\le\sum_i m_i z_i^b Q(z_i)
   \le \exp\{n\log(e^{10}m/n)-m\alpha/20\}<1 .
\]
For the last step use monotonicity of $v\log(e^{10}/v)$ on
$(0,1)$ and the assumed upper bound for $n/m$.
Thus the continuation argument of Section~\ref{zeroroute}
applies under the improved bound on distinct zeros.

\lead{Two averages with the same model}
By partial summation $B=\log u+O(1/L+uL^2/T)$, uniformly
in the stated range. Here the smoothing costs
$O((\log y)/\log x)$ and the prime number theorem gives
the other error. In particular $B=(1+o(\delta))\log u$,
as one sees by splitting at $u=\sqrt T$.
The model for both sums in \eqref{splitexp} is
$\EE_0\exp(ztY)$, $t=a/B$, by independence of the two
prime intervals. Its logarithm satisfies \eqref{analyticmodel}
with the new $B$, and
\[
 \frac{t^4}{TL}=o(\delta^2 a^2/B)
\]
since $B\gg_\ee1$ and $J/L\to0$.

For every coefficient through degree $m$ the largest Hecke
index is at most $y^m x^2\le k^{2-1/L}$, and the absolute
coefficient sum before normalization is bounded by
$(1+C\sqrt x)^2(1+Ct\sqrt y)^m=e^{O_{c,\ee}(T)}$.
The largest Bessel argument is $o(k)$, so the exponential
Petersson error still applies. In particular
$\avg{1+R_f^2}/\avg1=1+\sum_{y<p\le x}q(p)^2/p+o(1)\ll L$.
The normalized Taylor coefficients therefore agree with the
model up to $O(e^{-c_0k})$ for some $c_0>0$.
As before GRH gives $|Y_f|\ll T^3$. The weights in both
averages are positive, so the bounds on the logarithms
and the comparison at the origin in Section~\ref{zeroroute}
apply to each sum.

If the product has fewer than \eqref{splitzeros} distinct
zeros for some allowed $h$, the same holds for both factors.
The preceding interpolation and continuation give
\[
 \log W_j(z)=\log\EE_0\exp(ztY)+o(1)
       \qquad(0\le z\le1+2\delta,\ j=0,1).
\]
Indeed the error from the Taylor tail is
$O(T^6\alpha^{-1}e^{-m\alpha/4})=o(1)$.
Tilt normalized harmonic mass by
$\exp((1+\delta)tY_f)/W_0(1+\delta)$. Under this probability
the expectation of $1+R_f^2$ is
\[
 \frac{\avg{1+R_f^2}}{\avg1}\,
      \frac{W_1(1+\delta)}{W_0(1+\delta)}\ll L .
\]
Thus $|R_f|\le\delta a/4$ with probability $1-o(1)$.
The exponential bounds with shifts $\pm\delta/2$ give
$1+\delta/2\le Y_f/a\le1+3\delta/2$ with the same probability.
On the intersection, \eqref{chand} and the trivial bound on
primes up to $T$ give
\[
 \log L_f\le -Y_f+R_f+O(L+\sqrt T/L)\le-a .
\]
Undoing the tilt costs at most
$(1+3\delta+o(\delta))a^2/(2B)$ in the logarithm.
The harmonic weight bound now proves \eqref{splitcount}.
\end{proof}

\subsection{Where the signed sum is supported}\label{localmehler}
We now return to the exact weights of \eqref{clipheight},
including the original input cutoffs. The following localization
uses an average over the forms at the given weight. Put
\[
 x_j=S_{j,1}/\sqrt{V_j},\qquad X=\sum_j x_j^2,\qquad
 \mathcal E=\left\{f:\sum_j t_j x_j^2>4(1-1/J)M\right\}.
\]
Here $r=\lfloor(1-1/J)M/B\rfloor$ and $B=(\log J)^{1/3}$ as in Section~\ref{purelength}.

\begin{prop}\label{exceptionalsum}
Let $Q$ be the sum of the polynomials $P^*_{\mathbf d}$ in
\eqref{clipheight}, so its left side is $\avg{HQ}$.
At each sufficiently large weight, unconditionally,
\begin{equation}\label{rareforms}
 \boxed{\displaystyle
  \avg{\One_{\mathcal E}}\le e^{-(2+o(1))r},\qquad
  \avg{|H|P^*\One_{\mathcal E^c}}
                     \le e^{-(2+o(1))V/J^2}.}
\end{equation}
In particular,
\begin{equation}\label{localizedtrace}
 \avg{HQ}=-\EE_0(P^*G)+\avg{HP^*\One_{\mathcal E}}
                       +O\left(e^{-V/J^2}\right).
\end{equation}
The identity can also be expressed entirely in terms of signed
layers. Adjoin to $Q$ all layers with total degree in
\[
             \left(\frac r{\log J},\, (1-1/B)\frac M B\right],
\]
and denote the resulting sum by $Q'$. Then
\begin{equation}\label{localsigned}
 \begin{aligned}
 \avg{H(Q'-Q)}&=O(e^{-V/J^2}),\\
 \avg{H Q'\One_{\mathcal E^c}}
        &=-\EE_0(P^*G)+O(e^{-V/J^2}),\\
 \avg{H Q'\One_{\mathcal E}}
        &=\avg{H P^*\One_{\mathcal E}}+O(e^{-V/J^2}).
 \end{aligned}
\end{equation}
\end{prop}

Thus, after adjoining a block whose complete average is
negligible, the forms outside $\mathcal E$ contribute
$-1+o(1)$ to the signed sum. A positive contribution of at least
$1/2+o(1)$ from $\mathcal E$ is necessary for \eqref{clipheight}.
Small harmonic mass alone gives no such lower bound.

\begin{proof}
\lead{A short polynomial for the exceptional set}
Let $\mathrm{He}_n$ denote the monic Hermite polynomials generated
by $\exp(ux-u^2/2)$. With $h$ the number of bins, consider
\[
 K(x)=
 \sum_{\sum_j t_j n_j\le (1-1/J)M}
          \prod_j\frac{\mathrm{He}_{n_j}(x_j)^2}{n_j!}.
\]
We also use the polynomial $K_r$ with the condition replaced
by $\sum_j n_j\le r$. Both have Hecke indices at most
$k^{2-2/J}$. The diagonal Mehler formula
\cite[18.18.28]{DLMF}, rescaled to variance one, gives
\[
 \sum_{\mathbf n\ge0}q^{\sum n_j}
      \prod_j\frac{\mathrm{He}_{n_j}(x_j)^2}{n_j!}
       =(1-q^2)^{-h/2}\exp\left(\frac{qX}{1+q}\right),
                         \qquad 0<q<1 .
\]
Under $\EE_0$ the even moments of each $x_j$ are bounded by
those of a standard normal. Indeed the Sato--Tate moment of
order $2a$ is the Catalan number $\binom{2a}a/(a+1)$,
at most $(2a-1)!!$, and expansion uses only even powers
at each prime. By independence, the expectation of the right
side is thus at most $(1-q)^{-h}$. Taking $q=1-1/(M+1)$
gives $\EE_0(K+K_r)\le e^{O(hL)}$.

Since $|G|\le 2-G$, we obtain
\begin{equation}\label{mehlertransfer}
          \avg{(2-G)(K+K_r)}\le e^{O(B^2L)}.
\end{equation}
In fact $h=O(B^2)$ and integrating $2-G$ over the exterior
primes gives a model bound $e^{O(BL)}$ as in
Proposition~\ref{byheight}. After multiplication by $2-G$
the largest index is at most $k^{2-2/J+O(1/L)}$.
The absolute coefficient sum is $e^{O_c(BT)}$ by the
explicit expansion of the Hermite generating function. Each $x_j$ has absolute coefficient sum at most $T^{B/2}$
by Cauchy--Schwarz, and the factorials and Hecke products up
to degree $2M$ cost at most $e^{O(M\log M)}$.
The exponential Petersson error therefore suffices.

Take $q=1-J^{-2}$ and normalize the terms in the Mehler
series to probabilities. By logarithmic differentiation in
each coordinate the mean weighted degree is
\[
 \frac{q^2}{1-q^2}\sum_j t_j+
 \frac{q}{(1+q)^2}\sum_j t_j x_j^2 .
\]
On $\mathcal E^c$ this is at most
$(1-1/(5J^4))(1-1/J)M$, since
$4q/(1+q)^2=1-(1-q)^2/(1+q)^2$ and
$\sum_j t_j\ll B^3$. Markov's inequality now yields
\begin{equation}\label{mehlerlow}
 K(x)\ge \exp\{X/2-O(M/J^2)\}\qquad(f\notin\mathcal E).
\end{equation}
With all weights one and bound $r$ the same argument gives
$K_r(x)\ge e^{2r-O(r/J^2)}$ when $X=4r$. This lower bound
persists for $X\ge4r$. Indeed $K_r$ depends only on $X$,
by comparing powers of $q$ in the formula above. At
$(\sqrt X,0,\ldots,0)$ each summand is increasing or constant
for $\sqrt X\ge2\sqrt r$. The Hermite recurrence gives
$\mathrm{He}_n(t)/\mathrm{He}_{n-1}(t)\ge\sqrt r$ inductively
for $1\le n\le r$ there, and
$\mathrm{He}'_n=n\mathrm{He}_{n-1}$. Since $\mathcal E$
implies $X>4r$, \eqref{mehlertransfer} proves the first
bound in \eqref{rareforms}.

\lead{The saving from the input cutoffs}
We may impose $|S_{j,2}-V_j|\le V_j/J^2$ in every bin.
The exceptional mass is at most $e^{-\Omega(rJ^2)}$ by the
$2\lfloor r/3\rfloor$ moment argument in
Proposition~\ref{byheight}, replacing $J^2$ by $J^4$ inside
the moment bound. This absorbs $|H|P^*$ on $\mathcal C$,
since the unit input circles in \eqref{radlocal} at $s=1$
give $P^*\le e^{O(V)}$ there, $\|G\|_\infty\le e^{O(M)}$
and $rJ^2/V\to\infty$.

At a fixed form take the conditional independent variables
$\xi_p=\pm2$ of Section~\ref{topremove}, and let $\|\cdot\|$
be their conditional $L^2$ norm. In a bin put
\[
 U_j(z)=\prod_{p\in j}\frac{1+zw_p\xi_p}{\sqrt{1+4w_p^2}} .
\]
The bin factor of $P^*$ is the squared norm of the sum of
coefficients through $m'_j$. For $|z|\le2$ the exact local
factor of the squared norm has numerator
$1+2w_p\lambda_f(p)\Re z+4w_p^2|z|^2$. Thus
\[
 \log\|U_j(z)\|^2
 =4(|z|^2-1)V_j+2S_{j,1}\Re z-2S_{j,2}(\Re z)^2
                         +O(V_j\max_p|u_p|).
\]
The last two main terms attain at most
$S_{j,1}^2/(2S_{j,2})$. On the circle $|z|^2=1+1/J$
Cauchy's formula and the triangle inequality bound the
squared norm of the discarded sum of coefficients by
\[
 \exp\left\{\frac{S_{j,1}^2}{2S_{j,2}}
                  -(2+o(1))V_j/J^2\right\}.
\]
Indeed the radial cost contributes
$4V_j(1/J-(1+1/J)\log(1+1/J))$, up to $o(V_j/J^2)$,
and the geometric series costs $O(J^2)$ as a factor.

For the full value at $z=1$ the loss from the quadratic
maximum is $(S_{j,1}-2S_{j,2})^2/(2S_{j,2})$. This is
$\gg V_j$ when $|S_{j,1}|\le V_j$. The other bins have total
variance at most $X\le4M=o(V)$ on $\mathcal E^c$.
Subtracting the discarded sum from the full value in each
bin and taking the product gives
\[
 P^*\le \exp\left\{\frac X2+O(X/J^2)
                  -(2+o(1))V/J^2\right\}
                       \qquad(f\notin\mathcal E)
\]
under the strengthened variance restrictions.
Since $B^2L+M/J^2=o(V/J^2)$, \eqref{mehlerlow} and
\eqref{mehlertransfer} prove the second bound in
\eqref{rareforms}.

\lead{The signed identity}
For the two lower cutoffs $a=\lfloor (1-1/B)M/B\rfloor$
and $a=\lfloor r/\log J\rfloor$ we have
\[
 \avg{H P_{\le a}^*}=\EE_0(P^*G)+O(e^{-\Omega(MB)}).
\]
Indeed the model identity is exact by the degree of $G$.
In the proof of Proposition~\ref{byheight} the cost of the
restriction is at most
$\exp\{-(r-a)\log(V/r)/2+O_c(M)\}$, which suffices for
both cutoffs. The estimate \eqref{heighttail} also holds
with any further indicator inside the average, by its
pointwise proof. Subtracting the two ends now gives
\eqref{localizedtrace} and the first line of \eqref{localsigned}.

For the smaller cutoff $a=\lfloor r/\log J\rfloor$, weighting
the squared coefficients by $(a/V)^{\Omega(n)}$ gives
\[
 \avg{G^2|P_{\le a}^*|^2}
 \le e^{O(BL)}\exp\{a\log(V/a)+O(a)\}=e^{(1+o(1))r}.
\]
Here the exterior model fourth moment of $S$ is $O(L^2)$
for its centered exterior part, so integration of $G^2$ costs
$e^{O(BL)}$. The length is $k^{2Ba/M+O(1/L)}=k^{o(1)}$
and the exponential Petersson bound applies as before.
By Cauchy--Schwarz and \eqref{rareforms} the contribution
of this short sum against $H$ on $\mathcal E$ is at most
$e^{-(1/2+o(1))r}$. Since $V/J^2=o(r)$, subtracting the
short sum and the large vectors on each set separately
proves the last two identities in \eqref{localsigned}.
\end{proof}

\lead{An enlargement using traces beyond the exponential range}
The preceding argument can use the pointwise estimate in
the proof of \eqref{through4} as well. This improves the
localization when the large prime sums occur chiefly in the
bins with $t_j$ close to one.

\begin{cor}\label{mehlerarithmetic}
All the conclusions of Proposition~\ref{exceptionalsum} hold
with $\mathcal E$ replaced by
\begin{equation}\label{arithregion}
 \mathcal E_*=\mathcal E\cap
 \left\{
 \max\left(\sum_j(3t_j/2-1)x_j^2,\,
           3\sum_j(t_j-1)x_j^2\right)>4(1-1/J)M
 \right\}.
\end{equation}
In particular, if $\sum_j(t_j-1)x_j^2=o(M)$, membership
in $\mathcal E_*$ requires $X\ge(8-o(1))M$.
\end{cor}

\begin{proof}
Use the same Hermite kernel, this time retaining precisely
the vectors with
\[
 \max\left(\sum_j(3t_j/2-1)n_j,\,
            3\sum_j(t_j-1)n_j\right)\le(1-1/J)M.
\]
Write $K_*$ for the result. Then $\sum n_j\le2M$ and
$\sum t_j n_j\le 2(1-1/J)M$, since
$3t_j/2-1\ge t_j/2$. The model bound for
$\EE_0((2-G)K_*)$ is $e^{O(B^2L)}$ as before, using
$q=1-1/(2M+1)$.

For a fixed retained vector its product of squared Hermite
polynomials divided by the factorials has absolute sum of
Hecke coefficients at most
\begin{equation}\label{hermitel1}
   \prod_j\frac{(C T^{t_j})^{n_j}}{n_j!}
      \le\exp\left\{L\sum_j(t_j-1)n_j+O(MJ)\right\}.
\end{equation}
Indeed $x_j$ has absolute coefficient sum at most
$T^{t_j/2}$, and each multiplication by a prime has at most
two terms in the Hecke relation. In the ordinary monomial
expansion we can therefore replace each $x_j$ by
$2T^{t_j/2}$ after taking absolute values. In
$\mathrm{He}_{n_j}$ the terms of degree $n_j-2i$ then
cost at most $(n_j^2/(8T^{t_j}))^i/i!$ relative to the
leading term. Summing and squaring costs at most $C^{n_j}$
since $n_j\le2M$. The second inequality follows from
$n!\ge(n/e)^n$ and
$\sum_{n_j>0}n_j\log(T/n_j)\ll MJ$, by concavity and
$h=O(B^2)$.

Multiplication by $2-G$ costs a further $e^{O(M)}$ by its
length and model supremum, Cauchy--Schwarz and the divisor
bound for the Hecke contractions. The largest index is now
at most $\exp(2L\sum_j t_j n_j+O(M))\le k^5$.
In the pointwise trace estimate, the two terms
$m^{1/4}/k$ and $k^{-1/3}$ for an index $m$ give respective
errors, after \eqref{hermitel1}, of at most
\[
 \exp\left\{-T+L\sum_j(3t_j/2-1)n_j+O(MJ)\right\},
 \qquad
 \exp\left\{-T/3+L\sum_j(t_j-1)n_j+O(MJ)\right\}.
\]
Both are at most $e^{-T/(4J)}$ for large $k$, and the
number of retained vectors is at most $(1+2M)^h$.
Thus $\avg{(2-G)K_*}\le e^{O(B^2L)}$.

It remains to bound $K_*$ from below where both quadratic
sums in \eqref{arithregion} are at most $4(1-1/J)M$.
There $X\le8M$. Take $q=1-J^{-2}$ in the Mehler series.
For either set of weights $a_j=3t_j/2-1$ or $3(t_j-1)$
the same mean estimate gives a margin of at least
$(1-1/J)M/(5J^4)$ below the cutoff. A second logarithmic
differentiation gives the variance of $\sum_j a_j n_j$ as
\[
 \frac{2q^2}{(1-q^2)^2}\sum_j a_j^2+
 \frac{q(1-q)}{(1+q)^3}\sum_j a_j^2 x_j^2
 \ll B^2(hJ^4+M/J^2)=o\big((M/J^4)^2\big).
\]
By Chebyshev's inequality the two cutoffs together retain
probability $1-o(1)$. Hence $K_*\ge\exp\{X/2-O(M/J^2)\}$.
The conditional norm estimate in the preceding proof works
unchanged for $X\le8M=o(V)$. On $\mathcal E_*^c$ we may
therefore use $K+K_*$ in place of $K$ in the argument for
\eqref{rareforms}. The exceptional mass only decreases, and
the two signed identities follow as before.
\end{proof}

\subsection{Positivity from the second prime sum}\label{gramlocal}

In \eqref{radlocal} the choice $b=4$ ensures positivity
separately at each prime. We can take $b$ close to one if
we use all the primes of a bin together. The following
coefficient criterion controls the two input cutoffs.

\begin{lemma}\label{lowering}
Let $m\ge1$ and let $c_{ad}=c_{da}$ be real for $a,d\ge1$.
Put $q=c_{11}>0$ and $R=3\sqrt{m/q}$. If
\begin{equation}\label{commcost}
 \sum_{\substack{a,d\ge1\\a+d>2}}
          a|c_{ad}|R^{a+d-2}\le q/4 ,
\end{equation}
then the matrix
\[
 \left([x^i y^j]\exp\left\{\sum_{a,d\ge1}c_{ad}x^a y^d\right\}
                                      \right)_{0\le i,j\le m}
\]
is positive definite.
\end{lemma}

\begin{proof}
Multiply all coefficients except $c_{11}$ by a common
parameter varying from zero to one. Below, $c_{ad}$ denote
the coefficients at the current parameter. While the matrix
is positive definite, use it as the Gram matrix of a basis
$e_0,\ldots,e_m$ of a real inner product space. Define
\[
 A e_0=0,\qquad A e_i=e_{i-1}\quad(1\le i\le m),\qquad
 D=\sum_{a,d\ge1} a c_{ad}(A^*)^d A^{a-1}.
\]
Here $A^*$ is the adjoint and the sum is finite by nilpotence.
Differentiating in $x$ gives
\[
 \langle D e_i,e_j\rangle
 =\sum_{a,d\ge1} a c_{ad}\langle e_{i+1-a},e_{j-d}\rangle
 =(i+1)\langle e_{i+1},e_j\rangle
 \quad (i<m,\ 0\le j\le m),
\]
where negative subscripts mean zero. Thus $D e_i=(i+1)e_{i+1}$
for $i<m$.

Use the orthonormal basis obtained by Gram--Schmidt in the
given order. In this basis $A$ is strictly upper triangular,
and $D$ vanishes below its first subdiagonal. In fact, if the
$i$-th unit vector has leading term $\gamma_i e_i$,
$\gamma_i>0$, then
\[
 A_{i,i+1}=\gamma_{i+1}/\gamma_i,\qquad
 D_{i+1,i}=(i+1)\gamma_i/\gamma_{i+1}\qquad(0\le i<m).
\]
Write $\|\,\cdot\,\|$ for the larger of the maximum absolute
row sum and the maximum absolute column sum in this basis.
This norm is submultiplicative, invariant under transposition,
and cannot increase upon setting any entries to zero.

Put $E=D-qA^*$. Whenever $\|A\|\le R$, \eqref{commcost} gives
$\|E\|\le q\|A\|/4$. For $v=A_{i,i+1}$ the preceding identities
give $qv^2\le i+1+v\|E\|$, whence
$v\le\sqrt{m/q}+\|E\|/q$. Below the first subdiagonal,
$A^*$ agrees with $-E/q$. Separating these two parts gives
\[
 \|A\|=\|A^*\|\le\sqrt{m/q}+2\|E\|/q
                  \le\sqrt{m/q}+\tfrac12\|A\|.
\]
Consequently $\|A\|\le2\sqrt{m/q}<R$.

At parameter zero the Gram matrix is diagonal with entries
$q^i/i!$, so $\|A\|=\sqrt{m/q}$. By continuity the improved
bound persists until any first singular matrix. The Euclidean
operator norm in the orthonormal basis is at most $\|A\|$
by the row and column sum inequality. Hence, for every vector
$v$ with fixed coordinates in the original basis, the Gram
norm of $Av$ is at most $2\sqrt{m/q}$ times that of $v$.
This inequality passes to the limiting positive semidefinite
matrix. A nonzero null vector with highest nonzero coordinate
at $i$ would then give a nonzero null multiple of $e_0$ upon
application of $A^i$. Since $\langle e_0,e_0\rangle=1$, this
is impossible. The deformation therefore reaches one.
\end{proof}

\lead{Application to the square-free factors}
Use the bins and $u_p$ of Section~\ref{purelength}, and put
\[
 b=1+2/J,\quad \mu=\max_p|u_p|,\qquad
 m_j=\left\lceil(1+1/J)b\sum_{p\in j}w_p^2\right\rceil ,
\]
where $w_p$ is the small solution of \eqref{radidentity}.
Let $P_j$ be the bin factor in \eqref{radlocal} with $s=1$,
retaining both input degrees at most $m_j$ and then setting
$x=y=1$. Write $P=\prod_j P_j=\sum_n b_n U_n$.
At every sufficiently large weight,
\begin{equation}\label{localpositive}
 \boxed{\displaystyle
            S_{j,2}\le(1+1/J)V_j\quad\Longrightarrow\quad P_j(f)>0.}
\end{equation}

Indeed, with $z_p=w_p\lambda_f(p)$, put
\[
 F(x,y)=\prod_{p\in j}(1+z_p(x+y)+bw_p^2xy),\qquad
 \log\frac{F(x,y)}{F(x,0)F(0,y)}
                =\sum_{a,d\ge1} c_{ad}x^a y^d .
\]
The coefficients are real and symmetric. Since
$w_p=u_p+O(|u_p|^3)$, the hypothesis in \eqref{localpositive}
gives
\[
 q=\sum_{p\in j}(bw_p^2-z_p^2)
       = bV_j-S_{j,2}+O(\mu^2 V_j)\ge V_j/(2J).
\]
For $a+d\ge3$ the local logarithm has mixed coefficient
bounded by $C^{a+d}|w_p|^{a+d}$ for an absolute $C$.
This follows by Cauchy's inequality on the two circles of
radius $1/(16|w_p|)$, using $|\lambda_f(p)|\le2$.
Summing gives $|c_{ad}|\le C_1^{a+d}\mu^{a+d-2}V_j$.
Now $m_j\le2V_j$ and $R=3\sqrt{m_j/q}\ll\sqrt J$.
Since $\mu\le e^{-J^2/2+O(J)}$, the sum in \eqref{commcost}
is $O(V_j\mu\sqrt J)=o(q)$.

Lemma~\ref{lowering} therefore applies to the quotient
$F(x,y)/(F(x,0)F(0,y))$. Multiplying back the two axis factors
acts on the truncated coefficient matrix by congruence with a
unit lower triangular matrix, since the factors have identical
coefficients and constant term one. Dividing by the positive
normalizing factor in \eqref{radlocal} preserves positive
definiteness. The quadratic form at the all-ones vector is
precisely $P_j(f)$, proving \eqref{localpositive}.

\begin{prop}\label{sharpwindow}
For $P$ above all indices are square-free, and each nonzero
$b_n$ has sign $(-1)^{\Omega(n)}$. We have
\begin{equation}\label{sharpwindowlength}
 \boxed{\displaystyle
 \log\max_{b_n\ne0}n\le(c^2/2+o(1))TJ,\qquad
 \max_{b_n\ne0}\Omega(n)\le(c^2/4+o(1))MJ.}
\end{equation}
Put $H'=G\One_{\{S_{j,2}\le(1+1/J)V_j\ \mathrm{for\ all}\ j\}}$.
At every sufficiently large weight, unconditionally,
\begin{equation}\label{sharpwindowshort}
       \sum_{n\le k^{1-1/J}} b_n\avg{\lambda_f(n)H'}=1+o(1).
\end{equation}
Thus on GRH for $L(s,f)$ the single additional bound
\begin{equation}\label{sharpwindowopen}
       \sum_{n>k^{1-1/J}} b_n\avg{\lambda_f(n)H'}\ge-1/2
\end{equation}
would imply \eqref{countheight}.
\end{prop}

\begin{proof}
The signs and square-freeness follow from \eqref{radlocal}.
We have $m_j=(1+o(1))V_j$ uniformly, so
$2\sum_jm_j\sim2V$ and $2L\sum_j t_j m_j\sim4LV$.
Use \eqref{squarelength} to obtain \eqref{sharpwindowlength}.
The unit-circle calculation of \eqref{radcap} uses only $b\ge1$,
and hence $P_j\le e^{(2+o(1))V_j}$ on $D<1$.

We verify the model mean directly. Before the two cutoffs
the coefficient at a square-free $n$ is
$\prod_{p\mid n}2u_p/(1+u_p^2)$. To account for the cutoffs,
assign each single prime to one of the two copies with equal
probabilities, and at every other prime use a double with
probability $bw_p^2/(1+bw_p^2)$, independently. Multiply the
coefficient by the probability of meeting both cutoffs
in every bin. This follows by expanding \eqref{radlocal}.
For $\Omega(n)\le4$ this probability is
$1+O(\exp(-c_0\min_j V_j/J^2))$ by the exponential bound
for a sum of independent Bernoulli variables. These are the
only degrees pairing with $G$. There are at most
$e^{O(BL)}$ such coefficients, and the average of $G$ over
exterior primes is bounded by $e^{O(BL)}$ on the model.
The uncut density on each prime is identical to that in
Proposition~\ref{byheight}. Hence $\EE_0(PG)=1+o(1)$.
The same coefficient formula gives $\sum_n |b_n|^2\le e^{4V}$.

The part up to $k^{1-1/J}$ pairs with $G$ to give this
model mean, with an exponentially small Petersson error.
Its harmonic second moment is at most $e^{4V}+o(1)$ by
the same formula, since the product length is at most
$k^{2-2/J}$. The variance exceptions have total harmonic
mass $\ll\exp\{-\Omega_c(MJ^2/B)\}$ as in
Proposition~\ref{byheight}. This absorbs both $e^{4V}$
and $\|G\|_\infty^2$ in Cauchy--Schwarz, proving
\eqref{sharpwindowshort}. Finally \eqref{localpositive}
gives $P>0$ on the support of $H'$. The cap on $D<1$,
\eqref{chand} and the harmonic weight bound give the result.
\end{proof}

The passage from \eqref{clipheight} to \eqref{sharpwindowopen}
changes the polynomial. It removes the restriction on the
linear prime sums and retains only an upper bound for the
quadratic sums. No estimate for the intervening layers of
the old polynomial is implicit here.

\lead{The positive contribution in the original sum}
We compare the two tests on the part that can supply the
missing mass in \eqref{clipheight}. Write $Q$ for the original
sum of layers in Proposition~\ref{exceptionalsum}, $P^*$ for
the original polynomial with $b=4$, and $P$ for the new one
in Proposition~\ref{sharpwindow}. Put $\mathcal A=\{G>0\}$.

\begin{prop}\label{bridge}
With these exact cutoffs, unconditionally,
\begin{align}
 \avg{\One_{\mathcal A}}&\le
      \exp\{-(2+o(1))M\log J\},\label{positivefew}\\
 \avg{HQ\One_{\mathcal A^c}}&=
      -1-\avg{|H|P^*\One_{\mathcal A^c}}+o(1),\label{negside}\\
 \avg{HQ\One_{\mathcal A}}&=
      (1+o(1))\avg{G P\One_{\mathcal A}}+o(1).\label{posside}
\end{align}
In particular the complement in \eqref{negside} contributes
at most $-1+o(1)$ to the original signed sum, without adding
any layers. On $\mathcal A$ one has uniformly
\begin{equation}\label{compareinputs}
                   P^*/P=1+O\big(e^{-c_1\min_j V_j/J^2}\big)
\end{equation}
for some absolute $c_1>0$.
\end{prop}

\begin{proof}
The first bin has $t_1\le1+1/B+J^2/L$ and
$V_1\asymp_c MJ/B$. Take $r=\lfloor(2-12/B)M\rfloor$.
For $x_1=S_{1,1}/\sqrt{V_1}$ we have
$\avg{x_1^{2r}}\le(Cr)^r$. Indeed this is the Gaussian
moment bound in the model. After division by $r^r$ the
absolute coefficient sum is at most $(4T^{t_1}/r)^r$ and
the largest index is $T^{2rt_1}\le k^4$. The two pointwise
errors in the proof of \eqref{through4} cost at most
\[
 e^{O(MJ)}
 \left(\exp\{-T+rL(3t_1/2-1)\}
       +\exp\{-T/3+rL(t_1-1)\}\right)=o(1)
\]
after summation. On $\mathcal A$ we have $x_1^2\ge3V_1$.
Markov's inequality proves \eqref{positivefew} since
$\log(V_1/r)=\log J-\log B+O_c(1)\sim\log J$.

By Proposition~\ref{byheight}, the part through degree
$\lfloor(1-1/B)M/B\rfloor$ has harmonic second moment
at most $\exp\{O_c((M/B)\log J)\}$. By \eqref{positivefew}
and Cauchy--Schwarz with $\|H\|_\infty\le e^{O(M)}$,
its average against $H$ on $\mathcal A$ is $o(1)$, while
its complete average is $1+o(1)$. The upper estimate
\eqref{heighttail} permits either indicator. Subtracting the
two ends proves \eqref{negside} and gives \eqref{posside}
with $P^*$ in place of $P$ and no relative error.

It remains to compare the positive weights. In a single bin
write $a=S_{j,1}$ and $v=S_{j,2}$. On $\mathcal A$ we have
$a=2V_j+O(V_j/J^2)$ and $v=V_j+O(V_j/J^2)$, so $bV_j-v>0$
for both choices of $b$. The full value of \eqref{radlocal}
at $x=y=s=1$ is
$\prod_{p\in j}(1+2u_p\lambda_f(p)/(1+u_p^2))$,
positive and independent of $b$. Its logarithm is
$2a-2v+O(\mu V_j)$.

At $s=1$, $|x|=1+h$, $|y|=1$ with $h=1/(2J)$, the log
modulus of the product is at most
\[
 -bV_j+(bV_j-v)(1+h)
       +\tfrac v2((1+h)^2+1)+a^2/(2v)+O(\mu V_j).
\]
Indeed each variable contributes at most
$v|x|^2/2+a^2/(4v)$ on completing the square in its real
part. Subtract the full logarithm and extract a degree in
$x$ above its cutoff. Up to $O(\mu V_j)$ the resulting
log ratio is at most
\[
 bV_j h+vh^2/2+\frac{(a-2v)^2}{2v}
       -(1+1/J)bV_j\log(1+h)\le -V_j/(5J^2)
\]
for large $k$. Interchanging the variables handles the other
cutoff. The number of input degree pairs in one bin is
$e^{O(BL)}$, negligible here. Multiplying over all bins
proves \eqref{compareinputs}, hence \eqref{posside}.
\end{proof}

Before changing the positive weight, the proof gives the
additive comparison
\[
 \avg{HQ}=-1+\avg{GP^*\One_{\mathcal A}}
             -\avg{|H|P^*\One_{\mathcal A^c}}+o(1).
\]
Thus \eqref{clipheight} requires a difference of at least
$1/2-o(1)$ between the two nonnegative averages.
We retain the relative error in \eqref{posside} since the
positive average need not be bounded by the estimates above.

\subsection{Ordinary traces at the same length}\label{twocorrect}
We remove the variance indicator by adding a second
square-free polynomial multiplied by a short polynomial.
The total length stays at the leading constant in
\eqref{sharpwindowlength}. In particular the estimate needed
below is an ordinary signed trace, with no exceptional set
inside the harmonic sum.

For the same $w_p,m_j$ as in \eqref{localpositive} put
\[
 Q=\prod_j Q_j=\sum_n q_n U_n,\qquad
 Q_j=\sum_{l=0}^{m_j}[x^ly^l]
  \prod_{p\in j}\left(1+w_p\lambda_f(p)(x+y)+4w_p^2xy\right).
\]
Both $b_n$ and $q_n$ are supported on square-free indices
in \eqref{sharpwindowlength}. For a sufficiently large absolute
constant $C$ let
\[
 r=\lceil V/J^{3/2}\rceil,\qquad
 Z=e^{CV}\sum_j\left(\frac{J(S_{j,2}-V_j)}{V_j}\right)^{2r}.
\]
Write $G'$ for $G$ with the factor $J^4$ on the quadratic
deviations $(S_{j,2}-V_j)^2/V_j^2$ in $D$ replaced by
$e^{J^2/2}$. The factors on the linear deviations are unchanged.

\begin{prop}\label{ordinaryoptimal}
The two multipliers $G',ZG'$ have length and model supremum
at most $k^{O_c(B/\sqrt J)}$. Put $F=(P+ZQ)G'$.
Unconditionally one has
\begin{equation}\label{testpos}
 \begin{gathered}
 P+ZQ\ge0,\qquad \EE_0 F=1+o(1),\\
 0<F\ \Longrightarrow\ S_f\le\tau+L^{5/4},\qquad
 \sup F\le e^{(2+o(1))V}.
 \end{gathered}
\end{equation}
These pointwise assertions hold on the full product of
the local intervals $[-2,2]$. The length of $F$ satisfies
\begin{equation}\label{sharpactual}
           \log\operatorname{length}(F)
              =(c^2/2+o(1))\log k\,\log_3 k .
\end{equation}
For the untwisted family, assume GRH for $L(s,f)$. If
\begin{equation}\label{ordinarythin}
 \boxed{\displaystyle
 \sum_{n>k^{2-J^{-1/4}}}
 \left(b_n\avg{\lambda_f(n)G'}+
       q_n\avg{\lambda_f(n)ZG'}\right)\ge-1/2 ,}
\end{equation}
then
\begin{equation}\label{finalsharp}
 \boxed{\displaystyle
 \#\left\{f\in\HH:0\le L_f\le
     \exp\left(-c\sqrt{\frac{\log k\,\log_3 k}{\log_2 k}}\right)\right\}
 \ge k\exp\left\{-\left(\frac{c^2}4+o(1)\right)
                \frac{\log k\,\log_3 k}{\log_2 k}\right\}.}
\end{equation}
\end{prop}

\begin{proof}
\lead{A pointwise comparison}
We claim that $Q_j\ge1$ and
\begin{equation}\label{majorgram}
                         |P_j|\le e^{CV_j}Q_j .
\end{equation}
Take independent variables $\xi_p=\pm2$ of mean $\lambda_f(p)$
as in Section~\ref{topremove}. The $l$-th term of $Q_j$ is
the conditional mean square of the elementary symmetric
function of degree $l$ in $w_p\xi_p$. It is at least the
square of the same function in $z_p=w_p\lambda_f(p)$, by
independence and Jensen's inequality. This gives $Q_j\ge1$.

Write $A=\sum_{p\in j}z_p$. On circles of radius $0<s\le1$
in both input variables the log modulus of the numerator
of \eqref{radlocal}, with output variable one, is at most
$2s|A|+O(s^2V_j)$. If $|A|\le C_1V_j$ for a fixed large
$C_1$, unit circles prove \eqref{majorgram}.
Otherwise take $s=m_j/|A|$. Cauchy's inequality gives
\[
 |P_j|\le e^{O(V_j)}(|A|/m_j)^{2m_j}.
\]
Since $\sum z_p^2\le5V_j$ and $\max|z_p|=o(1)$, the Newton
recursion in \eqref{evenpart} gives the lower bound
$(|A|/2)^{m_j}/m_j!$ for the absolute value of the elementary
symmetric function of degree $m_j$ in the $z_p$. Its square
is at most $Q_j$. This proves \eqref{majorgram}.
Whenever $S_{j,2}>(1+1/J)V_j$ in some bin, we have
$Z\ge e^{CV}$, which dominates $|P|/Q$ by multiplication.
On the other forms $P>0$ directly. Thus $P+ZQ\ge0$ everywhere.

\lead{The cost of the correction}
Since $|S_{j,2}-V_j|\le3V_j$, the supremum of $Z$ is
at most $\exp\{CV+O(r\log J+\log B)\}$. Its length is at
most $(T^B)^{4r}$. The change to $G$ adds no length and
increases the supremum by at most $O(1+ B^2 e^{J^2/2})$
additively. These estimates prove the stated bounds on
the multipliers. In the model,
\[
 \EE_0 Z^2\le e^{2CV}O(B^4)
   \max_j\left(\frac{C_2 rJ^2\mu^2}{V_j}\right)^{2r}
      \le \exp\{-\Omega(V\sqrt J)\}.
\]
This is the independent bounded moment estimate used for
$S_{j,2}-V_j$ in Lemma~\ref{clipshort}. Here
$rJ^2/\min V_j\ll B^4\sqrt J$ and $\mu^2\le e^{-J^2+O(J)}$.
Allowing all input degrees in the coefficient majorant for
$Q$ gives
$\EE_0 Q^2\le\prod_p((1+4w_p^2)^2+4w_p^2)=e^{O(V)}$.
Thus $\EE_0|ZQG'|=o(1)$ by Cauchy--Schwarz, since
$\|G'\|_\infty\le e^{O(M)}$.
The calculation of $\EE_0(PG)$ applies to $G'$ as well.
Indeed the uncut second prime sum has mean exactly $V_j$
and variance $O(\mu^2V_j)$ under the linear product density,
so the extra model cost is
$O(B^2e^{J^2/2}\mu^2/\min V_j)=o(1)$. The exponential cutoff
saving still absorbs the larger multiplier after exterior
integration.

On $G'>0$, every $|S_{j,2}-V_j|/V_j$ is at most $e^{-J^2/4}$,
so $Z\le\exp\{-\Omega(V\sqrt J)\}$. Unit input circles bound
$Q\le e^{O(V)}$ there, since each $|S_{j,1}|\le3V_j$.
The old cap for $P$ applies since $D<1$. This proves
\eqref{testpos}. The upper bound in \eqref{sharpactual}
follows from \eqref{sharpwindowlength} and the multiplier
lengths. For the reverse bound use Proposition~\ref{sharpsign}
below. Indeed $F>0$ implies $S\le-c\Phi$ on the entire model,
and $\EE_0F>0$. This is precisely the setting of that
proposition.

\lead{The trace}
For $n\le k^{2-J^{-1/4}}$ all product indices with either
multiplier are at most $k^{2-J^{-1/4}/2}$ for large $k$.
The Petersson error is exponentially small. The absolute
coefficient sums cost at most $e^{O_c(TJ)}$ by the length and
squared norm estimates, including the Hecke contractions.
Every nonzero model term lies in this range by orthogonality.
Consequently the complementary sum to \eqref{ordinarythin}
is $1+o(1)$ and the stated assumption yields $\avg F\ge1/2-o(1)$.
The cap and \eqref{chand} give \eqref{finalsharp}.
\end{proof}

The exponent in \eqref{sharpactual} is optimal for this
model problem. The two long factors in \eqref{ordinarythin}
are square-free. The multipliers can involve repeated primes.
The bound for $\EE_0 Z^2$ alone does not permit us to drop the
second sum, since the corresponding application of Cauchy--Schwarz
on the family would also require control of $Q^2$.
Proposition~\ref{simultaneous} below places the possible
discrepancy for the combined sum at the upper end of its range.

\lead{A single ordinary sum without a variance restriction}
If only one group is used, a simpler argument removes the
correction entirely. It gives a different tradeoff between
length and count.

\begin{cor}\label{onebincor}
Fix $u>1$. Use the single group $Te^{J^2}<p\le T^u$ of
Corollary~\ref{twosquare} with weights proportional to
$1/\sqrt p$, the same center, and $b=1+2/J$ as in
\eqref{localpositive}. Take $G$ from \eqref{shortmult} with
this one group. Then
\[
 \log\max_{b_n\ne0}n
     \le\left(\frac{c^2 u}{2\log u}+o(1)\right)TJ .
\]
Assume GRH for $L(s,f)$ and the signed bound
\begin{equation}\label{oneordinaryeq}
 \sum_{n>k^{2-1/J}}b_n\avg{\lambda_f(n)G}\ge-1/2 .
\end{equation}
Then
\[
 \#\{f\in\HH:0\le L_f\le e^{-c\Phi}\}
    \ge k\exp\left\{-\left(\frac{c^2}{2\log u}+o(1)\right)MJ\right\}.
\]
All $n$ in \eqref{oneordinaryeq} are square-free. The least leading
log length here occurs at $u=e$.
\end{cor}

\begin{proof}
Here $V\sim c^2MJ/(4\log u)$, $m=(1+o(1))V$ and
$\mu\le e^{-J^2/2+O(J)}$. The model, cap and short Petersson
calculations are unchanged. We need to bound possible
positive contributions to $PG$ from $P<0$.

With $z_p=w_p\lambda_f(p)$ and $A=\sum z_p$ we first show
that $P\ge0$ if $|A|>C_1V$ for a sufficiently large constant
$C_1$. Fix the subset of double primes in \eqref{radlocal}.
If its size is $m-l$, the remaining factor after summation
over the single primes is
\[
       \sum_{d=0}^{2l}
         \left(\sum_{\substack{i+j=d\\0\le i,j\le l}}
                               \binom di\right)e_d ,
\]
where $e_d$ is the elementary symmetric function in the
remaining $z_p$. Removing the doubles changes $A$ by at most
$O(m\mu)=o(V)$. The recursion in \eqref{evenpart} therefore
shows that $|e_d|$ increases and the sign is
$\operatorname{sgn}(A)^d$. The parenthesis is nondecreasing,
since every two-letter word of length less than $2l$ with at
most $l$ copies of either letter admits an extension.
Pair odd terms with their successors. All double factors
are nonnegative, as required.

On the remaining set $|P|\le e^{O(V)}$ by unit circles, and
$P<0$ requires $S_{1,2}>(1+1/J)V$ by \eqref{localpositive}.
The $2\lfloor M/(4u)\rfloor$-th moment argument of
Corollary~\ref{twosquare} bounds its mass by
$\exp\{-\Omega_u(MJ^2)\}$. Thus
$\avg{|PG|\One_{\{P<0\}}}=o(1)$. The hypothesis in
\eqref{oneordinaryeq} gives $\avg{PG}\ge1/2-o(1)$.
The cap and \eqref{chand} conclude the proof.
\end{proof}

\section{Length, entropy and a quantitative model counterexample}\label{lower}
\subsection{Varying the prime weights}\label{frontier}
For $r>0$ take
\[
 g(t)=\frac{c}{r(1+t/(e^r-1))},
\]
and take $g(t)=c/t$ at $r=0$. These profiles have the same target
$\int_1^\infty g(t)\dd t/t=c$. Direct integration in
\eqref{costs} gives
\begin{equation}\label{integrals}
 \begin{aligned}
 h&=\frac12\int_1^\infty g(t)^2\dd t
    =\frac{c^2(\cosh r-1)}{r^2},\\
 d&=\frac12\int_1^\infty g(t)^2\frac{\dd t}t
    =\frac{c^2(r-1+e^{-r})}{2r^2}.
 \end{aligned}
\end{equation}
At $r=0$ the limits are $h=c^2/2$ and $d=c^2/4$.

\begin{cor}\label{trade}
The two choices in Theorem~\ref{conditional} correspond to $r=3/2$
and $r=0$, respectively. For fixed $r\ge0$ use \eqref{centering}
for the Fourier weights and Section~\ref{powerscale} for the power
weights. Under \eqref{ftest} for this choice of $r$, at least
\[
 k\exp\left\{-\left(\frac{r-1+e^{-r}}{2r^2}+o(1)\right)v^2\right\}
\]
forms satisfy $L_f>0$ and $\log L_f=v+O_{c,r}(1)$,
where $v=\pm c\Phi$ for the chosen sign. The quotient at $r=0$ is interpreted by
continuity. The same count holds with an error
$O_{c,r}(\sqrt{\log_2 k})$ under the corresponding power
assumptions \eqref{tests}. In each case the largest index
is at most $k^{(h+o(1))\log_3 k}$.
\end{cor}
\begin{proof}
For the power tests this is Proposition~\ref{windowprop}.
For the Fourier tests choose the centering \eqref{centering}
and form \eqref{weights}. This change of center preserves the
asymptotic formula for the proportionality constant in $u_p$.
By \eqref{mus} the last bound of \eqref{comp} gives
$\log P_1\le(d+o(1))\Phi^2$ on $P_1>0$.
The other comparisons are unchanged. The proof of
Theorem~\ref{conditional} gives the count, including the version
under GRH with two smoothed tests. For the alternative under GRH
use the center $v+B/2$ and \eqref{oneerror} as in
Proposition~\ref{oneordinary}. The length follows from \eqref{budget} since all auxiliary
factors have length $k^{O(1)}$.
\end{proof}

The increase in length and the reduction of the counting loss
are given by the following values, rounded to five decimals.
\[
 \begin{array}{c|cc}
 r & h/c^2 & d/c^2\\ \hline
 0 & 0.50000 & 0.25000\\
 1 & 0.54308 & 0.18394\\
 4/3 & 0.57861 & 0.16789\\
 3/2 & 0.60107 & 0.16070\\
 2 & 0.69055 & 0.14192\\
 3 & 1.00752 & 0.11388
 \end{array}
\]
Each row requires its own trace estimates.

\subsection{An extremal inequality}
Here $\ee=\pm1$ denotes the sign of $v$.
The following result applies to an arbitrary Hecke polynomial,
without any restriction on its prime factors.
\begin{theorem}\label{entropy}
Let $R=\sum_{n\le N}b_n U_n$ be a nonzero polynomial with complex
coefficients, $2\log N\le(h+o(1))\log k\,\log_3 k$ for fixed $h>0$.
Take primes up to $N$ in Section~\ref{models}. Suppose
\begin{equation}\label{ratio}
 \ee\log\frac{\EE_1|R|^2}{\EE_0|R|^2}\ge(c+o(1))\Phi .
\end{equation}
Choose $i=1$ for $\ee=1$ and $i=0$ for $\ee=-1$, and let
$\dd\nu=|R|^2\dd\mu_i/\EE_i|R|^2$. Then
\[
 h\ge c^2/2,\qquad
 \liminf_{k\to\infty}\frac{\KL(\nu\Vert\mu_i)}{\Phi^2}
   \ge \sup_{\theta>0}\left\{\frac{c^2}{2\log(1+1/\theta)}
                                      -h\theta\right\}.
\]
For the parameters of Section~\ref{frontier} the supremum is $d$.
The length bound is attained at $r=0$ and the entropy bound
is attained for each fixed $r\ge0$.
\end{theorem}
Here relative entropy means $\KL(\nu\Vert\mu_i)=\int\log(\dd\nu/\dd\mu_i)\dd\nu$.
This is a statement about the model, with no upper bound on the
number of actual forms in a given central-value window.

\begin{proof}
Normalize $R$ to have norm 1 for $\mu_i$ and expand it in the
basis of Section~\ref{models}, with coefficients $a_n$.
Multiplication by $U_p$ gives
\[
 w_p=2\Re\sum_{np\le N}a_{np}\overline{a_n},\qquad
 \EE_\nu U_p=w_p+\frac{i}{\sqrt p}\sum_{p\nmid n}|a_n|^2 .
\]
Cauchy--Schwarz gives $w_p^2\le4\sum_{p\mid n}|a_n|^2$, whence
\[
 \sum_p w_p^2\log p\le4\sum_n|a_n|^2\sum_{p\mid n}\log p
                          \le4\log N.
\]
For the positive sign Jensen applied to $1/K$ under $\nu$ gives
$\EE_\nu\log K\ge\log(\EE_1|R|^2/\EE_0|R|^2)$.
For the negative sign apply Jensen to $K$ under $\nu$ instead.
Using $\log K_p(u)=u/\sqrt p+O(1/p)$ and
$\sum_{p\le \log k}p^{-1/2}\ll\sqrt{\log k}/\log_2 k$ we get
\begin{equation}\label{score}
 \ee\sum_{\log k<p\le N}w_p/\sqrt p\ge(c+o(1))\Phi .
\end{equation}

\lead{The entropy bound}
Cauchy--Schwarz in \eqref{score}, with weights $\log p$, and
$\sum_{p>\log k}1/(p\log p)\sim1/\log_2 k$ give $c^2\le2h$.

For entropy take $F=\sum_{\log k<p\le N}w_pU_p$ and use
\[
 \KL(\nu\Vert\mu_i)\ge\EE_\nu F-\log\EE_i e^F .
\]
The difference between the two sides is the entropy of $\nu$
relative to the probability law proportional to $e^F\dd\mu_i$.
Under $\mu_0$ each coordinate has odd moments zero and even
moments $\binom{2j}{j}/(j+1)\le(2j-1)!!$. For $i=1$ use also
$\log K_p(u)=u/\sqrt p+O(1/p)$. Thus
\[
 \log\EE_i e^F\le\frac12\sum_{\log k<p\le N}w_p^2
       +O\left(\sum_{\log k<p\le N}|w_p|/\sqrt p+\log_2 k\right).
\]
Since $\sum_{\log k<p\le N}w_p^2\ll\Phi^2$ and
$\sum_{p\le N}1/p\ll \log_2 k$, the error is $O(\Phi\sqrt{\log_2 k}+\log_2 k)$.
The same bound covers replacing $\EE_\nu U_p$ by $w_p$ in
$\EE_\nu F$. Consequently
\[
 \KL(\nu\Vert\mu_i)\ge\tfrac12\sum_{\log k<p\le N} w_p^2-o(\Phi^2).
\]
Apply Cauchy--Schwarz to \eqref{score} with weights $1+\theta t_p$.
Partial summation gives
\[
 \sum_{p>\log k}\frac1{p(1+\theta t_p)}
 =\int_1^\infty\frac{\dd t}{t(1+\theta t)}+o(1)
 =\log(1+1/\theta)+o(1).
\]
More precisely, multiply the inequality for $\KL$ by $2$
and add $(\theta/\log_2 k)\sum w_p^2\log p$ on the right,
compensating by $4\theta\log N/\log_2 k$ on the left. This gives
\[
 (c+o(1))^2\Phi^2
 \le\left(2\KL(\nu\Vert\mu_i)+2h\theta\Phi^2+o(\Phi^2)\right)
                         \big(\log(1+1/\theta)+o(1)\big).
\]
The stated bound follows for each fixed $\theta>0$.

For $r>0$, substituting $\theta=(e^r-1)^{-1}$ gives $d$ by
\eqref{integrals}. For $r=0$ take $\theta\to\infty$ after
$k\to\infty$. No larger value is possible by applying weighted
Cauchy--Schwarz to $g$ with measure $\dd t/t$ and weight
$1+\theta t$. The power series for $\cosh r$ shows that $h$
increases from $c^2/2$ to infinity as $r$ increases from zero.
We next prove attainability.

\lead{Attainment}
Use the polynomial of Section~\ref{res} for the chosen $r$,
with the centering of Corollary~\ref{onesided}.
By the product estimates of Section~\ref{expect}, the ratio in
\eqref{ratio} has signed logarithm $(c+o(1))\Phi$.
Under the tilted law the event $D\le1$ has complement of
probability $o(1)$. On the event use \eqref{sizeP}.
The log density is bounded above everywhere by $O(\log k\,\log_3 k)$ by
Cauchy--Schwarz on the coefficients and $|U_n|\le d(n)$.
We need an exceptional probability $o(1/\log_2 k)$ to use this bound.

For the entropy calculation require each of
$|S_{j,1}-2V_j|$ and $|S_{j,2}-V_j|$ to be at most
$V_j/(3(\log_3 k)^3)$. For large $k$ this implies $D\le1$.
By Chebyshev and \eqref{mus}, the exceptional probability under
the full tilt is $O((\log_3 k)^{12}/\Phi^2)=o(1/\log_2 k)$. The change of
normalized law in total variation under the cutoff is
$O(\exp(-c_2\Phi^2/(\log_3 k)^6))$ by the same Cauchy--Schwarz estimate
as above. The log density on $D\le1$ is $(d+o(1))\Phi^2$ by
\eqref{sizeP} since the log normalization is $O(\Phi)$.
On the complement the positive contribution to entropy is
$o(\Phi^2)$, while the negative contribution in absolute value is
at most $1/e$ by $u\log u\ge-1/e$.
This proves the claim.
\end{proof}

\subsection{Stability at equality}\label{stability}
Suppose first that $r>0$ and put $\theta=(e^r-1)^{-1}$.
Then $\log(1+1/\theta)=r$ and $g(t)=c/[r(1+\theta t)]$.
Let $\rho$ be the probability law proportional to $e^F\dd\mu_i$
from the proof of Theorem~\ref{entropy}. If $\KL(\nu\Vert\mu_i)\le(d+o(1))\Phi^2$,
then
\begin{align*}
 &\sum_{\log k<p\le N}(1+\theta t_p)
 \left(\ee w_p-\frac{\Phi g(t_p)}{\sqrt p}\right)^2
 +2\KL(\nu\Vert\rho)\\
 &\quad +\frac{\theta}{\log_2 k}
 \left(4\log N-\sum_{\log k<p\le N}w_p^2\log p\right)
 \le\left(2d+2h\theta-\frac{c^2}r+o(1)\right)\Phi^2 .
\end{align*}
Indeed the entropy inequality of the preceding proof has remainder
$\KL(\nu\Vert\rho)$. Expand the square, use \eqref{score} for its
cross term and bound the last term in the expansion by the prime
integral in that section. Each term on the left is nonnegative.
For the values in \eqref{integrals} the right side is $o(\Phi^2)$.
Thus the assumed entropy upper bound forces convergence to $g$
in this weighted mean square. Equality of the liminf alone gives
this conclusion along every subsequence attaining the liminf.
Indeed one may alternate the constructions for $r$ and $0$.
Both satisfy the length bound for $r$. By \eqref{integrals},
the second has strictly larger limiting entropy and profile $c/t$,
which differs from $g$ already on a fixed interval.

Under the same entropy upper bound, $w_p^2\le4\sum_{p\mid n}|a_n|^2$ gives
\begin{align*}
 4\sum_n|a_n|^2\log\frac{N}{\operatorname{rad}(n)}
 &\le 4\log N-\sum_{\log k<p\le N}w_p^2\log p\\
 &=o(\log k\,\log_3 k),
\end{align*}
where $\operatorname{rad}(n)=\prod_{p\mid n}p$.
Thus most coefficient mass lies near the cutoff on a logarithmic
scale, and repeated prime factors have negligible mean log cost.

At $r=0$ the profile is $g(t)=c/t$. Expanding the square with
weights $\log p$ in \eqref{score} gives
\[
 \sum_{\log k<p\le N}\log p
 \left(\ee w_p-\frac{\Phi g(t_p)}{\sqrt p}\right)^2=o(\log k\,\log_3 k)
\]
since $4\log N\le(c^2+o(1))\log k\,\log_3 k$ and
$\sum_{p>\log k}1/(p\log p)\sim1/\log_2 k$.

\subsection{What is lost by restricting the support}\label{sparselimit}
At the lengths of Section~\ref{lengthintro}, retaining only
polynomially many coefficients cannot preserve the full
$\sqrt{\log_3 k}$ gain in the model quotient. We quantify the
effect of the length on this restriction.

\begin{prop}\label{spentropy}
Let $H\to\infty$ satisfy $H=o(\log_2 k/\log_3 k)$.
Suppose $R=\sum_{n\le N}b_nU_n\ne0$ has at most $k^{A+o(1)}$
nonzero coefficients for fixed $A>0$ and $\log N\ll H\log k$.
Then
\begin{equation}\label{thinbound}
 \left|\log\frac{\EE_1|R|^2}{\EE_0|R|^2}\right|
 \le (2\sqrt A+o(1))
          \sqrt{\frac{\log k\,\log H}{\log_2 k}} .
\end{equation}
The leading constant is attained for either sign.
\end{prop}

\begin{proof}
Use $T,L,J,z_p$ as in Section~\ref{sparsered}.
With $i$ chosen according to the sign of the logarithm,
normalize and change basis as in Theorem~\ref{entropy}.
Let $n$ be random with probabilities $|a_n|^2$ in the new
basis. Its Shannon entropy $\mathsf H(n)$ is at most
$(A+o(1))T$. Indeed the new indices divide the old ones, and
$\max_{m\le N}\log d(m)=o(T)$. The primes at most $\sqrt T$
cost $O(\sqrt T L)$ in the last estimate, while larger factors
have total multiplicity $O(TH/L)=o(T)$.

The proof of \eqref{score} bounds the left side of
\eqref{thinbound} by $\sum_{p>T}|w_p|/\sqrt p+
O(\sqrt T/L+L)$. For $0<z_p<L/H$ use
$\sum w_p^2\log p\le4\log N$ and
\[
 \sum_{0<z_p<L/H}\frac1{p\log p}\ll\frac1{LH}.
\]
This part costs $O(\sqrt{T/L})$.

For each remaining prime condition on all prime exponents other
than its own. Let $q_p$ be the conditional probability of a
positive exponent and put
\[
 b_p^*=\EE\left[q_p\One_{\{q_p\le TL^2/p\}}\right].
\]
By the chain rule for entropy and the fact that conditioning
reduces entropy,
\[
 \sum_{z_p\ge L/H} b_p^*(z_p-2J)
 \le\sum_{p\le N}\EE[-q_p\log q_p-(1-q_p)\log(1-q_p)]
 \le \mathsf H(n).
\]
Indeed the conditional binary entropy is at most the conditional
entropy of the exponent, and conditioning on all other exponents
costs at most conditioning on just the preceding ones.

In the formula for $w_p$, the edge between exponents zero and
one contributes in absolute value at most $2\sqrt{q_p}$ on a
normalized conditional fiber. All the other edges together
contribute at most $2q_p$ by Cauchy--Schwarz. Where
$q_p>TL^2/p$ we have $\sqrt{q_p/p}\le q_p/(L\sqrt T)$. Thus
\[
 \frac{|w_p|}{\sqrt p}\le
 2\sqrt{\frac{b_p^*}{p}}+
 2\Pr(p\mid n)\left(\frac1{\sqrt p}+\frac1{L\sqrt T}\right).
\]
Since $L/H\gg J$ with $(L/H)/J\to\infty$, the second term sums
to $O(TH/(L^2\sqrt T))=o(\sqrt{T/L})$ by
$\sum_{p>T}\Pr(p\mid n)\le\log N/L$.
For the first term use Cauchy--Schwarz and partial summation,
\[
 \sum_{z_p\ge L/H}\frac1{p(z_p-2J)}
 \sim\int_{L/H}^\infty\frac{\dd z}{z(L+z)}
 =\frac{\log(1+H)}L .
\]
Here we sum over all primes beyond the indicated threshold. Combining the estimates proves \eqref{thinbound}.

For equality, repeat the construction of Section~\ref{sparsered}
on $L/H<z_p\le L$ with
\[
 u_p=\frac{\pm\sqrt{ATL/\log H}}{\sqrt p\, z_p}.
\]
Then $\sum z_pu_p^2\sim AT$, $\sum u_p^2\sim ATH/(L\log H)$
and $\max |u_p|^2=o(1)$. The binomial estimate gives
$\log\#\operatorname{supp}R\le (A+o(1))T$ since
$J\sum u_p^2=o(T)$. The log length is $O(TH/\log H)$.
In each bin $V_j\asymp_A T/(z_j^2\log H)$, and
$\min |u_p|\sqrt p\gg_A\sqrt{T/(L\log H)}$. Thus the
discarded pair estimate of Section~\ref{expect}, with the same
relative slack $1/J$, saves $\exp(-c_1 T/(L^2J^2\log H))$,
which absorbs $\exp(O(\sqrt{T\log H/L}))$ for either sign.
As $\sum u_p^2/p=o(1)$, the product calculation there gives
\[
 \log\frac{\EE_1|R|^2}{\EE_0|R|^2}
 =\sum_p\frac{2u_p}{(1+u_p^2)\sqrt p}+o(1)
 =(\pm2\sqrt A+o(1))\sqrt{T\log H/L}.
\]
\end{proof}

Taking $H=\log_3 k$ gives only $\sqrt{\log_4 k}$ in place of
$\sqrt{\log_3 k}$. For $H=\log_2 k/(\log_3 k)^3$ we have
$\log H\sim\log_3 k$, consistent with Section~\ref{sparsered}.
This restriction concerns the model quotient of a square. It
does not exclude cancellation in the signed trace \eqref{oneerror}.

\subsection{A restriction inequality for signed tests}\label{signedlimit}
We return to the sum $S_f$ of \eqref{shortmult}, writing $S$ for
its value on the model space. For the rest of this section put
$T=\log k$, $L=\log_2 k$, $J=\log_3 k$, $M=T/L$ and $\Phi^2=MJ$. Theorem~\ref{entropy}
used a quotient of two means of a square. The following sharp
length bound needs only the ordinary mean and applies to
polynomials of either sign.

\begin{prop}\label{sharpsign}
Let $c>0$ and $0<\ee<c^2/2$ be fixed. There is a constant
$\kappa=\kappa(c,\ee)>0$ such that for all large $k$ and every
Hecke polynomial $Q$ of length at most $k^{(c^2/2-\ee)J}$,
\begin{equation}\label{signedlimitineq}
 \EE_0\big(|Q|\One_{\{|S|\ge c\Phi\}}\big)
 \le \exp\left(-\kappa\frac{\Phi^2}{L}\right)\EE_0|Q|.
\end{equation}
For either sign, the least possible log length of a real
polynomial with $\EE_0 Q>0$ and
$Q>0\Rightarrow \pm S\ge c\Phi$ is therefore
\[
                 (c^2/2+o(1))\log k\,\log_3 k .
\]
\end{prop}
In fact, for such a test the positive part has more than half
of the absolute mass. For the upper bound take the unshifted
weights of Section~\ref{common}, replacing the right side of
\eqref{centering} by the new center. More explicitly, choose
the small solution of
\[
 \sum_p\frac{2u_p}{(1+u_p^2)\sqrt p}
       =\tau=\pm(c\Phi+L^{3/2}).
\]
Use these weights throughout $P$ and $D$, and this same $\tau$ in
$G$ from \eqref{shortmult}. Since $|\tau|\sim c\Phi$, the leading term in the log length
is unchanged. On $PG>0$ we have $|S-\tau|<L^{5/4}$, so
$\pm S\ge c\Phi$ for the chosen sign. The model calculation in
Proposition~\ref{almostfour} gives $\EE_0(PG)=1+o(1)$ here as well.
Indeed $\sum |u_p|(\log p)/\sqrt p\ll\Phi L\log(2J)$ and
the discarded norm bound of Section~\ref{modelF} absorbs the
supremum on the resonator primes. The extra factor has length
$k^{O(1/L)}$. It remains to prove \eqref{signedlimitineq}.

\lead{A weighted degree estimate}
Consider a fixed number of disjoint blocks of primes, with fixed
weights $w_j\ge1$. In each block choose real $b_p$ with
$\sum_{p\in j}b_p^2=1$. Write
\[
 Y_j=\sum_{p\in j}b_pU_p,\qquad Z_j=\sum_{p\in j}b_p^2U_p^2 .
\]
For a monomial of total degree $d_j$ in block $j$ give it weight
$\sum_j w_j d_j$. The weighted degree of a polynomial is the
maximum of these weights. Variables outside the blocks are free.

\begin{lemma}\label{restriction}
Let $R\to\infty$ with $R\max_p|b_p|=o(1)$. Fix $H,C,\eta>0$.
For all sufficiently small fixed $\delta>0$, let $\mathcal E$ be
the event
\[
 |Y_j|\le CR,\quad |Z_j-1|\le\delta\quad\text{for all }j,
 \qquad \sum_j w_jY_j^2\ge(2H+\eta)R^2 .
\]
For every polynomial $Q$ of weighted degree at most $HR^2$
we have, with some fixed $\kappa>0$,
\[
 \EE_0(|Q|\One_{\mathcal E})\le e^{-\kappa R^2}\EE_0|Q|.
\]
\end{lemma}

\begin{proof}
Fix the other variables. We first record a Gaussian inequality
in the fixed number of blocks. For a polynomial $p$ of weighted
degree at most $HR^2$, put $f(y)=p(y)e^{-|y|^2/2}$.
If $\sum w_j y_j^2\ge(2H+\eta)R^2$, then for fixed sufficiently
large $B$ and some $\kappa_0>0$,
\begin{equation}\label{gausscut}
 |f(y)|\le e^{-\kappa_0 R^2}\int_{|z|\le BR}|f(z)|\dd z .
\end{equation}
Expand $f$ in products of orthonormal Hermite functions for
Lebesgue measure. Multiplication by the Gaussian takes each
monomial into the span of indices no larger in each coordinate.
By Cauchy--Schwarz and the diagonal Mehler formula
\cite[18.18.28]{DLMF}, for $s>0$,
\[
 |f(y)|^2\le\|f\|_2^2 e^{sHR^2}
 \prod_j\frac{\exp(-y_j^2\tanh(sw_j/2))}
                    {\sqrt{\pi(1-e^{-2sw_j})}}.
\]
Taking $s$ small and fixed gives exponential decay at the
indicated $y$, since $\tanh(sw_j/2)\sim sw_j/2$ uniformly in
this finite set of weights. The same bound integrated outside
$|z|\le BR$ is $o(\|f\|_2^2)$ for large fixed $B$.
Taking $s=R^{-2}$ gives $\|f\|_\infty\le R^{O(1)}\|f\|_2$.
On the ball bound $|f|^2$ by $\|f\|_\infty |f|$ to get
\eqref{gausscut}, decreasing $\kappa_0$ if necessary.

For fixed coordinates $x_p\in[-2,2]$ make the simultaneous
changes, with one real parameter per block,
\[
 x_p(t)=x_p+t_j b_p(4-x_p^2)/3\qquad(p\in j).
\]
For $|t|\le B'R$ and fixed $B'$ these maps are increasing
bijections of $[-2,2]$ for large $k$. The factor in the
Sato--Tate change of measure at $p$ is
\[
 (1-2t_j b_px_p/3)
 \left(1-2t_j b_px_p/3-t_j^2b_p^2(4-x_p^2)/9\right)^{1/2}.
\]
Consequently the product Jacobian relative to $\mu_0$ satisfies
\[
 \log\mathcal J_t(x)
 =-\sum_j t_j Y_j-\frac1{18}\sum_j t_j^2(4+5Z_j)
             +O_{B'}(R^3\max|b_p|).
\]
The error is $o(R^2)$. For $x\in\mathcal E$ this is
$(|Y|^2-|Y+t|^2)/2+O_{B'}(\delta R^2)+o(R^2)$.

For fixed $x$ put $p(y)=Q(x(y-Y))$ with $Y=Y(x)$.
The change is affine in each parameter, so $p$ has weighted
degree at most $HR^2$. Apply \eqref{gausscut} at $y=Y$ and take $B'$ so large that
$|Y+t|\le BR$ implies $|t|\le B'R$ on $\mathcal E$.
Choose $\delta$ small in terms of $\kappa_0,B'$. We obtain
\[
 |Q(x)|\le e^{-\kappa_0R^2/2}
        \int_{|t|\le B'R}|Q(x(t))|\,\mathcal J_t(x)\dd t .
\]
Integrate over $\mathcal E$, change variables for each fixed
$t$, and absorb the polynomial volume into the exponential.
\end{proof}

\begin{proof}[Proof of \eqref{signedlimitineq}]
We use an elementary estimate on any one block. If the degree
in the block is at most $d$, with all other coordinates fixed,
then
\begin{equation}\label{weaknorm}
                  \|Q\|_2\le25^d\|Q\|_1
\end{equation}
for the product Sato--Tate law of that block.
Indeed, on one coordinate multiply the coefficient of $U_{p^j}$
by $5^{-j}$. A centered real function of norm $b$ in $L^2$ is
sent to a centered function $X$ with
\[
 \|X\|_\infty^2\le b^2\sum_{j\ge1}(j+1)^2/25^j<b^2/4.
\]
Expanding the fourth power and using
$4|aX^3|\le2a^2X^2+2X^4$ yields
$\EE_0(a+X)^4\le(a^2+b^2)^2$.
This $L^2$ to $L^4$ contraction passes to products by Minkowski's
inequality. Undoing the multipliers gives
$\|Q\|_4\le5^d\|Q\|_2$ by orthogonality. Interpolation proves
\eqref{weaknorm} for real polynomials. For $Q=U+iV$ with $U,V$ real,
the triangle inequality for the integral of $(|U|,|V|)$ gives
\[
 \|Q\|_2\le25^d(\|U\|_1^2+\|V\|_1^2)^{1/2}\le25^d\|Q\|_1 .
\]
Thus a block event of probability $P_0$
contributes at most $25^d\sqrt{P_0}\,\EE_0|Q|$ after integration
over the other coordinates.

Put $H=c^2/2-\ee$, so the log length of $Q$ is at most
$H\Phi^2 L$. The primes $p\le T$ contribute
$O(\sqrt T/L)=o(\Phi)$ to $S$ uniformly. We estimate the
remaining primes in three ranges. All exceptional masses below
are measured with $|Q|\dd\mu_0/\EE_0|Q|$.

Choose a large fixed $A$. For $A<\log p/L\le L^2$ use the
intervals $(w,2w]$ with $w=A,2A,4A,\ldots$, truncating the last
at $L^2$. The degree of $Q$ in each such block is at most
$H\Phi^2/w$. Since $\sum q(p)^2/p\ll1$ on a block,
Hoeffding's inequality and \eqref{weaknorm} bound the mass
where its contribution to $S$ exceeds $\Phi w^{-1/4}$ in
absolute value by
\[
 \ll\exp\left\{\left(\frac{H\log25}{w}
                -\frac{c_1}{\sqrt w}\right)\Phi^2\right\}
 \le \exp\left(-\frac{c_1\Phi^2}{2L}\right)
\]
for some absolute $c_1>0$ and sufficiently large $A$.
There are $O(J)$ blocks.

Treat all primes with $\log p/L>L^2$ up to $x=k^{1/L}$ as
one block. Here the degree is at most $H\Phi^2/L^2$ and the
sum of the squared coefficients is $O(L)$. At the threshold
$A^{-1/4}\Phi$ the same argument bounds the exceptional mass by
\[
 \ll\exp\left\{\left(\frac{H\log25}{L^2}
                  -\frac{c_2}{\sqrt A\,L}\right)\Phi^2\right\}
       \ll e^{-\kappa\Phi^2/L}
\]
for an absolute $c_2>0$ and some $\kappa>0$ depending on $c,\ee$.
Outside these exceptions the total contribution from
$\log p/L>A$ is $O(A^{-1/4}\Phi)$ by geometric summation.

Subdivide $1<\log p/L\le A$ into fixed intervals with a
sufficiently fine mesh. For an interval with left endpoint $w_j$
put $B_j=\sum_{p\in j}q(p)^2/p$ and
$b_p=q(p)/\sqrt{pB_j}$. Each $B_j$ tends to the integral of
$\dd t/t$ over the interval. Thus $\Phi\max|b_p|=o(1)$ and
$\sum_j B_j/w_j$ is as close to $\int_1^A\dd t/t^2$ as desired.
The weighted degree of $Q$ is at most $H\Phi^2$, since
$\log p\ge w_j L$ in block $j$.

With $Y_j,Z_j$ as in Lemma~\ref{restriction}, the events
$|Y_j|>C\Phi$ and $|Z_j-1|>\delta$ have probabilities
$\ll e^{-c_2 C^2\Phi^2}$ and $\ll e^{-c_3\delta^2 T}$,
respectively, for some positive constants $c_2,c_3$.
Indeed $\EE_0 U_p^2=1$ and $\sum_{p\in j} b_p^4\ll 1/T$.
The degree in each block is at most $H\Phi^2$. Thus
\eqref{weaknorm} bounds the relative $|Q|$-mass of these
exceptions by $e^{-\Omega(\Phi^2)}$ for large fixed $C$ and
every fixed $\delta>0$, since $\Phi^2=o(T)$.
On the remaining part of $|S|\ge c\Phi$ we have
\[
 \sum_j w_jY_j^2
 \ge \frac{|\sum_j\sqrt{B_j}Y_j|^2}{\sum_j B_j/w_j}
 \ge (2H+\ee)\Phi^2 .
\]
Indeed $2H+\ee=c^2-\ee$, so we can first take $A$ large
and then the mesh sufficiently fine. Lemma~\ref{restriction}
with $R=\Phi$ bounds the remaining mass by $e^{-\Omega(\Phi^2)}$.
Combining the three ranges proves \eqref{signedlimitineq}
after decreasing $\kappa$ to absorb the $O(J)$ blocks.
\end{proof}

\subsection{Where the signed error can occur}\label{terminal}
The preceding result applies to arbitrary tests of the prime
sum. For the particular square of Section~\ref{fourthrange}
we can locate the difficulty in \eqref{negonly} more precisely.
Keep $\Omega_*$ from Section~\ref{exactdegree}. Recall
$V=\sum u_p^2\sim c^2T/(4J^3)$.

\begin{prop}\label{enddegrees}
For the $P,G$ in Proposition~\ref{almostfour} and each fixed
$0<\ee<1$, there exists a probability law $\nu$ on the model
coordinates with the following properties. For some $\kappa>0$,
\[
 \left\|\frac{\dd\nu}{\dd\mu_0}-1\right\|_{L^2(\mu_0)}
       \le e^{-\kappa V},\qquad
 \EE_\nu U_n=\EE_0 U_n\quad
       \big(\Omega_*(n)\le(2-\ee)V\big).
\]
Put $\Delta_\nu(n)=\EE_\nu(U_nG)-\EE_0(U_nG)$. Then
\begin{equation}\label{tailfail}
 \begin{aligned}
 \Delta_\nu(n)&=0 &&\big(\Omega_*(n)\le(2-\ee)V-4\big),\\
 \sum_{n>k^{4-12/J^2}} b_n\Delta_\nu(n)&=-1+o(1),&
 \sum_n|\Delta_\nu(n)|^2&\le e^{-\kappa V}.
 \end{aligned}
\end{equation}
The law can be taken on any finite set of coordinates containing
the primes of $PG$, with any additional coordinates independent
and unchanged.
\end{prop}

\begin{proof}
Use one block consisting of \eqref{narrowprime}, with weight one
and normalized coefficients $u_p/\sqrt V$. On $\mathcal E=\{D<1\}$
the definitions in Section~\ref{conditions} give
\[
 \frac{\sum u_pU_p}{\sqrt V}=(2+O(J^{-2}))\sqrt V,\qquad
 \frac{\sum u_p^2 U_p^2}{V}=1+O(J^{-2}) .
\]
Apply Lemma~\ref{restriction} with $R=\sqrt V$, $H=2-\ee$ and
$\eta=\ee$. Its small coefficient condition is
$\max |u_p|=o(1)$. For every real polynomial $Q$ of degree at
most $(2-\ee)V$ in this block we obtain, for some $\kappa_1>0$,
\[
 \int_{\mathcal E}|Q|\dd\mu_0
   \le e^{-\kappa_1 V}\int_{\mathcal E^c}|Q|\dd\mu_0 .
\]
The constant polynomial gives $\mu_0(\mathcal E)\le e^{-\kappa_1 V}$.

On the restrictions of these polynomials to $\mathcal E^c$
consider the functional $Q\mapsto\int_{\mathcal E}Q\dd\mu_0$.
It is well defined, with operator norm on $L^1$ at most $e^{-\kappa_1 V}$.
By Hahn--Banach and $L^1$ duality it is integration against a
real function $h$ on $\mathcal E^c$ of supremum norm at most
$e^{-\kappa_1 V}$. Thus
\[
                 \dd\nu=(1+h)\One_{\mathcal E^c}\dd\mu_0
\]
is positive, has mass one, and integrates all the stated
polynomials exactly. This construction may be made on the
resonator coordinates alone and extended by independence.
It gives the $L^2$ bound after decreasing the exponent.
The degree of $G$ in these coordinates is at most four, proving
the first line of \eqref{tailfail}. Also by Bessel's inequality
for the orthonormal $U_n$,
\[
 \sum_n|\Delta_\nu(n)|^2\le
   \|G\|_\infty^2
   \left\|\frac{\dd\nu}{\dd\mu_0}-1\right\|_2^2 .
\]
Here $\log\|G\|_\infty\le O(T/L)=o(V)$.

Finally, $G\le0$ on $\mathcal E^c$ and the density is at most
two. The model estimates in Proposition~\ref{almostfour} give
\[
 0\le-\EE_\nu(PG)
 \le 2\EE_0\left[P\left(D+(S-\tau)^2/L^{5/2}\right)\right]=o(1).
\]
Subtract $\EE_0(PG)=1+o(1)$ and expand $P$.
Every $n\le k^{4-12/J^2}$ has $\Omega_*(n)\le4T/L=o(V)$.
This proves \eqref{tailfail}.
\end{proof}

For $b_n\ne0$ the upper bound $\Omega_*(n)\le2\sum_j m_j
=(2+o(1))V$ holds. Thus the whole discrepancy in
\eqref{tailfail} can occur within
\[
        (2-\ee)V-4<\Omega_*(n)\le(2+o(1))V .
\]
Since $L<\log p\le L(1+J^{-2})$ on \eqref{narrowprime}, this
is an arbitrarily small fixed relative portion of the nominal
log length.

We can quantify the precision of this example directly on
the ordinary traces. For every fixed $\eta>0$, choosing $\ee$
sufficiently small in Proposition~\ref{enddegrees} gives
\[
 \exp\{-(2\log2+\eta)V\}
 \le\sum_{\substack{a_m\ne0\\\Omega_*(m)>(2-\ee)V}}
                |\EE_\nu U_m|^2
 \le e^{-\kappa V}.
\]
The upper bound follows from the density estimate by
orthogonality. For the lower bound expand $PG$ itself.
The terms below or at the cutoff have zero discrepancy, so
the indicated coefficients pair with the traces to give
$-1+o(1)$. Their squared norm is at most
$\exp\{(2\log2+\eta/2)V\}$ by the layer estimate following
\eqref{layerbounds} and continuity of $I$ at $1$.
Cauchy--Schwarz proves the claim.

The constructed law satisfies the Hecke
relations pointwise and the stated trace identities. It is not
an automorphic family. To establish \eqref{negonly} by this
route one needs arithmetic information beyond these identities
and positivity.

\lead{What the new mean square leaves open}
The same law $\nu$ satisfies the analogues of
\eqref{sharpenergy} and \eqref{topdirect} with multiplier $G$,
with $\EE_\nu$ in place of the harmonic average. Indeed the
only moments used in those two proofs have degree $O(M)$
on each copy of the resonator coordinates. Since $M=o(V)$
they agree exactly with the model moments under $\nu$, and
$\|G\|_\infty\le e^{O(M)}$ on the entire model space.
Nevertheless \eqref{tailfail} holds. Thus these two estimates
by themselves cannot establish \eqref{negonly}.

There is a quantitative reason for the loss in summing the
square-free terms. At degree $2m$ alone, the number of square-free
indices with $b_n\ne0$ is
\[
 \prod_j\binom{\#\{p\in j\}}{2m_j}
       =\exp\{(c^2/2+o(1))T\}.
\]
In fact every bin must supply $2m_j$ distinct primes. All splits
between the two copies have the same sign, and
$\log(\#\{p\in j\}/(2m_j))=z_j+O_c(J)$.
The two elementary binomial bounds thus give logarithm
$2\sum_jm_jz_j+O_c(JV)=(c^2/2+o(1))T$.
Cauchy--Schwarz on these indices costs $k^{c^2/4+o(1)}$,
whereas the square root of \eqref{sharpenergy} gives only
$k^{-(1+o(1))/J^2}$ there. This calculation concerns one
layer. It does not assert that the discrepancy in
\eqref{tailfail} is concentrated on that layer.

\subsection{The signed sum on the highest square-free layer}\label{osclaw}

Here we isolate just the square-free indices of degree $2m$.
Use the range \eqref{narrowprime} and the center and multiplier
of \eqref{shortmult}. Write $x_p=U_p$ for the real coordinates and put
\[
 Q=\sum_{\substack{\Omega(n)=2m\\ n\ \text{square-free}}} b_n U_n .
\]
The next result concerns this single sum. Its conclusion about
the full test differs from \eqref{tailfail}.

\begin{prop}\label{toplaw}
For each sign there is a probability law $\nu_\pm$ with
\[
 \begin{gathered}
 \EE_{\nu_\pm}(QG)=\pm1,\qquad
 \EE_{\nu_\pm}(PG)=1+o(1),\\
 \left\|\frac{\dd\nu_\pm}{\dd\mu_0}-1\right\|_\infty
              =\exp\{-(\log 2+o(1))V\}.
 \end{gathered}
\]
The exponent $\log 2$ is optimal for a discrepancy of one in
$QG$. Moreover $\EE_{\nu_\pm}U_n=\EE_0U_n$ whenever at most
$2V/5$ primes of \eqref{narrowprime} occur in $n$ to odd order,
with no restriction on the even exponents.
\end{prop}

\begin{proof}
All sums and products over primes in this proof, unless indicated, are
over \eqref{narrowprime}. The other coordinates remain independent
with their original laws. We first prove
\begin{equation}\label{topcos}
 \log\left|\EE_0\left[QG\cos\left(\sqrt2\sum_p u_px_p\right)\right]\right|
     =(\log2+o(1))V,\quad \log\|QG\|_2\le(\log2+o(1))V.
\end{equation}
Each index in $Q$ uses $2m_j$ distinct primes in bin $j$, with
\[
 b_n=\frac{\prod_j\binom{2m_j}{m_j}}{\prod_p(1+u_p^2)}
                  \prod_{p\mid n}u_p .
\]
For $r=2m_j$ the sum of $\prod_{p\in A}u_p^2$ over $r$-element
subsets of bin $j$ is $V_j^r e^{o(V_j)}/r!$ uniformly. Indeed
in the ordered sum the available weight at each step lies between
$V_j-r\max_p u_p^2$ and $V_j$. Thus orthogonality and Stirling's
formula give $\log\|Q\|_2=(\log2+o(1))V$. Since
$\log(1+\|G\|_\infty)=O(M)=o(V)$ this proves the upper bound.

Use the characteristic function $E=\exp(i\sqrt2\sum_p u_px_p)$
to compute the cosine integral. We have
$\EE_0 E=\exp(-V+o(V))$, and
\[
 \frac{\EE_0(U_n E)}{\EE_0 E}
      =\prod_{p\mid n} i\sqrt2 u_p(1+O(u_p^2)).
\]
All terms $b_n\EE_0(U_n E)$ have real sign $(-1)^m$. The same
subset estimate now gives
\[
 \log|\EE_0(QE)|
 =-2V+m\log2+\sum_j\log\frac{V_j^{2m_j}}{(m_j!)^2}
       +o(V)=(\log2+o(1))V .
\]

For the insertion of $G$ abbreviate the product functional
$\EE_0(U_n E\,\cdot)/\EE_0(U_n E)$ by $B_n$.
At $p\nmid n$ its first moment is $i\sqrt2u_p+O(|u_p|^3)$,
and at $p\mid n$ it is $(i\sqrt2u_p)^{-1}+O(|u_p|)$.
These identities follow by Taylor expansion and symmetry.
The moments through order four are bounded at $p\nmid n$ and
$O(1/|u_p|)$ at $p\mid n$. Put $u_p=A/(\sqrt p\,z_p)$
and write $z_j$ for the upper bin endpoints. Uniformly in the indices of $Q$,
\[
 \sum_{p\mid n}\frac1{u_p\sqrt p}
 =\frac1A\sum_j 2m_j(z_j+O(1))
 =(2+o(1))\sum_p\frac{u_p}{\sqrt p},
\]
since $\sum_p u_p/\sqrt p=A^{-1}\sum_p z_pu_p^2$ and
$z_j\ge J^2$. The smoothing weights are $1+o(1)$ here, so
the two first-moment terms cancel to give $B_n(S)=o(|\tau|)$.
Also
\[
 |B_n(S^2)-B_n(S)^2|\ll L+\sum_{p\mid n}\frac1{p u_p^2}
 \ll L,
\]
since $m_jz_j^2/A^2\ll1/L$ and the outside primes contribute
$O(L)$. For $l=1,2$, both $|B_n(S_{j,l})|$ and
$|B_n(S_{j,l}^2)-B_n(S_{j,l})^2|$ are $O(V_j+m_j)$ by the
local moment bounds and factorization. Thus $B_n(D)\ll J^4L$,
giving $B_n(G)=-(1+o(1))\tau^2/L^{5/2}$ uniformly. Taking real
parts proves \eqref{topcos}.

\lead{Matching the signs of low degree}
Condition on all $|x_p|$. The signs are independent uniform signs.
On the event
\[
 \mathcal A=\left\{\sum_p u_p^2x_p^2\ge(1-1/J)V\right\}
\]
the projection of $\Re E$ onto sign monomials of degree at most
$2V/5$ has conditional squared norm at most
\[
 \exp\left\{-\left(\frac85-\frac25\log5+o(1)\right)V\right\}.
\]
Indeed for $E$ this squared norm is the lower tail at $2V/5$
of a sum of independent Bernoulli variables with parameters
$\sin^2(\sqrt2u_p|x_p|)$, by expansion into sines and cosines.
Writing $N$ for the Bernoulli sum, $\EE N\ge(2-o(1))V$.
Use $\Pr(N\le 2V/5)\le 5^{2V/5}\EE(5^{-N})$
and $\EE(5^{-N})\le e^{-4\EE N/5}$. Taking the real part only
decreases the norm.

For a real polynomial $R$ of degree $d$ in independent signs,
the conditional norms satisfy $\|R\|_2\le3^d\|R\|_1$.
Indeed $\EE(a+b\sigma)^4\le(a^2+3b^2)^2$ for a uniform sign
$\sigma$. Induction and the triangle inequality in $L^2$
give $\|R\|_4\le3^{d/2}\|R\|_2$, and interpolation gives the
claim. Consequently, for some $\kappa>0$ and every such $R$
of degree at most $2V/5$ with integrable coefficients depending
on the absolute values,
\[
 \left|\EE_0(\One_{\mathcal A}\Re E\,R)\right|
       \le e^{-\kappa V}\EE_0|R|,
 \qquad
 \frac45-\frac15\log5-\frac25\log3>0 .
\]
Here we applied Cauchy--Schwarz conditionally and then integrated.
Hahn--Banach and real $L^1$ duality give a real $h$ with
$\|h\|_\infty\le e^{-\kappa V}$ such that
$H=\One_{\mathcal A}\Re E-h$ integrates to zero against all
these $R$. By parity this includes all the stated Hecke monomials.

Finally, the bounded independent summands give
$\mu_0(\mathcal A^c)\le\exp(-c_0 V/(J^2\max u_p^2))$
by Hoeffding's inequality. Hence
$\|H-\Re E\|_2\le2e^{-\kappa V}$ for large $k$.
By \eqref{topcos}, $|\EE_0(QGH)|=\exp\{(\log2+o(1))V\}$.
Take the two densities $1\pm H/\EE_0(QGH)$. These are positive
with mean one, and $\EE_0(QG)=0$ by degree. The stated exponent
cannot be increased by the norm bound in \eqref{topcos}.
Finally $\EE_0|PG|\le\EE_0 P+\EE_0[P(1-G)]=1+o(1)$ by
Section~\ref{fourthrange}, proving the assertion for $PG$.
\end{proof}

Thus a discrepancy of either sign on this exact layer can
be compensated by the other layers even when every trace of
index at most any fixed power of $k$ is unchanged. The examples
are probability laws on the model coordinates only.

\lead{Sharpness with four powers of the weight}
The exponent $2$ in \eqref{signedfull} at the top degree is best
possible if one uses only short trace identities, positivity and
the local bounds. In fact, take $Q$ as above and let $N$ denote
its number of terms. There is a probability law $\nu$ matching
every $\EE_0U_n$ for $n\le k^4$ and satisfying
\begin{equation}\label{matchfour}
 \EE_\nu(QG)=-\sqrt N\,\exp\left\{-(2+o(1))T/J^2\right\}.
\end{equation}
The law even preserves the joint distribution of all $|x_p|$.

To prove this, work on the signs in the resonator and put
$d=\lfloor4M\rfloor$. The number of sign monomials of degree
at most $d$ is
\[
 B=\sum_{j\le d}\binom{\#\{p\ \text{in \eqref{narrowprime}}\}}j
    =\exp\{(4+o(1))T/J^2\}
\]
by the prime number theorem and the elementary binomial bounds.
For any sign polynomial $R$ of degree at most $d$, evaluate
at the vector $\boldsymbol{-}$ of all negative signs. The
orthonormal expansion and the norm inequality just proved give
\[
 |R(\boldsymbol{-})|\le\sqrt B\,\|R\|_2
                     \le 3^d\sqrt B\,\|R\|_1.
\]
Put $a=(2\cdot3^d\sqrt B)^{-1}$. Real $L^1$ duality and
Hahn--Banach give a function $h$ of the signs with
$\|h\|_\infty\le1/2$ representing $R\mapsto aR(\boldsymbol{-})$.
Add mass $a$ at $\boldsymbol{-}$ to the measure of density
$1-h$ relative to uniform signs. The resulting probability
law has the required sign moments. Take the absolute values and
all outside coordinates independently with their original laws.
Parity gives exact agreement whenever at most $d$ resonator primes
occur to odd order, in particular for $n\le k^4$.

The bounded-density part contributes at most
$\exp\{(\log2+o(1))V\}$ to $|\EE_\nu(QG)|$ by \eqref{topcos}.
On the negative sign vector each summand of $Q$ is nonnegative
and has mean $b_n(\EE_0|x_p|)^{2m}$ over the magnitudes.
Weighting by the product of magnitudes on $n$ preserves
independence and only increases their means. Under this product
measure the mean of $S$ is at most
$-c_0\sqrt{Te^{Z_0}}/L$ by the primes in the last bin, for an
absolute $c_0>0$. Its absolute value is therefore much larger
than $|\tau|+L^{5/4}$. Since $D\ge0$, the mean of $G$ is at most
$-1$ for large $k$, and $|G|\le e^{O(M)}$ everywhere.
Using $b_n=N^{-1/2}e^{O(V)}$ from the proof of
Proposition~\ref{blocksprop}, the contribution of the added mass is
$-a\sqrt N\,e^{O(V)}$. This proves \eqref{matchfour}, since
$V=o(T/J^2)$ and $\log N\sim c^2T/2$.

This example concerns the unmodified multiplier $G$.
The restriction on the prime sums in Section~\ref{cutdegrees}
excludes the source of the large contribution in this argument.
Indeed on the negative sign vector,
$S_{j,1}\ge S_{j,2}/(2\max_p|u_p|)$.
If the second restriction in \eqref{clipcondition} holds, then
$\sum_j S_{j,1}^2/V_j\gg V/\max_p|u_p|^2$, contradicting the first.

\lead{The middle degrees of the modified test}
The change of polynomial in Section~\ref{topremove} is important
in interpreting \eqref{radend}. With the same lower prime cutoff
$bJ^2$, the ordinary square by itself has maximum degree
$(2+o(1))V$. The modified square has maximum degree
$(2b+o(1))V$. The upper estimate for the latter gives
cancellation on complete layers, including their square-free
parts. It does not shorten the original square at this same
cutoff.

In fact for the modified test there is a model law $\nu$ for
which \eqref{radend} holds with $\EE_\nu$ in place of the
harmonic average and yet
\begin{equation}\label{middlefail}
                 \sum_{d_0<d<d_1}\EE_\nu(H P^*_d)=-1+o(1).
\end{equation}
To see this, repeat Proposition~\ref{enddegrees} on the range of
\eqref{newprimebudget}, with any fixed $0<\ee<1$. The assumptions
of Lemma~\ref{restriction} are unchanged, since $\max |u_p|=o(1)$
and $V\to\infty$. We obtain a density bounded by two, supported
on $D\ge1$, matching all moments through degree $(2-\ee)V$ in
the resonator primes. On this support $G\le H\le0$, and hence
\[
 0\le-\EE_\nu(P^*H)\le 2\EE_0(P^*(1-G))=o(1)
\]
by the model calculation for \eqref{radsize}.
The short estimate of Lemma~\ref{clipshort} holds since all
moments used there have degree $O(M)=o(V)$. In particular,
the Cauchy--Schwarz bound for the part removed by the indicator
requires no exact moment identity for $H$ itself. The high
estimate follows from the pointwise calculation
\eqref{radcircle}. Subtracting both ends proves
\eqref{middlefail}, also for the all-square-free version in
Corollary~\ref{squareonly}.

The same conclusion holds for the interval in
\eqref{raisedmiddle} with the grouped polynomial. For clarity,
the model mass of the complement of \eqref{raisedclip} is
$O(e^{-c_1 V})$ for the first two restrictions by the
exponential moment bound, and $O(e^{-c_2 MJ^2})$ for the fine
bin exceptions. The density is at most two. The model squared
norm of the sum of the layers through $d_*$ is at most
$\exp\{O(MJ)\}$ by the coefficient estimate in
Lemma~\ref{clipshort}, weighting the squared coefficients
by $(M/V)^{\Omega(n)}$. Hence Cauchy--Schwarz removes the
indicator at cost $o(1)$. Matching the low moments gives
$1+o(1)$ for the short sum, and the upper tail is unchanged.
On the support of $\nu$ the full sum is $o(1)$ by the same
positivity argument. Thus the middle sum is again $-1+o(1)$.
Both tests need information specific to the arithmetic family.

\clearpage
\subsection{The cost of removing the tail at the
\texorpdfstring{$\sqrt{\log_3 k}$}{sqrt(log3 k)} scale}\label{lengthlaw}

For $S$ as in \eqref{shortmult} put
\[
 \mathcal E=\{|S|\ge c\Phi\},\qquad
 P=\mu_0(\mathcal E),\qquad
 V(\nu)=\|\nu-\mu_0\|_{\rm TV}=\sup_E|\nu(E)-\mu_0(E)|.
\]
Deleting $\mathcal E$ costs at least $P$ in total variation.
We determine the additional cost of preserving the short traces.
For fixed $c>0$ and $0<\ee<c^2/2$ call a probability law $\nu$ on
the model coordinates admissible if
\[
 \nu(\mathcal E)=0,\qquad \EE_\nu U_n=\One_{n=1}
 \quad(n\le N),\qquad N=k^{(c^2/2-\ee)J}.
\]

For $w\ge1$ define the following infima over admissible laws.
\[
 R(w)=\inf_{\nu\le(1+e^{-w})\mu_0}\frac{V(\nu)}P,\qquad
 \eta_k=\inf\{\eta\ge0:\ \nu\le(1+\eta)\mu_0
                     \text{ for some admissible }\nu\}.
\]
We call $w$ feasible when the class defining $R(w)$ is nonempty
and set $R(w)=\infty$ otherwise. Recall $T=\log k$, $L=\log_2 k$,
$J=\log_3 k$ and $\Phi^2=TJ/L$. Put $\lambda=\Phi/L$ and $\rho=L\lambda^2$.

\begin{prop}\label{simultaneous}
For $1\le w\le T/(L^5J)$ we have
\begin{equation}\label{matchlength}
 \boxed{\begin{aligned}
 \inf_\nu\left(\frac{V(\nu)}P-1\right)
 &\asymp_{c,\ee}\frac{(\log_2 k)^5\log_3 k}{\log k},\\
 R(w)-1 &\asymp_{c,\ee}w\,\frac{(\log_2 k)^5\log_3 k}{\log k}.
 \end{aligned}}
\end{equation}
More generally all $1\le w\le\lambda^2$ are feasible, and uniformly there
\[
 \log R(w)\asymp_{c,\ee}\min\{Z_w,\sqrt{Z_w}\},\qquad
 Z_w=\frac{wL^5J}{T}=(LJ)^2\frac{w}{\lambda^2}.
\]
For every feasible $w\ge\lambda^2$ we have
\[
 \log\left(1+\frac{\log R(w)}{LJ}\right)
      \asymp_{c,\ee} w/\lambda^2 .
\]
The largest feasible $w$ is
\[
 \boxed{\displaystyle
 -\log\eta_k=\left(\frac{(c-\sqrt{c^2-2\ee})^2}{2}+o(1)\right)
           \frac{\log k\,\log_3 k}{(\log_2 k)^2}.}
\]

For every admissible $\nu\le2\mu_0$, replacing the harmonic
average by $\EE_\nu$ in \eqref{ordinarysquare}, \eqref{clipheight},
\eqref{sharpwindowopen} and \eqref{ordinarythin} gives $-1+o(1)$
on all four left sides. For $1\le w\le\lambda^2$ the upper estimates
hold for a law matching through $N_+=k^{(c^2/2-\ee/2)J}$.
For any admissible $\nu\le2\mu_0$ matching through $Nk$,
the individual pairings in \eqref{ordinarythin} vanish for
$k^{2-J^{-1/4}}<n\le N$. In particular,
\begin{equation}\label{lastlength}
 \boxed{\displaystyle
 \sum_{n>k^{(c^2/2-\ee)J}}
 \bigl(b_n\EE_\nu(U_nG')+q_n\EE_\nu(U_nZG')\bigr)=-1+o(1).}
\end{equation}
All nonzero terms here have $n\le k^{(c^2/2+o(1))J}$.
\end{prop}

Thus an admissible law with density at most $1+e^{-w}$ and
$V(\nu)\sim P$ exists precisely when $w=o(T/(L^5J))$.
Indeed $R$ is nondecreasing and $T/(L^5J)=\lambda^2/(LJ)^2$.
Taking $w=L$ gives a single law with
\[
 0\le\frac{\dd\nu}{\dd\mu_0}\le1+\frac1{\log k},\qquad
 V(\nu)=P\left(1+O_{c,\ee}\left(
 \frac{(\log_2 k)^6\log_3 k}{\log k}\right)\right).
\]
If we require only $\dd\nu/\dd\mu_0\le1+o(1)$, the ratio of the
excess $V(\nu)/P-1$ to $L^5J/T$ must tend to infinity, but it may
do so arbitrarily slowly. Indeed the second lower bound in \eqref{matchlength}
then applies eventually for every fixed $w$, and for the upper bound
we may let $w$ tend to infinity as slowly as desired.

On the largest primes the length constraint permits only low
degrees. In Section~\ref{tvupper} we exploit this by interpolating
along lines. For the converse, Section~\ref{tvlower} uses nested
prime ranges to localize a polynomial near the endpoints without
exceeding $N$. Section~\ref{densitylimit} determines the minimal
density excess when the distance is unrestricted.

\lead{The probability removed}
Write $b_p=q(p)/\sqrt p$ for $p\le x=k^{1/L}$ and put
\[
 b=\sum_{T<p\le x}b_p^2,\qquad \Psi(t)=\log\EE_0e^{tS}.
\]
We shall use the two estimates
\begin{equation}\label{tailmgf}
 \log P=-\frac{c^2\Phi^2}{2b}+O_c(\rho J/L^2)
        =\Psi(c\Phi/b)-\frac{c^2\Phi^2}{b}+o(\lambda^2).
\end{equation}
By partial summation and Mertens' estimate
\cite[Theorem~1.1]{Lichtman},
\[
 b=L-2J+\int_0^1\frac{e^{-2v}(1-v)^2-1}{v}\dd v+O(1/L).
\]
The numerator has bounded variation and is $O(v)$ at zero.
The error from Mertens' estimate is $O(1/\log T)$, and
extending the integral down to zero costs $O(\log T/\log x)$.
Consequently every law realizing the upper bound in
the second line of \eqref{matchlength} satisfies
\[
 \boxed{\displaystyle
 -\log V(\nu)
 =\frac{c^2}{2}\frac{\log k\,\log_3 k}{(\log_2 k)^2}
 \left(1+\frac{2\log_3 k}{\log_2 k}
          +O_{c,\ee}\left(\frac1{\log_2 k}\right)\right).}
\]

To prove \eqref{tailmgf}, write $S_{>T}=\sum_{T<p\le x}b_p U_p$.
Uniformly for $0\le t\le2c\lambda$, symmetry and Taylor expansion give
\[
 \log\EE_0e^{tS_{>T}}=\tfrac12bt^2+O(t^4/(TL)),\qquad
 \frac{\dd}{\dd t}\log\EE_0e^{tS_{>T}}=bt+O(t^3/(TL)),
\]
since $t/\sqrt T=o(1)$ and $\sum_{p>T}p^{-2}\ll1/(TL)$.
For $t_0=c\Phi/b$, the primes $p\le t_0^2$ contribute
$\ll t_0\sum_{p\le t_0^2}p^{-1/2}\ll t_0^2/L$ to $\Psi(t_0)$.
Those with $t_0^2<p\le T$ contribute
$\ll t_0^2\sum_{t_0^2<p\le T}1/p\ll t_0^2 J/L$, since
$\log t_0^2=L-3J+\log J+O_c(1)$. Hence
\[
 \log P\le\log 2+\Psi(t_0)-t_0c\Phi
          =-c^2\Phi^2/(2b)+O_c(\rho J/L^2).
\]
For the reverse bound put $\Delta=L^{-2}$. The smaller primes
have nonnegative log moment derivatives for $t\ge0$, so
$\Psi'(0)=0$ and $\Psi'(2c\lambda)>(c+\Delta)\Phi$.
Choose $t$ in this interval with $\Psi'(t)=(c+\Delta)\Phi$.
Under the tilt $e^{tS-\Psi(t)}$ the coordinates remain independent
and $\Psi''(t)\le4\sum_{p\le x}1/p\ll L$. Since $L=o(\Delta^2\Phi^2)$,
the interval $c\Phi<S<(c+2\Delta)\Phi$ has tilted probability $1-o(1)$.
Reversing the tilt and using symmetry for $p\le T$ gives
\[
 \log P\ge \Psi(t)-tc\Phi-2t\Delta\Phi+o(1)
 \ge-\frac{c^2\Phi^2}{2b}-O_c(\rho/L^2),
\]
by completing the square in $bt^2/2-tc\Phi$.
This proves \eqref{tailmgf}, since $\rho J/L^2=o(\lambda^2)$.

\subsection{Preserving the traces by interpolation}\label{tvupper}
We prove the upper bounds for $R(w)$.
At $w=1$ they also give the unrestricted upper bound in \eqref{matchlength}. Work on a finite product
containing all primes in the tests and all primes up to $N_+$.
Unused coordinates keep their original laws. All implied constants
in the proof may depend on $c,\ee$.

\lead{Removing a set while preserving moments}
Let $\mu$ be the product law on a block of primes. Suppose that
every real Hecke polynomial $R$ on that block of length at most
$N_+$ satisfies
\[
 \int_E |R|\dd\mu\le\eta\int|R|\dd\mu,\qquad \eta<1/2 .
\]
Since the right side is at most
$\eta(1-\eta)^{-1}\int_{E^c}|R|\dd\mu$, the functional
$R|_{E^c}\mapsto\int_E R\dd\mu$ is well defined on the restricted
span and has norm at most $\eta/(1-\eta)$ in $L^1(E^c,\mu)$.
Hahn--Banach and $L^1$ duality give a real function $h$ on $E^c$
with $\|h\|_\infty\le\eta/(1-\eta)$ and
$\int_{E^c}Rh\dd\mu=\int_E R\dd\mu$.
Thus $(1+h)\One_{E^c}$ is nonnegative and preserves every integral
in the span. Taking $R=1$ gives mass one. The distance from $\mu$
is $\int_{E^c}\max(h,0)\dd\mu\le2\eta$.

\lead{Choosing the prime cutoff}
Take $1\le w\le\kappa\rho$ for a sufficiently small fixed $\kappa>0$.
Write $S=X+Y$ with $X$ on $p\le y$, $Y$ on $y<p\le x$, where
\[
 s_*=\max(1,w/\lambda^2),\qquad y=x^{\exp(-B_1s_*)}.
\]
We choose a large constant $H$ in the interpolation below, then
$B_1$ large in terms of $H,c,\ee$, then $\kappa$ sufficiently small.
Take $B_1\kappa<1/10$, so $\log y\ge T^{9/10}/L$ for large $k$.
The squared weights and the allowed degree on the upper block satisfy
\[
 B=\sum_{y<p\le x}b_p^2=B_1s_*+O(1),\qquad
 D=\left\lfloor\frac{\log N_+}{\log y}\right\rfloor
       \asymp LJ\exp(B_1s_*)\le T^{1/5}.
\]
The first estimate follows by partial summation, since
$\int_0^1|e^{-2v}(1-v)^2-1|\dd v/v<\infty$.
Write $\mu_X,\mu$ for the two product laws.

\lead{The lower primes}
Fix $\sqrt{c^2-\ee}<\beta<c$ and take $\kappa$ small enough that
$c_0=c(1-B/(8L))\ge(c+\beta)/2$. We first construct a law
$\nu_X$ matching through $N_+$ on the lower block, with
\begin{equation}\label{tvlow}
 |X|<c_0\Phi\quad\text{almost surely},\qquad
 \nu_X\le(1+e^{-b_0\rho})\mu_X,\qquad
 \|\nu_X-\mu_X\|_{\rm TV}=o(P/T)
\end{equation}
for some fixed $b_0>0$ independent of any further decrease in $\kappa$.
Split $X=X_1+X_2$ at $\exp(L^5)$, keeping the original
coefficients $b_p$. On the first of these two blocks we
remove $|X_1|\ge\beta\Phi$ at cost $e^{-\Omega(\rho\sqrt L)}$.

Here we need a stronger saving than in \eqref{signedlimitineq}
on this shorter prime range. The primes $p\le T$ contribute
$O(\sqrt T/L)=o(\Phi)$ uniformly. For
$A<(\log p)/L\le L^4$ take dyadic intervals $(v,2v]$
starting at a sufficiently large fixed $A$, truncating the last one.
The degree of $R$ in such a block is at most
$(c^2-\ee)\Phi^2/(2v)$ by the definition of $N_+$, and the sum
of squared weights is $O(1)$. Put $\alpha=1/16$.
By \eqref{weaknorm}, Cauchy--Schwarz and Hoeffding's inequality,
the relative $|R|$-mass where the absolute block sum exceeds
$\Phi v^{-\alpha}$ is
\[
 \ll\exp\left\{\Phi^2\left(\frac{(c^2-\ee)\log25}{2v}
                        -\frac{\kappa_1}{v^{2\alpha}}\right)\right\}
 \le \exp(-\kappa_2\rho\sqrt L)
\]
for positive constants $\kappa_1,\kappa_2$, since
$v^{2\alpha}\le\sqrt L$. There are $O(J)$ blocks, and the
thresholds sum to $O(A^{-\alpha}\Phi)$.

For $1<(\log p)/L\le A$ use the fixed mesh and the quantities
$B_j,w_j,Y_j,Z_j$ from the proof of \eqref{signedlimitineq}.
The weighted degree is at most $(c^2-\ee)\Phi^2/2$.
Since $\beta^2>c^2-\ee$, we may choose $A$ large and then the mesh
fine enough that, on $|X_1|\ge\beta\Phi$ outside the preceding exceptions,
\[
 \sum_jw_jY_j^2\ge
 \frac{|\sum_j\sqrt{B_j}Y_j|^2}{\sum_jB_j/w_j}
 \ge(c^2-\ee+\delta_0)\Phi^2
\]
for some fixed $\delta_0>0$. Indeed $\sum_jB_j/w_j$ can be
made arbitrarily close to $1-1/A$ for large $k$.
As before, the events $|Y_j|>C\Phi$ and $|Z_j-1|>\delta$ have
total relative $|R|$-mass $e^{-\Omega(\Phi^2)}$ for $C$ large
and every fixed $\delta>0$. Lemma~\ref{restriction} applies
to the remaining set with $\delta$ sufficiently small.
Thus we may take $|X_1|<\beta\Phi$ almost surely, preserving the
specified traces with both distance and density excess at most
$e^{-\Omega(\rho\sqrt L)}$.

\lead{The intermediate primes}
The degree in the primes of $X_2$ is at most
$d=\lfloor\log N_+/L^5\rfloor\ll\rho/L^3$.
For any polynomial $R$ of total degree at most $d$, apply
\eqref{weaknorm} to $R^{2^i}$ for $0\le i<j$ and take $2^i$-th roots.
H\"older's inequality then gives, for any event $E$ on this block,
\begin{equation}\label{tvholder}
 \|R\|_{2^j}\le25^{jd}\|R\|_1,\qquad
 \int_E|R|\dd\mu_{X_2}\le
 25^{jd}\mu_{X_2}(E)^{1-2^{-j}}\|R\|_1 ,
\end{equation}
where $\mu_{X_2}$ is the original law of the block.
Here and below this estimate uses only the total degree.

Given the first block, put
$a=c_0-\Delta\lceil|X_1|/(\Delta\Phi)\rceil$, where $\Delta=L^{-2}$.
Then $a\ge(c-\beta)/2-\Delta$ and $a$ takes only finitely many
values. Remove $E=\{|X_2|\ge a\Phi\}$ by the extension above with
$L^3\le2^j<2L^3$. The factor in \eqref{tvholder} is
$e^{-\Omega(\rho)}$ by Hoeffding's inequality, since
$\sum_{p\le y}b_p^2\ll L$ and $jd\ll\rho J/L^3$.
Both the conditional distance and the density excess are at most
twice this factor. This gives the first two assertions of
\eqref{tvlow}. Take $\kappa<b_0/2$ from now on.
Each conditional law has the required moments, so
integrating first over the intermediate primes preserves mixed
traces through $N_+$.

To average the distances, use $t=c_0\Phi/(b-B)$ for all $a$.
By symmetry $\mu_{X_2}(E)\le2e^{-ta\Phi}\EE_0e^{tX_2}$, with
$\EE_0e^{tX_2}\ge1$. The loss from the power $1-2^{-j}$ in
\eqref{tvholder} is at most $2^{-j}tc_0\Phi\ll\rho/L^3$
in the logarithm, and rounding costs $t\Delta\Phi\ll\rho/L^2$.
Using the first-block density bound and
$\EE_0e^{t|X_1|}\le2\EE_0e^{tX_1}$, we obtain
\[
 \|\nu_X-\mu_X\|_{\rm TV}
 \le e^{-\Omega(\rho\sqrt L)}
 +\exp\{\log\EE_0e^{tX}-tc_0\Phi+O(\rho/L^2)\}.
\]
Here $b-B\asymp L$, so $t=O_c(\lambda)$ uniformly.
The expansion used for \eqref{tailmgf} gives
$-c_0^2\Phi^2/(2(b-B))+O(\rho J/L^2)$ for the last exponent.
Since
\[
 \frac{c_0^2}{b-B}-\frac{c^2}b
   =\frac{c^2B(1-b/(4L)+bB/(64L^2))}{b(b-B)}
       \gg_c\frac{B}{L^2},\qquad \lambda^2\gg L^2,
\]
the saving in the exponent is $\gg_c B\lambda^2$, which absorbs
both the $o(\lambda^2)$ error in \eqref{tailmgf} and $\log T$.
This proves \eqref{tvlow}.

\lead{The two conditional tails}
Put $u=cB\lambda/16$. For each $k,w$ choose $0<\delta<u$ so small that
$\mu_0(|S|\ge c\Phi-\delta)\le (1+1/T)P$, possible by continuity.
For each $\sigma=\pm1$, round $c\Phi-\sigma X$ down to the
nearest multiple $a_\sigma$ of $\delta$. Thus $u\le a_\sigma\le2c\Phi$. Write
$A=\bigcup_{\sigma}\{\sigma Y\ge a_\sigma\}$ and $p_A=\mu(A)$.

Uniformly in the thresholds,
\[
 e^{-O_c(\Phi^2)}\le p_A\le 2e^{-\Omega_c(B\lambda^2)}\le e^{-4w}.
\]
For the upper bound use Hoeffding's inequality and take $B_1$ large. Under the tilt
proportional to $e^{tY}$ with $t=3c\Phi/B$ the mean of
$Y$ is $Bt+O(t^3/y)$ by Taylor expansion and the variance is at most
$4B$. Thus $2c\Phi<Y<4c\Phi$ has tilted probability $1-o(1)$, giving
the lower bound on undoing the tilt.

\lead{Moving the mass inside the interval}
For the high coordinates $z=(z_p)$ set $Z=B^{-1}\sum b_p^2z_p^2$.
On the side $\sigma Y\ge a_\sigma$ take
\[
 z_p(s)=z_p-\frac{\sigma s b_p}{3B}(4-z_p^2),\qquad
 \sigma Y(z(s))=\sigma Y(z)-s(4-Z)/3 .
\]
For $0\le s\le\eta u$ and $\eta>0$ sufficiently small and fixed
each coordinate map is an increasing bijection since
$s\max_{y<p\le x}b_p/B=o(1)$. Its product Jacobian relative to $\mu$ satisfies
\[
 \log\mathcal J_s=\sigma sY/B+O(s^2/B)\ge b_1s\lambda
\]
for a constant $b_1>0$ depending only on $c$, since $u/B=c\lambda/16$. Indeed for $z'=z+\alpha(4-z^2)/3$ the
one-coordinate factor is
$(1-2\alpha z/3)\sqrt{1-2\alpha z/3-\alpha^2(4-z^2)/9}$,
whose logarithm is $-\alpha z+O(\alpha^2)$ uniformly.
The image of the restricted measure has density at most $e^{-b_1s\lambda}$.
For $0<v\le\eta u$ the shift $s=v/4$ sends $\{\sigma Y\ge a_\sigma+v/2\}$
into $\{\sigma Y\ge a_\sigma\}$, since $0\le(4-Z)/3\le4/3$. Hence
\begin{equation}\label{tvtails}
 \sum_{\sigma}\mu(\sigma Y\ge a_\sigma+v/2)\le e^{-b_1v\lambda/4}p_A .
\end{equation}
Also $\mu(|Z-1|>1/4)\le e^{-\Omega(By)}$ by Hoeffding, since $\sum b_p^4\le B/y$.

\lead{Interpolation}
Every prime here exceeds $y$, so each test has degree at most $D$
on this block. Put $h=Hw/\lambda$ and $R_0=\lceil L^3/(Hw)\rceil$.
Since $R_0h\le(L^3+Hw)/\lambda$ and $B\asymp B_1 s_*$,
we have $R_0h\le\eta u/2$ by the choice of $B_1$.
For $1\le r\le R_0$ and each sign take the strip
\[
 (r-1)h/2\le \sigma Y-a_\sigma<rh/2,\qquad |Z-1|\le1/4 .
\]
All shifts $s\in[rh,\eta u]$ send it into $A^c$, since
$11/12\le(4-Z)/3\le13/12$ and
$\sigma Y(z(s))\ge u-13\eta u/12>0$ for $\eta<1/4$.
For each polynomial $Q$ of degree at most $D$, interpolate $Q(z(s))$
at $s=0$ from the affine images $s_i$ of $\cos(i\pi/D)$ in this interval.
The polynomial in $s$ has degree at most $D$, because each $z_p(s)$
is affine in $s$. The Lagrange weights $\ell_i$ alternate in sign by their product formula,
as zero lies to the left of the nodes. More explicitly,
\[
 Q(z)=\sum_{i=0}^D\ell_i Q(z(s_i)),\qquad
 \ell_i=\prod_{\substack{0\le j\le D\\j\ne i}}\frac{s_j}{s_j-s_i}.
\]
The Chebyshev polynomial $\mathsf T_D$ of the first kind, rescaled
to this interval, takes alternating values $1,-1$ at the nodes.
Consequently
\[
 A_r:=\sum_{i=0}^D|\ell_i|
 =\mathsf T_D\left(\frac{\eta u+rh}{\eta u-rh}\right)
 =\cosh\left(2D\operatorname{arctanh}\sqrt{\frac{rh}{\eta u}}\right)
 \le\cosh(CD\sqrt{rh/u}),
\]
where $rh/(\eta u)\le1/2$. As $\sum_i\ell_i=1$, the sum of
the positive weights is exactly $(1+A_r)/2$.

Push the restricted measure on each strip forward by the shifts $s_i$
and add the resulting measures with weights $\ell_i$. The signed sum
represents the integrals of all polynomials of degree at most $D$.
Summed over both signs and all strips, its absolute density is at most
\[
 2\sum_{r=1}^{R_0} A_re^{-b_1Hrw}\le e^{-w}/4 .
\]
Indeed $D\sqrt{rh/u}\ll_c(D/\lambda)\sqrt{Hrw/B}=o(Hrw)$
uniformly as $D\le T^{1/5}$. We first fix $\eta,b_1$ in the
Jacobian bound, then take $H$ large in terms of $b_1$.

\lead{Matching the remaining integrals}
Put $U=\max(L^3,w)$. By \eqref{tvtails} with $v=R_0h$ and
the estimate for $Z$, the part $E$ of $A$ left over has mass at
most $p_A e^{-\Omega(U)}$. Indeed $R_0h\lambda\ge\max(L^3,Hw)$
and $By\gg\Phi^2+U$ with quotient tending to infinity.
Take $T^2\le 2^j<2T^2$. By \eqref{tvholder} with $d=D$,
\[
 \int_E |Q|\dd\mu\le25^{jD}\mu(E)^{1-2^{-j}}\|Q\|_1
                   \le e^{-\Omega(U)}p_A\|Q\|_1 .
\]
Here $p_A^{-2^{-j}}\le\exp(O_c(\Phi^2/T^2))=1+o(1)$ and $jD=o(U)$.
Indeed $jD=O(L^2J)$ when $s_*=1$, and otherwise
$jD\ll LT^{1/5}=o(\lambda^2)$ while $w>\lambda^2$.
On $A$ itself the relative bound is $o(1)$ since $jD=o(B\lambda^2)$.
Thus the functional $Q|_{A^c}\mapsto\int_E Q\dd\mu$ has
$L^1(A^c,\mu)$ norm at most $p_A e^{-\Omega(U)}$.
Hahn--Banach and duality represent it by a real density on $A^c$
of at most this supremum norm. Add it and the signed strip densities
to $\One_{A^c}$. Since $p_A\le e^{-4w}$, the density lies in
$[0,1+e^{-w}/2]$. It has mass one and matches the prescribed moments.

\lead{The cost of interpolation}
The distance from $\mu$ equals the positive mass of the correction.
For each strip this is at most $(1+A_r)/2$ times the original mass.
Using \eqref{tvtails} at $(r-1)h$ for $r>1$ bounds the distance by
\[
 p_A\left(1+\sum_{r=1}^{R_0} (A_r-1)e^{-b_1H(r-1)w/4}+e^{-\Omega(U)}\right).
\]
Write $K_w$ for the parenthesis. For $1\le w\le L^3$ we have
$D^2R_0h/u\ll L^8J/T=o(1)$, so $A_r-1\ll D^2rh/u\ll rZ_w$.
Summing gives $K_w=1+O(Z_w)$. For $w>L^3$ there is just one
strip. Now $D\sqrt{h/u}\ll D\sqrt{w/(B\lambda^2)}$, which is
$O(\sqrt{Z_w})$ for $s_*=1$ and $O(D)$ for $s_*>1$.
Using $\log\cosh t\asymp\min(t^2,t)$ for $t\ge0$ gives
\[
 \log K_w\ll
 \begin{cases}
 \min(Z_w,\sqrt{Z_w})& (1\le w\le\lambda^2),\\
 LJ\exp(B_1w/\lambda^2)&(\lambda^2<w\le\kappa\rho).
 \end{cases}
\]

\lead{Joining the blocks}
Given the coordinates of law $\nu_X$, use the conditional density
just constructed. Only finitely many threshold pairs occur. The
rounding ensures $|S|<c\Phi$ almost surely, and \eqref{tvlow} gives
$\dd\nu/\dd\mu_0\le(1+e^{-b_0\rho})(1+e^{-w}/2)\le1+e^{-w}$
since $w\le\kappa\rho$ and $\kappa<b_0/2$.
For $n\le N_+$ factor $n=n_0n_1n_2$ according to
$p\le y$, $y<p\le x$ and $p>x$. Integrating over the last two blocks,
\[
 \EE_\nu U_n
 =\One_{n_2=1}\One_{n_1=1}\int U_{n_0}\dd\nu_X=\One_{n=1}.
\]

Extend $p_A$ by zero outside $|X|<c_0\Phi$.
Since $0\le p_A\le1$ and $A$ implies $|S|\ge c\Phi-\delta$,
\[
 \int p_A\dd\nu_X\le\int p_A\dd\mu_X+\|\nu_X-\mu_X\|_{\rm TV}
 \le(1+1/T)P+\|\nu_X-\mu_X\|_{\rm TV}.
\]
Inserting $\nu_X\otimes\mu$ on the first two blocks now gives
\[
 V(\nu)\le\|\nu_X-\mu_X\|_{\rm TV}+K_w\int p_A\dd\nu_X
              \le K_w P(1+O(1/T)).
\]
As $1/T=o(Z_w)$, this proves the required upper estimates
through $\kappa\rho$.

For any feasible $w$, let $v$ be the $\mu_0$-measure of
$\{\dd\nu/\dd\mu_0>1\}$ for an admissible law with density
at most $1+e^{-w}$. Hence $P\le V(\nu)\le\min(e^{-w}v,1-v)
\le(1+e^w)^{-1}$. In particular $w\le-\log P$. For feasible
$w>\kappa\rho$ we obtain
\[
 \log\left(1+\frac{\log R(w)}{LJ}\right)
 \le\log\left(1+\frac{-\log P}{LJ}\right)
 \ll L\ll_{c,\ee}w/\lambda^2
\]
by \eqref{tailmgf}. This finishes the upper bounds.

\lead{The two ordinary sums}
We now take any admissible law $\nu\le2\mu_0$ and return to the notation of
Sections~\ref{purelength}, \ref{gramlocal} and~\ref{twocorrect},
including $P$ for the polynomial and $V$ for the variance.
Take the primes, bins, $u_p$, $D$ and $\tau$ of Section~\ref{purelength}. Here $B=(\log J)^{1/3}$
and $V\sim c^2MJ/8$. The parameter in \eqref{radlocal} is $b=4$
for $P^*$ and $b=1+2/J$ for $P$ in Section~\ref{gramlocal}.
Use $Q$ from Section~\ref{twocorrect} with the same input cutoffs
as $P$. On $\mathcal E^c$ we have $G'\le G\le0$. Indeed
$e^{J^2/2}\ge J^4$ for large $k$, and $G>0$ would imply
$S<\tau+L^{5/4}<-c\Phi$.
Put $F=(P+ZQ)G'$ as in Proposition~\ref{ordinaryoptimal}.
Both $P^*$ and $P+ZQ$ are nonnegative. The constant terms
of $P^*$ and $P$ are at most one, since they are probabilities
of meeting the input cutoffs. The second moment estimates in
the proof of Proposition~\ref{ordinaryoptimal} give
\[
 \EE_0|ZQ|\le(\EE_0 Z^2\,\EE_0 Q^2)^{1/2}
     \le\exp\{-\Omega(V\sqrt J)+O(V)\}=o(1).
\]
Since $\EE_0(P^*G)=1+o(1)$ and $\EE_0F=1+o(1)$, the density bound
and $G',G\le1$ on the whole model give
\[
 \begin{aligned}
 0\le-\EE_\nu(P^*G)&\le2\EE_0[P^*(1-G)]=o(1),\\
 0\le-\EE_\nu F&\le2\EE_0[(P+ZQ)(1-G')]=o(1).
 \end{aligned}
\]
Let $\ell_0$ be the largest length of $G,G',ZG'$. We have
$\ell_0\le k^{O_c(B/\sqrt J)}=k^{o(1)}$. Multiplication by $U_n$
increases length by at most a factor $n$. Thus, for each
$W\in\{G,G',ZG'\}$,
\[
 \EE_\nu(U_nW)=\EE_0(U_nW)=[U_n]W\qquad(n\le N/\ell_0),
\]
where $[U_n]W$ is the coefficient of $U_n$ in $W$. Both short parts,
through $k^{2-1/J}$ in \eqref{ordinarysquare} and through
$k^{2-J^{-1/4}}$ in \eqref{ordinarythin}, lie in this range since
$N/\ell_0>k^2$ eventually. Each has mean $1+o(1)$ under $\nu$,
as all nonzero model pairings occur there by orthogonality.
Subtracting gives $-1+o(1)$ in both sums.

If the traces match through $Nk$, the same argument applies up to
$N$ since $\ell_0\le k$. This holds in particular for the construction
above since $N_+/N=k^{\ee J/2}$. The individual pairings therefore
vanish above the respective cutoffs through $N$, proving \eqref{lastlength}.
The upper endpoint follows from \eqref{sharpwindowlength}
for $b_n$ and the identical input degree bounds for $q_n$.

\lead{The two restricted sums}
For \eqref{clipheight}, $G\le H\le0$ on $\mathcal E^c$ gives
$\EE_\nu(P^*H)=o(1)$. Write $P^*_{\le\ell}$ for the sum through total degree
$\ell=\lfloor(1-1/B)M/B\rfloor$.
Each vector in this sum has weighted degree
at most $B\ell\le M=o(V)$ and hence is not large in the sense of
Proposition~\ref{byheight}. Its indices are at most $T^{B\ell}\le k$.
Since $G$ has degree at most four and $\ell\ge4$, matching
and orthogonality give
\[
 \EE_\nu(P^*_{\le\ell}G)
  =\EE_0(P^*_{\le\ell}G)=\EE_0(P^*G)=1+o(1).
\]

To pass from $G$ to $H$, we bound the discarded set directly.
By Hoeffding's inequality and the bounds on the weights in
Section~\ref{purelength},
\[
 \mu_0\bigl(|S_{j,2}-V_j|>V_j/J\text{ for some }j\bigr)
 \le 2\sum_j\exp\left(-\frac{V_j}{8J^2\max_p u_p^2}\right)
 =o(e^{-10V}),
\]
since $\min V_j\gg_c V/B^4$ and $\max u_p^2\le e^{-J^2+O(J)}$.
Also $\mu_0(|S_{j,1}|>t\sqrt{V_j})\le2e^{-t^2/8}$.
Integrating this bound and using independence across the
$O(B^2)$ bins gives
\[
 \EE_0\exp\left(\frac1{16}\sum_j S_{j,1}^2/V_j\right)
       \le e^{O(B^2)} .
\]
Thus \eqref{clipcondition} gives $\mu_0(\mathcal C^c)\le e^{-\Omega(V)}$.
The coefficient formula from \eqref{radlocal} bounds
$|b_n^*|$ by $\prod_{p\mid n}2|u_p|$ on its square-free support.
Consequently
\[
 \EE_0|P^*_{\le\ell}|^2\le\sum_{d\le\ell}\frac{(4V)^d}{d!}
       \le\exp\{O(\ell\log(eV/\ell))\}=e^{o(V)} .
\]
Since $\|G\|_\infty=e^{O(M)}=e^{o(V)}$, Cauchy--Schwarz and
$\dd\nu/\dd\mu_0\le2$ give $\EE_\nu|P^*_{\le\ell}(G-H)|=o(1)$.
The large degree vectors contribute $o(1)$ by the pointwise
bound on $\mathcal C$ used to prove \eqref{heighttail} in
Proposition~\ref{byheight}.
Subtracting both ends gives $-1+o(1)$ in \eqref{clipheight}.

Finally $H'=G$ on the set retained in \eqref{sharpwindowshort},
where $P>0$ by \eqref{localpositive}, and $H'=0$ elsewhere.
Since $ZQ\ge0$, on $\mathcal E^c$ we have
\[
                       0\le-PH'\le -(P+ZQ)G'=-F .
\]
The full mean is therefore $o(1)$. In the part through
$k^{1-1/J}$, the mean against $G$ is $\EE_0(PG)=1+o(1)$ by
matching and orthogonality. Its polynomial factor has
$L^2(\mu_0)$ norm at most $e^{2V}$ by the squared coefficient
bound in the proof of Proposition~\ref{sharpwindow}.
The quadratic deviation bound above shows that replacing
$G$ by $H'$ costs at most $2e^{2V}\|G\|_\infty\,o(e^{-5V})=o(1)$.
Subtracting the short part gives $-1+o(1)$ for the left
side of \eqref{sharpwindowopen} under $\nu$.

\subsection{Lower bounds for the total variation distance}\label{tvlower}
\begin{proof}[Lower bounds in Proposition~\ref{simultaneous}]
Return to $P=\mu_0(\mathcal E)$ and $V=V(\nu)$ for an arbitrary
admissible law $\nu$. Our first test gives the first lower bound
in \eqref{matchlength} without assuming absolute continuity.
We then use shifted Chebyshev polynomials to measure the cost of
the density constraint.

\lead{Nested prime ranges}
Write $a=c\Phi$, $\lambda=\Phi/L$ and $h=c^2/2-\ee$.
The degree available on the full prime sum is of order $LJ$.
To concentrate the test near $a$ we shall use successively
higher degrees on shorter prime sums.
Set $C=2^{14}$, $K=C^2$,
$A=10^6(1+c)\log K$, $D=\lfloor hLJ/4\rfloor$ and
\[
 W_i=A2^i\lambda,\quad n_i=DC^i,\quad
 S_i=\sum_{p\le x^{K^{-i}}} b_p U_p,\quad z_i=(a-S_i)/W_i .
\]
Use $0\le i\le m$, stopping at the first $W_m\ge4a$.
Thus $S_0=S$, $K^m\ll L^{28}$ and $n_m\ll L^{16}$.
Put $Y_i=S-S_i$. For $i\ge1$ its variance $B_i$ satisfies
$1\ll B_i\le2i\log K$ by partial summation. The primes above
$\sqrt x$ already give a positive limiting variance.

\lead{Outward shifts at the boundary}
For $T<p\le x$ and $\sigma=\pm1$ replace $U_p$ by
$U_p+\sigma s b_p(4-U_p^2)/(3b)$, with $0<s\le2\lambda$.
This is a bijection on each coordinate since $s/(b\sqrt T)=o(1)$.
Except on a set of mass $e^{-\Omega(Tb^2)}=o(P)$, we have
$|b^{-1}\sum_{T<p\le x} b_p^2 U_p^2-1|\le1/4$ by Hoeffding
and $\sum_{p>T}p^{-2}\ll1/T$.
Then the increase in $\sigma S$ lies in $[11s/12,13s/12]$.
On $\big||S|-a\big|\le\lambda$ the contribution from $p>T$ is $O(\Phi)$,
since the other terms total $O(\sqrt T/L)$ in absolute value.
The Jacobian computation in Section~\ref{tvupper} gives
$\log\mathcal J\ge-C_0 s\lambda$ there, since
$s\Phi/b+s^2/b\ll s\lambda$.
Thus
\begin{equation}\label{tvovershoot}
 \mu_0(S\ge a+1/\lambda)\gg P .
\end{equation}
Indeed if this probability is below $P/4$, the strip
$a\le S<a+1/\lambda$ has mass at least $P/4$ by symmetry.
Move its good part by $s=2/\lambda$ with $\sigma=1$.

\lead{Exceptional coordinates}
Put $t=a/b$ with $b=\sum_{T<p\le x}b_p^2$. By \eqref{tailmgf},
\[
 e^{-ta}\EE_0 e^{tS}\le P e^{o(\lambda^2)},\qquad
 -\log P=O(L\lambda^2),\qquad t\le 2c\lambda ,
\]
since $\rho J/L^2=o(\lambda^2)$. Let $\mathcal B$ be the union
over $1\le j\le m$ and $0\le i<j$ of the events
\[
 \begin{gathered}
 S_j>a,\qquad S_m<a-W_m,\qquad
 S_j\ge a-W_j\ \text{ and }\ S_j-S_i>W_j/4,\\
 S\ge a\ \text{ and }\ Y_j>W_j/16 .
 \end{gathered}
\]
We have $\mu_0(\mathcal B)\le P e^{-\Omega(\lambda^2)}$.
Indeed $\log\EE_0e^{tY_j}\ge t^2 B_j/3$ by Taylor expansion,
since $t\max_{x^{K^{-m}}<p\le x}b_p=o(1)$. By independence,
$e^{-ta}\EE_0e^{tS_j}\le Pe^{o(\lambda^2)-t^2B_j/3}$, giving
the first two bounds by symmetry. For the third, $S_j$ and $S_j-S_i$
are independent. Chernoff and Hoeffding bound its probability by
\[
 P\exp\{o(\lambda^2)+tW_j-W_j^2/(256j\log K)\}.
\]
For the last event tilt by $e^{tS}/\EE_0e^{tS}$. The coordinates
stay independent and the tilted mean of $Y_j$ is at most
$4t B_j\le W_j/32$, by integrating its variance bound.
Hoeffding gives tilted probability at most
$e^{-W_j^2/(16384j\log K)}$. Undoing the tilt on $S\ge a$
and summing proves the claim by the choice of $A$.

\lead{A polynomial concentrated near the boundary}
Let $F_D(\cos s)=\sin(Ds)/\sin s$, a polynomial of degree $D-1$.
Define
\[
 R_i(z)=\sum_{\ell\le n_i/8}\binom{n_i}{\ell}z^\ell(1-z)^{n_i-\ell},
 \qquad
 Q=\frac{a^2-S^2}{2aW_0}F_D(1-z_0)^2\prod_{i=1}^m R_i(z_i)^2 .
\]
Each factor of $S_i$ costs at most $x^{K^{-i}}$ in the Hecke
index, since the Hecke recurrence can only decrease the largest
index in a product. Thus the length of $Q$ is at most
\[
 x^{2D+2\sum_{i=1}^m n_i K^{-i}}
 \le x^{2D(1+1/(C-1))}\le N .
\]
For $0\le z\le1$ the binomial probability $R_i(z)$ lies in $[0,1]$.
Hoeffding gives $R_i(z)\le e^{-n_i/32}$ for $1/4\le z\le1$
and $R_i(z)\ge1-e^{-n_i/128}$ for $0\le z\le1/16$.

\lead{Inside the boundary}
On $\mathcal E^c\setminus\mathcal B$ we have $0\le Q\le1$.
Indeed all $z_i\ge0$. If all are at most one, use
\[
 0\le\frac{a^2-S^2}{2aW_0}
    =z_0\left(1-\frac{W_0z_0}{2a}\right)\le z_0,\qquad
 zF_D(1-z)^2\le\frac1{2-z}\quad(0\le z\le1).
\]
Otherwise let $j-1$ be the last index with $z_{j-1}>1$.
Since $z_m\le1$, we have $j\le m$. The third exclusion gives
$S_i\ge S_j-W_j/4$ for $i<j$, whence
$1/4<z_j\le1$ and $z_i\le 2^{j-i+1}$ for $i<j$.
By the recurrence and the binomial theorem,
$|F_D(1-z)|\le(3+2z)^D$ and $|R_i(z)|\le(1+2z)^{n_i}$ for $z\ge0$.
Thus the log of the product preceding $R_j^2$, including the prefactor,
is at most
\[
 8\sum_{i<j}(j-i+2)n_i\le 32 n_j/C<n_j/32.
\]
The factor $R_j^2$ absorbs this cost, saving $e^{-n_j/32}$ at least.
The same saving holds if the prefactor $(a^2-S^2)/(2aW_0)$ is
omitted, since the displayed growth bound still applies.

\lead{Controlling exceptional integrals}
The exceptional integral of $|Q|$ is at most $Pe^{-\Omega(\lambda^2)}$.
Indeed for $p_*=L^3$ we have $\|z_i\|_{8p_* n_m}\ll L$ by
Hoeffding, since $\|S_i\|_r\ll\sqrt{rL}$ for $r\ge2$.
Use the polynomial bounds with $|z|$ in place of $z$ and bound
the prefactor by $|z_0|(1+|z_0|)$, since $W_0<a$ for large $k$.
H\"older gives $\|Q\|_{p_*}\le\exp(O(n_m\log L))$.
Here the total degree is less than $4n_m$, so the stated moment
orders suffice even after replacing each factor by its absolute
majorant. Now use $\mu_0(\mathcal B)^{1-1/p_*}$ and
$-\log P=O(L\lambda^2)$, noting that $n_m\log L=o(\lambda^2)$.

\lead{Outside the boundary}
On $\mathcal E$ we have $Q\le0$. On $S\ge a$
outside $\mathcal B$, all $z_i$ for $i\ge1$ belong to $[0,1/16]$.
Their factors have product $1-O(e^{-n_1/128})$, and $F_D(1-z_0)\ge D$
by the hyperbolic sine formula. For $S\ge a+1/\lambda$
this gives $-Q\gg D^2/\lambda^2$ on a set of mass $\gg P$ by
\eqref{tvovershoot}. Matching gives
\[
 PD^2/\lambda^2\ll\int_{\mathcal E}(-Q)\dd\mu_0
 =\int_{\mathcal E^c}Q\dd(\mu_0-\nu)
 \le V-P+Pe^{-\Omega(\lambda^2)} ,
\]
since the positive part of $\mu_0-\nu$ on $\mathcal E^c$
has mass $V-P$ and is dominated by $\mu_0$.
This proves the bound as $D^2/\lambda^2\asymp_{c,\ee}L^5J/T$.

\lead{The cost of the density bound}
Suppose $1\le w\le\lambda^2$ and $\nu\le(1+e^{-w})\mu_0$.
The positive part $\omega$ of $\nu-\mu_0$ has mass $V$, is supported
on $\mathcal E^c$, and satisfies $\omega\le e^{-w}\mu_0$. We shift
the argument of the Chebyshev polynomial of the first kind so it grows
across a strip of width $\delta w/\lambda$ for small fixed $\delta>0$.
Put
\[
 \begin{gathered}
 d=\delta w/(A\lambda^2),\qquad
 H_+=\mathsf T_D(1+d-z_0)^2\prod_{i=1}^m R_i(z_i)^2,\\
 H=H_+(U)+H_+(-U),\qquad F=\cosh^2(D\operatorname{arcosh}(1+d)).
 \end{gathered}
\]
Here $-U$ reverses every prime coordinate. The previous length
bound applies to $H$. On $S\ge a$ off $\mathcal B$ we have
$z_0\le0$ and $0\le z_i\le1/16$ for $i\ge1$.
Thus $H_+\ge F(1-O(e^{-\xi D}))$ for a fixed $\xi>0$.
By symmetry and the bound for $\mu_0(\mathcal B)$,
\begin{equation}\label{tvoutside}
 \int_{\mathcal E} H\dd\mu_0\ge PF(1-O(e^{-\xi D})).
\end{equation}

Put $I=\{a-\delta w/\lambda\le |S|<a\}$. On $\mathcal E^c$
outside $\mathcal B\cup(-\mathcal B)$,
\[
 H\le 1+(F-1)\One_I+O(e^{-\xi D}).
\]
Indeed at most one sign can have $0\le z_0\le1$ since $W_0<a$.
For $d\le z_0\le1$ the squared Chebyshev factor is at most one,
and for $0\le z_0<d$ it is at most $F$. In the latter case
$dW_0=\delta w/\lambda$ places the point in $I$.
If any $z_i>1$, take the last such index $j-1$ as above.
Since $|\mathsf T_D(1+d-z)|\le(5+2|z|)^D$, the logarithmic cost
before $R_j^2$ is still at most
$8\sum_{i<j}(j-i+2)n_i<n_j/32$. Hence this summand saves
$e^{-\xi D}$, decreasing $\xi$ if necessary. The same moment bound
with $p_*=L^3$ shows that the exceptional integral of $H$ against
$\mu_0$ is at most $P e^{-\Omega(\lambda^2)}$.

\lead{Mass available on the strip}
Use the outward shift with $s=2\delta w/\lambda\le2\lambda$
on the good part of $I$, with the two respective signs. The images
in $\mathcal E$ are disjoint. Hence
$\mu_0(I)\le e^{2C_0\delta w}P+o(P)$. Take $2C_0\delta\le1/4$.
We obtain $\omega(I)\le(e^{-3/4}+o(1))P<P/2$.
Since $H$ is nonnegative and its integral is matched,
\[
 \begin{aligned}
 PF(1-O(e^{-\xi D}))&\le\int_{\mathcal E}H\dd\mu_0
                           \le\int_{\mathcal E^c} H\dd\omega\\
 &\le(1+O(e^{-\xi D}))V+(F-1)\omega(I)+P e^{-\Omega(\lambda^2)}.
 \end{aligned}
\]
Here the first bound is \eqref{tvoutside}. As
$D^2d\asymp_{c,\ee} Z_w$ and $F-1\gg D^2d$, the error
$Fe^{-\xi D}$ is $o(F-1)$ even at $w=1$.
Therefore $V/P\ge 1+\Omega(F-1)$. Now
$\operatorname{arcosh}(1+d)\asymp\sqrt d$ gives
\[
 \log R(w)\gg\log F\asymp\min(Z_w,\sqrt{Z_w}).
\]
For $Z_w\le1$ this and the upper bound give the second line of
\eqref{matchlength}.

\lead{Stronger density bounds}
For feasible $w\ge\lambda^2$, admissibility gives
$1\le(1+e^{-w})(1-P)$, so $w\le-\log P\le c^2\rho$ for large $k$.
Take $j=\lfloor\theta w/(\lambda^2\log K)\rfloor$ with a fixed small
$\theta>0$. If $j=0$, monotonicity gives $\log R(w)\ge\log R(\lambda^2)\gg LJ$,
which suffices since $w/\lambda^2<(\log K)/\theta$.
For $j\ge1$ move the first test from $S$ to $S_j$. This frees
a factor $K^j$ in the degree. More precisely take
\[
 \begin{gathered}
 D=\lfloor h LJ K^j/4\rfloor,\qquad n_i=DC^i,\qquad
 W_i=A(j+1)2^i\lambda,\\
 z_0=\frac{a-W_0/8-S_j}{W_0},\qquad
 z_i=\frac{a-S_{j+i}}{W_i}\quad(i\ge1).
 \end{gathered}
\]
Retain the stopping rule and the definitions of $S_i,R_i$.
Choose $\theta$ with $\theta c^2\le1/8$ and $4cA\theta\le\log K$.
Then $j\log K\le L/8$, $W_0<a$ and
$tW_0/8\le w/8$, with $t=a/b\le2c\lambda$.
This is possible since $j+1\le2\theta w/(\lambda^2\log K)$.
The nonnegative test
\[
 H=\mathsf T_D(1-z_0)^2\prod_{i=1}^mR_i(z_i)^2
\]
has length at most $x^{2DK^{-j}(1+1/(C-1))}\le N$. Also
$K^{j+m}\le T^{1/4}$ and $n_m\ll T^{1/8}L^{16}$.
As for $Q$, $\|H\|_{L^{L^3}(\mu_0)}\le\exp(O(n_m\log L))=e^{o(\lambda^2)}$,
since $\sqrt{L^4n_m}=o(\Phi)$.

\lead{Exceptional sets}
Write $Y_l=S-S_l$. For $1\le i\le m$ and $0\le r<i$ discard
\[
 \begin{gathered}
 S_{j+i}>a,\quad S_{j+m}<a-W_m,\quad
 \{S_{j+i}\ge a-W_i,\ S_{j+i}-S_{j+r}>W_i/4\},\\
 \{S\ge a,\ Y_{j+i}>W_i/16\},\qquad \{S\ge a,\ Y_j>W_0/16\}.
 \end{gathered}
\]
Their union has measure at most $P e^{-\Omega(\lambda^2)}$.
Indeed $1\ll\EE_0Y_l^2\le2l\log K$ for $j\le l\le j+m$, and
$\log\EE_0e^{tY_l}\ge t^2\EE_0Y_l^2/3$, since $x^{K^{-j-m}}\ge\exp(T^{3/4}/L)$.
In particular $t b_p=o(1)$ on all the omitted prime intervals.
Use \eqref{tailmgf}, symmetry and independence for the first two events.
For the third, $S_{j+i}$ and $S_{j+i}-S_{j+r}$ are independent.
The extra exponent is at most
$tW_i-W_i^2/(256(j+i)\log K)$.
For the last two the tilted mean is at most $8t(j+i)\log K\le W_i/32$
(including $i=0$). Hoeffding then saves
$W_i^2/(16384(j+i)\log K)$ in the exponent. Since $(j+1)2^i\ge j+i$, these savings absorb
the sum over $O(m^2)$ events and the $o(\lambda^2)$ in \eqref{tailmgf}.

On the remaining part of $S\ge a$, $z_0\le-1/16$ and
$0\le z_i\le1/16$ for $i\ge1$. Hence $\int_{\mathcal E} H\dd\mu_0\ge P e^{\Omega(D)}$.

To estimate the integral against $\omega$, enlarge the exceptional
set by $\{S_j>a-W_0/8\}$. By \eqref{tailmgf} and independence this
adds measure at most $P\exp(tW_0/8+o(\lambda^2))$. Thus the enlarged
set has measure at most $Pe^{w/4}$. Elsewhere $z_0\ge0$ and
$H\le1$ by the preceding last-index argument. Indeed
$z_0>1$ implies $S_j<a-9W_0/8$, and $z_0\le(a-S_j)/W_0$.
By H\"older and $\omega\le e^{-w}\mu_0$ the exceptional contribution
is bounded by
\[
 e^{-w+o(\lambda^2)}(Pe^{w/4})^{1-L^{-3}}\le Pe^{-w/2},
\]
since $-\log P=O(L\lambda^2)$. Matching $H$ now gives
\[
 Pe^{\Omega(D)}\le\int_{\mathcal E} H\dd\mu_0
            \le\int_{\mathcal E^c}H\dd\omega\le V+Pe^{-w/2}.
\]
Hence $\log R(w)\gg D$. Since $D\asymp LJ K^j$ and
$j\log K\ge\theta w/(2\lambda^2)$ for $j\ge1$, the lower bound follows.
\end{proof}

\newpage
\subsection{The smallest possible density excess}\label{densitylimit}
\begin{proof}[Completion of the proof of Proposition~\ref{simultaneous}]
\lead{A necessary condition}
Write $h=c^2/2-\ee$ and split $S=X+Y$ at $p=\exp(L^5)$, with $X$ on the smaller primes.
Fix $0<v<\sqrt{2h}$. Use the unshifted square of Section~\ref{common}
with target $v\Phi$, normalized to have mean one under $\mu_0$.
Denote this nonnegative polynomial by $Q$. Its primes are at most
$T^J<\exp(L^5)$. Its length is at most $k^{(v^2/2+o(1))J}\le N$,
by \eqref{twocost} and the bin cutoffs. Thus $\EE_\nu Q=1$.

The probability $Q\,\dd\mu_0$ assigns mass $1-o(1)$ to
$X\ge(v-\delta)\Phi$ for each fixed $\delta>0$. Indeed under the
uncut normalized square, the independent coordinates have means
$2u_p/(1+u_p^2)$ on the resonator and zero elsewhere. The expectation
of $X$ is $v\Phi-L/2+o(\Phi)$ by \eqref{centering} and $q(p)=1+o(1)$ uniformly
there. Its variance is $O(J)$ by boundedness and Mertens' formula.
To justify truncation, the fraction of squared coefficient mass
lost in bin $j$ is the upper tail of a Bernoulli sum with
probabilities $u_p^2/(1+u_p^2)$. The mean is at most $V_j$.
The cutoff is at least $(1+1/J)V_j$ and $V_j\gg_v\Phi^2/J^4$
from the bin width and the unshifted weights. More precisely the bin integral is
comparable to $\Phi^2\int_{I_j}t^{-3}\dd t$ by partial summation.
The relative error from the mesh in the log length is $O(1/J)$,
and rounding the cutoffs costs $O(J^3L)$ there. Chernoff and the
union bound over $O(J^2)$ bins give $o(1)$. Orthonormality and
Cauchy--Schwarz now give $o(1)$ in total variation for the squares.

For each fixed $d>0$, $\log\mu_0(Y\ge d\Phi)=-(d^2/2+o(1))\rho$.
Indeed the variance is $L-6J+O(1)$. At $t=O(\lambda)$ the logarithmic
moment generating function and its derivative equal the Gaussian
expressions up to $o(1)$ by Taylor expansion. Tilt to mean
$(d+L^{-2})\Phi$ and use the variance bound $O(L)$ as in the proof of \eqref{tailmgf}
for the reverse inequality. Independence therefore gives
\[
 \frac{\eta}{1+\eta}\ge\int_{\mathcal E} Q\dd\mu_0
 \ge \exp\{-((c-v+\delta)^2/2+o(1))\rho\}
\]
whenever $\nu\le(1+\eta)\mu_0$, since $1\le(1+\eta)\int_{\mathcal E^c}Q\dd\mu_0$.
Let $\delta\downarrow0$ and $v\uparrow\sqrt{2h}$.

\lead{Sufficiency}
Fix $\sqrt{2h}<\beta<c$. Match through $Nk$. Choose a fixed $h'$ with
$h<h'<\beta^2/2$, so $\log(Nk)\le h'TJ$ eventually.
The first-block argument in the proof of \eqref{tvlow} applies with
$c^2-\ee$ replaced by $2h'$ throughout, including in the application
of Lemma~\ref{restriction}. It removes $|X|\ge\beta\Phi$ with density
excess at most $e^{-\Omega(\rho\sqrt L)}$.

Given the retained coordinates delete $|Y|\ge\alpha\Phi$, where
$\alpha=c-L^{-2}\lceil L^2|X|/\Phi\rceil\ge c-\beta-L^{-2}$.
The degree in $Y$ is at most $\log(Nk)/L^5=O(\rho/L^3)$.
Taking $2^j\asymp L^3$ in \eqref{tvholder} and applying Chernoff
at the smallest allowed threshold gives the relative $L^1$ bound
\[
 \exp\{-((c-\beta)^2/2+o(1))\rho\},
\]
since $j\rho/L^3=o(\rho)$. The extension in Section~\ref{tvupper}
gives at most twice this density excess on the complement.
The threshold takes finitely many values. Integrating over $Y$
first preserves the prescribed traces and the rounding gives
$|S|<c\Phi$. Multiplying the density bounds and letting
$\beta\downarrow\sqrt{2h}$ proves the required asymptotic.

Finally $\eta_k$ is attained. We may restrict to densities
between zero and two for all large $k$ by the construction.
The constraints are weak-star closed in $L^\infty(\mu_0)$,
since the tests, including $\One_{\mathcal E}$, are integrable.
Weak-star compactness gives a minimizing density, and $P>0$
forces $\eta_k>0$. Thus $w$ is feasible exactly when
$w\le-\log\eta_k$. This proves Proposition~\ref{simultaneous}.
\end{proof}

The laws constructed in Section~\ref{tvupper} respect the local
Hecke relations pointwise. Even the relative estimate
$V(\nu)\sim\mu_0(\mathcal E)$ does not decide any of the four
signed inequalities for the untwisted family under GRH.

\clearpage
\section{Extreme eigenvalues, minimum length and the \texorpdfstring{$2\log_3 k$}{2 log3 k} term}\label{secondheight}
Set $B=\log N$ and let $N$ tend to infinity independently of $k$.
By \eqref{kernel}, Theorem~\ref{matrix} is equivalent to
\begin{equation}\label{spectral}
 \sup_R\,\ee\log\frac{\EE_1|R|^2}{\EE_0|R|^2}
 =2\sqrt{\frac{B}{\log B-\log_2 B}}
       \left(1+O\left(\frac1{\log B}\right)\right),
\end{equation}
where $\ee=\pm1$ and $R$ runs over nonzero Hecke polynomials
of length at most $N$.

\begin{proof}[Proof of Theorem~\ref{matrix}]
\lead{Reduction to the largest eigenvalue}
Write $S_d e_n=e_{dn}$ for the shift on the standard basis,
taking $e_j=0$ for $j>N$. Since $S_aS_b=S_{ab}$, M\"obius
inversion gives
\[
 C=\sum_{d\le N}\frac{S_d}{\sqrt d},\qquad
 C^{-1}=\sum_{d\le N}\frac{\mu(d)S_d}{\sqrt d}.
\]
Conjugation by the diagonal matrix with entries $(-1)^{\Omega(n)}$
takes $C^{-1}$ to the matrix $D$ obtained by retaining just the
square-free $d$ in $C$. Every positive integer is uniquely a
square times a square-free integer. Thus, entrywise,
\[
 0\le D\le C,\qquad C=D\sum_{b\le\sqrt N}\frac{S_{b^2}}b .
\]
Using the Euclidean operator norm and $|Dx|\le C|x|$ gives
\[
 \|C^{-1}\|=\|D\|\le\|C\|
       \le(1+\tfrac12\log N)\|D\|.
\]
As $\mathcal A_N=CC^*$, we obtain
\[
 0\le\log\lambda_{\max}(\mathcal A_N)+\log\lambda_{\min}(\mathcal A_N)
       \le 2\log(1+\tfrac12\log N).
\]
This is $o(\sqrt B/(\log B)^{3/2})$. We need only the positive
sign in \eqref{spectral}.

\lead{Upper bound}
Write $R/(\EE_1|R|^2)^{1/2}=\sum_{n\le N}a_n P_n$ in the
orthonormal product basis for $\mu_1$ from Section~\ref{models}.
Put $\dd\nu=|R|^2\dd\mu_1/\EE_1|R|^2$. To use this bound again in
Proposition~\ref{spectralgap}, keep the contribution of the distinct
prime factors in the proof of Theorem~\ref{entropy}. Thus
\[
 w_p=2\Re\sum_{np\le N}a_{np}\overline{a_n},\qquad
 \sum_p w_p^2\log p\le4\sum_n |a_n|^2\log\operatorname{rad}(n)=:4M,
 \qquad M\le B.
\]
Indeed $w_p^2\le4\sum_{p\mid n}|a_n|^2$.
Jensen's inequality applied to $K^{-1}$ gives
$\log(\EE_1|R|^2/\EE_0|R|^2)\le\EE_\nu\log K$.
Since $\EE_\nu U_p=w_p+p^{-1/2}\sum_{p\nmid n}|a_n|^2$ and
$\log K_p(U_p)=U_p/\sqrt p+O(1/p)$, the total error in using
$w_p/\sqrt p$ is $O(\log B)$. Bound the primes up to
$P_0=B/\log B$ trivially and use Cauchy--Schwarz on the rest.
As $\sum_{p\le P_0}p^{-1/2}\ll\sqrt B/(\log B)^{3/2}$, we get
\[
 \log\frac{\EE_1|R|^2}{\EE_0|R|^2}
 \le 2\left(M\sum_{p>P_0}\frac1{p\log p}\right)^{1/2}
        +O\left(\frac{\sqrt B}{(\log B)^{3/2}}\right).
\]
Partial summation and $M\le B$ give the required bound.

\lead{Lower bound with one cutoff}\label{secondcut}
Take $Q=\exp((\log B)^2)$, $s=1-1/\log B$ and
\[
 I=\sum_{P_0<p\le Q}\frac1{p\log p}
   =\frac1{\log B-\log_2 B}+O((\log B)^{-2}),\qquad
 u_p=\frac{s\sqrt{B/I}}{\sqrt p\log p}.
\]
The tail of the prime sum beyond $Q$ is $O((\log B)^{-2})$.
In $\prod_{P_0<p\le Q}(1+u_pU_p)$ retain just the terms
with index at most $N$, and call the result $R$.
The cutoff can only decrease the ordinary squared norm.
For the first moment all terms in the expansion of the full
square have positive means. Normalize these means to get a
probability law on pairs of indices. On either side, primes
occur independently, each with probability
\[
 \frac{u_p/\sqrt p+u_p^2(1+1/p)}
      {1+2u_p/\sqrt p+u_p^2(1+1/p)}
 \le u_p^2(1+o(1/\log B)),
\]
since $\min u_p\sqrt p\gg\sqrt B/(\log B)^{3/2}$.
The log index has mean at most
$(1+o(1/\log B))s^2 B\le B-B/\log B$
and variance at most $B\log Q$. Chebyshev's inequality on
each side and the union bound give probability $O((\log B)^4/B)$
that at least one log index exceeds $B$. This requires no
independence between the two indices. It follows that
\[
 \frac{\EE_1 R^2}{\EE_0 R^2}\ge(1-o(1))
 \prod_{P_0<p\le Q}
   \left(1+\frac{2u_p/\sqrt p+u_p^2/p}{1+u_p^2}\right).
\]
Partial summation gives
\[
 \sum_p u_p^2/p\ll1/\log B,\qquad
 \sum_p u_p^3/\sqrt p\ll\sqrt B/(\log B)^{3/2}.
\]
Thus the logarithm of the product is
$2s\sqrt{BI}+O(\sqrt B/(\log B)^{3/2})$.
This proves \eqref{spectral}.
\end{proof}

\subsection{Inverting the spectral estimate}
For fixed $c>0$ and each sign let $B_{\min}^{\pm}$ be the least
$B$ for which the corresponding signed log ratio in
\eqref{spectral} can reach $c\Phi$. For either sign,
\begin{equation}\label{inverse}
 2B_{\min}^{\pm}=\frac{c^2}2 \log k\,\log_3 k\left(
       1-\frac{\log_3 k-\log_4 k+O_c(1)}{\log_2 k}\right).
\end{equation}
Near $B=c^2\log k\,\log_3 k/4$ we have
$\log B=\log_2 k+\log_4 k+O_c(1)$ and $\log_2 B=\log_3 k+o(1)$. Substitute these expansions in \eqref{spectral}
and bracket by two fixed constants in the numerator.
The same result holds if the target is changed by $O(\log_2 k)$.

\subsection{A refined conditional length}\label{refined}
For the wider window \eqref{powergoal} one can retain the
second term of \eqref{inverse}. More precisely, assume the power
tests \eqref{tests} for the modified resonator below. Then \eqref{powergoal}
holds and the logarithm of the largest index is bounded above by the
right side of \eqref{inverse}, with a suitable $O_c(1)$.

This refinement is specific to the power tests. Even for the
unshifted square in Theorem~\ref{conditional} the Fourier factors
cost $O(\log k)$ in log length,
which is too large for the error term in \eqref{inverse}.

For sufficiently large fixed $C_2$ take
\[
 2B=\frac{c^2}2\log k\,\log_3 k
   \left(1-\frac{\log_3 k-\log_4 k-C_2}{\log_2 k}\right).
\]
Use the same $P_0,Q,I$ as in the proof of Theorem~\ref{matrix}, now with
\[
 u_p=\frac{\ee s\sqrt{B/I}}{\sqrt p\log p},\qquad
       1-C_3/\log B\le s\le1-4/\log B .
\]
Indeed the expansion of $I$ gives
\[
 2\sqrt{BI}=c\Phi\left(1+\frac{C_2+O_c(1)}{2\log_2 k}\right),
\]
where the error constant is independent of each fixed $C_2$ once
$k$ is large enough. The auxiliary sum $T$ of Section~\ref{powerscale}
now uses $Q<p\le y$, so
$b^2=\log_2 k-4\log_3 k+O(1)=o(\Phi/\log_2 k)$.
The estimate for $\sum |u_p|^3/\sqrt p$ is uniform in $s$.
Taking $C_3$ sufficiently large after $C_2$, we may therefore
choose $s$ by continuity so that
$\sum 2u_p/((1+u_p^2)\sqrt p)=\ee c\Phi-b^2/2$.

For the signed power tests we need the stronger cutoff estimate
of Section~\ref{expect}. After fixing $s$, divide the range of
$\log p$ into equal intervals $I_j$ of width between $1/2$ and one.
Use $R_j,R$ from Section~\ref{res}, with
$V_j=\sum_{\log p\in I_j}u_p^2$ and $m_j=\lceil(1+1/\log B)V_j\rceil$.
Since $\sum u_p^2\log p=s^2B$, the log length of $R$ is at most
\[
 (1+1/\log B)\left(1+\frac1{\log B-\log_2 B}\right)s^2B
          +O((\log B)^4)\le B .
\]
The prime number theorem gives
$\min V_j\gg B/(\log B)^5$ and $V=\sum V_j\sim B/(2\log B)$.
In the positive expansions of Section~\ref{expect}, the inclusion
probability on each side is at most
$u_p^2(1+o(1/\log B))$, also for $|w|\le1/\log k$.
Indeed $p^{|w|}\le 2$ and $\min |u_p|\sqrt p\gg\sqrt B/(\log B)^{3/2}$.
Bernstein's inequality thus bounds the relative discarded mass
by $\exp\{-\Omega(B/(\log B)^7)\}$. This absorbs the cost
$e^{O(\Phi)}$ of changing signs.
The extra log cost of the test factors is
$O((\log B)^2+\log k/\log_2 k)=o(\Phi^2)$. Uniformity of the
second model term follows from $\sum u_p^2/p\ll1/\log B$ and
$\sum |u_p|\log p/\sqrt p\ll\sqrt{B\log B}\log_2 B=o(\log k)$.

In the window condition sum only over bins with all
$p>P_0\sqrt{\log B}$. Replace $D$ in \eqref{tests} by
\[
 D'=\frac{(\log B)^{1/4}}{V}\sum_j^{\prime}
   \frac{(S_{j,1}-2V_j)^2+(S_{j,2}-V_j)^2}{V_j}.
\]
The prime denotes this restriction. Use $\log p\in I_j$ in the
definitions of $S_{j,1},S_{j,2},V_j$, and use all bins in $P$ and $V$.
On the retained bins $\max|u_p|\ll (\log B)^{-1/4}$, so the two
local mean errors relative to $V_j$ are $O((\log B)^{-1/2})$.
The variance and truncation argument of Section~\ref{expect}
gives
\[
 \EE_{\rm tilt}D'\ll(\log B)^{1/4}
 \left(\frac{(\log B)^2}{V}+\frac1{\log B}\right)+o(1)=o(1).
\]
Here $\sup D'\le\exp\{O((\log B)^2)\}$ by $p\le Q$, $|U_p|\le2$
and $\min V_j\gg B/(\log B)^5$. This cost and $e^{O(\Phi)}$
are absorbed by the preceding Bernstein bound.
The omitted bins have $\sum |u_p|\ll B/(\log B)^{7/4}=o(V)$
by the prime number theorem.
On $D'\le1$, Cauchy--Schwarz bounds the sum of absolute errors
in $S_{j,1},S_{j,2}$ over the retained bins by $O((\log B)^{-1/8}V)$.
Bounding each partial polynomial by $(m_j+1)\max_{|w|=1}|F_j(w)|$
now gives $\log|R|\le3V/2+o(V)$ by the expansion in
the proof of Proposition~\ref{windowprop}, since $\max_{|t|\le1}(2t-t^2+1/2)=3/2$.
The omitted bins cost $o(V)$ even in absolute sum.
Partial summation gives $\sum_p u_p^4\ll B/(\log B)^2=o(V)$,
so $\sum_p\log(1+u_p^2)\sim V$. Thus $P\le\exp((c^2/4+o(1))\Phi^2)$ on the
selected set, which suffices for the proof of Proposition~\ref{windowprop}.

\clearpage
\subsection{The \texorpdfstring{$2\log_3 k$}{2 log3 k} term in the difference of the logarithmic extremes}\label{difference}

The error bounds in \eqref{ev} are too large to resolve the
difference between the two logarithms. We compare the norms directly.

\begin{prop}\label{spectralgap}
Let $\gamma$ denote Euler's constant. For the matrix in
Theorem~\ref{matrix}, as $N\to\infty$,
\[
 \log\bigl(\lambda_{\max}(\mathcal A_N)\lambda_{\min}(\mathcal A_N)\bigr)
 =2\log_3 N+2\gamma-\frac{2\log_3 N}{\log_2 N}
       +O\left(\frac{1}{\log_2 N}\right).
\]
In particular, for fixed $c>0$ and
$\log N\sim(c^2/4)\log k\,\log_3 k$,
\[
 \boxed{\begin{aligned}
 \log\bigl(\lambda_{\max}(\mathcal A_N)\lambda_{\min}(\mathcal A_N)\bigr)
  &=2\log_3 k+2\gamma\\
  &\quad-2\,\frac{\log_3 k-\log_4 k}{\log_2 k}
         +O_c\left(\frac1{\log_2 k}\right).
 \end{aligned}}
\]
\end{prop}

\begin{proof}
In this proof put $B=\log N$, $L=\log B$ and $z=B/L$.
Write $C_N,D_N$ for the operators in the proof of
Theorem~\ref{matrix}, rounding subscripts down.
The shifts $S_d$ commute, so the square factor in that proof gives
\[
 C_N=D_N\prod_{p\le\sqrt N}(I-S_{p^2}/p)^{-1},\qquad
 \log(\lambda_{\max}\lambda_{\min})=2\log\frac{\|C_N\|}{\|D_N\|}.
\]
We shall prove
\[
 \frac{\|C_N\|}{\|D_N\|}
 =\left(1+O(1/L)\right)\prod_{p\le z}(1-1/p)^{-1}
 =e^\gamma(L-\log L)+O(1),
\]
For the second equality we use Mertens' estimate for the sum of
reciprocal primes and the contribution of higher prime powers.
By \cite[(1.1) and (1.3)]{Lichtman},
\[
 \log\prod_{p\le z}(1-1/p)^{-1}
  =\log\log z+\gamma+O(1/\log z).
\]
Theorem~\ref{matrix} gives
\[
 \log\|C_N\|=\sqrt{B/\log z}+O(\sqrt B/L^{3/2}),\qquad
 \log\|D_N\|\sim\sqrt z .
\]
The lower bound below uses only the second estimate. For the upper
bound we use the first one to control the contribution of repeated
prime factors in a maximizing vector for $C_N$.

\lead{Shortening the sum with one prime omitted}
Fix $p\le z$. Write $H_N$ for the sum defining $D_N$
restricted to $p\nmid d$, omitting the same prime at every size.
The identity $D_N=H_N(I+S_p/\sqrt p)$ and $0\le H_N\le D_N$
entrywise give $\log\|H_N\|\sim\sqrt z$ uniformly. We first prove,
for every integer $1\le h\le 2z^{1/4}$,
\[
           \|H_{N/B^{h/2}}\|\ge(1-O(h/\sqrt z))\|H_N\| .
\]
Take nonnegative unit vectors $u,v$ with $v^t H_Nu=\|H_N\|$.
Give the pairs $n=md\le N$ with $d$ square-free and $p\nmid d$
probability $v_nu_m/(\sqrt d\,\|H_N\|)$. Let $s(j)$ count prime
factors in $[B^{1/2},B^{16}]$ with multiplicity.
For any prime $q$ in this interval other than $p$, removing $q$
from $d$ and dropping the condition $q\nmid d/q$ gives
\[
 \Pr(q\mid d)
 \le\frac{\|H_{N/q}\|}{\sqrt q\,\|H_N\|}
            \left(\sum_{\substack{n\le N\\q\mid n}}v_n^2\right)^{1/2}.
\]
Since $s(n)\le 2z$ and $\sum_{B^{1/2}\le q\le B^{16}}1/q=O(1)$
over primes, Cauchy--Schwarz and $\|H_{N/q}\|\le\|H_N\|$ give
$\EE s(d)\ll\sqrt z$.

\lead{Rows with few prime factors}
The probability of $s(n)\le z/100$ is $\ll e^{-\sqrt z/3}$.
Indeed, these indices form a divisor-closed set, so restricting
the rows to this set also restricts the columns. On this set
$H_N$ is dominated entrywise by
$\exp(\sum_{q\le N} S_q/\sqrt q)$, where the shifts are compressed
to the same set and $q$ runs over primes. In the exponential every
square-free $d$ contributes $S_d/\sqrt d$, since its prime
factors may occur in any order.
The contribution to the norm of the exponent from $q<B^{1/2}$
is $O(B^{1/4})$. In the middle range each row has at most $z/100$
terms, so rowwise Cauchy--Schwarz and summation over the rows give
\[
 \left\|\sum_{B^{1/2}\le q\le B^{16}}\frac{S_q}{\sqrt q}\right\|^2
 \le \frac z{100}\sum_{B^{1/2}\le q\le B^{16}}\frac1q
 =\frac z{100}(\log 32+o(1)).
\]
For $q>B^{16}$ apply the same argument with weights $\log q$.
Since $\sum_{q\mid n}\log q\le B$,
\[
 \left\|\sum_{B^{16}<q\le N}\frac{S_q}{\sqrt q}\right\|^2
 \le B\sum_{q>B^{16}}\frac1{q\log q}=(1/16+o(1))z .
\]
Since $\sqrt{(\log32)/100}+1/4<1/2$, the restricted norm of
$H_N$ is at most $\exp(\sqrt z/2)$
for large $N$. Dividing by $\|H_N\|$ proves the probability bound.

\lead{Choosing a common divisor}
If $s(j)\ge h$, sample $h$ occurrences uniformly without replacement
from the indicated prime factors of $j$, and let $a_j(r)$ be the
probability that their product equals $r$. Otherwise put $a_j(r)=0$.
For $n=md$ label the occurrences coming from $d$ separately, even
if $(m,d)>1$. On $s(n)>z/100$, the probability of missing all of
these occurrences is
\[
 \binom{s(m)}h\bigg/\binom{s(n)}h\ge1-\frac{h\,s(d)}{s(n)} .
\]
Conditional on missing those occurrences, the product has law
$a_m$ if $s(m)\ge h$. Thus $a_n(r)$ is at least $a_m(r)$ times
the displayed probability, also when $s(m)<h$ by our convention.
Taking square roots and summing, we obtain
\[
 \EE\sum_r\sqrt{a_m(r)a_n(r)}
 \ge1-\Pr(s(n)\le z/100)-\frac{100h}z\EE s(d)
 \ge1-O(h/\sqrt z).
\]

Put $u^{(r)}_j=u_{rj}\sqrt{a_{rj}(r)}$ for $rj\le N$ and define
$v^{(r)}$ similarly. Since $r\ge B^{h/2}$ whenever it occurs,
regrouping by $m=rj$ gives
\[
 \|H_N\|\,\EE\sum_r\sqrt{a_m(r)a_n(r)}
 =\sum_{B^{h/2}\le r\le N}(v^{(r)})^t H_{N/r}u^{(r)}
 \le\|H_{N/B^{h/2}}\| .
\]
Indeed $(n/r)/(m/r)=d$ is unchanged. The inequality follows
by Cauchy--Schwarz and monotonicity, since
$\sum_r\|u^{(r)}\|^2\le1$ and $\sum_r\|v^{(r)}\|^2\le1$. This proves the shortening
estimate, uniformly in the omitted prime.

\newpage
\lead{Shifts at small primes}
Choose one nonnegative unit vector $x$ with $\|D_N x\|=\|D_N\|$.
For $p\le z$ take $h=\lceil(z/p)^{1/4}\rceil$ and
$\ell=1+\lfloor h/2\rfloor$. The norm of $H_{N/B^{h/2}}$ is attained on the
indices coprime to $p$, since the blocks for increasing $p$-adic
valuation are nested compressions of the first block. Multiplying
these indices by $1,p,\ldots,p^{\ell-1}$ stays within $N$ since
$p^{\ell-1}\le B^{h/2}$. On these indices the principal submatrix of $D_N$ is the tensor
product of the first block and the $\ell$ by $\ell$ matrix
with ones on the diagonal, $1/\sqrt p$ on the first subdiagonal
and all other entries zero. In fact the quotient of two indices
can be square-free only when their $p$-adic valuations differ by
at most one, and the row index must be a multiple of the column
index. With $t=1/\sqrt p$, the constant unit vector gives the
bilinear form $1+t-t/\ell$ for this second factor.
The shortening estimate and $D_N=H_N(I+tS_p)$ therefore give
\[
 \|(I+tS_p)x\|\ge\frac{\|D_N\|}{\|H_N\|}
 \ge (1+t-t/\ell)(1-O(h/\sqrt z)).
\]
Since $\|S_px\|\le1$, we have
\[
 (1+t)^2-\|(I+tS_p)x\|^2
 =t\|(I-S_p)x\|^2+t(1+t)(1-\|S_px\|^2).
\]
It follows that
\[
       \|(I-S_p)x\|^2\ll \ell^{-1}+h\sqrt{p/z}\ll(p/z)^{1/4}.
\]

Write $E_p=(I-S_{p^2}/p)^{-1}$. The operators $(1-1/p)E_p$
are contractions and
\[
 \|((1-1/p)E_p-I)x\|
 \le\frac{\|(I-S_{p^2})x\|}{p-1}
 \le\frac{2\|(I-S_p)x\|}{p-1}.
\]
The vector $x$ was chosen before $p$. We can therefore telescope
the product on this one vector, bounding the preceding factors by
one in operator norm. Partial summation over primes gives
\[
 \left\|\left(\prod_{p\le z}\bigl((1-1/p)E_p\bigr)-I\right)x\right\|
 \ll\sum_{p\le z}\frac{(p/z)^{1/8}}p\ll\frac1L .
\]
Applying $D_N$ costs at most $\|D_N\|$ in this error. Since
the remaining factors dominate the identity entrywise and
$x$ is nonnegative, we obtain the lower bound
\[
 \|C_N\|\ge\|C_N x\|
 \ge (1-O(1/L))\|D_N\|\prod_{p\le z}(1-1/p)^{-1}.
\]

\newpage
\lead{The upper bound}
Choose a nonnegative
unit vector $y$ with $\|C_N^*y\|=\|C_N\|$ and set
$a=C_N^*y/\|C_N\|$. Then $\|a\|=1$ and $C_N a=\|C_N\|y$.
In the orthonormal basis for $\mu_1$ of Section~\ref{models},
telescoping at each prime gives
\[
 U_n=\sum_{d\mid n}\sqrt{d/n}\,P_d,\qquad
 R:=\sum_{n\le N}y_nU_n=\|C_N\|\sum_{d\le N}a_dP_d .
\]
Thus $\EE_0R^2=1$ and $\EE_1 R^2=\|C_N\|^2$.
Keeping the sum over distinct prime factors in the upper bound
of Theorem~\ref{matrix} gives
\[
 \log\|C_N\|\le
 \left(M\sum_{p>z}\frac{1}{p\log p}\right)^{1/2}
       +O(\sqrt B/L^{3/2}),\qquad
 M=\sum_{n\le N}a_n^2\log\operatorname{rad}(n).
\]
Since $\sum_{p>z}1/(p\log p)=1/\log z+O(L^{-2})$ and $M\le B$,
comparison with $\log\|C_N\|$ gives
$\sqrt B-\sqrt M\ll\sqrt B/L$, hence $B-M\ll B/L$.
Each prime $p>z$ with $p^2\mid n$ contributes at least $\log z$
to $\log(n/\operatorname{rad}(n))$. It follows that
\[
 \sum_{p>z}\|S_{p^2}^*a\|^2
  =\sum_{n\le N}a_n^2\sum_{\substack{p>z\\p^2\mid n}}1
  \le\frac{B-M}{\log z}\ll\frac B{L^2}.
\]

Put $V=\sum_{p>z}S_{p^2}/p$ and $F=\prod_{p>z}E_p$.
Each row of $V$ has at most $B/(2\log z)$ terms. By rowwise
Cauchy--Schwarz and summation,
\[
 \|V\|^2\le\frac{B}{2\log z}\sum_{p>z}\frac1{p^2}\ll\frac1L,
 \qquad
 |\langle a,Va\rangle|
 \le\left(\sum_{p>z}\frac1{p^2}
                \sum_{q>z}\|S_{q^2}^*a\|^2\right)^{1/2}\ll\frac1L .
\]
For the first bound, each unit vector $v$ satisfies
$\sum_{n\le N,\ p^2\mid n}|v_{n/p^2}|^2\le1$.
For the second we used
$|\langle a,S_{p^2}a\rangle|\le\|S_{p^2}^*a\|$.
Both estimates use $\sum_{p>z}p^{-2}\ll1/(z\log z)\ll1/B$.
The shifts commute and are nilpotent for indices greater than one.
Expanding the logarithms of the factors of $F$ gives
$\|\log F-V\|\le\sum_{p>z}\sum_{j\ge2}p^{-j}\ll1/B$.
Consequently $F=I+V+O_{\op}(1/L)$ and
\[
 \|Fa\|^2=1+2\langle a,Va\rangle+O(1/L)=1+O(1/L).
\]
Applying $C_N=D_N(\prod_{p\le z}E_p)F$ to $a$ and using
$\|E_p\|\le(1-1/p)^{-1}$ proves the upper bound.

Finally
\[
 2\log\frac{\|C_N\|}{\|D_N\|}
  =2\log L+2\gamma-2\frac{\log L}{L}+O(1/L).
\]
At the stated length $L=\log_2 k+\log_4 k+\log(c^2/4)+o(1)$.
Thus $\log L=\log_3 k+(\log_4 k+O_c(1))/\log_2 k$ and
$(\log L)/L=(\log_3 k)/\log_2 k+o(1/\log_2 k)$.
This gives the formula in the weight aspect.
\end{proof}

\clearpage
\section{Bounds without long trace assumptions}\label{comparison}
At fixed powers of $k$, the third logarithm enters as a
lower-order term. Recall that $M=\log k/\log_2 k$.
For a sufficiently large absolute constant $A$ put
\begin{equation}\label{newscale}
 \begin{aligned}
 R_k&=\left(1-\frac A{\log_2 k-\log_3 k}\right)
                     \sqrt{\frac{\log k}{\log_2 k-\log_3 k}}\\
 &=\sqrt M\left(1+\frac{\log_3 k}{2\log_2 k}
                  +O\left(\frac1{\log_2 k}\right)\right).
 \end{aligned}
\end{equation}
Thus $R_k/\sqrt M\to1$, whereas the factor
$\Phi/\sqrt M=\sqrt{\log_3 k}$ in Theorem~\ref{conditional}
tends to infinity.
Two constants used in the following theorems are
\[
 C_6=1.23076240\ldots,\qquad C_*=1.69729558\ldots .
\]
Their definitions appear in Sections~\ref{newprofile} and~\ref{twosidedproof}.

\begin{theorem}\label{uncond}
For either sign and every sufficiently large $k$ divisible by four,
at least $k e^{-0.474M}$ forms in $\HH$ satisfy
\begin{equation}\label{positive}
 L_f>0,\qquad |\log L_f\mp C_6R_k|\le\tfrac14\log_4 k+O(1).
\end{equation}
For each fixed $0<c<C_6$, at least $k e^{-0.474(c/C_6)^2 M}$
forms satisfy
\[
 L_f>0,\qquad \log L_f=\pm c\sqrt M+O_c(1).
\]
For fixed $0<c\le1$ the latter count can be increased to
\begin{equation}\label{improvedcount}
 k\exp\left\{-\frac{1+2e^{-3/2}}9\,c^2 M
                -O_c\left(\frac{M}{\log_2 k}\right)\right\}.
\end{equation}
For $1<c<\sqrt{1+1/\sqrt5}$ the same bound holds with
$(1+2e^{-3/2})/9$ replaced by a constant strictly below $1/4$
that may depend on $c$.
The one-sided bounds are
\begin{align*}
 \#\{f\in\HH:L_f\ge e^{C_*R_k}\}&\ge k e^{-0.863M},\\
 \#\{f\in\HH:0\le L_f\le e^{-C_*R_k}\}&\ge k e^{-0.762M}.
\end{align*}
\end{theorem}
All counts are ordinary cardinalities. The signs give separate
assertions. The last inequality allows vanishing.

The coefficient in \eqref{improvedcount} is the one in
\eqref{goal}. Removing $\log_3 k$ from the square of the target
reduces the length to a fixed power of $k$. Even the pointwise
second moment \eqref{t2} gives \eqref{improvedcount} for $0<c\le1$
with the slightly larger coefficient
$(3+9e^{-4/3})/32=0.16788669\ldots$.
See Section~\ref{transfer} and the proof of Theorem~\ref{uncond} in
Appendix~\ref{local}.

\begin{theorem}[GRH]\label{grhmain}
Assume GRH for the standard $L(s,f)$ with $f\in\HH$.
For either sign at least $k e^{-0.762M}$ forms satisfy
\[
 L_f>0,\qquad \log L_f=\pm C_*R_k+O(\sqrt{\log_3 k}).
\]
For each fixed $0<c<C_*$, at least $k e^{-0.762(c/C_*)^2 M}$
forms satisfy $L_f>0$ and $\log L_f=\pm c\sqrt M+O_c(1)$.
For each fixed $0<c\le3/2$ this count can be increased
to \eqref{improvedcount}.
At least $k\exp(-(1+o(1))M)$ forms satisfy $0\le L_f\le e^{-2R_k}$.
An estimate by absolute values gives
\begin{equation}\label{newsmall}
 \#\{f\in\HH:0\le L_f\le \exp(-2\sqrt{\log 3}\,R_k)\}
       \ge k\exp\left\{-\left(\frac4{\log 3}-2+o(1)\right)M\right\}.
\end{equation}
Keeping the oscillation improves both the threshold and the
count. With
\[
 C=\sqrt{\frac{14}3\log 2+\frac76}=2.09794030\ldots,\qquad
 d=\frac{49}{576}\left(\frac{14}C\right)^2-\frac73
    =1.45495839\ldots,
\]
we have
\begin{equation}\label{bilcount}
 \#\{f\in\HH:0\le L_f\le e^{-C R_k}\}
         \ge k\exp\{-(d+o(1))M\}.
\end{equation}
A further improvement comes from applying Poisson summation
three times, with two additional differences before the last
transformation. With
\[
 C_+=\sqrt{468\left(\frac{\log(119/75)}{84}+\frac{10}{2499}\right)}
       =2.10824990\ldots,\qquad
 d_+=1.32245543\ldots,
\]
where $d_+$ is the value of $d$ in \eqref{shiftcosts}, we have
\begin{equation}\label{shiftcount}
 \boxed{\displaystyle
 \#\{f\in\HH:0\le L_f\le e^{-C_+R_k}\}
         \ge k\exp\{-(d_++o(1))M\}.}
\end{equation}
\end{theorem}
The last four bounds allow zeros. In \eqref{newsmall} the
constant $2\sqrt{\log 3}=2.09629414\ldots$ and loss
$4/\log 3-2=1.64095690\ldots$ follow by separating the nearest
modulus and taking absolute values. In \eqref{bilcount} we
average the constant Fourier coefficient over moduli and use
differencing at the other end of the phase range.
In \eqref{shiftcount} two differences turn the inverse-square
phase into a perturbation of an inverse fourth power. A third
Poisson summation gives a phase of exponent $4/5$ to which
we apply the fourth derivative test. To gain $\sqrt{\log_3 k}$
for the untwisted family one still needs \eqref{negonly} or
another argument at that scale.

\lead{Arithmetic input}
For the one-sided bounds we split the square resonator into
two factors supported on $[1,N]$ and a sparse set $\mathcal J$.
By Lemma~\ref{lem:bilin} the squared operator norm of the
first-moment error is $\ll e^{O(M)}(N/k)(1+|\mathcal J|\max\mathcal J/\sqrt k)$.
A second square of lower degree in each prime interval gives
the count.

For positive values in short intervals we bound the twisted
second moment. Fourth and sixth powers of its kernel matrix
give a rectangle phase and a difference of two such phases.
We count shifts for which two derivatives can be small at
the same point. The remaining shifts give two sums over
$l_1+l_3+l_5=l_2+l_4+l_6$. Grouping prime factors into two
products of comparable size gives a bilinear exponential sum.
A short-interval count for its coefficients also bounds the
weights on short differences. Localizing a further prime sum
by the ordinary and first traces gives the radius in \eqref{positive}.

Appendix~\ref{bilinear} treats the first moment and
Appendices~\ref{fourth} and~\ref{six} the second.
Appendices~\ref{actual} and~\ref{local} complete the proofs
of Theorems~\ref{uncond} and~\ref{grhmain}.

\clearpage
\appendix
\section{Fixed-weight traces and the bilinear first moment}\label{bilinear}
\subsection{Fixed-weight trace formulas}\label{inputs}
For any fixed $\delta>0$, the Petersson formula \cite[(17)--(18)]{S} gives
$\avg{\lambda_f(n)}=\One_{n=1}+O(e^{-c_0 k})$ for $n\le k^{2-\delta}$.
For the first moment, the error
\[
 E_k(n)=\avg{L_f\lambda_f(n)}-2/\sqrt n
\]
is exponentially small for $n\le k^{1-\delta}$ by
\cite[Theorem~3.1]{BF2}. Appendix~\ref{bilinear} treats longer
indices by a bilinear estimate.

\lead{Second trace}
For $n\le k^{6/5}$ we use
\begin{equation}\label{t2}
 \avg{L_f^2\lambda_f(n)}
  =\frac{2d(n)}{\sqrt n}(C_k-\log n)
       +O\left(\sqrt{n/k}\,\log^8(2k)\right),
\end{equation}
where $C_k$ is defined in Section~\ref{modelcheck}. A loss of any fixed
positive power of $n$ would be too large. We therefore track the
logarithms in Section 6 of \cite{BF2}, whose weight parameter
is $k/2$ in our notation.

The infinite sum in Lemma 6.2 of \cite{BF2} is exponentially small
in $k/\sqrt n$ up to a polynomial factor. The pointwise kernel bound
in the proof of Lemma 6.3, with symmetry about $n/2$, bounds the
finite sum by a constant times
\[
 \frac1{\sqrt{nk}}\sum_{j=1}^{n-1}
 d(j)d(n-j)\big((j/n)(1-j/n)\big)^{-1/4}.
\]
Apply H\"older with exponents $4,4,2$, using
\[
 \sum_{j\le n}d(j)^4\le\sum_{j\le n}d_{16}(j)
             \ll n\log^{15}(2n),\qquad
 \sum_{j<n}\big((j/n)(1-j/n)\big)^{-1/2}\ll n .
\]
The first inequality follows from $(a+1)^4\le\binom{a+15}{15}$
for integers $a\ge0$, by comparing successive ratios. Summing the divisor
convolution gives the next bound. Thus the logarithmic exponent
is $15/4+15/4=15/2<8$. Replacing the digamma term by
its logarithm costs $O(d(n)/(k\sqrt n))$. This proves \eqref{t2}
with an absolute implied constant.

In particular $\avg{L_f^2}=(4+o(1))\log k$.
When the indices are short enough for these estimates, we will
compare a weighted trace with its corresponding formal main term.
For the longer polynomials in Theorem~\ref{conditional}, no such
comparison is inferred from the pointwise formulas.

\subsection{A quantitative first-moment estimate}
We estimate the first moment when one factor is
supported on a sparse set. The bound is uniform in that set.
All operator norms are for Euclidean spaces.

\begin{lemma}\label{lem:bilin}
Let $1\le N\le k$ and let $\mathcal J$ be a nonempty set of
positive integers up to $k^C$ for fixed $C>0$. Then
\begin{equation}\label{operator}
 \big\|(E_k(mj))_{m\le N,\ j\in\mathcal J}\big\|_{\op}^2
 \le e^{O(M)}
    \left(\frac Nk+
              \frac{N|\mathcal J|\max\mathcal J}{k^{3/2}}\right).
\end{equation}
The same bound holds with entries
$\avg{L_f\lambda_f(m)\lambda_f(j)}-2\EE_1(U_mU_j)$.

The constant in the exponential may depend on $C$.
\end{lemma}

\begin{proof}
We start with the exact formula of Balkanova and Frolenkov
\cite{BF1}, whose weight parameter is $k/2$ here.

Write $e(t)=e^{2\pi i t}$ and $\nu=(k-1)/2$.
Equations (3.2)--(3.4) of \cite{BF1} give
\begin{equation}\label{bf}
 E_k(q)=2\sqrt2\pi(-1)^{k/4}
 \sum_{r\ge1}\frac{J_\nu(\pi q/r)}{\sqrt r}
 \sum_{\substack{uv=r\\(u,v)=1}}
  e\left(\frac{q\bar v}u-\frac{q}{2r}\right).
\end{equation}
Here $\bar v$ denotes the inverse of $v$ modulo $u$, with
the phase interpreted modulo one. To obtain \eqref{bf},
group the two coprime variables by their product $r$. The identity
$\bar v/u+\bar u/v\equiv 1/(uv)\pmod1$ interchanges the two
signs in the Bessel formula. Each gives the common real sum
displayed above, with $e(\pm k/8)=(-1)^{k/4}$. We use only the linearity of the
phases in $q$ and the divisor bound for the number of terms.

\lead{Dyadic decomposition}
Take $P\le m<2P$, $J\le j<2J$. We compare the Bessel argument
with its turning point,
\[
 x=\pi mj/r,\qquad \lambda=\sqrt{\nu^2-1/4}.
\]
For $r>100PJ/k$ we have $x<\pi k/25$. Poisson's integral
gives, for $\nu>-1/2$ and $x>0$,
\begin{equation}\label{poisson}
 \left|J_\nu(x)\right|=
 \frac{(x/2)^\nu}{\sqrt\pi\,\Gamma(\nu+1/2)}
 \left|\int_{-1}^{1}e^{ixt}(1-t^2)^{\nu-1/2}\dd t\right|
 \le\frac{(x/2)^\nu}{\Gamma(\nu+1)}.
\end{equation}
Stirling's formula gives exponential decay at $x=\pi k/25$.
The remaining factor $(100PJ/(kr))^\nu$ makes the tail of
\eqref{bf} summable, with at most a polynomial loss in $k$.
Since the dimensions are polynomial in $k$ and $N/k\ge1/k$,
the tail is negligible. We may assume $PJ\gg k$.
Put $\mathcal J_J=\mathcal J\cap[J,2J)$ for the duration of this
proof.

The number of dyadic choices is bounded by a fixed power of
$\log k$. An integer of polynomial size in $k$ has at most
$e^{O(M)}$ divisors. We absorb both costs in $e^{O(M)}$.

\lead{Transition and decay}
Take $|1-\lambda/x|\le k^{-2/3}$ with $T=k^{-2/3}$ or
$\lambda/x-1\asymp T$ with $k^{-2/3}\le T\le2$.
Larger ratios give exponential decay. We have
$|J_\nu(x)|\ll(kT)^{-1}$ by Landau \cite{L} at the transition
and the first derivative estimate in Schl\"afli's integral
\cite[10.9.6]{DLMF} on the decaying side. Indeed the derivative
of $\nu u-x\sin u$ on $[0,\pi]$ is monotone and bounded below
by $\nu-x\gg kT$ there. The nonoscillating integral is
$O(1/\nu)$.

Each $m,j$ admits $O(1+PJT/k)$ moduli, and each $j,r$ admits
$O(1+PT)$ rows. Since $\sum_{r\asymp PJ/k}1/r\ll1$,
Cauchy--Schwarz over $r$ and the divisor bound in \eqref{bf}
bound the squared Hilbert--Schmidt norm by
\[
 \ll e^{O(M)}\frac{|\mathcal J_J|}{(kT)^2}(1+PJT/k)(1+PT).
\]
This is largest at $T=k^{-2/3}$. Apart from $e^{O(M)}$, its four
terms are bounded by
\[
 |\mathcal J_J|\big(k^{-2/3}+Pk^{-4/3}
                   +PJk^{-7/3}+P^2Jk^{-3}\big).
\]
The first, third and fourth are $O(|\mathcal J_J|PJ/k^{3/2})$
since $PJ\gg k$ and $P\le k$. The second is at most $P/k$
if $|\mathcal J_J|\le k^{1/3}$. Otherwise $J\gg k^{1/3}$
and it is also $O(|\mathcal J_J|PJ/k^{3/2})$.

\lead{The oscillatory side}
Suppose $1-\lambda/x\asymp T$, $k^{-2/3}\le T\le1$ and
$r\asymp R\ll PJ/k$. Put $\psi'(x)=\sqrt{1-\lambda^2/x^2}$
and $v(x)=\sqrt{x}J_\nu(x)$. Then $v''+(\psi')^2v=0$ and
\[
 J_\nu(x)=\sum_{\pm} A_\pm(x)e^{\pm i\psi(x)},\qquad
 A_\pm(x)=\frac{e^{\mp i\psi(x)}}{2\sqrt x}
                       \big(v(x)\mp i v'(x)/\psi'(x)\big).
\]
Here $x\asymp PJ/R$, $\psi'\asymp\sqrt T$ and
$|v|\ll T^{-1/4}$ by Krasikov \cite[Theorem 5]{Kr}.
Since $T\ge k^{-2/3}$, the same estimates hold on
$[x,x+T^{-1/2}]$. Taylor's formula and the differential equation
give $|v'|\ll T^{1/4}$. In differentiating $\sqrt x A_\pm$ only
a multiple of $e^{\mp i\psi}v'\psi''/(\psi')^2$ survives.
Integrating and using monotonicity of $\psi'$ gives
\begin{equation}\label{am}
 r^{-1/2}(\sup|A_\pm|+\operatorname{Var}_m A_\pm)
                       \ll (PJ)^{-1/2}T^{-1/4}.
\end{equation}
If $PT<1$, each $j,r$ admits $O(1)$ rows, and each $m,j$ admits
$O(1+PJT/k)$ moduli. Cauchy--Schwarz and \eqref{am} bound the
squared Hilbert--Schmidt norm by
\[
 \ll e^{O(M)}\frac{|\mathcal J|}{k}
        \big(T^{-1/2}+(PJ/k)T^{1/2}\big)
                  \ll e^{O(M)}|\mathcal J|PJ/k^{3/2},
\]

since $T^{-1/2}\le k^{1/3}$ and $PJ\gg k$.

\lead{Curvature and nearly equal ratios}
Suppose $PT\ge1$. Fix one sign and label each column by $j,r$
and the factorization in \eqref{bf}. Group columns by $(j,r)\asymp G$.
Summing over divisors of $j$ shows that each column coefficient
is repeated at most $e^{O(M)}R/G$ times. Enlarge the rows to the
full dyadic interval. For overlapping columns the common support
has length $O(PT)$ and $\Delta=|jr'-j'r|/(JR)\ll T$.
Since $x=\pi mj/r$,
\[
 \frac{\mathrm d^2}{\mathrm dm^2}\psi(x)=
      \frac{\lambda^2}{m^2\sqrt{x^2-\lambda^2}},\qquad
 \frac{\partial}{\partial\log(j/r)}
      \frac{\lambda^2}{\sqrt{x^2-\lambda^2}}
      =-\frac{\lambda^2x^2}{(x^2-\lambda^2)^{3/2}} .
\]
On the overlap, for $\Delta>0$ the second derivative of the phase
difference has magnitude $\asymp k^2R\Delta/(P^3JT^{3/2})$.
The other phases in \eqref{bf} are linear in $m$.

By the van der Corput second derivative estimate \cite[Chapter~8]{IK}, partial summation
and \eqref{am}, the absolute Gram entry for $\Delta>0$ is
\begin{equation}\label{entry}
 \ll\frac{T^{1/4}}{PJ}
     \left(k\sqrt{\frac{R}{PJ}}+\frac Pk\sqrt{\frac{PJ}{R\Delta}}\right).
\end{equation}
For the first term we used
$PT\sqrt{k^2R\Delta/(P^3JT^{3/2})}\ll T^{3/4}k\sqrt{R/(PJ)}$
before inserting the amplitudes. At $\Delta=0$ use the trivial
bound $O(T^{1/2}/J)$.

Fix a column. There are $\ll Ge^{O(M)}$ coincidences since
the reduced ratio $j/r$ is fixed and the partner has gcd $\asymp G$.
For each $j'$ the signed gaps $(jr'-j'r)/(JR)$ have spacing
$\asymp1/R$. The closest nonzero gap on either side of zero has
size at least $1/(JR)$. Thus, including factorizations,
\[
 \sum_{\Delta>0}\Delta^{-1/2}
    \ll |\mathcal J|e^{O(M)}
          \left(\sqrt{JR}+\sum_{1\le n\ll R}\sqrt{R/n}\right)
    \ll |\mathcal J|e^{O(M)}(\sqrt{JR}+R).
\]
The map from a vector $(b_j)$ to the enlarged vector
$(b_j)_{j,r,u,v}$ in this group has squared norm
$\ll e^{O(M)}R/G$. Schur's bound for the Gram matrix therefore
bounds the squared norm of the original block by the largest
absolute Gram row sum times this repetition factor.

\lead{Summation of the Gram entries}
For the first term of \eqref{entry} there are at most
$|\mathcal J|e^{O(M)}R$ possible partners. For the second term
use the preceding sum of inverse square roots. Exact coincidences
contribute $\ll e^{O(M)}R/J$ after the repetition factor cancels
the factor $G$ in their count.

In the other two terms we discard $1/G$ and use $T\le1$.
The squared operator norm is therefore bounded by
\[
 \ll e^{O(M)}\frac{R}{PJ}
 \left(P+|\mathcal J|
     \left(\frac{kR^{3/2}}{\sqrt{PJ}}
       +\frac{P\sqrt{PJ}}k(\sqrt R+\sqrt J)\right)\right).
\]
Every term increases with $R$. Substituting $R\ll PJ/k$ gives
\[
 \ll e^{O(M)}\left(\frac Pk+
 \frac{|\mathcal J|PJ}{k^{3/2}}
       \left(1+\frac Pk+\sqrt{\frac Pk}\right)\right).
\]
Since $P\le N\le k$ and $J\le\max\mathcal J$, this is bounded
by the right side of \eqref{operator}. Take square roots and sum
the dyadic pieces.

\lead{The product kernel}
By \eqref{hecke} the second kernel is
\[
 \avg{L_f\lambda_f(m)\lambda_f(j)}-2\EE_1(U_mU_j)
      =\sum_{d\mid(m,j)} E_k(mj/d^2).
\]
For each $d$ restrict both coefficient sequences to multiples of
$d$ and divide their indices by $d$. The row length, the number
of columns and the largest column index can only decrease.
Apply \eqref{operator} to the resulting bilinear form and then
Cauchy--Schwarz over $d$. Each squared coefficient occurs at
most once per divisor of its original index, so the total loss
is at most $e^{O(M)}$.
\end{proof}

\section{Cancellation in the twisted second moment}\label{fourth}

Write $\Delta_k(n)$ for the difference between the left side of
\eqref{t2} and its main term. The pointwise estimate treats the
two divisor factors in the finite sum by absolute values. We
keep these factors separate and estimate the fourth power of
a matrix norm. The resulting phase is a difference over a
rectangle. Its third derivative has a fixed sign.

\begin{lemma}\label{grouped}
Let $m,L$ be positive integers, $N=mL$ and $2N\le k^C$ for any fixed $C>0$.
Let $(c_l)$ be complex coefficients supported on $S$ integers
of $[L,2L)$. Then
\begin{equation}\label{sparse}
 \left|\sum_l c_l\Delta_k(ml)\right|
 \le e^{O(M)}\sqrt{\frac Nk}\,\|c\|_2
 \left[L\left(1+\frac{S\sqrt k}N+
                 \frac{L^{2/3}S^{1/3}}{k^{1/3}}\right)\right]^{1/4}.
\end{equation}
One may also use the bound $e^{O(M)}\sqrt S\|c\|_2$.
The implied constants may depend on $C$.
\end{lemma}

For example, if $S=L$, division by $\sqrt L\|c\|_2$ in
\eqref{sparse} gives the bound
\[
 e^{O(M)}\sqrt{N/k}
 \left(L^{-1/4}+(\sqrt k/N)^{1/4}+k^{-1/12}\right).
\]
For any fixed $0<\delta<1/6$ this saves a power of $k$
over the elementary estimate when $L\ge k^{1/3}$ and
$k\le N\le k^{7/6-\delta}$. The application below uses sparse
sets with $N<k$.

\begin{proof}
We can assume $1\le S\le L$. Divisor bounds on integers of polynomial
size and fixed powers of $\log k$ are absorbed in $e^{O(M)}$.

The elementary estimate follows from
$|\lambda_f(n)|\le d(n)$ and $\avg{L_f^2}\ll\log k$.
When $N\ge k^{7/6}$ it already implies \eqref{sparse}, since
\[
 \sqrt{N/k}\,L^{5/12}S^{1/12}k^{-1/12}\ge \sqrt S .
\]
It remains to treat $N<k^{7/6}$, so $2N\le k^{6/5}$ for
sufficiently large $k$.

\lead{The oscillating kernel}
For $n\le k^{6/5}$, Lemmas 6.1 and 6.2 of \cite{BF2} give
\[
 \Delta_k(n)=\frac1{\sqrt n}\sum_{\substack{j+q=n\\j,q\ge1}}
   d(j)d(q)\phi_{k/2}(j/n)+O\left(\frac{d(n)}{k\sqrt n}\right).
\]
We use the formula numbers of the preprint \cite{BF2}.
Set
\[
 \theta(j,q)=2\arctan\sqrt{j/q},\qquad \kappa=(k-1)/2,\qquad
 F(\theta)=\sqrt{\sin\theta}\,\phi_{k/2}(\sin^2(\theta/2)).
\]
Substitution in \cite[(5.12), (5.16)--(5.18)]{BF2} and the symmetry
in (5.3) there give
\[
 F''+\left(\kappa^2+\frac1{4\sin^2\theta}\right)F=0,
 \qquad F'(\pi/2)=0 .
\]
Also $F(\pi/2)\ll k^{-1/2}$ by \cite[(5.15)]{BF2} and Stirling's
formula. On $0<\theta\le\pi/2$ variation of
constants gives
\[
 F(\theta)=F(\pi/2)\cos(\kappa(\theta-\pi/2))
 -\int_{\pi/2}^{\theta}\frac{\sin(\kappa(\theta-v))}{4\kappa\sin^2v}
                  F(v)\dd v .
\]
For our arguments $\sin\theta=2\sqrt{jq}/n\gg n^{-1/2}$. The
absolute integral of the kernel is $O((k\sin\theta)^{-1})=o(1)$
uniformly on the arc to the midpoint. Taking a supremum on this
arc bounds $F$ by $O(k^{-1/2})$, and the integral by
$O(k^{-3/2}/\sin\theta)$. Reflection handles the other half.

Since $(n\sin\theta)^{-1/2}=(4jq)^{-1/4}$, the remaining sums,
apart from factors $O(k^{-1/2})$, have the form
\begin{equation}\label{kernelrect}
 \sum_{j+q\equiv0\bmod m}
  \frac{d(j)d(q)}{(jq)^{1/4}}\,
        c_{(j+q)/m}\exp(\pm i\kappa\theta(j,q)).
\end{equation}
All coefficients outside the support are zero. The integrated
error per $n$ is $\ll e^{O(M)} k^{-3/2}\sqrt n$, since
$n\sum_{j+q=n}(jq)^{-3/4}\ll\sqrt n$. After summing in $l$,
both errors are admissible by $\|c\|_1\le\sqrt S\|c\|_2$,
$\sqrt S/k\le\sqrt N/k\le1$ and $\sqrt S/(\sqrt k N)\le1$.

\lead{A fourth power}
Use independent dyadic intervals $j\asymp U$, $q\asymp V$. We may
assume $U\le V$, so $V\asymp N$, since interchanging the variables
replaces $\theta$ by $\pi-\theta$. If $U<m$, summing first at
fixed $l$ gives a bound, including the factor $O(k^{-1/2})$, of
\[
 e^{O(M)}\sqrt{N/k}\,\|c\|_2\sqrt S\,(U/N)^{3/4}.
\]
This suffices since $U/N<1/L$. Otherwise split into
$j\equiv r$, $q\equiv-r\pmod m$. In these intervals form the matrix
\[
 A_r=\big(c_{(j+q)/m}\exp(i\kappa\theta(j,q))\big)_{j,q}.
\]
The other sign has the same proof. The two vectors of divisor
weights have norms at most $e^{O(M)} U^{1/4}/\sqrt m$ and
$e^{O(M)} V^{1/4}/\sqrt m$. By H\"older and
$\|A_r\|_{\op}^4\le\operatorname{tr}((A_r A_r^*)^2)$,
\eqref{kernelrect} on this box is bounded by
\begin{equation}\label{fourthbound}
 e^{O(M)}(UN)^{1/4}m^{-1/4}
   \left(\sum_{r\bmod m}\operatorname{tr}((A_r A_r^*)^2)\right)^{1/4}.
\end{equation}

In the trace expansion the four corners have coordinates
$j,j+mu$ and $q,q+mv$. Fix $l,u,v$ and set $q=ml-j$. Summing
over $r$ restores a single interval of consecutive integers $j$.
The absolute value of the coefficient is
\[
 C(l,u,v)=|c_l c_{l+u} c_{l+v} c_{l+u+v}|.
\]
If $uv=0$ the contribution is $O(N\|c\|_2^4)$. Otherwise, up to a
sign, the phase is
\[
 f(j)=\kappa\{\theta(j+mu,q+mv)-\theta(j+mu,q)
                       -\theta(j,q+mv)+\theta(j,q)\}.
\]

\lead{The derivative estimate}
Along the interval the derivative acts as
$\partial=\partial_j-\partial_q$. Direct differentiation gives
\[
 \partial\theta=(jq)^{-1/2},\quad
 \partial^2\theta=\frac{j-q}{2(jq)^{3/2}},\quad
 \partial^3\partial_j\partial_q\theta=
 \frac{15(j/q+q/j)-18}{16(jq)^{5/2}} .
\]
The last expression is positive throughout the rectangle and
$\gg N^{-5}$. Integrating it over the two shifts, and bounding
the second derivative at the four corners separately, gives
\[
 |f'''|\gg H/N^3,\qquad |f''|\ll kU^{-3/2}N^{-1/2},
 \qquad H=k|uv|/L^2 .
\]
Moreover $f''$ is monotone. For $H\ge1$ remove the interval
$|f''|<H^{2/3}/N^2$, of length $O(NH^{-1/3})$. On each remaining
dyadic strip $|f''|\asymp\lambda$ the second derivative test
gives $O(U\sqrt\lambda+\lambda^{-1/2})$. This is the classical van der Corput bound
\cite[Chapter 8]{IK}. The two terms are
$\ll \sqrt k (U/N)^{1/4}$ and $\ll NH^{-1/3}$, respectively.
There are $O(\log k)$ strips. Including $H<1$ by the trivial bound,
we have
\[
 \left|\sum_j e^{if(j)}\right|\ll (\sqrt k+NH^{-1/3})\log k .
\]

\lead{Summation over the shifts}
For fixed $u$,
$\sum_{l,v}C(l,u,v)=(\sum_l|c_l c_{l+u}|)^2\le\|c\|_2^4$.
Its sum over all $u$ is at most $\|c\|_2^2\|c\|_1^2\le S\|c\|_2^4$.
By symmetry the contribution of a box $|u|\asymp A$, $|v|\asymp B$
to $\sum C(l,u,v)|uv|^{-1/3}$ is
\[
 \ll (AB)^{-1/3}\min(A,B,S)\|c\|_2^4
 \le S^{1/3}\|c\|_2^4 .
\]
Thus the sum of traces in \eqref{fourthbound} is at most
\[
 e^{O(M)}N\|c\|_2^4
 \left(1+\frac{S\sqrt k}N+\frac{L^{2/3}S^{1/3}}{k^{1/3}}\right).
\]
Using $U\ll N$ and $N/m=L$ in \eqref{fourthbound} and restoring
the factor $k^{-1/2}$ gives \eqref{sparse}.
\end{proof}

\section{A sixth moment of the kernel matrices}\label{six}

A sixth power reduces the diagonal cost $L^{1/4}$ in
\eqref{sparse} to $L^{1/6}$. Its expansion contains differences
of two rectangle phases. We control their possible cancellation
by projecting a set where two derivatives are small onto a single
integer shift.

\begin{lemma}\label{sixth}
Let $m,L$ be positive integers, $N=mL$, $2N\le k^{9/10}$, and let $c\ne0$ be supported on
at most $S$ integers in $[L,2L)$. For $\sigma=0,1/3$ write
\begin{equation}\label{energy}
 \mathcal E_\sigma(c)=S\|c\|_2^6+
 \sum_{l_1+l_3+l_5=l_2+l_4+l_6}
 \left(\frac{L^2}{(1+|l_1-l_2|)(1+|l_4-l_5|)}\right)^\sigma
 \prod_{j=1}^6|c_{l_j}|.
\end{equation}
Then
\begin{equation}\label{sixestimate}
 \begin{aligned}
 \left|\sum_l c_l\Delta_k(ml)\right|^6
 &\le e^{O(M)}(N/k)^3 L
 \bigg\{\left(1+\frac{L^{5/4}}{k^{1/4}}\right)\|c\|_2^6\\
 &\hspace{32mm}+\frac{\sqrt k}N\mathcal E_0(c)
                  +\frac{L^{2/3}}{k^{5/12}}\mathcal E_{1/3}(c)\bigg\}.
 \end{aligned}
\end{equation}
\end{lemma}
The weights on the two differences record the loss in the
derivative test for short shifts. We estimate the two sums
together in Section~\ref{newprofile}.

\subsection{Two rectangle differences}\label{rectjets}
Use independent dyadic intervals with endpoints $2N,N,N/2,\ldots$
as in Appendix~\ref{fourth}. After interchanging the two variables
we have $j\asymp U$, $q\asymp N$, $U\le N$. Set
\[
 z=U/N,\qquad x=j/U,\qquad y=q/N,\qquad D=\partial_x-z\partial_y.
\]
Thus $1\le x\le2$, $1/2\le y\le2$ and $D$ differentiates in
$x$ with $j+q$ fixed. For $\theta$ in Appendix~\ref{fourth},
$D\theta(Ux,Ny)=\sqrt{z/(xy)}$. With
\[
 w=\frac{y-zx}{(xy)^{5/2}},\qquad V=(w,Dw,D^2w)^{\mathsf t}
\]
we find
\begin{equation}\label{jetdet}
 \begin{aligned}
 \partial_x\partial_y D^2\theta(Ux,Ny)&=-\tfrac38\sqrt z\,w,\\
 \det(V,V_x,V_y)&=
 \frac{5z(zx-y)(zx+y)(z^2x^2-14zxy+y^2)}
             {2(xy)^{21/2}} .
 \end{aligned}
\end{equation}
In particular $\|V\|\asymp1$, since $Dw$ is nonzero where $w=0$.

Work in a box of side at most $\eta R$ where $\eta>0$ is a
sufficiently small absolute constant and $R$ is comparable to the
distance to the three lines $y=zx$, $y=(7\pm4\sqrt3)zx$,
capped at one. Take $R=1$ for sufficiently small $z$.
For a rectangle based at $(x,y)$ and contained in this box, write
\[
 V(a,b)=\int_0^1\!\int_0^1 V(x+ta,y+ub)\dd t\dd u .
\]
For any two such rectangles we claim
\begin{equation}\label{separate}
 \|V(a,b)\times V(a',b')\|\gg R(|a-a'|+z|b-b'|).
\end{equation}
Divide by the component with largest absolute value at zero
offset and retain the other two coordinates. The denominator
stays bounded away from zero. At zero the differential of this
map of offsets is obtained by applying the differential of the
normalization to $V_x/2,V_y/2$. Its absolute determinant is
$|\det(V,V_x,V_y)|$ divided by four times the absolute cube
of the normalizing component.

Scale the second column of the differential by $1/z$. The
scaled matrix at zero has bounded norm and absolute determinant
$\gg R$ by \eqref{jetdet}, as at most one line can approach
the box. It varies by $O(\eta R)$ over the offsets. Indeed at
$z=0$ the vector is $y^{-3/2}$ times a function of $x$ alone,
so the normalized average is independent of $b$. Its
$b$-derivative and the first derivatives of that derivative
are $O(z)$ by smoothness. This justifies the scaling uniformly.
The least singular value at zero is $\gg R$. Integrating along
the segment between offsets and comparing with this fixed matrix
acting on $(a-a',z(b-b'))$ proves \eqref{separate}.

\subsection{The six entries}
Normalize $\|c\|_2=1$. In \eqref{kernelrect} retain the factor
$O(k^{-1/2})$ outside. The kernel errors and the case $U<m$
in Appendix~\ref{fourth} are admissible here as well, using at
most $L$ supported indices. For the remaining boxes use dyadic
subdivision in $(x,y)$ until the side is at most $\eta$ times
the capped distance to the lines, stopping also at side
$\asymp\eta/L$. There are $O_\eta(1/R)$ accepted boxes per
scale, by the area of a strip of width $O(R)$ and the failure
of the parent box to pass the test. For small $z$ use a bounded
number of fixed boxes. Any leftover region lies within $O(1/L)$
of the lines, where $U\asymp N$. Each $j+q=ml$ meets it in
$O(1+N/L)$ integers by transversality. Its contribution, with
the kernel factor, is $\ll e^{O(M)}\sqrt{N/k}\sqrt L/L$.

In an accepted box $RU\gg m$. Restrict the matrices $A_r$ of
Appendix~\ref{fourth} to this box. The norms of the divisor
vectors are at most $e^{O(M)}\sqrt{R/m}$ times $U^{1/4}$ and
$N^{1/4}$, respectively. By H\"older the sum before restoring
the kernel factor is bounded by
\begin{equation}\label{sixholder}
 e^{O(M)} R(UN)^{1/4}m^{-1/6}
 \left(\sum_{r\bmod m}\operatorname{tr}((A_r A_r^*)^3)\right)^{1/6}.
\end{equation}
It suffices to bound the sum of traces by $Ne^{O(M)}$ times
the expression in braces in \eqref{sixestimate}.

Use rows $j+m\alpha,j,j+m\gamma$ and columns
$q+m\beta,q+m\delta,q$, with $q=ml-j$. The six coefficient
indices in cyclic order are
\begin{equation}\label{edges}
 l+\alpha+\beta,\quad l+\beta,\quad l+\delta,\quad
 l+\gamma+\delta,\quad l+\gamma,\quad l+\alpha .
\end{equation}
Their odd and even sums are equal. They determine all five
parameters, since $l$ is the second plus the sixth minus the
first entry. Write $C$ for the absolute product of the six
coefficients. For each tuple the sum over residues restores one
interval of consecutive $j$. Write its phase as a function of
$x=j/U$, so $y=l/L-zx$. Up to sign this is
\[
 f(x)=\kappa(\Delta_{\alpha,\beta}-\Delta_{\gamma,\delta})\theta,
 \qquad
 \Delta_{a,b}\theta=
 \theta(j+ma,q+mb)-\theta(j+ma,q)-\theta(j,q+mb)+\theta(j,q).
\]
If two rows or two columns coincide, a squared coefficient
is left over from a single rectangle. For instance if
$\alpha=0$, the sum over $\beta$ of $|c_{l+\beta}|^2$ is at
most one, and the rectangle estimate is uniform in the extra
interval restriction. By Appendix~\ref{fourth} all repetitions
together cost at most
\[
 e^{O(M)}(N+S\sqrt k+NL k^{-1/3}),
\]
which suffices since $\mathcal E_0(c)\ge S$. We henceforth use
distinct rows and distinct columns.

\subsection{A single derivative threshold}
By cyclic relabeling, take the base column at an extreme whose
distances to the other two columns are both at least half their
diameter. There are only three choices. On dyadic ranges write
\[
 \max(|\alpha|,|\gamma|)\asymp A\ll zRL,\qquad
 |\beta|\asymp|\delta|\asymp B\ll RL,\qquad
 \Lambda=\frac{kAB}{\sqrt z\,L^2}.
\]
For every $x$ in the interval,
\begin{equation}\label{jetbounds}
 \Lambda zR|\beta-\delta|/L
 \ll \max_{2\le i\le4}|f^{(i)}(x)|\ll\Lambda\ll k .
\end{equation}
Indeed by \eqref{jetdet} the vector of the three derivatives
is, up to sign, $3\kappa/(8\sqrt z L^2)$ times
\[
 \alpha\beta V(\alpha/(zL),\beta/L)
   -\gamma\delta V(\gamma/(zL),\delta/L).
\]
Take the vector product with the vector having the smaller
absolute coefficient, and use \eqref{separate}.

Call the tuple exceptional if somewhere on the interval
\begin{equation}\label{flat}
 \max(|f''(x)|,|f'''(x)|)\le\Lambda k^{1/4}/L^2.
\end{equation}
Otherwise the second and third derivatives already suffice.
In fact
\begin{equation}\label{goodtest}
 \left|\sum_j e^{if(j/U)}\right|
 \ll\log k\left(\sqrt k+
 U\begin{cases}
 (\Lambda k^{1/4}/L^2)^{-1/3},&\text{ordinary tuples},\\
 (\Lambda zR|\beta-\delta|/L)^{-1/4},&\text{exceptional tuples}.
 \end{cases}\right)
\end{equation}
To see this, suppose $\max_{2\le i\le r}|f^{(i)}|\gg H$ for
$r=3$ or $4$, taking $H$ to be the corresponding base in the
display. In the ordinary case the threshold cannot exceed a
constant times $\Lambda$, by \eqref{jetbounds}. For $H\le1$ use the trivial bound. For larger $H$
remove $|f''|<c_1 H^{2/r}$ with $c_1$ small. On each removed
piece either $|f'''|\gg H$ or, for $r=4$, $|f^{(4)}|\gg H$.
Its length in $x$ is $O(H^{-1/r})$ by the mean value theorem
or the second difference at the endpoints and midpoint. On
the remaining dyadic ranges $|f''|\asymp v$ the second
derivative test gives $O(\sqrt v+U/\sqrt v)$. This proves
\eqref{goodtest} since $v\ll k$.

All sign comparisons of positive-order derivatives above use
only a bounded number of intervals per range. Indeed the
derivatives involve rational functions and square roots of
polynomials of bounded degree. Isolating radicals and checking
signs before squaring gives a bounded number of polynomial
sign conditions of bounded degrees. This also holds jointly
in $x$ and a real shift, as used below.

\subsection{Projection onto a single shift}\label{net}
Fix $l,\beta,\delta,\gamma$. The number of integer $\alpha$
for which \eqref{flat} is possible is
\begin{equation}\label{exception}
 \ll 1+Ak^{1/4}/(RL^2).
\end{equation}
The same holds with the roles of $\alpha,\gamma$ reversed.
To prove the bound, first discard the restrictions that the six
indices in \eqref{edges} lie in the support of the coefficients.
Allow real shifts satisfying only the box and dyadic restrictions
and \eqref{flat}. We count integer shifts in this larger projection
and restore the coefficients in Cauchy--Schwarz below. At fixed
$x$, the box restricts $\alpha$ to an interval on which
\[
 |\partial_\alpha f''|\gg\Lambda R/A .
\]
By \eqref{jetdet} this derivative is an edge integral of $w$
times a factor of size $\asymp\Lambda/A$. Throughout the box
$w$ has fixed sign and absolute value $\gg R$. In particular
each vertical fibre of \eqref{flat} has width $O(Ak^{1/4}/(RL^2))$.

Split the set in the $(x,\alpha)$ plane into a bounded number
of cells over the $x$-axis. On each nonvertical cell take a
boundary graph $\alpha=u(x)$, smooth in its interior, so that
$f''(x,u(x))$ is monotone after further subdivision. The
inequalities hold on the graph by continuity. By the chain rule,
\[
 \frac{\Lambda R}{A}\int |u'(x)|\dd x
 \ll \int\left|\frac{\mathrm d}{\mathrm dx} f''(x,u(x))\right|\dd x
         +\int|f'''(x,u(x))|\dd x
 \ll \Lambda k^{1/4}/L^2,
\]
since the first integral is a total variation and the $x$-range
is bounded. Combining the graph variation and the fibre width
gives \eqref{exception}, also for vertical cells.

For completeness, factor the polynomials defining the sign
conditions into distinct irreducibles. Cut the $x$-axis at the
zeros of factors depending only on $x$, of leading coefficients
in $\alpha$, of discriminants and of pairwise resultants of the
other factors. The nonconstant factors in $\alpha$ are coprime
and separable over $\mathbb R(x)$, so there are only $O(1)$ cuts.
Between cuts their real roots form ordered smooth graphs, and
all signs are constant on each graph and each intervening
strip. To impose monotonicity on a boundary $P(x,\alpha)=0$,
use $u'=-P_x/P_\alpha$ in the derivative of $f''(x,u(x))$.
Eliminate radicals as before. Every new polynomial either
vanishes on the graph or has only boundedly many intersections
with it by its resultant with $P$. This proves the required
uniform subdivision.

Set $p_b^2=\sum_n|c_nc_{n+b}|^2$, so $\sum_b p_b^2=1$.
For fixed $l,\beta,\delta$, Cauchy--Schwarz in $\alpha,\gamma$
and the two multiplicity bounds \eqref{exception} give a sum
$\ll (1+Ak^{1/4}/(RL^2))p_\beta p_\delta$ for the four factors
involving the row shifts. Sum the remaining factors using
$\sum_l|c_{l+\beta}c_{l+\delta}|\le1$. Thus
\[
 \sum_{\rm exceptional}\frac C{|\beta-\delta|^{1/4}}
 \ll (1+Ak^{1/4}/(RL^2))
   \sum_{0<|\beta-\delta|\ll B}\frac{p_\beta p_\delta}{|\beta-\delta|^{1/4}}
 \ll B^{3/4}(1+Ak^{1/4}/(RL^2)).
\]

\lead{Completion of the estimate}
The $\sqrt k$ term in \eqref{goodtest} costs at most
$\sqrt k\,\mathcal E_0(c)$ apart from logarithms. For exceptional
tuples the other term costs, in units of $Nk^{-1/4}$,
\[
 \ll z^{7/8}L^{3/4}R^{-1/4} A^{-1/4}B^{1/2}(1+Ak^{1/4}/(RL^2))
 \ll L^{5/4}+k^{1/4}
\]
by $1\le A,B\ll RL$. For ordinary tuples the first two indices
in \eqref{edges} differ by $O(A)$, the fourth and fifth by
$O(B)$. Consequently
\[
 U(\Lambda k^{1/4}/L^2)^{-1/3}\sum C
 \ll N k^{-5/12}L^{2/3}
       \left(\frac{L^2}{AB}\right)^{1/3}\sum C
 \ll N k^{-5/12}L^{2/3}\mathcal E_{1/3}(c).
\]
This proves the required bound in \eqref{sixholder}. Sum over
the boxes, absorbing the dyadic costs into $e^{O(M)}$, and
restore $k^{-1/2}$ to obtain \eqref{sixestimate}. \hfill$\square$

\section{Resonators at the endpoints}\label{actual}

\subsection{Counting the indices}
In this appendix and the next put
\[
 E=\log_2 k-\log_3 k,\qquad W=\frac{\log k}{E}.
\]
In particular $e^E=M\sim W$. The lower limit $e^E$ permits
bounded coefficients at the first primes. Some of them need
not tend to zero, so we keep the local normalizations exactly.

For an interval $I$ let $h_I,d_I$ denote the integrals defining
$h,d$ in \eqref{costs} restricted to $I$. Take $g$ as in
Section~\ref{res}, and put
\[
 t_p=\frac{\log p}E,\qquad
 u_p=\ee\rho\frac{\sqrt W\,g(t_p)}{2\sqrt p}\quad (1<t_p\le E),
 \qquad
 \tau=\sum_p\frac{2u_p}{(1+u_p^2)\sqrt p}.
\]
Here $1/2\le\rho\le1$. Cut at the finitely many fixed endpoints
in use and subdivide each piece into equal bins of width between
$1/2$ and $1$ in $\log p$. At a common endpoint use the left
bin and the left limit of $g$. Changing the value at finitely
many endpoints costs $O(1)$ in $\sum u_p^2$ and $O(E)$ in
$\sum u_p^2\log p$, since $g(t)\ll1/t$ and $p>e^E$. Use $V_j,R_j,P$ from Section~\ref{res} with
$m_j=\lceil(1+1/E)V_j\rceil$, and denote by $P_I$ the product of
the normalized squares on the bins in $I$. The intervals used
for $h_I,d_I$ may be unbounded. The prime products always end
at $t_p=E$.

\begin{lemma}\label{costlemma}
Uniformly in $\rho$,
\[
 \tau=\ee\rho c\sqrt W+O(\sqrt W/E).
\]
Writing $P_I=\sum a_n\lambda_f(n)$, we have
\begin{equation}\label{support}
 \begin{aligned}
 \log\max\{n:a_n\ne0\}&\le \rho^2h_I {\log k}+O(W),\\
 \log\#\{n:a_n\ne0\}&\le \rho^2(h_I-d_I){\log k}+O(W),\\
 \sum_n|a_n|^2&\le e^{O(W)} .
 \end{aligned}
\end{equation}
The same upper bounds hold after multiplication by a Hecke
polynomial of length and supremum on the model space at most
$e^{O(W)}$.
\end{lemma}

\begin{proof}
Let $t_j$ be the right endpoint of a bin. By the prime number
theorem with its classical error term, uniformly in the bins,
\[
 V_j\asymp\frac{W}{E t_j^3},\quad
 \sum_{t_p\in I}u_p^2=\frac{\rho^2d_I}2 W+O(W/E),\quad
 \sum_{t_p\in I}u_p^2\log p=\frac{\rho^2h_I}2 {\log k}+O(W).
\]
Indeed the measure $\sum 1/p$ in a bin is its integral
$\int\dd t/t$ with relative error $O(E^{-2})$, and $g$ varies
by a relative $O(1/E)$ within the bin. The omitted tails in
$h_I,d_I$ are $O(1/E),O(1/E^2)$, respectively. We also have
\begin{equation}\label{smallmom}
 \sum_p (|u_p|^3+u_p^4)\ll W/E,\quad
 \sum_p u_p^2/p\ll 1/E,\quad
 \sum_p |u_p|^3/\sqrt p\ll\sqrt W/E .
\end{equation}
These follow by partial summation from $p>e^E\asymp W$ and
$|u_p|\ll\sqrt{W/p}$. The last estimate gives the stated
formula for $\tau$ after replacing $1+u_p^2$ by $1$.

Each bin contributes at most $2m_j$ prime occurrences. Summing
$2m_jEt_j$ gives the first bound in \eqref{support}. The mesh
and the extra $V_j/E$ cost $O(W)$, and rounding costs $O(E^4)$.
The logarithm of the number of choices is bounded per bin by
\[
 \log\binom{\pi(e^{Et_j})+2m_j}{2m_j}
 \le 2m_j\{(t_j-1)E+O(1+\log t_j)\}.
\]
Here $\pi(e^{Et_j})/m_j\ll e^{(t_j-1)E}t_j^2$ and
$\sum_j m_j(1+\log t_j)\ll W$. This proves the second bound.
For the last use orthogonality and restore all monomials after
taking absolute values, since their $\mu_0$ moments are nonnegative.
Thus
\[
 \sum_n|a_n|^2=\EE_0P_I^2
 \le \prod_{t_p\in I}\frac{1+6u_p^2+2u_p^4}{(1+u_p^2)^2}
 \le e^{O(W)} .
\]
Multiplication costs at most the supremum in the norm bound.
For the first two bounds use \eqref{hecke} and $d(n)\le e^{O(M)}$
for $n\le k^{O(1)}$.
\end{proof}

\subsection{Concentration and the size of the weight}\label{newtilt}
For $S_{j,1},S_{j,2}$ as in Section~\ref{conditions} define
\[
 S_{j,1}^0=\sum_{p\ {\rm in}\ j}\frac{2u_p^2}{1+u_p^2},\qquad
 S_{j,2}^0=\sum_{p\ {\rm in}\ j}\frac{u_p^2(1+2u_p^2)}{1+u_p^2},\qquad
 D_0=\frac{E^4}{W^2}\sum_j\sum_{l=1}^2 (S_{j,l}-S_{j,l}^0)^2.
\]
We shall use the following model estimates, uniform for $|w|\le1/\log k$,
\begin{equation}\label{tilts}
 \begin{aligned}
 \EE_0 P&=1+o(1),&
 \EE_1 P&=(1+o(1))e^\tau,&
 \EE_{2,w}P&=(1+o(1))e^{2\tau},\\
 \EE_i(PD_0)&\ll (E^4/W)\EE_iP\quad(i=0,1).
 \end{aligned}
\end{equation}
For the first line apply the exact local factors of
Section~\ref{expect}. The logarithmic errors are
$O(\sum u_p^2/p)=o(1)$ and
$\sum |u_p|(\log p)/\sqrt p\ll\sqrt W E\log(2E)=o({\log k})$.
For the second line, before the cutoffs, $S_{j,1}^0,S_{j,2}^0$ are
precisely the means under the normalized $\mu_0$ tilt.
Changing to the $\mu_1$ tilt changes the means in total absolute
value by $O(\sum_p(|u_p|+u_p^2)/\sqrt p)=O(\sqrt W)$,
since the single-prime density changes by $1+O(p^{-1/2})$.
Independence and boundedness give a sum of variances $O(W)$
under either tilt.

To justify the cutoffs in both lines, apply the positive
pair expansion of Section~\ref{expect}. The inclusion probability
in either member of the pair is at most
\[
 u_p^2\{1+O(1/p+1/(|u_p|\sqrt p))\}=u_p^2(1+o(1/E))
\]
as an upper bound, using $\min |u_p|\sqrt p\gg\sqrt W/E$.
Since $\min V_j\gg W/E^4$, Bernstein's inequality gives a total
discarded fraction $\ll\exp(-c_1 W/E^6)$ for some $c_1>0$.
This absorbs $e^{O(\sqrt W)}$ from a sign change. For the real
tilts apply Cauchy--Schwarz to the discarded part of $R$, whose
normalized squared norm is bounded by the same positive pair
sum. This remains valid with a multiplier of supremum
$\exp(O(E^2))$, in particular $D_0$. This proves \eqref{tilts}.
The first line applies to any union of bins with the corresponding
partial score.

We only need an upper bound on the weight. On $D_0\le1$,
simultaneously for the intervals in use,
\begin{equation}\label{windowmax}
 P_I\le\exp\{\rho^2d_I W+O(W/E)\}.
\end{equation}
Indeed, by Cauchy--Schwarz over $O(E^2)$ bins and \eqref{smallmom},
\[
 \sum_j(|S_{j,1}-2V_j|+|S_{j,2}-V_j|)\ll W/E .
\]
The inequality $\log|1+z|\le\Re(z-z^2/2)+O(|z|^3)$ holds
for all complex $z$, by Taylor expansion near zero and a direct
upper bound elsewhere. On $|z|=1$,
$2\Re z-\Re(z^2)/2=3/2-(1-\Re z)^2$.
Cauchy's estimate for the first $m_j+1$ coefficients of
$\prod_{p\ {\rm in}\ j}(1+zu_p\lambda_f(p))$ therefore yields
\[
 \log |R_j|\le\log(m_j+1)+\tfrac32 V_j+
 O\left(|S_{j,1}-2V_j|+|S_{j,2}-V_j|+\sum_{p\ {\rm in}\ j}|u_p|^3\right).
\]
Sum over the bins, double, and subtract
$\sum_{t_p\in I}\log(1+u_p^2)=\sum_{t_p\in I}u_p^2+O(W/E)$.
This proves \eqref{windowmax}, also when a factor vanishes.

\subsection{The two one-sided bounds}\label{twosidedproof}
Let $s_0=1.35375996\ldots$ be the unique solution on $(1,\infty)$
of $\log(2-1/s_0)=s_0/(2(2s_0-1)^2)$.
Here $C_*=\sqrt{\log(2-1/s_0)}+\sqrt{2/s_0}$ and we take
\begin{equation}\label{twoprofile}
 g_*(t)=
 \begin{cases}
 ((2t-1)\sqrt{\log(2-1/s_0)})^{-1},&1<t\le s_0,\\
 \sqrt{2s_0}/t,&t>s_0 .
 \end{cases}
\end{equation}
With $I=(1,s_0]$ one has
\[
 \int_1^\infty g_*(t)\frac{\dd t}t=C_*,
 \qquad h_{I^c}=1,\qquad 2h_I-d_I=\tfrac12 .
\]
Indeed $\int_1^s\dd t/(t(2t-1))=\log(2-1/s)$.
Cauchy--Schwarz with weight $2-1/t$ on $I$ and weight $1$ on
$I^c$ gives these functions at equality for the indicated costs.
Differentiating the resulting sum of square roots gives the
equation for $s_0$. Its left side increases and its right side
decreases, so this is the unique maximum.

By \eqref{newscale} the endpoint scale is $R_k=(1-A/E)\sqrt W$.
Fix the profile, its partition and the constants in the length
and supremum bounds for the auxiliary factors. Choose $B$
sufficiently large in terms of these data, then $A$ sufficiently
large in terms of them and $B$. For any prescribed
$\tau=\ee cR_k+O((\log_2 k)^2)$ we can then take
\begin{equation}\label{room}
 \rho=1-O(1/E),\qquad \rho\le1-B/E .
\end{equation}
This follows from Lemma~\ref{costlemma} and continuity, by
bracketing with $1-(A\pm C)/E$ for fixed sufficiently large $C$.
The losses $O(W)$ in \eqref{support} are uniform in $\rho$.
For Theorems~\ref{uncond} and~\ref{grhmain} we make a single
choice of $A$ for the finitely many endpoint profiles and
auxiliary bounds used in the proofs.

With $g=g_*$ take $\tau=\ee(C_*R_k+{\log_3 k})$. Then
\begin{equation}\label{ordinaryfirst}
 \avg{PF}=\EE_0(PF)+O(e^{-W}),\qquad
 \avg{L_fPF}=2\EE_1(PF)+O(e^{-W})
\end{equation}
for $F=1,D_0$. In fact the same proof applies to any of the
fixed list of multipliers below of length and supremum $e^{O(W)}$,
where $B$ is chosen after fixing the constants in these bounds.
The ordinary trace follows from $h_I+h_{I^c}<3/2$ and
Appendix~\ref{inputs}. For the mixed trace take $P_{I^c}F$ on the
row side and $P_I$ on the column side of Lemma~\ref{lem:bilin}.
By \eqref{support} the squared error is at most
\[
 e^{O(W)}\left(k^{\rho^2-1}+k^{3(\rho^2-1)/2}\right).
\]
Here the version for products of Hecke eigenvalues allows shared
prime factors. Condition \eqref{room} makes this $O(e^{-2W})$.

For the negative sign \eqref{tilts} gives $P$ mass $1-o(1)$ on
$D_0\le1$. The part with $L_f>e^{-C_*R_k}$ has mass $O(e^{-{\log_3 k}})$
by \eqref{ordinaryfirst}. For the positive sign the $L_fP$ mass
on $D_0\le1$ is $(2+o(1))e^\tau$, and the part below $e^{C_*R_k}$
has mass $O(e^{\tau-{\log_3 k}})$. In the first case \eqref{windowmax}
and the bound for $w_f$ give at least
$k\exp(-(d+o(1))W)$ forms.

Here $d=d_I+1/(2s_0)=0.761748\ldots$.
The positive mass estimate above will be converted into a
count in Lemma~\ref{largenumber} using a second square weight.

\subsection{Transferring the second moment}\label{transfer}
Split the primes at $t=s>1$. Write $h_s,d_s$ for the parts
of $h,d$ coming from $t>s$.
For the moment absorb $\rho$ into $g$, so that all four costs
$h,d,h_s,d_s$ include the factor $\rho^2$. We claim that the
conditions for the second trace furnished by Lemma~\ref{grouped} are
\begin{equation}\label{criterion}
 \begin{gathered}
 h<9/10,\qquad 2h-d-h_s/2+d_s<1,\\
 2h-d-h/2+d_s/2<3/4,\qquad 2h-d+5d_s/6<7/6 .
 \end{gathered}
\end{equation}
With fixed strict inequalities we obtain a power saving. At a
moving endpoint it suffices that $h$ stay a fixed distance below
$9/10$ and the three other gaps exceed a sufficiently large
constant times $1/E$.

Indeed let $F$ use only primes outside the upper part of the
resonator, with length and model supremum $\le e^{O(W)}$.
Expand $P_{(1,s]}F$ in $m$ and $P_{(s,\infty)}$ in $l$.
These indices are coprime. The two coefficient norms are
$\le e^{O(W)}$ by Lemma~\ref{costlemma}. For each $m$ and dyadic
range $[L,2L)$ use \eqref{sparse}, with
\[
 N=mL\le k^h e^{O(W)},\quad L\le k^{h_s} e^{O(W)},\quad
 S\le k^{h_s-d_s}e^{O(W)}.
\]
With the coefficient norm held fixed, the bound in \eqref{sparse}
is increasing in $N,L,S$
after multiplication out. Sum absolutely in $m$, using
Cauchy--Schwarz and at most $k^{h-d-h_s+d_s}e^{O(W)}$ choices.
The square of the total error is at most
\[
 e^{O(W)} k^{2h-d-h_s/2+d_s-1}
 \left(1+k^{h_s-d_s+1/2-h}+k^{h_s-d_s/3-1/3}\right)^{1/2}.
\]
The three exponents obtained upon expansion give exactly
\eqref{criterion}. The ordinary and first moments use the short
formulas directly. Thus with the indicated gaps we may use all
three model main terms with absolute errors $O(e^{-W})$.

We record the fixed-margin version for later use. For the original
choice of $\sqrt M$ in place of $\Phi$ in Section~\ref{res}, the same calculation holds
with $\rho=1$ in the costs and $e^{O(W)}$ replaced by $k^{o(1)}$.
This also applies to profiles restricted to a fixed $1<t\le U$,
bounded above and below there, with the rest of the primes omitted.
Indeed the bins of Section~\ref{res} have width $\asymp 1/{\log_3 k}$ in
$t$, $V_j\gg M/(\log_3 k)^4$, and $\sum V_j=O(M)$. The same binomial bound
as in Lemma~\ref{costlemma} gives per occurrence
$(t_j-1){\log_2 k}+O(1+\log_4 k)$, with mesh error $O({\log k}/{\log_3 k})$ in total.
The norm proof is unchanged. If the inequalities in
\eqref{criterion} have fixed slack, we may even use auxiliary
polynomials of length and supremum $k^{\eta+o(1)}$ for sufficiently
small fixed $\eta>0$. The support size, length and norm bounds for
the lower part then increase by at most $k^{\eta+o(1)}$ each.
This changes the exponents of the errors by $O(\eta)$, and a
fixed power saving remains.

\lead{Choice of the profile}
Using only \eqref{t2} gives the constraint $2h-d<1$ and hence,
by Cauchy--Schwarz, $c\le\sqrt{2\log2}$. In the second inequality
of \eqref{criterion} the weight in the quadratic integral changes
from $2-1/t$ on the lower interval to $3/2$ on the upper interval.
To minimize this cost pointwise one switches at $s=2$.
Cauchy--Schwarz then gives
\[
 c^2\le 2(2h-d-h_s/2+d_s)
 \left(\int_1^2\frac{\dd t}{t(2t-1)}
             +\frac23\int_2^\infty\frac{\dd t}{t^2}\right).
\]
The quantity in parentheses is $\log(3/2)+1/3$. Equality at
unit cost gives the following function with $C_4=\sqrt{2\log(3/2)+2/3}=1.21556442\ldots$,
\begin{equation}\label{gplus}
 g_4(t)=\frac2{C_4}
 \begin{cases}
  (2t-1)^{-1},&1<t\le2,\\
  2/(3t),&t>2 .
 \end{cases}
\end{equation}
Its integral against $\dd t/t$ is $C_4$. In the unscaled costs,
\[
 d_s=\frac1{9C_4^2}=0.075197\ldots,\qquad
 h_s=4d_s,\qquad h=10d_s,\qquad d=19d_s-1 .
\]
The last three left sides of \eqref{criterion} are respectively
$1$, $1-7d_s/2<3/4$ and $1+11d_s/6<7/6$.
Returning to the notation of Lemma~\ref{costlemma}, multiplication
by $\rho$ as in \eqref{room} supplies the required gaps.
The pointwise condition fails at this profile
since $2h-d=1+d_s$ before scaling.

\lead{Minimum length at a fixed target}
Cauchy--Schwarz in \eqref{costs} gives
\[
 c^2\le\int_1^\infty g(t)^2\dd t\int_1^\infty\frac{\dd t}{t^2}=2h .
\]
Equality forces $g(t)=c/t$ almost everywhere, and then $d=c^2/4$.
Thus $c/t$ minimizes the length. A longer square can have a
smaller counting loss. For $g(t)=c/t$ take $s=(3+\sqrt5)/2$.
The last three left sides of \eqref{criterion} become
\[
 \frac{c^2}4(3-1/s+1/s^2),\qquad
 c^2(1/2+1/(8s^2)),\qquad c^2(3/4+5/(24s^2)).
\]
At $c=C_0:=\sqrt{1+1/\sqrt5}$ the first two reach their limits
and the third has fixed slack. Again \eqref{room} suffices.

\lead{Improving the count in a bounded interval}
We use the bins of Lemma~\ref{costlemma} and evaluate all
costs at $\rho=1$ in the following calculation. For the family in
Section~\ref{frontier} write $a=e^r-1$. Direct integration gives
\begin{equation}\label{tailcosts}
 h_s=\frac{c^2 a^2}{2r^2(s+a)},\qquad
 d_s=\frac{c^2}{2r^2}
     \left(\log(1+a/s)-\frac{a}{s+a}\right).
\end{equation}
At $s=1$ these are $h,d$. For $r=3/2$ we have
\[
 d=\frac{1+2e^{-3/2}}9\,c^2.
\]
Take $s=8$. At $c=1$ the four left sides of \eqref{criterion}
are, in order,
\[
 0.60107094\ldots,\quad 0.93704243\ldots,\quad
 0.74736343\ldots,\quad 1.05220065\ldots .
\]
They are strictly below $9/10,1,3/4,7/6$, respectively,
and each scales by $c^2$. For example the third is
$3h/2-d+d_s/2<0.74737$ at $c=1$. These comparisons follow
from \eqref{tailcosts} using $4.481689<e^{3/2}<4.481690$ and
the logarithm bounds in Section~\ref{newprofile}.
Thus the error after taking the square root is
$\ll k^{-0.00131+O(\eta)+o(1)}$ for $0<c\le1$, even with
auxiliary factors of length and supremum at most $k^\eta$
as in the proof of Proposition~\ref{bounded}. Fix $\eta>0$
small enough to retain a power saving. The ordinary and first
traces are short since $h<0.602$.

There is also a proof using only the pointwise formula
\eqref{t2} for the second trace. Take $r=4/3$. By \eqref{integrals},
\[
 d=\frac{3+9e^{-4/3}}{32}\,c^2,\qquad
 2h-d=(0.98932488\ldots)c^2 .
\]
A multiplier of length and supremum at most $k^\eta$ increases
the length and the support size in \eqref{support} by at most
$k^{\eta+o(1)}$ each, by Hecke multiplication. Orthogonality
bounds the increase in the coefficient norm by $k^\eta$.
Cauchy--Schwarz on the support therefore bounds the total error by
\[
 k^{(h-1)/2}\,k^{(h-d)/2}\,k^{O(\eta)+o(1)}
 \le k^{-0.00533+O(\eta)+o(1)}\qquad(0<c\le1).
\]
Here too $h<1$ leaves a fixed margin for the first trace.

Finally, for any fixed $0<c<C_0$, \eqref{criterion} holds
strictly at $r=0$ and $s=(3+\sqrt5)/2$. By continuity it
still holds for sufficiently small $r>0$ depending on $c$.
Since
\[
 \frac{d}{c^2}=\frac14-\frac r{12}+O(r^2),
\]
we obtain a strict improvement throughout this open range.

\subsection{Short intervals and additive relations}\label{newprofile}

Keep the convention of Section~\ref{transfer} that costs include
$\rho^2$. Split at $s\ge2$. A condition involving just the
upper interval will allow the same saving for both sums
in \eqref{energy}.

\begin{lemma}\label{localcap}
Let $P_{(s,\infty)}=\sum_n c_n\lambda_f(n)$. On $[L,2L)$
take $v_l=c_{bl}$ for a fixed integer $b\ge1$, allowing
arbitrary further restrictions. In \eqref{energy} take
$S=k^{h_s-d_s}e^{O(W)}$, with a sufficiently large constant.
Suppose there is a final interval $I\subset(s,\infty)$ with
\begin{equation}\label{tailtest}
 h_I=9d_s/2,\qquad d_I\le h_I/6 ,
\end{equation}
with the same scaling by $\rho^2$ as for $h_s,d_s$. Then
\begin{equation}\label{fouriergain}
 \mathcal E_0(v)\le\mathcal E_{1/3}(v)\le S^2 k^{-d_s} .
\end{equation}
Without \eqref{tailtest} both sums are $\le S^2$.
\end{lemma}

\begin{proof}
In this proof $\lesssim$ allows a factor $e^{O(W)}$ and all
logarithms of integer sizes in exponents of $k$ are taken to
base $k$. An admissible integer is cube-free, has all its primes
in the upper bins and has at most $2m_j$ prime factors counted
with multiplicity in bin $j$. The support of the square has
these properties, and every divisor inherits them. For the
half bounds replace $2m_j$ by $m_j$. The full bounds allow
total logarithmic size $h_s+O(1/E)$ by Lemma~\ref{costlemma}.

\lead{Counting divisors}
For fixed occurrence counts $r_j\le2m_j$ the natural logarithm
of the number of choices is at most
$\sum_j r_j(t_j-1)E+O(W)$, by the binomial estimate in
Lemma~\ref{costlemma}. Indeed $r_j\log(2m_j/r_j)=O(m_j)$ for
$r_j>0$, and summing over count vectors costs $e^{O(E^2\log W)}$.

List the $2m_j$ available places in each bin in order of
decreasing $t_j$ over all bins, giving each place size $Et_j/{\log k}$.
Leaving a place unused saves its size times $1-1/t_j$ in
the exponent of $k$. This factor is at least $1/2$. On the
initial segment of size $9d_s/2$ it averages at least
$5/6-O(1/E)$ by \eqref{tailtest} and the prime sums of
Lemma~\ref{costlemma}. It is nonincreasing along the list, so the same lower
bound holds on every shorter initial segment. Fractional
places at the boundary have negligible cost.
Thus if the total unused size is at least $u$ and the first
$v$ units of size are unused, the number of possibilities is
\begin{equation}\label{deficit}
 \lesssim k^{h_s-d_s-u/2-\min(v,9d_s/2)/3}.
\end{equation}
For the half bounds halve $h_s-d_s$ and $9d_s/2$, measuring
$u,v$ in the shorter list. Errors $O(1/E)$ in the sizes
are harmless. Without \eqref{tailtest} omit the minimum term.

For $1\le H\le L$ put $k^u=L/H$. From an admissible
$l\in[L,2L)$ remove the largest primes first until
their product first reaches $k^u$. The product is at most
$k^ue^{E^2}$. The retained divisor is at least $He^{-E^2}$
and has $O(e^{E^2})$ multiples in any interval of length $H$.
The first $u-O(1/E)$ units are unused by this divisor, since
the removed primes precede all those retained. Places missing
from $l$ only increase the unused size, and within the last
bin the unused places may be put first. By \eqref{deficit},
for any such interval $J$,
\begin{equation}\label{cap}
 \#\{l\in J:v_l\ne0\}\lesssim k^{h_s-d_s-u/2-\min(u,9d_s/2)/3}.
\end{equation}
Again the basic bound omits the minimum term. For the sharper
estimate assume \eqref{tailtest} in the next steps.

\lead{A positive majorant}
Put $w(n)=(e^{E\Omega(n)}/n)^{1/2}$.
Restoring all degrees after taking absolute values in the
square gives $|c_n|\lesssim w(n)$ on its support. In fact
each prime of exponent one contributes at most $2|u_p|$,
each of exponent two at most $u_p^2$, and $\Omega(n)=O(W)$.
Here $W\asymp e^E$ and all the primes exceed $e^{2E}$,
so $w(bl)\le w(l)$. Also, over admissible indices,
\begin{equation}\label{gcdnorm}
 \sum_{n:\,g\mid n}w(n)^2\lesssim g^{-1/2}.
\end{equation}
The sum vanishes unless $g$ is admissible. Factor out
$w(g)^2\le g^{-1/2}$ and enlarge the range of $n/g$ to all
admissible integers. The contribution of bin $j$ is at most
\[
 \sum_{r\le 2m_j}\frac{2^r}{r!}
       \left(e^E\sum_{p\ {\rm in}\ j}\frac1p\right)^r
 \le \exp\{O(m_j(1+\log t_j))\}.
\]
Indeed each multiset has at least $r!/2^r$ orderings since
the multiplicities are at most two. For the last inequality
use $e^E\sum_{p\ {\rm in}\ j}1/p\ll m_j t_j^2$ and bound
$t_j^{2r}$ by $t_j^{4m_j}$. Multiplication over $j$ gives
$e^{O(W)}$ by Lemma~\ref{costlemma}.

Split each $l$ into two factors by dividing its occurrences
as evenly as possible in every bin. Both factors obey the
half bounds and lie between $\sqrt L e^{-O(W)}$ and
$\sqrt L e^{O(W)}$, since the mesh in $\log p$ is at most one
and the rounding cost is $O(E^4)$. Hence the positive
coefficients $|v_l|$ are majorized, up to $e^{O(W)}$, by the
additive Fourier coefficients of
\[
 F(\alpha)=\sum_{m,n}w(m)w(n)e^{2\pi i\alpha mn},
\]
where both variables run independently over these half ranges.
Parseval, \eqref{gcdnorm} and the divisor bound give
$\int_0^1|F|^2\dd\alpha\lesssim1$. By positivity we may use the coefficients of $F$ to
majorize either sixfold sum in \eqref{energy}.

\lead{Rational approximation}
Write $L=k^{h_s-\Delta}$, with $\Delta\ge-O(1/E)$.
By Dirichlet approximation choose
$\alpha=b/q+\delta$, $(b,q)=1$, $q\le\sqrt L$,
$|\delta|\le 2/(q\sqrt L)$. Write $k^r=q(1+L|\delta|)$.
We prove
\begin{equation}\label{hybridfourier}
 |F(\alpha)|^2\lesssim
 k^{h_s-d_s-\Delta/2-\min(2r,9d_s/2)/3}.
\end{equation}
Group each variable by its residue modulo $q$ and by
intervals of length $\sqrt L/(1+L|\delta|)$. In the first
variable write $m=uv$, where $v$ is the product of its
largest prime factors up to the first crossing of $k^r$.
If $m<k^r$ take $v=m$. Then $v=k^r e^{O(W)}$ since
$k^r\ll\sqrt L$. Fix $g=(u,q)$, at a divisor cost.
From the half bounds, $u/g$ has total and initial unused sizes at least
\[
 \Delta/2+r+(\log g)/{\log k},\qquad r,
\]
up to $O(1/E)$, as in \eqref{cap}. With $u$ fixed, $v$ is in
one residue class modulo $q/g$ and an interval of length
$\lesssim q$, since
$\sqrt L/(u(1+L|\delta|))\lesssim k^r/(1+L|\delta|)=q$. Thus there are
$\lesssim g$ choices. By \eqref{deficit} the largest cell
population for this $g$ is
\[
 \lesssim \sqrt g\,
 k^{(h_s-d_s)/2-\Delta/4-r/2-\min(r,9d_s/4)/3}.
\]
Cauchy--Schwarz bounds the squared norm of the sums of the
weights within the cells by this population times the squared
norm of the weights. The latter is $\lesssim g^{-1/2}$ by
\eqref{gcdnorm}, so the two factors in $g$ cancel. The same
estimate holds independently for the other variable and for
weights multiplied by arbitrary complex numbers of modulus
at most one.

\lead{The bilinear bound}
The squared operator norm of the phase matrix on the cell
indices is $\lesssim k^r$. Indeed the residue matrix has
squared norm $q$ by orthogonality. For the real phase put
$P=1+L|\delta|$. First divide the ranges of $m,n$ into intervals of
length $\sqrt L$, at a cost $e^{O(W)}$, and translate each
interval to start at zero, absorbing the resulting linear phases
into the coefficients. Retain the original residue classes. For
the translated coordinates write $m=(i+u)\sqrt L/P$ and
$n=(j+v)\sqrt L/P$ with integer $i,j$ and $0\le u,v<1$.
The real phase on the block indices is
then $e^{2\pi i\delta Lij/P^2}$ for $0\le i,j\le P$.
Its squared norm is $O(P\log(2P))$ by the geometric sum bound
and Schur's test, since for $P\ge2$ the frequencies have
spacing $\gg1/P$ modulo one, after splitting into a bounded
number of intervals of length at most $P/2$. For $P<2$ this
is trivial. The remaining phase involving $iv,ju,uv$ separates
into products of bounded weights on the two variables by
expanding the three exponentials, with total absolute scalar
cost $O(1)$ since $|\delta|L/P\le1$. The discrete phase matrix is a tensor product, so
its two norm bounds multiply. Applying the resulting bilinear estimate to the two
cell vectors gives \eqref{hybridfourier} after summing over
divisors of $q$.

\lead{A smoothed sixth moment}
Put $G=|F|^2$. Its Fourier coefficients are nonnegative.
For $1\le H\le L$ let $K_H$ be the Fej\'er kernel of order
$\lceil 4H\rceil$, of integral one. With $k^u=L/H$, we claim
\begin{equation}\label{smoothsix}
 \int_0^1(K_H*G)^3\dd\alpha
       \lesssim k^{2h_s-3d_s-u}\qquad(0\le u\le2d_s).
\end{equation}
The same estimate at $u=0$ holds without the convolution.

Choose one Dirichlet approximation at each point, breaking
ties measurably. Group $q(1+L|\delta|)$ and $1+L|\delta|$
dyadically, of sizes $k^r$ and $k^t$ respectively. An error
$O(1/\log k)$ in the exponents is harmless. There are only
$O((\log k)^2)$ groups, so we may treat each separately by the
triangle inequality in $L^3$. In the rest of the argument
$G$ denotes its restriction to a group. Always $\int G\lesssim1$.
If $r\ge9d_s/4$, then by \eqref{hybridfourier}
\[
 \int(K_H*G)^3\le \|G\|_\infty^2\int G
       \lesssim k^{2h_s-5d_s},
\]
which suffices.

For $r\le9d_s/4$, the group lies on arcs of length
$O(k^t/L)$ about fractions of denominator $\asymp k^{r-t}$.
Their centers are separated by $\gg k^{-2r+2t}$ on the circle.
The measure is $\ll k^{2r-t}/L$, and
\[
 \|K_H*G\|_\infty
 \ll \|G\|_\infty\left(\min(1,k^{t-u})+k^{2r-t}/L\right).
\]
Indeed an interval of length $J$ meets the arcs in measure
$\ll\min(J,(1+Jk^{2r-2t})k^t/L)$. Sum this bound over the
dyadic distances from $1/H$ onwards, using
$K_H(x)\ll H(1+H\|x\|_{\mathbb R/\mathbb Z})^{-2}$.

Multiply the square of this supremum bound by $\int G$.
For the first term use the measure bound times $\|G\|_\infty$
for the integral. By \eqref{hybridfourier} this gives at most
\[
 \lesssim k^{2h_s-3d_s-\Delta/2-t-2\max(u-t,0)}
 \lesssim k^{2h_s-3d_s-u}.
\]
For the second term use $\int G\lesssim1$. After removing
$k^{2(h_s-d_s)}$ the exponent is at most
\[
 -2h_s+\Delta+8r/3\le -h_s+2r/3+O(1/E)\le-3d_s+O(1/E),
\]
since $k^{2r}\ll L$ and $h_s\ge 9d_s/2$.
For $G$ without smoothing the measure bound alone gives
the first estimate with $u=0$. This proves \eqref{smoothsix}.

\lead{The two differences}
On dyadic ranges $1+|l_1-l_2|\asymp A$ and
$1+|l_4-l_5|\asymp B$ take $A,B$ to be the left endpoints,
and put $k^u=L^2/(AB)$. First suppose $u\le2d_s$.
The sum of the sixfold products on this range is at most
\[
 \lesssim \int_0^1 G(K_A*G)(K_B*G)\dd\alpha
 \lesssim k^{2h_s-3d_s-u/3},
\]
where $G=|F|^2$ is again unrestricted. For the first inequality
expand in Fourier series. The three differences
$l_1-l_2,l_5-l_4,l_3-l_6$ sum to zero. The kernel multipliers
on the first two are at least $1/2$, and all terms are
nonnegative. For the second inequality apply H\"older and
\eqref{smoothsix}. The weight in \eqref{energy} costs at most
$k^{u/3}$.

For $u>2d_s$ use \eqref{cap} on each pair. The sum of absolute
products for a pair is at most the maximum number of neighbors
times $\|v\|_2^2$, by $2|v_iv_j|\le |v_i|^2+|v_j|^2$.
The remaining two indices cost at most $\|v\|_2^2$ by the
additive relation. Including the weight now gives
\[
 \lesssim k^{2(h_s-d_s)-u/6-\min(u,9d_s/2)/3}
 \le k^{2h_s-3d_s} .
\]
Without \eqref{tailtest}, the same argument for all $u$
with only the basic bound in \eqref{cap} gives
$\lesssim k^{2(h_s-d_s)-u/6}$. The extra term $S\|v\|_2^6$
is admissible since $h_s\ge 2d_s$. The unweighted sum is no larger.
\end{proof}

\lead{Applying the sixth moment}
Use the decomposition of Section~\ref{transfer}, with $h$ bounded
strictly below $9/10$. Under \eqref{tailtest},
Lemmas~\ref{sixth} and~\ref{localcap}
bound the square of the total error by
\begin{equation}\label{sixtransfer}
 \begin{aligned}
 &e^{O(W)}k^{2h-d-1-2h_s/3+d_s}\\[-2pt]
 &\qquad{}\times
 \left(1+k^{2h_s-3d_s+1/2-h}
       +k^{5h_s/4-1/4}
       +k^{8h_s/3-3d_s-5/12}\right)^{1/3}.
 \end{aligned}
\end{equation}
Indeed, the lower support contributes $k^{h-d-h_s+d_s}e^{O(W)}$
after Cauchy--Schwarz. Taking a cube root in \eqref{sixestimate}
contributes the further factor $k^{h-1+h_s/3}e^{O(W)}$ outside
the parentheses. We use the unnormalized sums in \eqref{fouriergain}
before taking this root. After multiplying out, each term
is increasing in $N,L$, so the respective upper bounds
$k^h e^{O(W)},k^{h_s} e^{O(W)}$ suffice.
Without \eqref{tailtest}, replace $3d_s$ by $2d_s$ in both
places inside the parentheses. This version uses just the
local count and the two coefficient norms.

\lead{Choice of the coefficients}
The weight $2-1/t$ in the lower part of the first exponent
suggests a multiple of $(t-1/2)^{-1}$ by Cauchy--Schwarz.
We shift the pole slightly to increase $h$ enough to control
the term with $\sqrt k/N$. Take $s=8/3$ and put
\begin{equation}\label{g6}
 g_6(t)=
 \begin{cases}
  \alpha/(t-0.54),&1<t\le 8/3,\\
  \beta/(t-1/6),&t>8/3 ,
 \end{cases}
 \qquad C_6=\int_1^\infty g_6(t)\frac{\dd t}t .
\end{equation}
Determine the two positive multipliers by the unscaled equations
\[
 \frac{8h_s}3-3d_s=\frac5{12},\qquad
 2h-d-\frac{2h_s}3+d_s=1.
\]
The first fixes $\beta^2$, the second $\alpha^2$. To evaluate
the integrals, use
\[
 \begin{aligned}
 \int_u^\infty\frac{\dd t}{t(t-v)}&=-\frac{\log(1-v/u)}v,\qquad
 \int_u^\infty\frac{\dd t}{(t-v)^2}=\frac1{u-v},\\
 \int_u^\infty\frac{\dd t}{t(t-v)^2}
 &=\frac1v\left(\frac1{u-v}+\frac{\log(1-v/u)}v\right).
 \end{aligned}
\]
The entries below are accurate to within $10^{-8}$.
\[
\begin{array}{ccccccc}
 \alpha &\beta & h& d&h_s&d_s&C_6\\ \hline
 .82860410&.99791040&.78403006&.47343013&
 .19916503&.03814670&1.23076240
\end{array}
\]
For instance these decimals can be checked by reducing
logarithm arguments to $1\le x\le2$ by powers of two and
using, also for $\log2$,
\[
 \left|\log x-2\sum_{j=0}^{24}\frac{z^{2j+1}}{2j+1}\right|
 \le\frac{2z^{51}}{51(1-z^2)},\qquad z=\frac{x-1}{x+1}.
\]
For \eqref{tailtest} the lower endpoint of the final interval
is $1/6+\beta^2/(9d_s)=3.06723874\ldots$. The average of $1/t$
there with weight $g_6^2$ is $0.16604858\ldots<1/6$. Applying
the displayed remainder bound to the exact integrals before
rounding gives $h_s<1/5$ and
\[
 -0.000140085<2h_s-3d_s+1/2-h<-0.000140084 .
\]
Scaling $g_6$ by $\rho$ preserves \eqref{tailtest}. To check
the term containing $\sqrt k/N$ in \eqref{sixtransfer}, keep
$h,h_s,d_s$ at their unscaled values. After multiplication by
the outside factor its exponent of $k$ is
\[
 -\frac56(1-\rho^2)
   +\frac{\rho^2}3(2h_s-3d_s+1/2-h)<-\frac56(1-\rho^2).
\]
The other terms have exponents at most $\rho^2-1$.
Thus \eqref{room} absorbs $e^{O(W)}$ and leaves an absolute
error $O(e^{-W})$. A fixed factor $c/C_6<1$ gives a power saving.
In either case the ordinary and first moments
follow from the short formulas since $h<9/10$.

\subsection{Counting the large values}\label{saddlecount}

\begin{lemma}\label{largenumber}
For every sufficiently large admissible weight,
\[
 \#\{f\in\HH:L_f\ge e^{C_*R_k}\}\ge k e^{-0.863M}.
\]
\end{lemma}

\begin{proof}
Retain the positive resonator of Section~\ref{twosidedproof}.
To use Cauchy--Schwarz on the set carrying its first moment,
we construct a second square $Q$ of lower degree. We need a
lower bound for $Q$ there, which follows from Newton's identities.

\lead{Choice of degrees}
Subdivide $(1.00001,8]$ into eight consecutive intervals with
the following right endpoints. Use the indicated value of $r$
throughout each interval, and put $\theta=r(2-r)$.
\[
\begin{array}{c|cccccccc}
 \text{right endpoint}&1.2&s_0&1.6&2&2.5&3.5&5&8\\ \hline
 r&.70&.61&.54&.42&.36&.24&.11&.03
\end{array}
\]
Include all endpoints in the bin partition. In each bin of
these intervals take $l_j=\lfloor\theta V_j\rfloor$ and put
\[
 Q=\prod_j\frac{l_j!}{V_j^{l_j}}
       \left([z^{l_j}]\prod_{p\ {\rm in}\ j}
               (1+zu_p\lambda_f(p))\right)^2.
\]
Only the eight intervals enter this product.

\lead{Size on the selected set}
Fix a bin and suppress $j$. Write $e_n$ for the coefficient
of $z^n$ in the product and $x_p=u_p\lambda_f(p)$.
Uniformly on $D_0\le1$,
\[
 \sum x_p=(2+o(1))V,\quad \sum x_p^2=(1+o(1))V,\quad
 \max|x_p|=o(1).
\]
Indeed $V\gg W/E$, the deviations of the two sums from their
tilted means are $O(W/E^2)$ and $t_p>1.00001$.

For a suitable $\eta=o(1)$ tending to zero sufficiently slowly,
let
\[
 R(t)=\frac{2-\eta+\sqrt{(2-\eta)^2-4(1+\eta)t}}{2t}.
\]
This is decreasing and exceeds one on $0<t\le\theta\le0.91$
for large $k$. We claim $e_n/e_{n-1}\ge R(n/V)$ for
$1\le n\le l$. Indeed $e_0=1$, and Newton's identities give
\[
 n e_n=\sum_{i=1}^n(-1)^{i-1}e_{n-i}\sum_p x_p^i.
\]
By induction the terms with $i\ge3$ together cost
$\le e_{n-1}(\sum x_p^2)\max|x_p|/(1-\max|x_p|)=o(V)e_{n-1}$.
Hence
\[
 n e_n/e_{n-1}
 \ge V\left(2-\eta-\frac{1+\eta}{R(n/V)}\right)=nR(n/V),
\]
with the negative term dispensable for $n=1$. Summing logarithms
and passing to the integral gives
\[
 \frac{\log e_l}{V}\ge
 \int_0^\theta-\log(1-\sqrt{1-t})\dd t+o(1)
 =2r-r^2/2-\theta\log r+o(1).
\]
Here $\log R(t)+\log t$ converges uniformly even at $t=0$
by continuous extension, and Stirling handles $-\log t$.
After inserting the factorial in $Q$, Stirling and the prime
number theorem yield
\begin{equation}\label{qlower}
 \frac{\log Q}W\ge
 \int_{1.00001}^{8}
 \left(r+\frac{\theta}2\log\frac{2-r}{r}\right)
 \frac{g_*(t)^2}{2t}\dd t+o(1)>0.66058.
\end{equation}

\lead{The second trace}
For $Q$ evaluate the costs in \eqref{sixtransfer} at the split
$2$ using $\sqrt\theta\,g_*$ on the eight intervals and zero
elsewhere. Every bin contributes at most $2l_j$ prime occurrences,
so the length, support and basic local support bounds in
Lemmas~\ref{costlemma} and~\ref{localcap} hold to within
$e^{o({\log k})}$ by the same binomial estimates.
To bound the coefficients, replace $u_p$ by $\sqrt\theta\,|u_p|$
in each bin and restore all degrees in the squared product.
The Hecke multiplication coefficients are nonnegative, and
the required prefactor per bin is
\[
 \frac{l_j!}{(\theta V_j)^{l_j}}
       =\exp\{-l_j+O(\log V_j)\}.
\]
Thus the two coefficient norms are at most $e^{O(W)}$ by the
fourth-power calculation in Lemma~\ref{costlemma}.
For $|w|\le1/\log k$, the local second moment of
Section~\ref{expect} with absolute parameters gives
\[
 \log|\EE_{2,w}Q|\le\sum_j(\theta V_j-l_j)
  +O\left(\sum_j\log V_j+\sum_p
              (|u_p|/\sqrt p+u_p^2/p)\right)=o(W).
\]

For clarity, direct integration gives
\[
 (h,d,h_s,d_s)=(.8064543,.5614016,.1754023,.0652068)
\]
to within $10^{-6}$ in each entry, and the integral in
\eqref{qlower} is $0.6605856$ to the same accuracy.
Indeed primitives of $(g_*^2/2,g_*^2/(2t))$ are
\[
 \begin{cases}
 \displaystyle\frac{(2s_0-1)^2}{s_0}
 \left(-\frac1{2(2t-1)},\log\frac{t}{2t-1}-\frac1{2t-1}\right),
    & t\le s_0,\\[5pt]
 \displaystyle\left(-\frac{s_0}t,-\frac{s_0}{2t^2}\right),
    & t>s_0 .
 \end{cases}
\]
One may bracket $s_0$ between $1.353759965591$ and
$1.353759965592$ by substitution in its defining equation.
For every logarithm, reduce its argument by a power of two
to $[1,2]$ and apply the series following \eqref{g6} also to
$\log2$. This gives
\[
 0.99977886<2h-d-2h_s/3+d_s<0.99977888 .
\]
In \eqref{sixtransfer} with $2d_s$ in both places all three
nonconstant terms in parentheses save a power of $k$, so
the total error also saves a fixed power of $k$. Cauchy's derivative estimate in $w$ gives
\begin{equation}\label{qsaddle}
 \avg{L_f^2Q}\le e^{o(W)} .
\end{equation}

On $\mathcal A=\{D_0\le1,\ L_f\ge e^{C_*R_k}\}$ we have
$\avg{\One_{\mathcal A} L_fP}\gg e^\tau$ by
Section~\ref{twosidedproof}. By \eqref{qlower},
\eqref{qsaddle} and \eqref{windowmax},
\[
 e^{2\tau}\ll\avg{L_f^2 Q}\sum_{f\in\mathcal A}w_f\frac{P(f)^2}{Q(f)}
 \le\frac{\#\mathcal A}{k}
   \exp\{(2\cdot0.761749-0.66058+o(1))W\}.
\]
Here the cost $d$ of $g_*$ is $0.7617483362\ldots$ by the same
primitives. Since $W\sim M$, this proves the lemma.
\end{proof}

\section{Short intervals for positive central values}\label{local}
\subsection{A weighted limit law}\label{shrinking}
Hough \cite{Hough} studied the distribution of the logarithm
in this orthogonal family. Bui, Evans, Lester and Pratt \cite{BELP}
proved weighted central limit theorems for Dirichlet central
values and, under GRH, for pairs of twisted central values.
Here the resonator enters the probability law.

Use $(g,c)=(g_6,C_6),(g_4,C_4)$ or $(C_0/t,C_0)$ in
Appendix~\ref{actual}. With $y=k^{1/(\log_2 k)^2}$ take
\[
 b^2=\sum_{e^{E^2}<p\le y}1/p={\log_2 k}-4\log_3 k+O(1),\qquad
 T=\frac1b\sum_{e^{E^2}<p\le y}\frac{\lambda_f(p)}{\sqrt p},
 \qquad \tau=\ee c R_k-b^2/2 .
\]
Choose $\rho$ by \eqref{room}. Put $\ell=\lfloor(b^2+1)/2\rfloor$.
The bounds of Sections~\ref{transfer} and~\ref{newprofile}, \eqref{tilts} and
the auxiliary prime calculation in Section~\ref{calibrate} give
\begin{equation}\label{narrowtests}
 \begin{aligned}
 \avg{P\Hh_\ell(T)}&=1+o(1),&
 \avg{L_f^2P\Hh_\ell(T-2b)}&=(4+o(1))(\log k)e^{2\tau},\\
 \avg{L_fP}&=(2+o(1))e^\tau,&
 \avg{L_fPD_0}&=o(e^\tau/b).
 \end{aligned}
\end{equation}
In the second entry the model factorization is uniform for
$|w|\le1/\log k$, so the derivative error is $o((\log k)e^{2\tau})$.
All auxiliary factors have lengths and suprema $e^{O(W)}$.
For the first trace, including $D_0$, we use the short formula
since $h<0.9$. The same argument applies to $(T-b)^j$ for
each fixed $j\ge0$.

Put $\nu(f)=w_f L_f P(f)/\avg{L_fP}$. This probability measure
gives mass zero to the vanishing central values.

\begin{cor}\label{clt}
For any of the three profiles of Section~\ref{shrinking}, with
the corresponding $c$ and probability measure $\nu$,
\[
 \frac{\log L_f-\ee cR_k}{b}\ \Longrightarrow\ N(0,1).
\]
\end{cor}
\begin{proof}
The short first trace transfers each fixed moment of $T-b$ to
the product model, where the primes of $T$ are independent of
the resonator. By \eqref{mgf}, whose proof also applies with
lower endpoint $e^{E^2}$, these moments tend to the Gaussian
moments. The method of moments gives $T-b\Longrightarrow N(0,1)$.
Fix $K>0$. When $|T-b|\le K$,
Stirling gives
\[
 \log\Hh_\ell(T)=b^2/2+b(T-b)+O_K(1),\qquad
 \log\Hh_\ell(T-2b)=b^2/2-b(T-b)+O_K(1).
\]
By \eqref{narrowtests} the probability on this set that
$|\log L_f-\ee cR_k-b(T-b)|>\eta b$ is
$O_K((1+(\log k)e^{-b^2})e^{-\eta b})$ for any fixed $\eta>0$.
Let $K\to\infty$ after $k\to\infty$. The difference of the two
normalized variables tends to zero in probability.
\end{proof}

There is also a fixed-$c$ version for the weights of Section~\ref{res}.
Replace $\Phi$ by $\sqrt M$ and take $g=(c/C_4)g_4$ for $0<c<C_4$, with the
original $b,T$ of that section. One may alternatively take
$g(t)=c/((\log2)(2t-1))$ for $c<\sqrt{2\log2}$, since then
$2h-d=c^2/(2\log2)<1$ and $h<3/4$, so \eqref{t2} alone suffices.
The same convergence holds with $\ee cR_k$ replaced by $\ee c\sqrt M$
and $\nu$ formed from this $P$. Indeed the fixed-margin transfer
in Section~\ref{transfer}, or \eqref{t2} in the latter case,
gives the two tail estimates with the original $b$. The short
first trace gives convergence of every fixed moment of $T-b$
to the Gaussian moment. Now use ${\log_2 k}-b^2=o(b)$ in the preceding proof.

\subsection{Localization using all the primes}\label{localwindow}

The shorter auxiliary sum uses all primes up to its cutoff,
including those in the resonator. At the endpoint only the
ordinary and first traces have room to go farther. On the
additional primes we localize at the mean predicted by the
second trace, without inserting them into that trace.

\begin{prop}\label{bounded}
Let $g$ be a fixed profile as in Appendix~\ref{actual}, with $c,h,d$
as in \eqref{costs}. Fix either sign $\ee=\pm1$.

By a trace estimate we mean the corresponding main term in
Section~\ref{models} for $PF$, with absolute error $O(e^{-W})$,
uniformly in the calibrations of $\tau$ used below.
The multiplier $F$ may have length and model supremum at most
$k^\eta$ for some fixed $\eta>0$, subject to the exception below.

At the moving endpoint assume $h<1$ and all three estimates.
For the second moment only, it suffices to allow length and
supremum $e^{O(W)}$ with the constants fixed before choosing
$A$ as in \eqref{room}. Then at least $k\exp\{-dW-O_g(W/E)\}$
forms satisfy
\begin{equation}\label{halfw}
 L_f>0,\qquad |\log L_f-\ee c R_k|\le \tfrac14\log_4 k+O_g(1).
\end{equation}
In the interior assume all three estimates with the fixed
$\eta$ above. The width below may depend on $\eta$, which we fix
in terms of $g$ in the applications. Then at least $k\exp\{-dM-O_g(M/\log_2 k)\}$ forms satisfy
\begin{equation}\label{fixedw}
 L_f>0,\qquad |\log L_f-\ee c\sqrt M|\ll_{g,\eta} 1 .
\end{equation}
Under GRH for the standard $L(s,f)$, \eqref{fixedw} with this count
requires only the ordinary and first traces with the same
multiplier bounds, and allows $h\ge1$.
\end{prop}

Here are sufficient conditions for the applications. Apart from
the last assertion, $h<1$ suffices for the first two estimates.
For the second moment one may use \eqref{criterion} or
\eqref{sixtransfer}. In both cases keep $h$ a fixed distance
below $9/10$. In \eqref{sixtransfer} use the version with
$2d_s$ if \eqref{tailtest} is unavailable.
At the endpoint include $\rho^2$ in the costs and require each
resulting exponent of $k$ in the squared error to be at most
$-B/E$ for a sufficiently large fixed $B$. In the interior a
fixed negative bound suffices, and one can also use \eqref{t2}
when $h<1$ and $2h-d<1$. For the two traces under GRH,
\eqref{firstslack} below suffices.

\begin{proof}
Write $v$ for $\ee cR_k$ at the endpoint and $\ee c\sqrt M$
in the interior. We keep $\tau=v+O({\log_2 k})$ free for now. Use
\eqref{room} at the endpoint. In the interior, Lemma~\ref{costlemma}
and continuity give $\rho=\sqrt{E/{\log_2 k}}+O_g(1/E)<1$ and
$\rho^2 W=M+O_g(M/{\log_2 k})$. The fixed gaps persist.

\lead{Auxiliary factors with shared primes}
For the second trace at the endpoint allow a multiplier $F$
of length and model supremum $e^{O(W)}$, fixing the constants
before the contraction in \eqref{room}. For the ordinary and
first traces at the endpoint and all required traces in the
interior, both bounds can be $k^\eta$ for small fixed $\eta>0$.
In particular $h<1$ at the endpoint permits the short first
trace with this extra length. The ordinary trace is
immediate from the length gap. In the first trace place $F$ on
the row side of \eqref{operator} when that lemma is needed.
Multiplication increases the row length by at most the length
of $F$ and the coefficient norm by at most its model supremum.

For the second trace write $F=\sum_r f_r U_r$. By orthogonality
and Cauchy--Schwarz, $\sum_r|f_r|$ is bounded by the supremum
times the square root of the length. Let $m,l$ be the two
coprime indices in the expansion of $P$ in
Section~\ref{transfer}. For each $r$ we have
\[
 U_{ml}U_r
   =\sum_{\substack{a\mid m,\ b\mid l\\ ab\mid r}}
     U_{(m/a)(r/(ab))(l/b)} .
\]
For fixed $a,b$ restrict each coefficient sequence to the
indicated multiples, and replace the indices by
$m'=(m/a)(r/(ab))$ and $l'=l/b$. This is injective on each
sequence and the norms and support sizes do not increase.
The length on the $m$ side grows by at most $r$.
For Lemma~\ref{localcap} each $l'$ is itself a divisor of a
permitted index, so the same local count holds in its own
dyadic block. The energy bound \eqref{fouriergain} applies directly to
the restricted sequence $c_{bl'}$ by its formulation.
The estimate for the twist at $m'l'$ does not require $(m',l')=1$.
The number of pairs $a,b$ is at most $d(r)^2\le e^{O(M)}$.
Thus the same proof as in Section~\ref{transfer} costs at most
an extra $e^{O(W)}$ at the endpoint, or $k^{O(\eta)+o(1)}$
in the interior. These losses are covered by the respective gaps.
In particular all transfer errors below can be taken $O(e^{-W})$.

\lead{Applying the Fourier estimates}
Use Section~\ref{primeblocks} with $x=k^\delta$. Take $\delta=1/\log_2 k$ at the endpoint and sufficiently small
fixed $\delta>0$ in the interior. Keep the unnormalized
$Q_\alpha$ of \eqref{Fourier}. Their lengths and model
suprema are $k^{O(K/\log_2 k+K\delta)}$, allowing squares and
the quadratic insertions in \eqref{weights}. In fact
$|A_\nu|\ll\sqrt y$ for a block ending at $y$, and the
same degree computation as in Section~\ref{definitionF}
applies. Here $D_0$ has length and supremum $\exp(O(E^2))$.
Choose $K$ first, then the contraction in \eqref{room} or
a sufficiently small fixed $\delta$, as appropriate.

We give the details needed to apply Section~\ref{modelF}
to the present resonator. By \eqref{tilts} the uncut means
are $(1+o(1))e^{m\tau}$ for $m=0,1,2$. The local expansion
\eqref{overlapmom} uses only bounded $u_p$ and
$\sum_{p\le x}r_p\ll_g1$, which here follow from
\eqref{smallmom} and the estimate for
$\sum|u_p|(\log p)/\sqrt p$ in Section~\ref{newtilt}.
Consequently \eqref{overlapmgf} and
\eqref{boundedupper}--\eqref{boundedtails} hold with
constants depending on $g$. In the proof of the signed
estimate replace $D$ by $D_0$.
We have $\mathbb E_1^\circ D_0^2\ll E^8/W^2$. Indeed, the
fourth moments of the centered bin sums from
Section~\ref{newtilt} are $O(V_j^2)$ by independence and
boundedness. The absolute differences of means from
$S_{j,1}^0,S_{j,2}^0$ sum to $O(\sqrt W)$. The triangle inequality
in $L^2$ for the squared deviations therefore gives the
assertion. By Cauchy--Schwarz,
$\mathbb E_1^{\circ}(D_0|Q|^2)=o(B^{-1/2})$.

To restore the cutoffs integrate the primes outside the
resonator first as in Section~\ref{modelF}. All resonator primes
lie in block $*$. Their part of $A_*$ is bounded by
$\exp(O(E^2))$, so the function left after integration has
supremum $\exp(O_{g,K}(E^3))$. This loss and the factor
$\exp(O_g(\sqrt W))$ from taking absolute coefficients are
absorbed by the discarded-pair bound in Section~\ref{newtilt}.
For complex $w$ use the same comparison with real densities
as in Section~\ref{modelF}. Thus the absolute error is
$\ll\exp(-c_1W/E^6)$ for some $c_1>0$.

\lead{Comparison on the family}
For a large fixed $R_0$ take
\[
 \mathcal G=\{D_0\le1,\ |A-B|\le R_0,\
                 |A_\nu|\le n_\nu/100\ \text{for all }\nu\}.
\]
With the common cutoff of Section~\ref{primeblocks},
\eqref{samecut} implies
\[
 |Q_0(\psi)|^2\left(1-D_0-\frac{(A-B)^2}{R_0^2}
                    -10^4\sum_\nu\frac{A_\nu^2}{n_\nu^2}\right)
 \le C_1 \One_{\mathcal G}
\]
for an absolute constant $C_1$. By \eqref{boundedlower},
\eqref{boundedtails} and the bound with $D_0$, the expectation
of the left side under $\mathbb E_1^\circ$ is $\gg_g 1/\sqrt B$
for large $R_0$ and then large $K$. Strict positivity of the
Fourier transform on the compact interval $[-R_0,R_0]$ gives
\[
 \One_{\mathcal G}\ll_{R_0}e^{-B}|Q_{1/2}(\psi)|^2,\qquad
 \One_{\mathcal G}\ll_{R_0}e^{B}|Q_{-1/2}(\psi)|^2 .
\]
Choose the trace margins as specified above. By nonnegativity
of $L_f$, transfer of these comparisons gives
\begin{align*}
 \avg{L_fP\One_{\mathcal G}}&\gg_g e^\tau/\sqrt B,\\
 \avg{P\One_{\mathcal G}}&\ll_g e^{-B/2}/\sqrt B,\\
 \avg{L_f^2P\One_{\mathcal G}}&\ll_g (\log k)e^{2\tau-B/2}/\sqrt B .
\end{align*}
The last line is used and asserted only in the case of three
traces. Here $\beta=1/2$ for $m=0$ and $\beta=-3/2$ for $m=2$
in \eqref{boundedupper}. The derivative in the second trace
costs $O({\log k})$ by Cauchy's estimate on $|w|=1/\log k$.

In the interior take $\tau=v-{\log_2 k}/2$. The choice of the
prime cutoff depends on the available length $k^\eta$, so
$B={\log_2 k}+O_{g,\eta}(1)$.
For the two-trace argument under GRH use the smoothed $A$ of
Section~\ref{primeblocks} throughout.
The mass with $L_f<e^{v-r}$ is $O_{g,\eta}(e^{-r} e^\tau/\sqrt B)$.
For $L_f>e^{v+r}$ the second trace gives the same bound.
In the GRH case this last range is empty for large fixed $r$
by \eqref{grhpoly}, since $A=B+O_{g,\eta}(1)$ on $\mathcal G$.
Thus $r=O_{g,\eta}(1)$ suffices in either case.

\lead{Additional primes at the endpoint}
Take $x=k^{1/{\log_2 k}}$ and fix a sufficiently small constant
$\delta_0>0$. Put
\[
 H=\sum_{x<p\le k^{\delta_0}}\frac{U_p}{\sqrt p},\qquad
 D=\sum_{x<p\le k^{\delta_0}}\frac1p={\log_3 k}+O_g(1),\qquad
 \tau=v-B/2-3D/2-\tfrac14\log D .
\]
Here $D$ is local to this argument. Note that $B+D={\log_2 k}+O_g(1)$.
Localizing $H$ near $2D$ costs a factor $e^{-D/2}$ in the
first trace and gains a factor $e^{-2D}$ in the ordinary trace,
apart from the common factor $D^{-1/2}$.

Repeat the construction of $Q_\alpha$ on these primes, using
$x<p\le k^{1/(\log_3 k)^2}$ as the initial block of degree $\lceil K{\log_3 k}\rceil$
and intersecting the intervals
$(k^{\delta_0 2^{-j-1}},k^{\delta_0 2^{-j}}]$ with
$(k^{1/(\log_3 k)^2},k^{\delta_0}]$ for the other blocks. Keep the
degrees $n_j$ as before. Write $H_\nu$ for the block sums.
Denote the new polynomial by $Q^H_\alpha$, replacing $A_\nu$
by $H_\nu$ and $e^{-itB}$ by $e^{-2itD}$ in the integral.
Its length and supremum, also after squaring and inserting
quadratic factors, are $k^{O(K/\log_3 k+K\delta_0)}$.
We choose $K$ large before fixing $\delta_0$.

For $m=0,1$ take $\alpha=1-m/2$. In the full double integral,
\[
 \EE_m e^{(2\alpha+iu)H}
   =e^{(2-m^2/2+2iu-u^2/2)D}(1+o(1))\qquad (|u|\le2),
\]
by local expansion since $\sum_{p>x}p^{-3/2}=o(1)$.
The initial block has reciprocal mass $\sim D$ and the other
blocks have bounded mass. The phase $2iuD$ cancels. As
$|\alpha+it|\le2$, the same Cauchy estimate and integration as
in \eqref{boundedupper}--\eqref{boundedlower} give
\[
 \EE_m|Q^H_\alpha(\psi)|^2
 =\frac{e^{(2-m^2/2)D}}{\sqrt D}
   \left(\sqrt{2\pi}\int\psi^2+O_\psi(e^{-\eta_0 K})+o(1)\right).
\]
For $m=1$ the upper bound remains valid with an insertion
$(H-2D)^2$ or $K^2\sum_\nu H_\nu^2/n_\nu^2$ with the new
degrees. For the first insertion use the integration by parts
identity in Section~\ref{modelF} with $\alpha=1/2$ and $B$ replaced by $2D$.
The terms of degree exactly $n_\nu$ have the same exponential
saving relative to $e^{3D/2}$ in the squared norm. For the
second use the two derivatives in \eqref{boundedtails}.

Let $\mathcal S$ be $\mathcal G$ with $|H-2D|\le R_0$ and
$|H_\nu|\le n_\nu/100$ also imposed. In the signed first test
above multiply the squared factor by
$e^{-2D}|Q^H_{1/2}(\psi)|^2$ and subtract
\[
 (H-2D)^2/R_0^2+10^4\sum_\nu H_\nu^2/n_\nu^2
\]
inside the same parentheses, keeping the original three
penalties including $D_0$. By relative Taylor approximation
the result is bounded above by $O_{R_0}(1)\One_{\mathcal S}$.
The low and high variables are independent in the model.
Relative to the positive main term before the penalties,
their total cost is $O_{\psi,g}(R_0^{-2}+K^{-2})+o(1)$.
For the ordinary trace use the additional majorant
$O_{R_0}(e^{-4D}|Q^H_1(\psi)|^2)$ on the high conditions.
For the second trace retain only $\mathcal G$. Thus
\begin{align*}
 \avg{L_fP\One_{\mathcal S}}&\gg_g e^{\tau-D/2}/\sqrt{BD},\\
 \avg{P\One_{\mathcal S}}&\ll_g e^{-B/2-2D}/\sqrt{BD},\\
 \avg{L_f^2P\One_{\mathcal S}}&\ll_g (\log k)e^{2\tau-B/2}/\sqrt B .
\end{align*}
With the stated calibration, the lower and upper tails outside
radius $r$ about $v$ cost a fraction $O_g(D^{1/4}e^{-r})$ of
the first mass. Take $r=\tfrac14\log D+C$ with large fixed $C$.
Since $D={\log_3 k}+O_g(1)$ this gives the radius in \eqref{halfw}.

In fact \eqref{halfw} allows the center to move by $O_g({\log_2 k})$,
since \eqref{room} still holds for the new calibration.
In particular moving it outward by $\log_4 k$ gives strict
one-sided inequalities beyond either endpoint, with $L_f>0$.

Finally divide the surviving mass by the maximum of $w_f L_f P$
in the interval. In both cases \eqref{windowmax} and the bound
on $w_f$ give at least $k\exp\{-\rho^2dW-O_g(W/E)\}$ forms,
since $|\tau-v|+{\log_2 k}=O({\log_2 k})=o(W/E)$. The two calibrations at the
beginning of the proof give the stated counts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{uncond}]
Applying \eqref{halfw} to the profiles in Section~\ref{shrinking}
gives \eqref{positive}. For $0<c\le1$ use \eqref{fixedw} with
$r=3/2$ and the split at $s=8$ in Section~\ref{transfer}.
The calibration $\rho^2W=M+O_c(M/\log_2 k)$ retains the fixed
margins there, so
\[
 \rho^2dW=\frac{1+2e^{-3/2}}9\,c^2 M+O_c(M/\log_2 k).
\]
This proves \eqref{improvedcount}. Taking $r=4/3$ gives the
version using \eqref{t2} alone for the second moment. For
$1<c<C_0$ use the small positive shift in Section~\ref{transfer}.

For $C_0\le c<C_4$ take $(c/C_4)g_4$, and for $C_4\le c<C_6$
take $(c/C_6)g_6$. By \eqref{gplus} and \eqref{g6}
the respective losses are
\[
 (c/C_4)^2\{19/(9C_4^2)-1\},\qquad (c/C_6)^2(0.47343013\ldots).
\]
Both are strictly below $0.474(c/C_6)^2$, as is $c^2/4$.
The one-sided estimates follow from Section~\ref{twosidedproof}
and Lemma~\ref{largenumber}.
\end{proof}

\lead{The count under GRH}
For the interior assertion in \eqref{fixedw}, split at $s>1$,
putting the primes with $t>s$ on the row side of \eqref{operator}.
By \eqref{support} it suffices that
\begin{equation}\label{firstslack}
 h<2,\qquad h_s<1,\qquad 2h-d-h_s+d_s<3/2 .
\end{equation}
The first inequality gives the ordinary trace. The other two
make both terms of \eqref{operator} small, as the column length
and support size have exponents $h-h_s$ and $h-h_s-d+d_s$,
respectively, up to $o(1)$ before inserting the auxiliary factors.

For $r=3/2$ take $s=8/3$. At $c=3/2$ the three left sides of
\eqref{firstslack} are, by \eqref{tailcosts},
\[
 1.35240961\ldots,\qquad 0.98580492\ldots,\qquad 1.49198708\ldots .
\]
In particular the exponents of the two squared errors in
\eqref{operator} are below $-0.014$ and $-0.008$, respectively,
before the $O(\eta)+o(1)$ loss. The inequalities persist for
$0<c\le3/2$ by quadratic scaling. Thus GRH gives
\eqref{improvedcount} throughout this range.

For comparison the unshifted weight $g(t)=c/t$ gives
\begin{equation}\label{grhcount}
 d=c^2/4\quad\text{for}\quad 0<c<\sqrt{(5+\sqrt{13})/3}.
\end{equation}
Indeed take $s$ slightly larger than $\max(1,c^2/2)$. Then
$h_s=c^2/(2s)<1$, and as $s$ tends to this maximum the last
left side of \eqref{firstslack} tends to $c^2/2$ if $c^2\le2$
and to $3c^2/4-1+1/c^2$ otherwise. Both are below $3/2$ in
\eqref{grhcount}, where $h=c^2/2<2$ as well.

\subsection{The first-moment endpoint under GRH}\label{grhstop}

\begin{prop}\label{grhend}
Assume GRH for the standard $L(s,f)$. For either sign at least
$k\exp\{-d_*W-O(W/E)\}$ forms satisfy
\[
 L_f>0,\qquad \log L_f=\ee C_*R_k+O(\sqrt{\log_3 k}),
 \qquad d_*=\tfrac12\int_1^\infty g_*(t)^2\frac{\dd t}t .
\]
\end{prop}

\begin{proof}
We adapt the use of several prime ranges in Harper's
conditional moment method \cite{Harper}. For $g_*$ the ordinary trace has fixed slack since $h<3/2$.
The first trace has less room, so we use it only up to
$x=k^{1/{\log_2 k}}$. Take the smoothed $A$ of Proposition~\ref{bounded}
at this cutoff with $\tau=\ee C_*R_k-{\log_2 k}/2$ and $B={\log_2 k}-{\log_3 k}+O(1)$.
Write $q_y$ for the smoothing function $q$ with cutoff $y$.
Let $x_j=k^{r_j}$ with $r_j=\delta 2^{-j}>1/{\log_2 k}$,
$0\le j\le J$, and put $x_{J+1}=x$, $r_{J+1}=1/{\log_2 k}$.
Here $\delta$ is a sufficiently small fixed constant.

\lead{Changing the cutoff}
For $j\le J+1$ denote by $D_j'$ the change in $A$ from replacing
$q_x$ by $q_{x_j}$ on $p\le x$ only. For $j\le i\le J$ put
\[
 H_{ij}=\sum_{x_{i+1}<p\le x_i}
 \left(\frac{q_{x_j}(p)U_p}{\sqrt p}
             +\frac{q_{x_j}(p^2)U_{p^2}}{2p}\right),
 \qquad b_i=\sum_{x_{i+1}<p\le x_i}\frac1p .
\]
As usual $U_n$ denotes $\lambda_f(n)$ on the family.
The argument of \eqref{grhpoly}, retaining the conductor term,
gives simultaneously
\begin{equation}\label{stopupper}
 \log L_f\le \tau+A-B/2+D_j'
      +\sum_{i\ge j}(H_{ij}-b_i/2)+O(1/r_j),
\end{equation}
with empty sum and $D_{J+1}'=0$ at the last cutoff.

We may impose $|D_j'|\le C(j+1)$ on the set $\mathcal G$
in Proposition~\ref{bounded} while retaining
\begin{equation}\label{stoppedlow}
 \avg{L_fP\One_{\mathcal G}}\gg e^\tau/\sqrt B,\qquad
 \One_{\mathcal G}\ll e^{-B}|Q_{1/2}(\psi)|^2 .
\end{equation}
Indeed subtract $C^{-2}\sum_{j\le J}(D_j')^2/(j+1)^2$
inside the parentheses of the signed test using $Q_0(\psi)$.
Uniformly in $j$ we have
$\mathbb E_1^{\circ}(|Q_0(\psi)|^2(D_j')^2)\ll1/\sqrt B$.
To see this, insert $\exp(uD_j')$, $|u|\le1$, in the proof of
\eqref{boundedupper} and differentiate twice at zero.
Write $X_p$ for the summand of $D_j'$ at $p$. Both changes of
cutoff are $O(\log p/\log x)$, so the local means in the proof
of \eqref{overlapmom} give
\[
 \|X_p\|_\infty\ll\frac{\log p}{\sqrt p\log x},\qquad
 \left|\mathbb E_1^\circ X_p\right|
 \ll\left(\frac{|a_p|}{\sqrt p}+\frac1p\right)\frac{\log p}{\log x}.
\]
Consequently
$\sum_{p\le x}(|\mathbb E_1^\circ X_p|+\|X_p\|_\infty^2
+\|X_p\|_\infty\|V_p\|_\infty)\ll1$
uniformly in $j$, by partial summation and Section~\ref{newtilt}.
The new terms in the
exponent of \eqref{overlapmgf} cost $O(1)$ in total, also
on the disks used for Taylor truncation. The same Gaussian
integral therefore applies. Restoring the cutoffs is unchanged
since only two more linear sums on the low primes are inserted.
Their squared lengths and suprema are $e^{O(W)}$, so the mixed
transfer in \eqref{ordinaryfirst} applies, with the contraction
chosen after fixing the Taylor degrees. This proves
\eqref{stoppedlow} for large $C$ with constants independent of
$\delta$.

\lead{Ordinary bounds above $x$}
For $j\le J+1$ let $\mathcal B_{j}$ denote the conditions
$|H_{ij}|\le r_i^{-3/4}$ for all $i\ge j$, vacuous for $j=J+1$.
For real $1/2\le t\le 3/2$ we have
\begin{equation}\label{stoptilt}
 \left\langle P\One_{\mathcal G}\One_{\mathcal B_{j}}
        \exp\left(t\sum_{i\ge j}H_{ij}\right)\right\rangle_k
 \ll \frac{e^{-B/2}}{\sqrt B}
             \exp\left(\frac{t^2}2\sum_{i\ge j} b_i\right).
\end{equation}
For $j\ge1$ the additional condition that $\mathcal B_{j-1}$
fails gives a saving of
\[
 \exp\{-c_1\log(1/r_{j-1})/r_{j-1}\},
\]
where $c_1>0$ is independent of $\delta$.

On $\mathcal B_{j}$ majorize each exponential
by $T_n(tH_{ij}/2)^2$ times $1+O(e^{-n/4})$ with
$n=\lceil20r_i^{-3/4}\rceil$, by the Taylor remainder. The
product of the extra factors is bounded. For a failure in block
$l\ge j-1$ insert
$r_l^{3m/2}H_{l,j-1}^{2m}$, $m=\lfloor c_2/r_l\rfloor$,
where $c_2>0$ is a small fixed constant. These polynomials
together have length and supremum
$k^{O(\delta^{1/4}+c_2)}$, by summing $nr_i$ and using
$m r_l\le c_2$. With \eqref{stoppedlow} the ordinary trace
therefore applies if $c_2$ and then $\delta$ are small enough.
The low factor costs $\ll e^{-B/2}/\sqrt B$ by
\eqref{boundedupper} and the cutoff argument.

The high blocks are independent under $\mu_0$. Each sum is
centered with $b_i\ll1$, and
$\|H_{ij}\|_{L^p(\mu_0)}\ll\sqrt p$ for $p\ge2$ by Hoeffding's
inequality. Moreover
\[
 \EE_0 e^{tH_{ij}}\le
 \exp\left(t^2 b_i/2+O\left(\sum_{x_{i+1}<p\le x_i}p^{-3/2}\right)\right)
\]
by expansion at each prime and $0\le q_{x_j}\le1$.
Replacing the exponential by its squared Taylor approximation
costs $O(e^{-n/4})$ in expectation by the moment bound and
Stirling. Its second moment is bounded by the same argument.
In the exceptional block, Cauchy--Schwarz therefore costs at most
$(C_3 m r_l^{3/2})^m$, also if $l=j-1$ and the Taylor factor is
absent. Summing over $l\ge j-1$ proves the extra saving.
All implied constants here are uniform for sufficiently small
$\delta$.

\lead{Completion}
If the first successful test is $\mathcal B_{j}$ with $j\ge1$,
combine \eqref{stopupper} on $\mathcal G$ with the improved
\eqref{stoptilt} at $t=1$. Its $L_fP$ mass is
\[
 \ll\frac{e^\tau}{\sqrt B}
 \exp\left(\frac{O(1)-c_1\log(1/r_{j-1})}{r_{j-1}}\right)
\]
since $j+1\ll 1/r_j$ and $r_{j-1}\le2r_j$. By taking $\delta$
small, their sum is less than half the lower bound in
\eqref{stoppedlow}.

On $\mathcal B_0$ write $H=\sum_i H_{i0}$ and
$b=\sum_i b_i={\log_3 k}+O_\delta(1)$. The mass with
$|H-b|>U\sqrt b$ is $\ll_\delta e^{-U}e^\tau/\sqrt B$
by \eqref{stopupper} and \eqref{stoptilt} with
$t=1\pm1/\sqrt b$. With the Taylor degrees, contraction and
$\delta$ now fixed, choose $U$ sufficiently large. On the
remaining set \eqref{stopupper} gives
$\log L_f\le\tau+{\log_2 k}/2+U\sqrt b+O_\delta(1)$.
Its $P$ mass is $\ll_\delta e^{-{\log_2 k}/2+U\sqrt b}/\sqrt B$
by \eqref{stoptilt} at $t=1$ since $B+b={\log_2 k}+O_\delta(1)$.
Hence $L_f<e^{\tau+{\log_2 k}/2-(U+1)\sqrt b}$ contributes negligible
$L_fP$ mass. Now apply \eqref{windowmax} and the bound for $w_f$.
\end{proof}

\subsection{Larger constants under GRH}\label{gnew}
\begin{proof}[Proof of Theorem~\ref{grhmain} through the bound at $2R_k$]
For $0<c<C_*$ use $(c/C_*)g_*$ from \eqref{twoprofile}
in Proposition~\ref{bounded}.
Scaling the two first-moment exponents in
Section~\ref{twosidedproof} gives fixed slack and the loss
$(c/C_*)^2 d_*$. The stronger count for $0<c\le3/2$
follows from \eqref{firstslack} as shown above.
Proposition~\ref{grhend} gives the endpoint, as $W\sim M$
and $d_*=0.761748\ldots$. We first prove the bound at $2R_k$ allowing zeros.
Take $x=k^{1/{\log_2 k}}$ and write
\[
 S_f=\sum_{p\le x}\frac{\lambda_f(p)}{\sqrt p}
         e^{-\log p/\log x}\left(1-\frac{\log p}{\log x}\right).
\]
On GRH for $L(s,f)$, with $\log 0=-\infty$, one has
\begin{equation}\label{chand}
 \log L_f\le S_f+O({\log_2 k}).
\end{equation}
Indeed take $\lambda=1$ in \cite[proof of Theorem 2.1, (13)]{Ch}.
The conductor term is $O(\log k/\log x)$ and the prime powers
of exponent at least two contribute $O(1+\sum_{p\le\sqrt x}1/p)$
by Deligne. The term involving zeros is nonpositive.

For the profiles here and in Sections~\ref{pastk2}, \ref{ordinarybil} and~\ref{shiftbil},
the normalized model measure
with density proportional to $P$ relative to $\mu_i$, $i=0,1$,
satisfies
\begin{equation}\label{chmean}
 \EE_i[P(S_f-\tau)^2]\ll (\log_2 k)^2\EE_iP .
\end{equation}
Here $S_f$ on the model space has coordinates $U_p$. For the
uncut tilt the mean of $U_p$ is $2u_p/(1+u_p^2)+O(p^{-1/2})$,
taking $u_p=0$ elsewhere. The error is zero for $i=0$.
The smoothing changes the resonant part by
$O(\sqrt W E\log(2E)/\log x)=o(1)$, and the other terms in the
mean sum to $O({\log_2 k})$. The variance is $O({\log_2 k})$ by independence.
For the cutoffs use Section~\ref{newtilt} on the resonator primes,
where the partial sum has supremum $\exp(O(E^2))$. The remaining
primes are independent, so their first two moments can be taken
before applying the cutoff argument.

For the one-sided small values take $g(t)=2/t$,
$\tau=-2R_k-(\log_2 k)^{3/2}$. Then $h=2$ and $d=1$. Only the ordinary
trace is needed. By \eqref{support} and \eqref{room}, $PF$ has
length $\le k^2e^{-W}$ for $F=1,D_0,(S_f-\tau)^2$. In this
range the exponential Petersson error still holds. Indeed for
$n\le k^2e^{-W}$, \eqref{poisson} gives, for every modulus $q$,
\[
 |J_{k-1}(4\pi\sqrt n/q)|
 \le\frac{(2\pi\sqrt n/q)^{k-1}}{\Gamma(k)}
 \ll e^{-k}q^{1-k}.
\]
The trivial bound for Kloosterman sums suffices after summation.
Thus \eqref{chmean} with $i=0$ leaves $P$ mass $\gg1$ on
$D_0\le1$, $S_f\le\tau+C{\log_2 k}$. On this set \eqref{chand} yields
$L_f\le e^{-2R_k}$ for large $k$. The count follows from
\eqref{windowmax}.
\end{proof}

\subsection{The ordinary trace beyond the square of the weight}\label{pastk2}
The ordinary trace admits a longer range if we count the
indices near the transition of the Bessel function separately.
With the notation of Appendix~\ref{actual}, take
\begin{equation}\label{logthreeprofile}
 g(t)=\frac{4}{\sqrt{\log 3}\,(3t-2)},\qquad
 c=2\sqrt{\log 3},\qquad h=\frac8{3\log 3},\qquad
 d=\frac4{\log 3}-2 .
\end{equation}
These values follow from \eqref{costs}. The reason for this choice
is the cost of summing the Petersson bound $n^{1/4}/k$ over the
support in \eqref{support}. Cauchy--Schwarz gives the exponent
$\rho^2(3h-2d)/4-1$. For every profile,
\[
 c^2\le
 \int_1^\infty(3-2/t)g(t)^2\dd t
 \int_1^\infty\frac{\dd t}{t(3t-2)}
 =(3h-2d)\log 3 .
\]
Equality holds in \eqref{logthreeprofile} with $3h-2d=4$.
We must still account for indices where the Bessel function is
larger than its usual oscillatory bound.

\begin{prop}\label{longordinary}
Use \eqref{logthreeprofile} with $\rho=1-O(1/E)\le1$ and a bin
boundary at $5/3$. For either sign and every Hecke polynomial
$F$ of length and model supremum at most $e^{O(W)}$,
\begin{equation}\label{besselsaving}
 \avg{PF}=\EE_0(PF)+O\left(e^{O(W)}
                    \left(k^{\rho^2-1}+k^{-0.07}\right)\right).
\end{equation}
This estimate is unconditional. The constants in the exponential
depend only on the bounds for $F$ and the fixed profile.
\end{prop}

\begin{proof}
Write $PF=\sum_n b_n\lambda_f(n)$. The Petersson formula and the
Weil bound \cite[Chapters 14 and 11]{IK} bound the error by
\[
 2\pi\sum_n |b_n|\sum_{q\ge1}\frac{d(q)}{\sqrt q}
            |J_{k-1}(4\pi\sqrt n/q)| .
\]
Here the Kloosterman sum has arguments $n,1$. Put
$Y=4\pi\sqrt n/(k-1)$. For $q>2Y$ the bound \eqref{poisson}
and Stirling's formula give an exponentially small total, using
$(eY/(2q))^{k-1}$ and summing the tail. For $q<Y/2$ the Bessel
factor is $\ll(kY/q)^{-1/2}$. For $Y/2\le q\le2Y$ it is
\[
 \ll k^{-1/2}\max\{k^{-2/3},|q/Y-1|\}^{-1/4}.
\]
Indeed use Landau's bound \cite{L} at the transition,
Krasikov's estimate \cite[Theorem 5]{Kr} above it, and the first
derivative bound in Appendix~\ref{bilinear} below it.
In the last case $(k|q/Y-1|)^{-1}$ suffices outside the transition.

\lead{All but the nearest modulus}
Omit a nearest positive integer to $Y$ from the middle range,
breaking a tie arbitrarily. At the other moduli the sum is
$\ll e^{O(W)}\sqrt{Y/k}$, since the sum of $|q/Y-1|^{-1/4}$
over the remaining comparable moduli is $O(Y)$.
By \eqref{support} this part costs at most
\[
 \frac{e^{O(W)}}k\sum_n |b_n|n^{1/4}
 \le e^{O(W)}k^{-1+\rho^2(h/4+(h-d)/2)}
 =e^{O(W)}k^{\rho^2-1}.
\]

\lead{The nearest modulus}
Group the exceptional terms by $Q\le q<2Q$ and
$\max\{k^{-2/3},|q/Y-1|\}\asymp k^{-u}$, with
$0\le u\le2/3$. There are $O((\log k)^2)$ dyadic choices.
For fixed $q$, the integers $n\asymp k^2Q^2$ lie in an interval
of length $O(k^2Q^2 k^{-u})$. We claim that it contains at most
\begin{equation}\label{shortcap}
 e^{O(W)}k^{\rho^2(h-d)-2u/5}
\end{equation}
indices of the support.

In fact, by \eqref{hecke} every such $n$ is $ab$ with $b\le e^{O(W)}$
and $a$ a divisor of an index of $P$. Fix $b$. From $a$ remove
the largest prime factors, with multiplicity, until their product
first reaches $k^u$ (remove none if $u=0$). This is possible since
$a\gg k^2Q^2e^{-O(W)}$. The product is at most $k^u e^{E^2}$.
The retained divisor is at least $k^2Q^2 k^{-u}e^{-O(W)}$, so it has
at most $e^{O(W)}$ multiples in the interval.

For the count of retained divisors use the binomial estimate
in Lemma~\ref{costlemma}. With $r_j\le2m_j$ retained occurrences
per bin, the logarithm of their number is at most
\[
 \sum_j r_j(t_j-1)E+O(W).
\]
This follows from $r_j\log(2m_j/r_j)\ll m_j$ for $r_j>0$.
Summing over count vectors costs $e^{O(E^2\log W)}$.
With all places filled the sum equals
$\rho^2(h-d)\log k+O(W)$. In bins above $5/3$ each unused
place saves at least $(2/5)Et_j$. If all removed factors are
above $5/3$ in the $t_p$ variable, the unused size there is at
least $u\log k$. Otherwise no such factors remain and the
entire available size there is unused. It equals
\[
 \left(\frac{\rho^2}{2}\int_{5/3}^\infty g(t)^2\dd t+O(1/E)\right)
 \log k=\left(\frac{\rho^2h}{3}+O(1/E)\right)\log k
 >\frac23\log k .
\]
This proves \eqref{shortcap}, including the choices of $b$.

Since only one exceptional $q$ was assigned to each $n$, the
squared coefficient sum over the group is at most $e^{O(W)}$.
Cauchy--Schwarz over the union of $O(Q)$ intervals cancels
the factor $Q^{-1/2}$ and gives at most
\[
 e^{O(W)} k^{-1/2+u/4+(\rho^2(h-d)-2u/5)/2}
 =e^{O(W)} k^{(\rho^2(h-d)-1)/2+u/20}.
\]
Here $h-d=2-4/(3\log 3)$, so the exponent is at most
$(h-d-1)/2+1/30<-0.073$. This proves \eqref{besselsaving}.
\end{proof}

\begin{proof}[Proof of \eqref{newsmall}]
Take the negative sign in \eqref{logthreeprofile}.
For $F=1,D_0,(S_f-\tau)^2$ the length and supremum bounds in
Proposition~\ref{longordinary} hold since $x=k^{1/\log_2 k}$
in Section~\ref{gnew}. The constant $B$ of \eqref{room}
can now be chosen so that the error in \eqref{besselsaving}
is $O(e^{-W})$ in all three cases. With this $B$ fixed, choose
$A$ and $\rho$ by \eqref{room} so that
$\tau=-2\sqrt{\log 3}\,R_k-(\log_2 k)^{3/2}$.
By \eqref{tilts} and
\eqref{chmean},
\[
 \avg P=1+o(1),\qquad \avg{PD_0}=o(1),\qquad
 \avg{P(S_f-\tau)^2}\ll(\log_2 k)^2 .
\]
Thus $D_0\le1$ and $S_f\le\tau+C\log_2 k$ retain harmonic
$P$-mass $\gg1$ for a sufficiently large fixed $C$.
Only now do we apply GRH, through \eqref{chand}. Every retained
form satisfies $0\le L_f\le\exp(-2\sqrt{\log 3}\,R_k)$.
Divide by the maximum of $w_fP$ from \eqref{windowmax} to get
\[
 \#\{f\in\HH:0\le L_f\le e^{-2\sqrt{\log 3}\,R_k}\}
 \ge k\exp\left\{-\left(\frac4{\log 3}-2\right)W-O(W/E)\right\}.
\]
Since $W\sim M$, this implies
\eqref{newsmall}.
\end{proof}

\lead{Why the argument stops at a fixed power}
There is a precise obstruction to applying the same absolute
bound at the scale of Section~\ref{single}. For the square $P$
alone in that section write $P=\sum b_n U_n$ and take $h,d$
from \eqref{costs} for the corresponding profile. Then
\begin{equation}\label{absoluteprice}
 \log\left(\frac1k\sum_n|b_n|n^{1/4}\right)
 =\left(\frac{3h-2d}4+o(1)\right)\log k\,\log_3 k-\log k .
\end{equation}
To see this, write $T=\log k$, $L=\log_2 k$, $J=\log_3 k$.
In each bin of Section~\ref{common} with right endpoint $t_j$
the number of primes has logarithm $t_jL+O(J)$ by the prime
number theorem, and $\log m_j=L+O_c(J)$ by \eqref{mus}.
The binomial upper bound of Lemma~\ref{costlemma} now gives
\[
 \log\#\operatorname{supp} P\le
 \sum_j 2m_j\{(t_j-1)L+O_c(J)\}=(h-d+o(1))TJ .
\]
Together with \eqref{budget} and $\sum|b_n|^2\le e^{O(V)}$
this proves the upper bound in \eqref{absoluteprice}.

For the lower bound choose $2m_j$ distinct primes in every
bin, possible since $(t_j-1)L\gg L/J$. The lower binomial
bound gives $\exp((h-d+o(1))TJ)$ such square-free integers,
each with $\log n=(h+o(1))TJ$ since the mesh is $O(1/J)$.
Partition the primes equally between the two factors of $R^2$
in every bin. All contributions to a given coefficient have
the same sign, since repeated primes occur in pairs. Hence
\[
 |b_n|\ge\frac{\prod_{p\mid n}|u_p|}{\prod_p(1+u_p^2)}
       =\exp\left\{-\left(\frac{h-d}2+o(1)\right)TJ\right\}.
\]
Here $\log|u_p|=-(t_p-1)L/2+O_c(J)$ on the support.
This proves \eqref{absoluteprice}. As $3h-2d>0$, the absolute
majorant grows faster than any fixed power of $k$. This is a
limitation of the estimate used for the nonexceptional moduli
in this subsection.
It gives no lower bound for the actual error in \eqref{oneerror}.

\subsection{A bilinear estimate for the ordinary trace}\label{ordinarybil}
We now improve both the threshold and the count in
\eqref{newsmall}. Keep the oscillation in the Bessel function,
split the index at $t_p=3$, and sum over the factor made up of
the larger primes. In the resulting correlation the smallest
phase differences require averaging the constant Fourier
coefficient over the moduli. For the largest differences a shift
by a multiple of the modulus removes the Kloosterman weight.

In Appendix~\ref{actual} take bin boundaries at $2$ and $3$
and use the profile
\begin{equation}\label{optimordinary}
 g(t)=\frac{14}{C}
 \begin{cases}
 (5t-3)^{-1},&1\le t\le3,\\
 (4t)^{-1},&t>3,
 \end{cases}
 \qquad C=\sqrt{\frac{14}3\log 2+\frac76}.
\end{equation}
Write $a=h_{(3,\infty)}$. Direct integration in \eqref{costs}
gives
\begin{equation}\label{optcost}
 c=C,\quad a=\frac{(14/C)^2}{96},\quad h=5a,\quad
 d_{(3,\infty)}=a/6,\quad d=49a/6-7/3 .
\end{equation}
The identity $5h_{[1,3]}-3d_{[1,3]}+4a=7$ underlies the
exponent calculation below. Cauchy--Schwarz with the weight
$\min(5-3/t,4)$ gives
\[
 c^2\le 2(5h_{[1,3]}-3d_{[1,3]}+4a)
 \left(\int_1^3\frac{\dd t}{t(5t-3)}
            +\int_3^\infty\frac{\dd t}{4t^2}\right).
\]
The profile \eqref{optimordinary} gives equality. The preceding
absolute bound would cost $k^{(3h-2d)/4-1+o(1)}$ at the endpoint,
where $(3h-2d)/4-1=0.0120425\ldots>0$.

\begin{prop}\label{bettertrace}
Use \eqref{optimordinary} with either sign, $\rho=1-O(1/E)\le1$
and $F$ of length and model supremum at most $e^{O(W)}$. Then unconditionally
\begin{equation}\label{bettererr}
 \left|\avg{PF}-\EE_0(PF)\right|
       \le e^{O(W)}k^{-(1-\rho^2)/20}.
\end{equation}
The implied constant in the exponential is independent of the
contraction in \eqref{room}.
\end{prop}

\begin{proof}
Throughout the proof a factor $e^{O(W)}$ is allowed in upper
bounds. This includes powers of $\log k$ and divisor bounds
for integers of size $k^{O(1)}$. At each full index $n$ put
$Y=4\pi\sqrt n/\lambda$, with $\lambda=\sqrt{(k-1)^2-1/4}$.
Discard $q>2Y$ by \eqref{poisson}, then separate a nearest
positive integer to $Y$ if it lies in $[Y/2,2Y]$. The change from $k-1$ to $\lambda$
in Section~\ref{pastk2} is of relative size $O(k^{-2})$ and
leaves all the Bessel bounds there valid. Here
$h_{(2,\infty)}=11a/7>2/3$. Thus in the proof of
\eqref{shortcap} we can use the bins above $2$ and save $u/2$
in place of $2u/5$. The nearest modulus costs at most
$k^{(h-d-1)/2}$ up to the allowed factor, with exponent
less than $-0.067$.

\lead{Factorization}
Write $PF=P_{(3,\infty)}(P_{[1,3]}F)$. We may work with
coefficients $A_m,B_n$ from these factors and a single product
index $mn$. Indeed, for each contraction $b$ in \eqref{hecke}
replace the two coefficient sequences by $A_{bm},B_{bn}$.
The two prime supports before inserting $F$ are disjoint,
so every common divisor $b$ divides
an index of $F$ and is at most $e^{O(W)}$. This costs an allowed
factor. In the following dyadic ranges $m\asymp M$, $n\asymp N$,
$q\asymp Q$, write
\[
 M=k^p,\quad N=k^j,\quad Q=k^r,\quad
 X=\sqrt{MN}/Q=k^{1+z},\qquad r=(p+j)/2-1-z .
\]
Here $M$ denotes a dyadic length only in this proof.
Lemma~\ref{costlemma} gives
\[
 \begin{split}
 p&\le\rho^2 a+O(1/E),\qquad j\le4\rho^2a+O(1/E),\\
 \|A\|_2+\|B\|_2&\le e^{O(W)},\qquad
 \#\operatorname{supp} B\le k^\beta e^{O(W)},\qquad
 \beta=7/3-4a .
 \end{split}
\]
We also have $\#\operatorname{supp} A\le k^{5a/6}e^{O(W)}$.
The sum to estimate in the Petersson formula, up to a constant,
is
\[
 \sum_{q\asymp Q}q^{-1/2}\sum_{m,n}A_m B_n
       K_q(mn)J_{k-1}(4\pi\sqrt{mn}/q),
 \qquad K_q(l)=q^{-1/2}S(l,1;q).
\]
Here $S(l,1;q)$ is the Kloosterman sum. We have $|K_q|\le d(q)$.

\lead{Ranges away from oscillation}
The range $q>2Y$ is negligible by \eqref{poisson}, with $Y$
now computed at $mn$. In particular we may take $z\ge0$ up to
$O(1/\log k)$. For $q\le2Y$ split according to
$|1-q/Y|\asymp T=k^{-v}$ with $0\le v\le 2/3$.
Since the nearest modulus has been removed, there are
$O(QT)$ possible $q$ per pair and $v\le r+O(1/\log k)$.
In particular $v\le 5a/2-1+o(1)<0.16$.
The Bessel bound $X^{-1/2}T^{-1/4}$ and the two support sizes
give the absolute estimate
\[
 k^{(3h-2d)/4-1-(a-p)/4-(4a-j)/4-z-3v/4}.
\]
This saves a fixed power if $v\ge0.04$ or $p\le0.30$.
On the decaying side $q>Y$ replace the Bessel bound by
$O(1/(kT))$ as in Appendix~\ref{bilinear}, which again saves a
fixed power. Henceforth $p>0.30$, $0\le v<0.04$ and $q<Y$.

\lead{Completion of the row variable}
Use either oscillation in \eqref{am} and partition the columns $n$
into intervals of length at most $Nk^{-u}$ with
\[
 r_0=5a/2-1,\qquad u=1-r_0-a=2-7a/2.
\]
Since $j=2+2z+2r-p>1.5>u$, we can use $O(k^u)$ intervals.
For a fixed pair of columns $n,n'$
in one interval and fixed $q$, the common range of $m$ is a
bounded union of intervals of length $O(P_*)$, where
$P_*=MT=k^\ell$, $\ell=p-v$. Indeed the conditions on $q/Y$
are interval conditions, and the nearest-modulus exclusion on
this side is $Y\ge q+1/2$ up to endpoints.
The Bessel amplitudes have supremum and total variation
$O(X^{-1/2}T^{-1/4})$ there, by the proof of \eqref{am}.

Apply Cauchy--Schwarz in $(m,q)$ to each column interval,
using $\sum_{q,m}|A_m|^2\le Qe^{O(W)}$ and extending the second
factor over all rows in the dyadic interval. After expanding
that factor, the phases are differences
\[
 \phi(m)=\psi(4\pi\sqrt{mn}/q)-\psi(4\pi\sqrt{mn'}/q),
 \qquad \psi'(x)=\sqrt{1-\lambda^2/x^2}.
\]
Suppose that for distinct columns we have
\begin{equation}\label{rowcorr}
 \sum_{q\asymp Q}\sup_I
 \left|\sum_{m\in I}K_q(mn)\overline{K_q(mn')}e^{i\phi(m)}\right|
 \le e^{O(W)}QP_*k^{-s},
\end{equation}
where $I$ is any interval in a single connected component
of the common range.
By partial summation the contribution of a column interval
$\mathcal I$ is bounded, up to the allowed factor, by
\[
 (QP_*X^{-1}T^{-1/2})^{1/2}
 \left(\|B_{\mathcal I}\|_2+
               k^{-s/2}\|B_{\mathcal I}\|_1\right).
\]
The first term includes the diagonal $n=n'$. Summing over
intervals costs $k^{u/2}$ for the first norm and at most
$k^{\beta/2}$ for the second. In particular there is no
extra factor $k^{u/2}$ on the off-diagonal. The two exponents
for the squared bound are
\begin{equation}\label{rowbud}
 r-1-z+p-v/2+u,\qquad r-1-z+p-v/2+\beta-s .
\end{equation}

\lead{Choice of the saving}
Put $x=a-p$, $y=4a-j$, $\xi=1-\rho^2$ and
\[
 D_0'=\tfrac13-a/2,\qquad
 D'=r-1-z+p-v/2+\beta
       =D_0'-\tfrac32x-\tfrac12 y-2z-v/2.
\]
The first exponent of \eqref{rowbud} is $D'-D_0'$.
We have $x\ge a\xi-O(1/E)$ and $y\ge4a\xi-O(1/E)$.
Thus it suffices to prove \eqref{rowcorr} with
$s=\max(0,D'+\xi/10-C_0/E)$ for a sufficiently large fixed
$C_0$. The case $s=0$ follows immediately. Otherwise
\begin{equation}\label{corrineq}
 r\ge s,\qquad \ell-r\ge3s,\qquad
 3\ell-r-6s\ge1+z-u-v/2 .
\end{equation}
In fact the three differences with $D'$ in place of $s$ are
\[
 \begin{aligned}
 r-D'&=r_0-D_0'+x+z+v/2,\\
 \ell-r-3D'&=4x+2y+7z+v/2,\\
 3\ell-r-6D'-(1+z-u-v/2)&=13x/2+7y/2+12z+v/2 .
 \end{aligned}
\]
Here $r_0>D_0'$. The constant $C_0$ absorbs the uniform
$O(1/E)$ errors. In particular $\ell\ge4s$.

\lead{Derivatives of the phase difference}
Take $n\ne n'$ and write
\[
 F_*=X\sqrt T\,|n-n'|/N=k^f,\qquad f\le1+z-u-v/2.
\]
On a common interval, for $i=1,2,3$,
\begin{equation}\label{phase3}
           |\phi^{(i)}(m)|\asymp F_*/P_*^i
\end{equation}
with a fixed sign for each derivative. To see this, differentiate
first in $\log n$ to obtain
$\tfrac12\sqrt{16\pi^2 mn/q^2-\lambda^2}$.
Its $i$th derivative in $m$ has constant sign and size
$\asymp X\sqrt T/(MT)^i$ also for intermediate columns.
Integrating between $\log n'$ and $\log n$ proves \eqref{phase3}.

\lead{Small differences}
First suppose $F_*\le c_0 P_*/Q$ for a sufficiently small
absolute $c_0$. Expand the periodic weight
$K_q(mn)\overline{K_q(mn')}$ in additive characters modulo $q$.
Each coefficient is $O(d(q)^2)$. Since $\phi'$ is monotone
and small compared to $1/q$, the first derivative estimate
\cite[Chapter 8]{IK} bounds the total from nonconstant
frequencies by $O(d(q)^2 q\log(2q))$ for each $q$.
This suffices by $\ell-r\ge3s$.

For the constant coefficient, write $c_q$ for the Ramanujan
sum. Orthogonality in $m$ gives the exact value
\[
 \frac1q\sum_{\substack{w\bmod q,\ (w,q)=1\\n\equiv n'w\bmod q}}
                        c_q(1-\bar w).
\]
Its modulus is at most
\[
       \frac1q\sum_{d\mid(q,n-n')}d\,(n',q/d).
\]
Indeed use $|c_q(l)|\le(q,l)$, majorize the gcd by the sum
of its divisors and write $w=1+dt$. The congruence for $t$
has at most $(n',q/d)$ solutions modulo $q/d$.
On writing $q=dh$, summation over $q\asymp Q$ now costs at most
\[
 \sum_{d\mid |n-n'|}\ \sum_{h\asymp Q/d}\frac{(n',h)}h
 \ll d(|n-n'|)d(n') .
\]
The integer $n-n'$ is nonzero. The trivial row length $O(P_*)$
therefore suffices by $r\ge s$. This proves \eqref{rowcorr}
for small differences without a coprimality assumption.

\lead{Intermediate differences}
For $c_0P_*/Q<F_*\le k^{2(\ell-r-s)}$ split the rows into
residue classes modulo $q$. By \eqref{phase3} the second
derivative estimate \cite[Chapter 8]{IK}, summed over these
classes and divided by $P_*$, gives up to the allowed factor
\[
            \frac{Q\sqrt{F_*}}{P_*}+\frac1{\sqrt{F_*}}
                     \ll k^{-s}.
\]
Here the second term uses $\ell-r\ge3s$.

\lead{Large differences}
In the remaining range $f>2(\ell-r-s)\ge4s$.
Choose $H\asymp k^b$, with $1\le H\ll P_*/Q$, so that
\[
 \max(2s,\ell+4s-r-f)\le b\le
          \min(\ell-r,3\ell-4s-r-f).
\]
Such a choice exists by \eqref{corrineq}, $f\ge4s$ and
$\ell\ge4s$. For fixed $q$ translate the sum in \eqref{rowcorr}
by $hq$ for $1\le h\le H$, extending the phase factor by zero
off $I$. The periodic factor is unchanged. Average these
identities and apply Cauchy--Schwarz in $m$, removing the
periodic factor by the Weil bound before expanding the square.
The union of the translated intervals has length $O(P_*)$.
Consequently the square of the normalized sum, divided by
the allowed factor, is bounded by a constant times
\[
 \frac1H+\frac1{HP_*}\sum_{1\le h<H}
 \left|\sum_{m\in I\cap(I-hq)}
         e^{i(\phi(m+hq)-\phi(m))}\right|.
\]
The second derivative of the differenced phase has size
$\asymp F_*hQ/P_*^3$ by \eqref{phase3}. Applying the second
derivative estimate, summing in $h$ and taking square roots
gives the normalized bound
\[
 H^{-1/2}+\frac{(F_*HQ/P_*)^{1/4}}{\sqrt{P_*}}
                   +\left(\frac{P_*}{F_*HQ}\right)^{1/4}
 \ll k^{-s}.
\]
This proves \eqref{rowcorr} in all cases. In \eqref{rowbud}
both exponents are at most $-\xi/10+O(1/E)$. Taking square
roots and summing over the dyadic choices gives \eqref{bettererr}.
\end{proof}

\begin{proof}[Proof of \eqref{bilcount}]
With the negative sign in \eqref{optimordinary}, choose
$\tau=-CR_k-(\log_2 k)^{3/2}$ using \eqref{room}.
The bound \eqref{bettererr} is $O(e^{-W})$ for $F=1,D_0,(S_f-\tau)^2$
once the constant in \eqref{room} is sufficiently large.
The proof of \eqref{chmean} uses only the profile bounds in
Appendix~\ref{actual} and applies without change.
As in the proof of \eqref{newsmall}, the conditions
$D_0\le1$ and $S_f\le\tau+C_1\log_2 k$ for large fixed $C_1$ retain $P$-mass $\gg1$.
By \eqref{chand} and \eqref{windowmax} this gives
\[
 \#\{f\in\HH:0\le L_f\le e^{-CR_k}\}
       \ge k\exp\{-dW-O(W/E)\}
\]
with the exact $d$ of \eqref{optcost}. This proves \eqref{bilcount}.
\end{proof}

\subsection{Cancellation in the sum over shifts}\label{shiftbil}
We retain the sum over shifts in the last differencing step of
Section~\ref{ordinarybil}. Poisson summation in the rows produces
a phase with leading term proportional to the two-thirds power
of the shift. A second Poisson summation, now in the shifts,
gives an inverse-square phase. Differencing it twice and
applying Poisson summation once more gives a phase of exponent
$4/5$. We use the fourth derivative estimate at this last stage.
The calculation below keeps the lower order terms in these
estimates. We also need a short-interval bound for nearly
equal columns.

Split the primes at $w=21/10$ and take
\begin{equation}\label{shiftprofile}
 C_+^2=468\left(\frac{\log(119/75)}{84}+\frac{10}{2499}\right),
 \qquad
 g(t)=\frac{468}{C_+}
 \begin{cases}
   (159t-84)^{-1},&1\le t\le w,\\
   (119t)^{-1},&t>w .
 \end{cases}
\end{equation}
Here $C_+>0$. With $a=h_{(w,\infty)}$, integration in
\eqref{costs} gives
\begin{equation}\label{shiftcosts}
 c=C_+,\qquad a=\frac5{297381}\left(\frac{468}{C_+}\right)^2,
 \qquad h=\frac{2059}{750}a,\qquad
 d=\frac{34709}{7000}a-\frac{39}{14}.
\end{equation}
Indeed $d_{(w,\infty)}=5a/21$ and
$159h-40a-84d_{[1,w]}=234$. The last constraint comes from
the largest phase differences below. Its left side is the
integral of $g^2/2$ against the weight $\min(159-84/t,119)$.
Cauchy--Schwarz gives equality for \eqref{shiftprofile} at
the stated value of $c$.

\begin{prop}\label{shifttrace}
The unconditional estimate \eqref{bettererr} holds for
\eqref{shiftprofile} under the same assumptions on $\rho,F$.
Take bin boundaries at $5/4,7/5,7/4,2$ and $21/10$.
\end{prop}

\begin{proof}
We use the notation of Section~\ref{ordinarybil}, allowing
$e^{O(W)}$ in all upper bounds. The estimate for a nearest modulus
applies since $h_{(2,\infty)}>0.87$ and $h-d<0.953$.
After splitting at $w$ and carrying out the Hecke contractions as
before, put
\[
 \beta=h-a-d_{[1,w]},\qquad r_0=h/2-1,\qquad
 u_0=1-r_0-a,\qquad D_0'=r_0-1+a+\beta.
\]
Then $40a-66r_0=84D_0'$ and
\[
 a=0.828522\ldots,\quad r_0=0.137285\ldots,\quad
 u_0=0.034192\ldots,\quad D_0'=0.286667\ldots .
\]
For $x=a-p$, $y=h-a-j$, $\xi=1-\rho^2$ we have
$x\ge a\xi-O(1/E)$ and $y\ge(h-a)\xi-O(1/E)$.
The row and column supports have sizes at most
$k^{a-d_{(w,\infty)}}$ and $k^\beta$ up to the allowed factor.
The absolute bound of Section~\ref{ordinarybil} becomes
\[
 k^{(3h-2d)/4-1-(x+y)/4-z-3v/4},\qquad (3h-2d)/4-1<0.045 .
\]
Thus we can assume $p>0.60$ and $0\le v<0.06$.
The decaying side is again negligible by the first derivative
bound there. In particular $\ell=p-v>0.54$ on the remaining
ranges.

\lead{The required savings}
Use column intervals of length $Nk^{-u}$ with $u=u_0+v/2$.
Here $j=2+2z+2r-p>1.17$, so there are $O(k^u)$ intervals.
The two squared exponents in \eqref{rowbud} are now
\[
 -3x/2-y/2-2z,\qquad D'-s,\qquad
 D'=D_0'-3x/2-y/2-2z-v/2 .
\]
Choose $s=\max(0,D'+\xi/10-C_0/E)$ with $C_0$ sufficiently
large. For $s=0$ the trivial estimate suffices. For $s>0$ put
$f_0=1+z-u-v/2$. We use the inequalities
\begin{equation}\label{shiftmargin}
 \begin{aligned}
 \ell-r-2s&>0.11,\qquad 2\ell-3r-4s>0.09,\qquad s-r+v/2<0.15,\\
 5\ell-14s&>0.12,\\
 40\ell-84s&\ge 33(f_0+r-\ell),\qquad
 160\ell-292s\ge159(f_0+r-\ell).
 \end{aligned}
\end{equation}
Indeed $r=r_0-(x+y)/2-z$ and
$f_0+r-\ell=2r_0+(x-y)/2$. On substituting $D'$ for $s$,
the first two expressions are
\[
 a-r_0-2D_0'+5x/2+3y/2+5z,\qquad
 2a-3r_0-4D_0'+11x/2+7y/2+11z.
\]
Their constant terms exceed $0.117$ and $0.098$, respectively.
The third expression is $D_0'-r_0-x-z$ with
$D_0'-r_0<0.1494$. Next
\[
 5\ell-14D'=5a-14D_0'+16x+7y+28z+2v,\qquad
 5a-14D_0'>0.129 .
\]
The two differences in the last line of \eqref{shiftmargin} are
\[
 \begin{aligned}
 &139x/2+117y/2+168z+2v,\\
 &160a-318r_0-292D_0'+397x/2+451y/2+584z-14v .
 \end{aligned}
\]
The constant in the second line exceeds $5.19$. Since
$v<0.06$, $z\ge-O(1/\log k)$, and $\xi=O(1/E)$, the bounds
on $x,y$ absorb the loss from replacing $D'$ by $s$ as in
Section~\ref{ordinarybil}. In particular the coefficient of
$\xi$ provided by $(139x+117y)/2$ exceeds $84/10$.

\lead{The constant Fourier coefficient and close columns}
For $F_*\le c_0P_*/Q$ the nonconstant modes in \eqref{rowcorr}
cost $O(Q/P_*)$ after normalization, up to the allowed factor.
For the constant coefficient the same Ramanujan sum calculation
as before, followed by the first derivative bound for $\phi$,
gives
\[
    \ll k^{-r}\min(1,F_*^{-1})
\]
in the same normalization. Indeed $|\phi'|\asymp F_*/P_*$
and we have taken $c_0$ small. Thus only $f<s-r$ remains.
In this case
\[
 |n-n'|/N=k^{f-1-z+v/2}\le k^{-0.84}
\]
by \eqref{shiftmargin}, since $z\ge-O(1/\log k)$.

We claim that for fixed $n$ there are at most
$k^{\beta-0.21}e^{O(W)}$ such $n'$ in the column support.
Apply the divisor argument of \eqref{shortcap} to the primes in
$[1,w]$. After fixing factors of size $e^{O(W)}$ arising from
$F$ and the contractions, the remaining integer is a divisor of
an index of $P_{[1,w]}$ of size $\gg Ne^{-O(W)}$.
Remove its largest primes until their product reaches $k^{0.84}$,
with overshoot at most $e^{E^2}$. This leaves a divisor with
at most $e^{O(W)}$ multiples in the required interval.
The available size in $(5/4,w]$, in units of $\log k$, is
\[
 \rho^2 h_{(5/4,w]}+O(1/E)=0.730327\ldots+o(1)<0.84 .
\]
Hence every place in these bins is unused by the retained divisor.
For the three consecutive intervals $(b,b']$ with endpoints
$5/4,7/5,7/4,w$, the saving in the support exponent is at least
\[
 \rho^2 \sum_{(b,b']}(1-1/b)h_{(b,b']}+O(1/E)
       =0.214125\ldots+o(1)>0.21 .
\]
These numbers follow from
$h_{(b,w]}=(468/C_+)^2((159b-84)^{-1}-10/2499)/318$.
Here the contraction constant in \eqref{room} is fixed first,
so $\rho^2\to1$. The binomial bound of Lemma~\ref{costlemma}
proves the claim.

In each column interval $\mathcal I$, the sum of $|B_n B_{n'}|$
over the close pairs is therefore at most
$k^{\beta-0.21}e^{O(W)}\|B_{\mathcal I}\|_2^2$, by symmetry.
Use the saving $k^{-r}$ from the zero mode and sum the interval
bounds by Cauchy--Schwarz. In place of the second exponent in
\eqref{rowbud} we obtain
\[
 D'-r+u-0.21
   =D_0'-r_0+u_0-0.21-x-z<-0.026 .
\]
This handles the close pairs without requiring \eqref{rowcorr}
for their constant coefficients individually.

\lead{Intermediate differences}
For $c_0 P_*/Q<F_*\le k^{2(\ell-r-s)}$ the residue class
estimate of Section~\ref{ordinarybil} is sufficient, since
$\ell-r>2s$. Expanding the periodic weight in Fourier modes,
Parseval and the Weil bound give an absolute coefficient sum
$\ll Q^{1/2}e^{O(W)}$. Each added phase is linear, so the
second derivative bound now gives, after normalization,
\[
 Q^{1/2}\left(\frac{\sqrt{F_*}}{P_*}
                   +\frac1{\sqrt{F_*}}\right).
\]
This is $O(k^{-s})$ for $r+2s\le f\le 2\ell-r-2s$.
The ranges overlap by $2\ell-3r\ge4s$.

\lead{Large differences}
It remains to treat $f>2\ell-r-2s$. Fix $q$ and write
\[
 m_c=\frac{\lambda^2q^2}{16\pi^2n},\qquad
 b=\frac{m-m_c}{P_*},\qquad H=\lceil k^{2s}\rceil .
\]
On the common interval $I$ of \eqref{rowcorr} we have
$b\asymp1$, since $1-m_c/m=1-(q/Y)^2\asymp T$.
Choose a fixed smooth function $\omega$ supported on a compact
subinterval of $(0,\infty)$ and equal to one throughout this
range of $b$. The second turning point, for $n'$, differs from
$m_c$ by $O(P_*k^{v-u})$, where $u-v>0.004$. Thus both phases
are smooth on the enlarged support. Fourier inversion of the
indicator of $I\cap\mathbb Z$ costs $O(\log k)$ by the $L^1$
bound for the Dirichlet kernel. We may therefore replace this
indicator by $\omega(b)e^{i\alpha m}$, uniformly for real $\alpha$.

Translate by multiples of $q$ and apply Cauchy--Schwarz as in
Section~\ref{ordinarybil}, using $HQ/P_*\ll k^{-0.11}$.
Keep the sum over shifts inside the absolute value. After
division of the row sum by $P_*$ its square is bounded, up to
the allowed factor, by
\begin{equation}\label{shiftpair}
 \frac1H+\frac1{HP_*}\left|
 \sum_{1\le h<H}(1-h/H)e^{i\alpha hq}
 \sum_m\omega(b+hq/P_*)\overline{\omega(b)}
              e^{i(\phi(m+hq)-\phi(m))}\right|.
\end{equation}
Indeed the periodic weight is removed before the square is
expanded, and each positive difference $h$ occurs $H-h$ times.

Split the shifts into dyadic intervals $R\le h<2R$, $h<H$.
For $y=h/R$ put
\[
 U=F_* RQ/P_*,\qquad
 \Psi(b,y)=\frac{\phi(m+Ryq)-\phi(m)}{U}.
\]
Here $U/R=F_*Q/P_*>k^{\ell-2s}\ge k^{0.11}$.
On every fixed compact
positive $b$-interval and $1/2\le y\le3$ we have
\begin{equation}\label{shiftshape}
 \Psi(b,y)=B y b^{-1/2}+O(k^{-0.003}),\qquad
 B=\frac{\pi\sqrt n\,R\log(n/n')}{\sqrt{P_*}\,U},
 \qquad |B|\asymp1 ,
\end{equation}
with the same error after any fixed number of derivatives in
$b,y$. In fact the mixed derivative in $m$ and $\log n$ of the
first phase in $\phi$ is $(\pi\sqrt n/q)(m-m_c)^{-1/2}$.
Integrate this identity over the two increments, rescaling
both integration intervals to $[0,1]$. The normalized argument
$b$ changes by $O(k^{v-u}+HQ/P_*)$ and the numerator $\sqrt n$
by a relative $O(k^{-u})$. This proves \eqref{shiftshape}.

\lead{Poisson summation and the transformed phase}
Poisson summation writes the inner sum of \eqref{shiftpair} as
\[
 P_*\sum_{j\in\mathbb Z} e^{-2\pi i j m_c}
 \int \omega(b+Ryq/P_*)\overline{\omega(b)}
       e^{iU(\Psi(b,y)-\theta b)}\dd b,\qquad
       \theta=2\pi jP_*/U .
\]
Outside a fixed range $|\theta|\asymp1$, $B\theta<0$, repeated
integration by parts bounds the integral by
$O_A(U^{-A}(1+|\theta|)^{-A})$. The sum of these integrals is
$O_A(U^{-A}(1+U/P_*))$, negligible also when $U<P_*$.
There remain $O(U/P_*)$ frequencies, all nonzero.

For each of these frequencies the critical point $b_*(y)$
satisfies
\[
 b_*(y)=(-B y/(2\theta))^{2/3}+O(k^{-0.003}).
\]
Indeed we may enlarge the fixed $b$-interval to contain the
support and all these model critical points in its interior.
On this interval $|\Psi_{bb}|\asymp1$, so the solution is
unique and the error holds with any fixed number of derivatives
by implicit differentiation. Stationary phase gives the integral
in the form
\[
 U^{-1/2}a_*(y)e^{iU\Theta(y)}+O(U^{-3/2}),
 \qquad \|a_*\|_{C^\nu}\ll_\nu1\quad(\nu\ge0) ,
\]
where
\[
 \Theta(y)=\Psi(b_*(y),y)-\theta b_*(y)
   =\tfrac32 B(-B/(2\theta))^{-1/3} y^{2/3}
                  +O_{C^\nu}(k^{-0.003})\quad(\nu\ge0).
\]
For uniformity, change variables to
$t=\operatorname{sgn}(b-b_*)\sqrt{2|\Psi-\theta b-\Theta|}$.
Taylor's formula and the curvature bound give uniformly bounded
derivatives of this change and its inverse on the fixed interval.
The new compactly supported amplitude has the same uniform
smoothness, also when the critical point is outside the support.
Fourier inversion against $e^{\pm iUt^2/2}$ gives a constant
times $U^{-1/2}$ and the Fourier multiplier
$e^{\mp i\zeta^2/(2U)}$ at frequency $\zeta$. Replacing that
multiplier by one costs $O(U^{-3/2})$ by rapid decay of the
Fourier transform. The leading amplitude is a constant times
the value of the new amplitude at $t=0$, hence has bounded
derivatives of every fixed order in $y$. We will not need
derivatives of the remainder.

\lead{Poisson summation in the shifts}
Write $D=U/R$ temporarily. Fix a frequency retained in the row
transformation. To bound the remaining $h$-sum on
$R\le h<\min(2R,H)$ it is enough, up to a logarithm, to bound
\[
 \frac1R\sum_{h\in\mathbb Z}
    a_1(h/R)\exp\{iU\Theta(h/R)+i\alpha_1 h\}
\]
uniformly in $\alpha_1\in\mathbb R$. Indeed multiply
$(1-Ry/H)a_*(y)$ by a fixed smooth cutoff supported inside
$(1/2,3)$ and equal to one on $[1,2]$, obtaining $a_1(y)$.
Fourier inversion of the sharp interval gives the assertion,
as for the rows. The derivatives of $a_1$ are bounded uniformly
since $R\le H$.

Poisson summation gives the sum over $l\in\mathbb Z$ of
\[
 \int a_1(y)e^{iU(\Theta(y)-\beta_l y)}\dd y,
 \qquad \beta_l=(2\pi l-\alpha_1)/D .
\]
Write the leading term of $\Theta(y)$ as $C_1 y^{2/3}$ with
$|C_1|\asymp1$. Outside a fixed range $|\beta_l|\asymp1$,
$\beta_l C_1>0$, integration by parts costs a total of
$O_A((1+D)U^{-A})$. For the other $O(D)$ frequencies let
$y_*(\beta)$ solve $\Theta'(y)=\beta$ and put
$\widetilde\Theta(\beta)=\Theta(y_*(\beta))-\beta y_*(\beta)$.
Uniformly throughout the frequency interval,
\[
 \begin{aligned}
 y_*(\beta)&=(2C_1/(3\beta))^3+O(k^{-0.003}),\\
 \widetilde\Theta(\beta)&=\frac{4C_1^3}{27\beta^2}
                               +O(k^{-0.003}).
 \end{aligned}
\]
Both errors hold after any fixed number of differentiations.
For these assertions one may extend the first stationary phase
calculation to a larger fixed compact positive $y$-interval
containing the support and all the model critical points for
the second transformation. Indeed \eqref{shiftshape} follows
on any such interval by the same proof, and the compact
$b$-interval used for the first critical points may then also
be enlarged. We have $|\Theta''|\asymp1$ there, so implicit
differentiation gives the assertions.

The same stationary phase argument as before gives
\[
 U^{-1/2}a_2(\beta_l)e^{iU\widetilde\Theta(\beta_l)}
       +O(U^{-3/2}),\qquad \|a_2\|_{C^1}\ll1 ,
\]
including frequencies with critical point off the support.
The total remainder here is $O(DU^{-3/2})$. The fourth derivative
of the new phase in $l$ has constant sign and size
$\asymp U/D^4$, since $|\widetilde\Theta^{(4)}|\asymp1$.

\lead{A fourth derivative estimate}
For a phase with this fourth derivative condition the sum on any subinterval
divided by $D$ is
\[
 \ll U^{1/14}D^{-2/7}+U^{-1/14}D^{1/28}.
\]
For clarity, on an interval of length $O(D)$ the third derivative
bound with derivative of constant sign and size $\asymp Z/D^3$
is $O(Z^{1/6}D^{-1/2}+Z^{-1/6})$ after division by $D$.
For $1\le Z\le D^3$, difference with $L\asymp DZ^{-1/3}$
shifts. The second derivative test \cite[Chapter~8]{IK}
on each difference, whose second derivative has size
$\asymp Zl/D^3$ at shift $l$, and van der Corput's inequality
give a bound for the normalized square of
\[
 \ll L^{-1}+\sqrt{ZL/D^3}+\sqrt{D/(ZL)} .
\]
This proves the assertion, the other cases being trivial.
For the fourth derivative bound the trivial estimate suffices
when $U<1$ or $U>D^4$. Otherwise
$1\le D^{4/7}U^{-1/7}\le D$, so we may use
$L\asymp D^{4/7}U^{-1/7}$ shifts. The third derivative
estimate with $Z=Ul/D$ now bounds the normalized square by
\[
 \ll L^{-1}+U^{1/6}L^{1/6}D^{-2/3}
                      +U^{-1/6}L^{-1/6}D^{1/6}.
\]
Substituting $L$ and taking square roots proves the bound.
These differencing arguments allow short subintervals by
extending the summands by zero.

\lead{Two differences of the inverse-square phase}
We now prove that on any subinterval of the retained frequencies
\begin{equation}\label{dualshift}
 \frac1D\left|\sum_l e^{iU\widetilde\Theta(\beta_l)}\right|
 \ll U^{1/20}D^{-9/40}+U^{-7/80}D^{13/160}
\end{equation}
up to a logarithm. First $D=U/R\gg k^{\ell-2s}$, and
$R\le H\ll k^{2s}$. Thus $D\le U\le D^{7/2}$ by
$5\ell-14s>0.12$ in \eqref{shiftmargin}. Put
\[
 P=U^{1/20}D^{-9/40},\qquad
 H_1=\lceil P^{-2}\rceil,\qquad H_2=\lceil P^{-4}\rceil.
\]
Here $P$ denotes only this real parameter. We have
$D^{-7/40}\le P\le D^{-1/20}$ and $H_2\ll D^{7/10}$.
Difference twice by van der Corput's inequality with these
shift ranges. The fourth power of the left side of
\eqref{dualshift} is bounded, up to a constant, by
\[
 H_1^{-2}+H_2^{-1}+
 \frac1{H_1H_2}\sum_{1\le h_1\le H_1}\sum_{1\le h_2\le H_2}
 \frac1D\left|\sum_l
   e^{iU\Delta_{h_1}\Delta_{h_2}\widetilde\Theta(\beta_l)}\right|.
\]
Here $\Delta_h$ takes the forward difference in $l$.
The inner interval is the intersection of the four translated
intervals. We have used Cauchy--Schwarz in the first shift.

For each pair of shifts set
\[
 Z=\frac{U h_1h_2}{D^2},\qquad Z_0=\frac{U H_1H_2}{D^2}
     \asymp U^{7/10}D^{-13/20}\ll D^{9/5}.
\]
On the retained interval $\beta_l C_1>0$. Hence
$t=\operatorname{sgn}(C_1)\beta_l$ is positive and affine in $l$,
with step $\operatorname{sgn}(C_1)2\pi/D$. Integrating the second
derivative twice, we obtain $Z$ times a smooth function of the form
\[
 C_2t^{-4}+O_{C^\nu}(k^{-0.003}+D^{-3/10}),\qquad
 C_2=(2\pi)^2\,\frac{24C_1^3}{27},\quad |C_2|\asymp1.
\]
The estimate holds on a fixed compact positive interval
containing the frequency range in its interior, for every
fixed $\nu$. We claim that the normalized inner sum is
\begin{equation}\label{quarticshift}
              \ll Z^{2/7}D^{-5/7}+Z^{-1/2}
\end{equation}
up to a logarithm. For $Z\le D$ the second derivative
test gives $\sqrt Z/D+Z^{-1/2}$, which suffices.

For $Z>D$ remove the sharp interval by Fourier inversion
as above, at the cost of a logarithm and an arbitrary factor
$e^{2\pi i\omega l}$. Apply Poisson summation in $l$ with a
fixed smooth cutoff in $t$. At frequency $n$, since
$2\pi l=\alpha_1+\operatorname{sgn}(C_1)Dt$, the Fourier factor is
\[
 e^{2\pi i(\omega-n)l}
   =e^{i(\omega-n)\alpha_1}e^{-iZ\gamma t},
 \qquad \gamma=\operatorname{sgn}(C_1)(n-\omega)D/Z .
\]
The first phase is linear in $n$. The second shifts the phase
of the integral by $-Z\gamma t$, with spacing $D/Z$ in $\gamma$.
Integration by parts outside $|\gamma|\asymp1$,
$C_2\gamma<0$, saves $O_A((1+Z/D)Z^{-A})$ in total.
At the remaining $O(Z/D)$ frequencies, the model stationary
point and critical value are
\[
 t_0=(-4C_2/\gamma)^{1/5},\qquad
             C_2 t_0^{-4}-\gamma t_0=5C_2 t_0^{-4}.
\]
The fourth derivative of this last function of $\gamma$ has
constant sign and modulus bounded above and below on the
retained range. These assertions persist under the displayed
smooth perturbation by implicit differentiation. As in the two
preceding transformations, enlarge the fixed interval to
include the model stationary points, extending the earlier
calculations on compact intervals if needed.

The stationary phase expansion therefore costs $Z^{-1/2}$
per frequency, with uniformly bounded smooth amplitude and
remainder $O(Z^{-3/2})$ per frequency. The constant factors
from the lattice offset are linear phases in the frequency
index and do not affect the fourth derivative. That derivative
has size $\asymp Z/(Z/D)^4$. Partial summation and the fourth
derivative estimate above give, up to a logarithm,
\[
 \frac{Z/D}{\sqrt Z}
 \left(Z^{1/14}(Z/D)^{-2/7}+Z^{-1/14}(Z/D)^{1/28}\right)
 =Z^{2/7}D^{-5/7}+Z^{13/28}D^{-29/28}.
\]
The remainder is absorbed by $Z^{-1/2}$. The ratio of the
second term to the first is $(Z^5/D^9)^{1/28}\ll1$ since
$Z\le Z_0\ll D^{9/5}$.
This proves \eqref{quarticshift}.

Averaging \eqref{quarticshift} over the two shifts gives
$O(Z_0^{2/7}D^{-5/7}+Z_0^{-1/2})$ up to a logarithm,
using $\sum_{h\le H_i}h^{-1/2}\ll\sqrt{H_i}$.
The first term is $\asymp P^4$. Taking fourth roots now
gives \eqref{dualshift}. The estimate permits the weight
$a_2(\beta_l)$ by partial summation.

\lead{Completion of the estimate}
After the first stationary phase expansion the sum over
shifts divided by $R$ is bounded, up to logarithms, by
\[
 \frac D{\sqrt U}
 \left(U^{1/20}D^{-9/40}+U^{-7/80}D^{13/160}\right).
\]
This absorbs the second stationary phase remainder.
Summing the $O(U/P_*)$ retained row frequencies in absolute
value, including the factor $U^{-1/2}$ from the row integral,
gives a contribution to \eqref{shiftpair} bounded by
\[
 \frac RH\,\frac{D}{P_*}
 \left(U^{1/20}D^{-9/40}+U^{-7/80}D^{13/160}\right)
\]
up to the allowed factor. Indeed the first stationary phase
remainder after summing those frequencies costs only
$O((R/H)/(P_*\sqrt U))$. Both terms in the display increase
with $R$, since $U=RD$ with $D$ fixed. At $R=H$,
$D=k^{f+r-\ell}$ and $U\asymp k^{2s}D$, so the bound is
$O(k^{-2s})$ up to the allowed factor provided
\[
 33(f+r-\ell)+84s\le40\ell,\qquad
 159(f+r-\ell)+292s\le160\ell .
\]
These are precisely the last two conditions of \eqref{shiftmargin}
at the largest allowed $f$. This proves \eqref{rowcorr} for
large differences. Including the close pairs as above, both
squared exponents in \eqref{rowbud} are at most
$-\xi/10+O(1/E)$. Summing over dyadic choices proves
\eqref{bettererr}.
\end{proof}

\begin{proof}[Proof of \eqref{shiftcount}]
With the negative sign for \eqref{shiftprofile}, choose
$\tau=-C_+R_k-(\log_2 k)^{3/2}$ by \eqref{room}.
For a sufficiently large constant in that contraction,
Proposition~\ref{shifttrace} gives errors $O(e^{-W})$ for
$F=1,D_0,(S_f-\tau)^2$. The profile satisfies the hypotheses
used in \eqref{chmean}. As in the proof of \eqref{bilcount},
$D_0\le1$ and $S_f\le\tau+C_1\log_2 k$ retain $P$-mass
$\gg1$ for large fixed $C_1$. Now \eqref{chand} and
\eqref{windowmax} give
\[
 \#\{f\in\HH:0\le L_f\le e^{-C_+R_k}\}
     \ge k\exp\{-dW-O(W/E)\}
\]
with the exact $d$ of \eqref{shiftcosts}.
\end{proof}

\section{Three moments of Hermite polynomials}\label{old}
The square-free weights make it possible to vary the profile across
prime intervals. We now ask a different question. For a fixed
prime interval and a given Hermite degree, how long can the
moment calculations be justified? The nominal length alone
loses information near the transition. We shall use weighted
coefficient norms to recover a second term in the admissible
degree. We retain
$y=k^{1/(\log_2 k)^2}$, take $A=2e$, $z=(\log k)^A$ and split
the primes at $z$. We use
\begin{align*}
 S&=\frac1a\sum_{(\log k)^2<p\le z}\frac{\lambda_f(p)}{\sqrt p},
 &a^2&=\sum_{(\log k)^2<p\le z}\frac1p\sim1,\\
 T&=\frac1b\sum_{z<p\le y}\frac{\lambda_f(p)}{\sqrt p},
 &b^2&=\sum_{z<p\le y}\frac1p\sim \log_2 k .
\end{align*}
Thus $T,b$ use the new lower endpoint $z$.
We use the same normalization
$\Hh_\ell(t)=t^{2\ell}/(2\ell-1)!!$ with $\ell=\lfloor(b^2+1)/2\rfloor$.

\lead{Degree and length}
Let $m$ be an integer with $m/\log_2 k\to\infty$ and $m=O(M)$,
where
\[
 M=\frac{\log k}{\log_2 k},\qquad
 \gamma=\frac{m\log z}{\log k}=\frac{Am}{M}.
\]
Thus $z^m=k^\gamma$. For each moment order $i=0,1,2$ put
\[
 v_i=\ee\sqrt{2m}+(1-i)a,\qquad Q_i=R_{v_i}(S-ia)^2 .
\]
Here $R_v$ is the Taylor polynomial in $w$ evaluated at $1$,
\[
 F_v(w,s)=\exp\left(\frac{wvs}{2}-\frac{(1+w^2)v^2}{8}\right),
 \quad R_v(s)=\sum_{j=0}^{d_v}[w^j]F_v(w,s),
\]
with $d_v=\lceil v^2/4+|v|^{3/2}\rceil$.
The notation $[w^j]$ denotes the coefficient of $w^j$ at zero.

\lead{Common center}
Since $ia+v_i=v_0$ for each $i$, all three weights center $S$
at $v_0$. The averages to be estimated are
\begin{equation}\label{oldtests}
 \avg{Q_0\Hh_\ell(T)},\quad
 \left\langle L_f Q_1
   \left(1-\frac{(S-v_0)^2+(T-b)^2}4\right)\right\rangle_k,\quad
 \avg{L_f^2Q_2\Hh_\ell(T-2b)}.
\end{equation}
We also consider the first moment with either or both squares
omitted.

\subsection{Ranges for the three moments}\label{ranges}
Put
\[
 \gamma_*=1+\frac{A}{2(2A-1)}=1.2753212575\ldots,\qquad A=2e .
\]
\begin{theorem}\label{hermites}
For some absolute $C>0$, the averages in \eqref{oldtests} satisfy
the following estimates for either sign and all sufficiently large
weights $k$ divisible by $4$.

\smallskip
\noindent\textit{Ordinary trace.} If
$\displaystyle\gamma\le2+\frac{(2/A)\log_3 k-C}{\log_2 k}$, then
\begin{equation}\label{zero}
 \avg{Q_0\Hh_\ell(T)}=1+o(1).
\end{equation}
Replacing $\Hh_\ell(T)$ by $1$ or $1-(S-v_0)^2/4$ gives main
terms $1$ and $3/4$, respectively.

\smallskip
\noindent\textit{First moment.} If
$\displaystyle\gamma\le\gamma_*+\frac{(\gamma_*/A)\log_3 k-C}{\log_2 k}$, then
\begin{equation}\label{first}
 \left\langle L_f Q_1
 \left(1-\frac{(S-v_0)^2+(T-b)^2}{4}\right)\right\rangle_k=1+o(1).
\end{equation}
Omitting either square gives main term $3/2$. Omitting both
gives main term $2$.

\smallskip
\noindent\textit{Second moment.} If
$\displaystyle\gamma\le\frac{A}{2A-1}
          +\frac{(A/(2A-1)^2)\log_3 k-C}{\log_2 k}$, then
\begin{equation}\label{second}
 \avg{L_f^2Q_2\Hh_\ell(T-2b)}=(4+o(1))\log k .
\end{equation}
\end{theorem}
Each endpoint has a positive correction of order $\log_3 k/\log_2 k$.
Proposition~\ref{prop:grh} extends \eqref{first} and both variants
to $\gamma\le1.2761$ under the sole hypothesis \eqref{pointL}.
Under GRH they hold throughout the ordinary trace range
\[
 \boxed{\displaystyle\gamma\le 2+
     \frac{(2/A)\log_3 k-C}{\log_2 k}.}
\]
This leaves \eqref{second} as the limiting condition for the three
moments in Corollary~\ref{hc}. We prove \eqref{zero} and \eqref{second}
in Section~\ref{ends} and the first moment in Appendix~\ref{long}.

\subsection{Exponential moments of the prime sums}\label{calibrate}
For $i=0,1,2$ write $\EE_{i,w}$ for $\EE_0,\EE_1,\EE_{2,w}$,
respectively, with $|w|\le1/\log k$ as in Section~\ref{modelcheck}.
The two centered prime sums satisfy
\begin{equation}\label{mgf}
 \begin{aligned}
 \EE_{i,w}e^{t(S-ia)}&=e^{t^2/2}(1+o(1))&&(|t|\le C\sqrt{\log k}),\\
 \EE_{i,w}e^{t(T-ib)}&=e^{t^2/2}(1+o(1))&&(|t|\le C\sqrt{\log_2 k}).
 \end{aligned}
\end{equation}
Both estimates hold uniformly on these complex disks for fixed
$C$, the second also with lower endpoint $(\log k)^{\log_3 k}$ as in
Section~\ref{expect}.

The local means are $0,p^{-1/2},2p^{-1/2-w}$, respectively.
In the logarithm, the linear error from $w\ne0$ is
$O(|t|\log z/(a\log k))$ for $S$ and $O(|t|\log y/(b\log k))$ for $T$
by partial summation. Both are $o(1)$.
The next two local cumulants are $1+O(1/p)$ and $O(1/\sqrt p)$.
The remainder after the cubic term is $O(|t/(a\sqrt p)|^4)$ for
$S$ and $O(|t/(b\sqrt p)|^4)$ for $T$, since the coordinates
and the absolute integrals of the complex densities are bounded.
After extracting $t^2/2$ the terms of degree at least two
therefore contribute $\ll (\log k)^2\sum_{p>(\log k)^2}p^{-2}\ll1/\log_2 k$ in total.

For $\ell=\lfloor(b^2+1)/2\rfloor$, \eqref{mgf} gives
$\EE_{i,w}\Hh_\ell(T-ib)=1+o(1)$. Indeed, Cauchy's formula
on $|t|=\sqrt{2\ell}$ bounds the error in the unnormalized moment by
\[
 o(1)\,\frac{(2\ell)!}{(2\ell)^\ell}\frac1{2\pi}
       \int_0^{2\pi}e^{\ell\cos(2u)}\dd u
       \ll o(1)\,\frac{(2\ell)!}{(2\ell)^\ell}\frac{e^\ell}{\sqrt \ell}.
\]
Divide by $(2\ell-1)!!$ and use Stirling. The relative error is
$o(1)$. Uniformity in $w$ gives an $o(\log k)$ derivative at $w=0$.

\subsection{Evaluation of the model averages}\label{herm_model}
Allow $m=O(\log k)$ with $m/\log_2 k\to\infty$. Since $S-ia-v_i=S-v_0$,
the same center works for each $Q_i$. We claim that for
$|w|\le1/\log k$ and complex $|t|\le1/100$,
\begin{equation}\label{twovar}
 \EE_{i,w}\big[Q_i e^{t(S-v_0)}\big]=e^{t^2/2}+o(1).
\end{equation}
Apply \eqref{mgf} on $|w_1|,|w_2|\le r=1+|v_i|^{-1/2}$ to get
\begin{align*}
 &\EE_{i,w}\big[F_{v_i}(w_1,S-ia)F_{v_i}(w_2,S-ia)
                        e^{t(S-v_0)}\big]\\
 &\quad=(1+o(1))
 \exp\left(\frac{(w_1w_2-1)v_i^2}{4}
       +tv_i\left(\frac{w_1+w_2}{2}-1\right)+t^2/2\right).
\end{align*}
At $w_1=w_2=1$ this gives the desired main term.
To truncate both series, subtract the two single tails, each with
one variable fixed to 1, and add back the double tail.
Cauchy's inequality on the circle of radius $r$ bounds a single
tail by
\[
 \frac{O(1)}{r-1}
 \exp\left((r-1)v_i^2/4+3|v_i|/100-d_{v_i}\log r\right)=o(1).
\]
For the double tail the bound is
\[
 \frac{O(1)}{(r-1)^2}
 \exp\left((r^2-1)v_i^2/4+3|v_i|/100-2d_{v_i}\log r\right)=o(1).
\]
Indeed the exponents without $3|v_i|/100$ are
$-(7/8+o(1))|v_i|$ and $-(3/2+o(1))|v_i|$, respectively.
This proves \eqref{twovar}.

The value and second derivative at $t=0$, together with
independence, give $\EE_1Q_1=1+o(1)$ and
$\EE_1[Q_1((S-v_0)^2+(T-b)^2)]=2+o(1)$. By Section~\ref{calibrate},
\[
 \EE_0[Q_0\Hh_\ell(T)]=1+o(1),\qquad
 \EE_{2,w}[Q_2\Hh_\ell(T-2b)]=1+o(1).
\]
Cauchy's inequality in $w$ makes the derivative in the second
main term $o(\log k)$.

\subsection{A large sieve at fixed weight}\label{sieve}
For a formal polynomial $F=\sum_n c_n\lambda(n)$ define
\[
 \|F\|_0^2=\sum_n|c_n|^2,\quad
 \|F\|_+^2=\sum_n n|c_n|^2,\quad
 |F|_+=\sum_n\sqrt n\,|c_n|.
\]
In particular $\|F\|_0^2=\EE_0|F|^2$.

\begin{lemma}\label{lem:sieve}
For coefficients supported on $n\le N$,
\begin{equation}\label{sieveineq}
 \avg{|F|^2}\ll(1+N/k)\|F\|_0^2 .
\end{equation}
\end{lemma}
\begin{proof}
For the dual estimate, integrate
$|\sum_f b_f f(z)/\|f\|_{\rm Pet}|^2(\Im z)^k$ against hyperbolic
area on $|\Re z|\le1/2$, $\Im z\ge k/(100N)$. The integral equals
\[
 \sum_{n\ge1}\left|\sum_f b_f\sqrt{w_f}\lambda_f(n)\right|^2
          \frac{\Gamma(k-1,\pi nk/(25N))}{\Gamma(k-1)} .
\]
The gamma ratio is at least $1/2$ for $n\le N$ and $k$ large
by Chebyshev's inequality for the gamma law.
Fold the strip to the standard fundamental domain. At a point
$z$ of imaginary part $y$ the multiplicity is at most the number
of primitive pairs $(c,d)$ up to sign with $|cz+d|^2\le100Ny/k$.
For $c=0$ this is $O(1)$. Otherwise $|c|\le10\sqrt{N/(ky)}$,
with $O(1+\sqrt{Ny/k})$ choices for $d$ at each $c$.
Since $y\ge\sqrt3/2$, the total is $O(1+N/k)$.
Orthogonality of the forms and duality prove \eqref{sieveineq}.

\end{proof}
\lead{Consequences}
If $F$ has polynomial length and is supported on $n>N_0$, a
dyadic decomposition and Cauchy--Schwarz give
\begin{equation}\label{tailLS}
 \avg{|F|^2}\ll(1/N_0+1/k)(\log k)\|F\|_+^2.
\end{equation}
For $i=0,1$, the corresponding formal means of $|F|^2$ are
$\ll\exp(O(M))\|F\|_+^2/N_0$. Indeed, for $i=1$ use
\[
 \EE_1|F|^2=\sum_d\left|\sum_t\frac{c_{dt}}{\sqrt t}\right|^2
 \ll(\log k)\sum_n d(n)|c_n|^2
\]
by \eqref{kernel} and Cauchy--Schwarz. The standard divisor bound
$d(n)\le\exp(O(M))$ for $n\le k^{O(1)}$ gives the assertion.

\subsection{Coefficient estimates for powers}\label{coeff}
Let $P$ be the contribution to $S$ of any subinterval of
$((\log k)^2,x]$, where $(\log k)^2\le x\le z$, with an optional constant
shift of size $O(1)$. For integers $0\le t=O(M)$ we need
\begin{align}
 \|(P/\sqrt M)^t\|_0&\le e^{O(M)},\label{coeff0}\\
 \|(P/\sqrt M)^t\|_+^2&\le e^{O(M)}(x/\log_2 k)^t,\label{coeff2}\\
 |(P/\sqrt M)^t|_+&\le e^{O(M)}(x/(\sqrt M\log_2 k))^t.\label{coeff1}
\end{align}
The same estimates hold for a product of at most three such
powers, with $t$ the total degree and $x$ a common upper bound.

For \eqref{coeff0}, the squared prime coefficients sum to $O(1)$.
For any real coefficients, multinomial expansion gives
\[
 \big\|\sum c_p U_p\big\|_{L^{2t}(\mu_0)}
               \le\sqrt{2t}\big(\sum c_p^2\big)^{1/2}\qquad(t\ge1).
\]
For \eqref{coeff2} multiply each formal coefficient by $\sqrt n$
and dominate coefficientwise by replacing each
$\lambda(p)/\sqrt p$ by $\lambda(p)$ and taking absolute scalar
coefficients. This is valid by \eqref{hecke} because an output
index is at most the product of all input indices.
Apply the preceding moment inequality with $\pi(x)\ll x/\log_2 k$
and use H\"older for products. For \eqref{coeff1}, each step
involving a prime costs at most two coefficients by \eqref{hecke},
giving the bound directly.

\lead{Cost of the Taylor coefficients}
In $R_{v_i}(\sqrt M\,t)$ the sum of the absolute scalar
coefficients in $t$ is at most
$\exp(|v_i|\sqrt M/2+v_i^2/8)=e^{O(M)}$ by the series majorant
at 1. The same holds after shifting the argument by $O(1)$
and squaring. Multiplication by a quadratic then gives degree
at most $m+O(M^{3/4}+1)$.
The auxiliary factors used here in $T$ of degree $O(\log_2 k)$ cost $e^{O(M)}$
even in $|\cdot|_+$ since $(\log_2 k)\log y=M$.

\subsection{The ordinary and second moments}\label{ends}
\begin{proof}[Proof of \eqref{zero} and \eqref{second}]
Write $Q_0\Hh_\ell(T)=F^2$ with
$F=R_{v_0}(S)T^\ell/\sqrt{(2\ell-1)!!}$. Replacing the factor
$T^\ell/\sqrt{(2\ell-1)!!}$ by $1$ or $S-v_0$ gives the cases
$Q_0$ and $Q_0(S-v_0)^2$. By Section~\ref{coeff} and disjointness of
the two prime intervals,
\[
 \log\|F\|_+^2\le (m/2)(A\log_2 k-\log_3 k)+O(M),\qquad
                         \|F\|_0\le e^{O(M)} .
\]
The term $O(M^{3/4}\log_2 k)$ is $o(M)$. In the range of \eqref{zero}
the first right side is at most $\log k-(C/2-O(1))M$.
Split $F$ at index $k/100$. For the short part the Gram matrix
equals the identity up to exponentially small entries by the
Petersson formula. Indeed its Bessel argument is at most
$4\pi k/(100c)$ at modulus $c$, so \eqref{poisson} and Stirling's
formula give an exponential saving after summation over $c$. The sum of squares of the short coefficients is $O(1)$
by the model calculation, and their absolute sum is
$O(\sqrt k)$ by Cauchy--Schwarz.
For the long part use \eqref{tailLS}, and for its model norm use
$\|F_{\rm long}\|_0^2\le100\|F\|_+^2/k$. Taking $C$ large makes
both errors $o(1)$. The model evaluation in Section~\ref{herm_model}
and the triangle inequality now give \eqref{zero}.

\lead{Second moment}
All indices in $Q_2\Hh_\ell(T-2b)$ are at most
$k^{\gamma+o(1)}\le k^{3/4}$ since $A/(2A-1)<3/4$.
By \eqref{coeff1},
\[
 \log |Q_2\Hh_\ell(T-2b)|_+
 \le m\big((A-1/2)\log_2 k-\tfrac12\log_3 k\big)+O(M).
\]
Indeed $\log(z/(\sqrt M\log_2 k))=(A-1/2)\log_2 k-\tfrac12\log_3 k$.
By \eqref{t2} the total error is
$\ll (\log k)^8 k^{-1/2}|Q_2\Hh_\ell(T-2b)|_+$. Its logarithm is at most
\[
 -\tfrac12\log k+\gamma\left(1-\frac1{2A}-\frac{\log_3 k}{2A\log_2 k}\right)\log k+O(M).
\]
At the upper endpoint of \eqref{second} the terms of order
$M\log_3 k$ cancel.
The fixed $C$ absorbs the $O(M)$ remainder. The model main term
from Section~\ref{herm_model} completes the proof.
\end{proof}

\section{The long mixed moment}\label{long}
\subsection{Sorting by the largest prime factors}\label{sorting}
Return to the degree $m$ and prime sums of Appendix~\ref{old}.
We prove \eqref{first} in three steps. Put
\[
 h_*=\lfloor M/(4A-2)\rfloor,\qquad
 N_0=k\exp(-C_0 M),\qquad J_0=\lceil10\log_3 k\rceil,
\]
where $C_0$ is a sufficiently large fixed constant.
By Section~\ref{coeff} the test reduces to powers of
$(S-a)/\sqrt M$ of degrees
\[
 h\le m+O(M^{3/4}+1),
\]
with optional auxiliary factors of degree at most two in $T-b$.
All sums of absolute scalar multipliers, including the multinomial
expansions below, are $\le\exp(O(M))$.
It suffices to save $\exp(-C_1M)$ in each normalized comparison
for a sufficiently large prescribed $C_1$.

Split the prime sum at the points $ze^{-j}$.
Let $H_j$ be the part of $S$ with $p>ze^{-j}$ and write
$I_j=H_{j+1}-H_j$ for the next interval.
In the expansion of $(S-a)^h$, count occurrences including
multiplicity, treating the constant as a low factor.

\lead{Choice of the column}
If $h<h_*$ all products have length $\le k^{\gamma_*-1+o(1)}$ and
the short first trace applies with exponentially small error.
Otherwise use the following disjoint classes.
For each $0\le j<J_0$ include monomials
\[
 H_j^s I_j^t (S-a-H_{j+1})^{h-s-t},\qquad s<h_*\le s+t,
\]
with their multinomial coefficients. The index $j$ records the
interval of the $h_*$-th largest prime. Assign
$H_j^s I_j^{h_*-s}$ to the column and
$I_j^{s+t-h_*}(S-a-H_{j+1})^{h-s-t}$ to the row. Divide each factor by
$\sqrt M$ as above, and attach the auxiliary polynomial to
the row. Thus all column primes exceed $ze^{-j-1}$ and all row
primes in the first interval are at most $ze^{-j}$.

For the remaining terms there are fewer than $h_*$ occurrences
above $ze^{-J_0}$. Put them all in the column and fill it up to
degree $h_*$ with low factors. Every remaining first-interval
row prime is at most $ze^{-J_0}$. This splitting is algebraic
and does not require coprimality.

\subsection{Rows below the cutoff}\label{below}
Write $F$ for one normalized row polynomial, $G$ for its column.
Their coefficient norms $\|F\|_0,\|G\|_0$ are both at most
$\exp(O(M))$ by \eqref{coeff0} and independence of the two prime
intervals. The column length is at most $z^{h_*}\le k^{\gamma_*-1}$
since $h_*=\lfloor(\gamma_*-1)M/A\rfloor$.
Its support has at most
\[
 \binom{\pi(z)+h_*}{h_*}
           \le\exp\{(1-1/A)(\gamma_*-1)\log k+O(M)\}
\]
members. Every output index has at most $h_*$ prime factors
by \eqref{hecke}. The logarithm of the binomial coefficient is at
most $h_*\log(e(\pi(z)+h_*)/h_*)$, and $\pi(z)\ll z/\log_2 k$ cancels the
extra factor of $\log_2 k$ from $h_*\asymp M$.

Split $F=F_{\le}+F_>$ according as its Hecke index is
at most $N_0$ or larger. By the two bounds on the support
of $G$ and the coefficient norms, Lemma~\ref{lem:bilin} gives
\begin{equation}\label{belowest}
 \left|\avg{L_f F_{\le} G}-2\EE_1(F_{\le}G)\right|
    \le\exp\big((-C_0/2+O(1))M\big).
\end{equation}
Here $(2-1/A)(\gamma_*-1)=1/2$. The implied constant is independent
of $C_0$. Choose $C_0$ first to dominate all
scalar costs and obtain the required saving.

\lead{The last class}
For the terms with fewer than $h_*$ primes above $ze^{-J_0}$,
$F_>$ is empty. Indeed
\[
 \log\max\operatorname{supp}F
        \le(h-h_*)(A\log_2 k-J_0)+2\log y.
\]
Use $h\le \gamma M/A+O(M^{3/4}+1)$ and
$\gamma\le\gamma_*+\big((\gamma_*/A)\log_3 k-C\big)/\log_2 k$. This gives at most
\[
 \log k+\left(\frac{\gamma_*-10}A+o(1)\right)M\log_3 k
                       \le \log k-C_0M .
\]
If $F_>$ is nonempty, the length estimate at $j=0$ requires
\[
 h-h_*\ge M/A-O_{C_0}(M/\log_2 k).
\]

\subsection{Long rows and the second moment of a column}\label{above}
It remains to handle $0\le j<J_0$ with $F_>\ne0$.
The weighted coefficient bound \eqref{coeff2} with $x=ze^{-j}$
and the large sieve \eqref{tailLS} give
\begin{equation}\label{row}
 \avg{|F_>|^2}+\EE_1|F_>|^2
 \le\exp\{-\log k+(h-h_*)(A\log_2 k-\log_3 k-j)+O_{C_0}(M)\}.
\end{equation}
The powers of $T-b$ have disjoint prime support and cost
$\exp(O(M))$ in this estimate.

\lead{The column}
All coefficients of $G$ are nonnegative since it is a product of
uncentered prime sums with positive weights. We claim
\begin{equation}\label{column}
 \avg{L_f^2G^2}+\EE_1 G^2
       \le \exp\{h_*(\log(j+1)-\log_3 k)+O(M)\}.
\end{equation}
For either $\EE_1$ or $\EE_2$, the sum of squared prime
coefficients of $H_{j+1}$ is $O((j+1)/\log_2 k)$ by partial summation.
The mean has the same bound. Under these independent product
laws the $L^{2h_*}$ norm of $H_{j+1}$ is consequently
$\ll\sqrt{h_*(j+1)/\log_2 k}$ by the exponential moment inequality for
bounded independent variables. Indeed centering each local term
gives a moment generating function at most
$\exp(Ct^2(j+1)/\log_2 k)$ for real $t$, and integration of its two
Gaussian tail bounds gives this estimate. Since $G^2$ is
dominated coefficientwise by $(H_{j+1}/\sqrt M)^{2h_*}$ and the
model functionals are nonnegative on each Hecke index, this
suffices for both model bounds. The second-moment main term is
at most $2C_k\EE_2G^2$ by nonnegativity of the coefficients.

For its error, $G^2$ has length $\le k^{2(\gamma_*-1)}<k^{3/4}$.
By \eqref{t2} and \eqref{coeff1} the error is at most
\[
 e^{O(M)}k^{-1/2}\left(\frac{z}{\sqrt M\log_2 k}\right)^{2h_*}
             =\exp\{-h_*\log_3 k+O(M)\}.
\]
The equality uses $(\gamma_*-1)(2-1/A)=1/2$.
This proves \eqref{column}.

\subsection{Completion of the first-moment estimate}\label{endfirst}
Apply Cauchy--Schwarz separately to the arithmetic sum and
its model. From \eqref{row} and \eqref{column} the squared
magnitude of their difference is bounded by the exponential of
\[
 -\log k+(h-h_*)A\log_2 k-h\log_3 k
       -j(h-h_*)+h_*\log(j+1)+O_{C_0}(M).
\]
Since $h-h_*\gg M$ on the remaining rows and $h_*\ll M$,
the $j$-dependent part is bounded above by $O(M)$ uniformly.
The expression is increasing in $h$ after this removal.
Using $h\le m+O(M^{3/4}+1)$ yields
\[
 (\gamma-\gamma_*)\log k-\frac{\gamma}{A}M\log_3 k+O_{C_0}(M).
\]
The error from the excess Hermite degree is $O(M^{3/4}\log_2 k)=o(M)$.
At the stated endpoint in \eqref{first}, this expression is
$\le(-C+O_{C_0}(1))M$. Choose $C$ sufficiently large after $C_0$.
The result absorbs the scalar sums in Section~\ref{sorting}.
Together with \eqref{belowest} and Section~\ref{herm_model}
this proves \eqref{first}, including both variants.
\hfill\qedsymbol

\lead{Source of the gain}
The term $-h\log_3 k$ has two contributions. The weighted row norm uses
the prime count $\pi(x)\ll x/\log_2 k$. On the column side both the
mean square of the prime sum in a thin interval and the divisor
error in \eqref{t2} save the same factor $1/\log_2 k$ per occurrence,
up to the displayed dependence on $j$. Keeping this factor
through the last application of Cauchy--Schwarz gives the
coefficient $\gamma_*/A$ in \eqref{first}.

For example along sequences with
$\gamma=\gamma_*+0.20\,\log_3 k/\log_2 k+O(1/\log_2 k)$, the mixed first-moment
asymptotic now follows since $\gamma_*/A=0.23458\ldots$.
This unconditional endpoint still tends to $\gamma_*$.

\subsection{The first moment under a bound for the maximum}\label{grh}
\begin{prop}\label{prop:grh}
For either sign the mixed first moment \eqref{first} and both variants
hold for $\gamma\le1.2761$ if
\begin{equation}\label{pointL}
 \max_{f\in\HH} L_f\le\exp((3/4+o(1))M).
\end{equation}
Assume GRH for the standard $L(s,f)$, $f\in\HH$. Then
\eqref{first} and its variants hold in the full range of \eqref{zero},
namely for some sufficiently large absolute $C$ and all
\[
 \boxed{\displaystyle
 \gamma\le 2+\frac{(2/A)\log_3 k-C}{\log_2 k},\qquad A=2e.}
\]
The main terms with both, one or neither of the two squared
deviations are $1$, $3/2$ and $2$, respectively.
\end{prop}
Chandee \cite[Corollary 1.3]{Ch} gives \eqref{pointL} under GRH,
since the conductor parameter is of order $k^2$. To reach the
second range we also use a prime sum to estimate the contribution
of large central values.

\begin{proof}[Proof under \eqref{pointL}]
\lead{A decomposition common to both proofs}
Put $A=2e$, $M=\log k/\log_2 k$ and $\gamma=Am/M$.
We assume $m/\log_2 k\to\infty$ as in Appendix~\ref{old}.
Partition $[2,A]$ into a fixed number of intervals of width
at most $10^{-6}$ with a boundary at $11/4$. Group the primes
of $S$ according to the interval containing $\log p/\log_2 k$. Write $t_j$ for
the right endpoints, $S_j$ for the corresponding parts of $S$,
$p_j=\EE_0S_j^2$ and $v=\ee\sqrt{2m}$. Thus $\sum p_j=1$ and
\[
 \sum_{\mathbf n} C_{\mathbf n}\mathbf w^{\mathbf n}
 =\exp\left\{\frac v2\sum_jw_j(S_j-ap_j)
             -\frac{v^2}8\left(1+\sum_jp_j w_j^2\right)\right\}.
\]
Setting all $w_j=w$ recovers $F_v(w,S-a)$.
Squaring the sum over $|\mathbf n|\le d_v=m/2+O(M^{3/4})$
gives $Q_1$. Here $J$ denotes the fixed number of blocks.
There are at most $(d_v+1)^{2J}=e^{o(M)}$ pairs. For positive $r_j$ with $\sum p_jr_j^2=1$,
Cauchy's formula on $|w_j|=r_j$ gives
\[
 \|C_{\mathbf n}\|_0
 \le\exp\left\{\frac{v^2}{8}\left(\sum_jp_j r_j^2-1\right)+O(|v|)\right\}
      \prod_jr_j^{-n_j}
 =e^{o(M)}\prod_j r_j^{-n_j}.
\]
Indeed the subgaussian estimate on each block gives the exponent
above by $2(\Re w_j)^2-\Re(w_j^2)=|w_j|^2$ and
$\sum_jp_jr_j\le1$.
At $r_j=1$ for all $j$ this gives $\|C_{\mathbf n}\|_0\le e^{o(M)}$. On this same torus the
$L^4(\mu_0)$ norm of the exponential is $e^{O(M)}$ by the
subgaussian bound, so $\|C_{\mathbf n}\|_{L^4(\mu_0)}\le e^{O(M)}$.

Write $h_j=n_j+n'_j$ in a pair of coefficients. Let $H$ be the factor
multiplying $L_fQ_1$ in \eqref{first} or one of its variants.
On both the model and the arithmetic family $\|H\|_\infty=e^{o(M)}$
since $\log y=o(M)$. Its length is $k^{o(1)}$. Throughout the
proof we compare the term for each pair with
$2\EE_1(C_{\mathbf n}C_{\mathbf n'}H)$.
By \eqref{spectral}, changing from $\mu_0$ to $\mu_1$ in the
squared norm of a polynomial of length $k^{O(1)}$ costs at most
$\exp(O(\sqrt M))$. This will preserve the fixed exponential
savings below.

\lead{Allocating factors according to their lengths}
Take
\[
 \Gamma=1.2761,\qquad g_0=\gamma_*-10^{-6},\qquad
 \gamma_*=1+\frac{A}{2(2A-1)} .
\]
Suppose $\gamma\le\Gamma$. When $\sum t_j h_j\le g_0 M$,
expand each pair into monomials in the $S_j/\sqrt M$.
Each has at most $h_j$ occurrences from block $j$. Give an
occurrence in block $j$ cost $t_j$ and put a maximal subcollection
of total cost at most $(\gamma_*-1)M$ in the column.
If some occurrences remain, the unused allowance is less than $A$.
Thus the row, including its fixed multiplier, has length
$N\le k^{1-10^{-6}+o(1)}$. This is also true for an empty remainder.

Write $v_j$ for the number assigned to the column from block $j$.
The column support $\mathcal J$ has largest index at most
$k^{\gamma_*-1}$. Every output there has
at most $v_j$ prime factors in that block, counted with multiplicity.
Hence
\[
 \begin{aligned}
 \frac{\log|\mathcal J|}{\log k}
 &\le\frac{1}{\log k}\sum_j\log\binom{\pi((\log k)^{t_j})+v_j}{v_j}
 \le \sum_j(t_j-1)v_j/M+o(1)\\
 &\le(1-1/A)(\gamma_*-1)+o(1).
 \end{aligned}
\]
The binomial bound follows from $\log M=\log_2 k-\log_3 k$
and $v_j\log(M/v_j)=O(M)$ for nonzero $v_j$. Since
$(2-1/A)(\gamma_*-1)=1/2$, \eqref{operator} bounds the
squared operator norm by $k^{-10^{-6}+o(1)}$. Its product form permits even a split within
one block. The absolute scalar costs and both coefficient norms
are $e^{O_J(M)}$ by Section~\ref{coeff}, using H\"older over the fixed
partition. The operator norm itself saves $k^{-10^{-6}/2+o(1)}$,
which absorbs all these costs.

\lead{The complementary pairs}
For $\sum t_jh_j>g_0M$ put
\[
 p_*=\sum_jp_j e^{-310(A-t_j)},\qquad
 r_j=p_*^{-1/2}e^{-155(A-t_j)}.
\]
Since $g_0M/A<\sum h_j\le(\Gamma/A+o(1))M$, the coefficient
estimate with $\sum p_jr_j^2=1$ yields
\[
 \|C_{\mathbf n}\|_0\|C_{\mathbf n'}\|_0
 \le\exp\left\{-M\left(\frac{g_0}{2A}\log(1/p_*)
                     -155(\Gamma-g_0)+o(1)\right)\right\}.
\]
By Mertens' formula the masses $p_j$ tend to the integrals of
$\dd t/t$ over the blocks since $\log(A/2)=1$. Rounding up to
$t_j$ costs a factor at most $e^{0.00031}$.
Using $1/t\le1/A+(A-t)/(2A)$ on $[2,A]$ gives
\[
 p_* \le e^{0.00031}\int_2^A e^{-310(A-t)}\frac{\dd t}{t}+o(1)
 \le e^{0.00031}\left(\frac1{310A}+\frac1{2A\cdot310^2}\right)+o(1).
\]
With this bound the rate
$g_0\log(1/p_*)/(2A)-155(\Gamma-g_0)$ exceeds $0.75035$
for large $k$. Thus the model contribution is exponentially small.
Each coefficient has length at most $k^{\Gamma/2+o(1)}$.
Since $\Gamma/2<1$, the short Petersson formula gives
\[
 \avg{|C_{\mathbf n}|^2}=(1+O(e^{-c_0k}))\|C_{\mathbf n}\|_0^2
\]
for an absolute $c_0>0$. Indeed the Gram error has exponentially
small entries and polynomial dimension.
Cauchy--Schwarz and \eqref{pointL} therefore absorb all these pairs.
Summing the comparisons and using Section~\ref{herm_model}
for the main terms proves the first assertion.
\end{proof}

\subsection{The full ordinary trace range under GRH}\label{fullgrh}
\begin{proof}[Proof under GRH]
We use the coefficients and the partition of Section~\ref{grh}.
Throughout the range of \eqref{zero} the cutoff satisfies $d_v\le M/A+o(M)$.

\lead{Arithmetic norms at the endpoint}
Expand in the variables $S_j/\sqrt M$. The absolute scalar sum is
$e^{O_J(M)}$ by taking absolute values in the exponential series
at unit arguments. Each monomial has total degree at most $d_v$.
The squared weighted norms multiply over disjoint prime blocks,
so applying \eqref{coeff2} in each block gives
\[
 \log\|C_{\mathbf n}\|_+^2
 \le d_v(A\log_2 k-\log_3 k)+O_J(M)
 \le \log k-(C/2-O_J(1))M .
\]
Split at index $k/100$ as in Section~\ref{ends}. Petersson gives the short
squared norm with exponentially small error. By \eqref{tailLS} the long
squared norm is $\ll k^{-1}(\log k)\|C_{\mathbf n}\|_+^2$.
Choosing $C$ large after fixing the partition yields uniformly
\[
 \avg{|C_{\mathbf n}|^2}^{1/2}\le\|C_{\mathbf n}\|_0+e^{-2M}.
\]

\lead{A single coefficient near length $k$}
Put $\delta=10^{-6}$ and $s(\mathbf n)=M^{-1}\sum_j t_j n_j$.
The length of $C_{\mathbf n}$ is at most $k^{s(\mathbf n)}$.
If $s(\mathbf n)>1-\delta$, take $b_0=10^4$ and
\[
 P=\sum_jp_j e^{-b_0(A-t_j)},\qquad
 r_j=P^{-1/2}e^{-b_0(A-t_j)/2}.
\]
By Mertens' formula, the block masses tend to the integrals of
$\dd t/t$ since $\log(A/2)=1$. Rounding up to the endpoints gives
$P\le e^{0.1}\int_2^A e^{-b_0(A-t)}\dd t/t+o(1)
\le e^{0.1}/(2b_0)+o(1)$.
As $(1-\delta)M/A<|\mathbf n|\le M/A+o(M)$,
\[
 \frac1M\log\|C_{\mathbf n}\|_0
 \le-\frac{1-\delta}{2A}\log(1/P)+\frac{b_0\delta}2+o(1)<-0.88 .
\]
If either vector satisfies this length condition, Cauchy--Schwarz,
the arithmetic norm estimate and \eqref{pointL} give a contribution
$\ll e^{-(0.88-3/4+o(1))M}$ per pair. The model contribution is
also exponentially small by \eqref{spectral}.

\lead{A bilinear split for the other pairs}
For $I=\{j:t_j\le11/4\}$ put
\[
 d_R=M^{-1}\sum_{j\notin I} t_j h_j,\qquad
 d_C=M^{-1}\sum_{j\in I}(t_j+7/4)h_j .
\]
Suppose $d_R\le0.995$ and $d_C\le0.49$. The generating function
factors across the blocks. Put the factors for $I$ in the column,
and all others with $H$ in the row. The row length is
$N\le k^{d_R+o(1)}$. With $D=\sum_{j\in I}h_j$, the column support
$\mathcal J$ satisfies
\[
 \max\mathcal J\le k^{d_C-7D/(4M)},\qquad
 |\mathcal J|\le\binom{\pi((\log k)^{11/4})+D}{D}
                 \le k^{7D/(4M)+o(1)}.
\]
Indeed each output has at most $D$ prime factors, and
$D\log(M/D)=O(M)$ for $0<D=O(M)$, with $D=0$ immediate.
Consequently
\[
 N/k\le k^{-0.005+o(1)},\qquad
 N|\mathcal J|\max\mathcal J/k^{3/2}\le k^{-0.015+o(1)} .
\] Taking the square root in the product version of
\eqref{operator} gives a saving of $k^{-0.0025+o(1)}$.
To bound the coefficient norms,
allocate the scalar $e^{-v^2/8}$ across the blocks with exponents
$p_j$. Each group coefficient is then a Cauchy integral of its
own exponential, with $L^4$ norm at most $e^{O(M)}$ on the unit
circles. The two coefficients on a side give $e^{O(M)}$ in $L^2$.
Multiplying the row by $H$ uses only its supremum. There is no
coprimality condition on the resulting row and column indices.

\lead{Exponential decay in the model}
If a constraint fails, write it as $\sum_j u_jh_j>a_0M$,
where $(u_j,a_0)$ are the weights and threshold for $d_R$ or
$d_C$. In both cases $(2/A)\sum_jp_ju_j<a_0$ with a fixed margin.
Indeed the two limiting means, including the factor $2/A$, are
bounded above respectively by
\[
 \frac2A(A-11/4+10^{-5})<0.989,\qquad
 \frac2A\left(\frac34+\frac74\log(11/8)+10^{-5}\right)<0.482 .
\]
Take $Z=\sum_jp_j e^{\tau u_j}$ and $r_j=e^{\tau u_j/2}/\sqrt Z$.
As $\sum h_j\le(2/A+o(1))M$, the coefficient bound gives
\[
 \|C_{\mathbf n}\|_0\|C_{\mathbf n'}\|_0
 \le \exp\left\{-\tfrac M2\left(\tau a_0-\tfrac2A\log Z+o(1)\right)\right\}
 \le e^{-\eta M}
\]
for small fixed $\tau>0$ and $0<\eta<1$, by expansion at zero.
For example take $\tau=10^{-3}$ and use
$\log Z\le\tau\sum p_j u_j+\tau^2(\max u_j)^2/8$, with
$\max u_j\le A$ in the row and $\max u_j\le9/2$ in the column.
Both rates exceed $2\cdot10^{-6}$ in the limit.
This suffices for the model by \eqref{spectral}.

\lead{An exceptional set under the ordinary trace}
Choose $0<\epsilon<\eta/4$ and then a sufficiently large fixed $B$.
Repeat the proof of \eqref{chand} using \cite[proof of Theorem 2.1, (13)]{Ch}, with smoothing parameter $1$ and $x=(\log k)^B$ to get
\[
 \begin{gathered}
 \log L_f\le X_f+O(M/B+\log_3 k)\le X_f+\epsilon M,\\
 X_f=\sum_{p\le x}\frac{\lambda_f(p)}{\sqrt p}
     e^{-\log p/\log x}\left(1-\frac{\log p}{\log x}\right).
 \end{gathered}
\]
The zero term is nonpositive. The conductor contributes
$O(\log k/\log x)$ with an absolute constant, and higher prime
powers contribute $O(1+\log_2 x)$ by Deligne. Where $X_f\le\epsilon M$,
Cauchy--Schwarz and the arithmetic norm estimate now give
$e^{-(\eta-2\epsilon+o(1))M}$ for the absolute contribution per pair.

Take $r=\lfloor cM\rfloor$ with $0<c<\delta/(2B)$. For each remaining pair,
$\max(s(\mathbf n),s(\mathbf n'))\le1-\delta$. Thus $C_{\mathbf n} X^r$
has length at most $k^{1-\delta/2}$ and Petersson gives
\[
 \avg{|C_{\mathbf n}|^2 X_f^{2r}}
 \le 2\EE_0(|C_{\mathbf n}|^2 X^{2r})
 \le e^{O_J(M)}(C_1 r\log_3 k)^r .
\]
Here the Gram error is exponentially small in operator norm.
The polynomial $X$ is obtained from $X_f$ by replacing $\lambda_f(p)$ by
$U_p$. Under $\mu_0$ its variance is $O(\log_3 k)$ and
$\|X\|_{4r}\ll\sqrt{r\log_3 k}$. Thus Cauchy--Schwarz gives the
last inequality using $\|C_{\mathbf n}\|_4^2\|X\|_{4r}^{2r}$,
even when the two prime supports overlap. Dividing by
$(\epsilon M)^{2r}$ bounds the squared mass on $X_f>\epsilon M$ by
\[
 \exp\{O_J(M)+r(\log r+\log_4 k-2\log M+O_\epsilon(1))\}
       =k^{-c+o(1)} .
\]
Cauchy--Schwarz and \eqref{pointL} absorb this exceptional set.
Indeed the supremum of $L_f|H|$ is at most $e^{(3/4+o(1))M}$,
whereas the product of the two restricted norms is at most $k^{-c+o(1)}$.
All constants are fixed before $k$ tends to infinity.
Summing over the $e^{o(M)}$ pairs and applying Section~\ref{herm_model} for the
model main terms proves the proposition.
\end{proof}

\subsection{From degree to central values}
Proposition~\ref{prop:grh} enlarges the range for \eqref{first}
but leaves \eqref{second} unchanged. Even at the endpoint for
\eqref{zero} the degree is $O(M)$, whereas a gain of $\sqrt{\log_3 k}$
on this fixed prime interval would require $m\asymp M\log_3 k$.

\begin{cor}\label{hc}
In the common range of \eqref{zero}--\eqref{second}, for either
sign at least $k\exp(-m-O(\sqrt m+\log_2 k))$ forms satisfy
\[
 L_f>0,\qquad
 \log L_f=\ee a\sqrt{2m}+b^2/2+O(\sqrt{\log_2 k}).
\]
\end{cor}
\begin{proof}
On $|S-v_0|\le2$ one has, uniformly for $i=0,1,2$,
\begin{equation}\label{localQ}
 \log Q_i=v_i^2/2+v_i(S-v_0)+o(1).
\end{equation}
Indeed put $s=S-ia$, $v=v_i$ and $\rho=1+|v|^{-1/2}$.
Completing the square in $\cos(\arg w)$ gives
\[
 \log\frac{\max_{|w|=\rho}|F_v(w,s)|}{F_v(1,s)}
 \le (s-v)^2/4+v^2(\rho^2-1)/8 .
\]
Subtracting $d_v\log\rho+\log(\rho-1)$ bounds the log of the
relative Taylor error by $-(3/4+o(1))|v|$.
Evaluating $F_v(1,s)^2$ proves \eqref{localQ}.
In particular, the logarithms of $Q_0/Q_1$ and $Q_1/Q_2$ are
both $\ee a\sqrt{2m}+O(1)$.

On $(S-v_0)^2+(T-b)^2\le4$ the $L_fQ_1$ mass is at least
$1+o(1)$ by \eqref{first}. Both auxiliary powers have logarithm
$b^2/2+O(\sqrt{\log_2 k})$ there. Below the claimed interval
the ordinary trace bounds the mass by
$\exp(-(C-O(1))\sqrt{\log_2 k})$ if its half-width is
$C\sqrt{\log_2 k}$. Above it the second moment gives the same
bound times $O(\exp(\log_2 k-b^2))$.
Here $b^2=\log_2 k-3\log_3 k+O(1)$ by Mertens' formula.
Taking $C$ large leaves positive mass bounded away from zero.
On this set $Q_1\le\exp(m+O(\sqrt m))$ by \eqref{localQ}.
Dividing by the maximum possible weight gives the count.
\end{proof}

\clearpage
\phantomsection

\par\smallskip
\begingroup
\small
\noindent\authoraddress\par
\noindent\textit{Email}\quad\href{mailto:\authoremail}{\authoremail}\par
\endgroup
\end{document}